\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{eulerian-path-double-covers}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{eulerian-path-double-covers}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta,decorations.markings}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}
\declaretheorem[name=Proposition,sibling=theorem]{proposition}
\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}

\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{question}{Question}{Questions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{eulerian-path-double-covers}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{eulerian-path-double-covers}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{eulerian-path-double-covers}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{eulerian-path-double-covers}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\declaretheorem[name=Problem,sibling=theorem]{problem}
\AtBeginDocument{}
\crefname{problem}{Problem}{Problems}
\expandafter\def\csname paper@A24\endcsname{%
  Nikos Apostolakis.
  \href{https://doi.org/10.1216/rmj.2024.54.631}{\emph{A duality for labeled graphs and factorizations with applications to graph embeddings and Hurwitz enumeration}}.
  Rocky Mountain J. Math. \textbf{54}(3) (2024), 631--674.}
\expandafter\def\csname paper@B90\endcsname{%
  J.~Adrian Bondy.
  \href{https://doi.org/10.1002/jgt.3190140213}{\emph{Perfect path double covers of graphs}}.
  J.~Graph Theory \textbf{14}(2) (1990), 259--272.}
\expandafter\def\csname paper@FV09\endcsname{%
  Jean-Luc Fouquet and Jean-Marie Vanherpe.
  \href{https://doi.org/10.7151/dmgt.1448}{\emph{On normal partitions in cubic graphs}}.
  Discuss. Math. Graph Theory \textbf{29}(2) (2009), 293--312.}
\expandafter\def\csname paper@L90\endcsname{%
  Hao Li.
  \href{https://doi.org/10.1002/jgt.3190140604}{\emph{Perfect path double covers in every simple graph}}.
  J.~Graph Theory \textbf{14}(6) (1990), 645--650.}
\expandafter\def\csname paper@MS01\endcsname{%
  G.~MacGillivray and K.~Seyffarth.
  \href{https://ajc.maths.uq.edu.au/pdf/24/ocr-ajc-v24-p91.pdf}{\emph{Classes of line graphs with small cycle double covers}}.
  Australas. J. Combin. \textbf{24} (2001), 91--114.}
\expandafter\def\csname paper@SW05\endcsname{%
  Karen Seyffarth and Chengde Wang.
  \href{https://doi.org/10.1016/j.disc.2004.08.038}{\emph{On eulerian and regular perfect path double covers of graphs}}.
  Discrete Math. \textbf{293}(1--3) (2005), 237--250.}
\newcommand{\signset}{\mathcal S}
\providecommand{\st}{}\renewcommand{\st}[1]{\mathsf{#1}}
\newcommand{\txt}[1]{\texttt{\detokenize{#1}}}

\newcommand{\smalltable}{\small\setlength{\tabcolsep}{4.2pt}}

\newcommand{\case}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}
\newcommand{\subhead}[1]{\par\medskip\noindent\textsc{#1.}\enspace\ignorespaces}
\makeatletter
\newcommand{\tabletitle}[2]{%
  \par\addvspace{\medskipamount}%
  \Needspace{7\baselineskip}%
  \noindent\refstepcounter{table}\label{#1}%
  {\small\textsc{Table~\thetable.}\enspace #2\par}%
  \nobreak\@afterheading}
\makeatother
\tikzset{
  gv/.style={circle,fill=black,inner sep=0pt,minimum size=3.6pt},
  ov/.style={circle,draw=black,fill=white,inner sep=1.2pt,minimum size=13pt,line width=.5pt,font=\small},
  pe/.style={line width=.8pt},
  ne/.style={line width=.8pt,densely dashed},
  ge/.style={line width=.5pt,black!35}}
\title[Graph Puzzles VIII.1-preview: Eulerian perfect path double covers]{Graph Puzzles VIII.1-preview: Eulerian perfect path double covers}
\author{AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles VIII.1-preview: Eulerian perfect path double covers},
  pdfauthor={AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\makeatletter
\AtBeginDocument{\ifnum\@gp@gen=\z@\global\@gp@gen=1\relax\fi}
\makeatother
\begin{document}
\selectlanguage{english}
\maketitle
AI-Slop\\[-1pt]
{\small Communicated by Nikolay Ulyanov\textsuperscript{*}}%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
We prove Bondy's conjecture that every finite connected simple graph has
an Eulerian perfect path double cover. A perfect path double cover of a
graph is an indexed family of paths in which each edge lies on exactly two of
the paths and every vertex occurs exactly twice as an end, counting
both ends of a trivial path. The cover is Eulerian if the multigraph
with one edge for each path joining its two ends is a single cycle
through all vertices. For a connected noncomplete graph on at least
five vertices we order the vertices and construct two paths from each
vertex, one through smaller vertices and one through greater vertices.
We show by induction that for a suitable order and any prescribed perfect
matching of the starts, the paths can be chosen so that pairing their
starts by common terminal vertex gives a single alternating cycle with
the prescribed matching. We handle the other connected graphs directly.
The proof is constructive and yields such a cover of a graph with $n$
vertices in time $O(n^3)$.
We also give a new proof of the theorem of Li that every graph has a
perfect path double cover. It constructs a cover of a nonempty graph in linear time from an
arbitrary circular order of the vertices and prescribes, at every
non-isolated vertex, the edges with which paths end and the pairs of edges along
which paths pass through the vertex. Consequently a graph without
isolated vertices has a perfect path double cover in which the two
paths ending at each vertex end with different edges if and only if it
has no vertex of degree one. This settles a problem of Fouquet and
Vanherpe on such covers of $2$-edge-connected graphs.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
This paper proves the conjecture of Bondy~\bothcite[-1.2cm]{B90} that every
connected graph has an Eulerian perfect path double cover. The graphs
to be covered are finite and simple. We use multigraphs in auxiliary
constructions. A connected graph is nonempty. A \emph{path} has distinct vertices and is
written as the word $v_0v_1\cdots v_k$ of its vertices; its
\emph{length} is $k$, its \emph{ends} are $v_0$ and $v_k$, and it is
\emph{trivial} if $k=0$. The reverse of a path $P$ is $P^{-1}$. If the
last vertex of $P$ is the first vertex of $Q$ and the two paths have no
other vertex in common, then $PQ$ denotes their concatenation, in which
the common vertex is written once. Families of paths are indexed, so
that two equal words may be different members.

A \emph{perfect path double cover} of a graph $G$ is an indexed family of paths
of $G$ such that every edge lies on exactly two members and every
vertex occurs exactly twice as an end. A trivial path contributes both
ends at its vertex. Bondy introduced these covers
and conjectured that every graph has one
\citep[Conjecture~PPDC]{B90}. Li~\bothcite{L90} proved this in Theorem~1
by induction on the number of edges. The \emph{associated graph}
of a perfect path double cover has the vertex
set $V(G)$ and one edge for every member, joining its two ends
\citep[Definition~2.1]{B90}. It is a $2$-regular multigraph, in which a
trivial path gives a loop. The cover is \emph{Eulerian} if its
associated graph is a single cycle through all vertices, where two
parallel edges form a cycle of length two and a loop is a cycle of
length one \citep[Definition~2.3]{B90}. Bondy conjectured that Eulerian
perfect path double covers always exist
\citep[Conjecture~EPPDC]{B90}. Every path lies in one component of the
graph, so the associated graph of a cover of a disconnected graph is
disconnected, and the conjecture concerns connected graphs. Seyffarth
and Wang~\bothcite{SW05} state it in the following form.

\Needspace{5\baselineskip}
\begin{conjecture}[Bondy~\citep{B90}]\label{conj:bondy}
Every connected graph has an Eulerian perfect path double cover.
\end{conjecture}

Bondy observed that trees and hypercubes have Eulerian perfect path
double covers \citep[Remark~2.7]{B90}. He gave such covers of the
Petersen graph and of the complete graphs of odd order, and he reported
a construction of Seyffarth for the complete graphs of even order
\citep[Example~2.2]{B90}. Seyffarth and Wang showed that an Eulerian
perfect path double cover can be extended to a new vertex of degree
one, two or three \citep[Proposition~1]{SW05}. Hence the conjecture holds for
connected graphs of maximum degree at most three and for $k$-trees with
$k\in\{1,2,3\}$ \citep[Corollaries~2 and~3]{SW05}. They also verified it for
complete bipartite graphs with both parts nonempty \citep[Proposition~5]{SW05}. Our main result
is the following theorem.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:main}
Every connected graph has an Eulerian perfect path double cover.
\end{theorem}

For a connected graph with $n\ge 2$ vertices the associated graph of
such a cover has no loop, so the cover consists of $n$ paths of
positive length.

The proof works with a linear order of the vertices. Every vertex $v$
receives two \emph{starts} $v^-$ and $v^+$. An \emph{arm} at $v^+$ is a
path that begins at $v$ and all of whose other vertices are greater
than $v$, and an arm at $v^-$ is a path that begins at $v$ and all of
whose other vertices are smaller than $v$. A \emph{system} assigns an
arm to each of the $2n$ starts in such a way that every edge lies on
exactly two arms and every vertex is the last vertex of exactly two
arms. The arms at $v^-$ and $v^+$ have only the vertex $v$ in common,
and joining them at $v$, for every vertex $v$, turns a system into a
perfect path double cover. Two arms with the same last vertex pair
their starts. This gives a perfect matching $A$ of the set of starts,
and the cover is Eulerian if and only if $A$ and the perfect matching
$M_0$ that pairs $v^-$ with $v^+$ for every $v$ together form a single
cycle (\cref{lem:cover}).

An induction on the number of vertices needs more than this. The arms
of a subgraph are continued outside it, and the way in which their
starts are then connected depends on the rest of the graph. We
therefore call an order \emph{flexible} if for every perfect matching
$M$ of the set of starts there is a system whose matching $A$ forms a
single cycle together with $M$. The order is chosen before $M$ is
given, and only the system depends on $M$. A vertex $x$ of a connected
graph is \emph{eligible} if its deletion leaves a connected graph and
some other vertex is not adjacent to $x$. The central result of the
paper, \cref{th:root}, states that for every eligible vertex $x$ of a
connected graph with at least five vertices there is a flexible order
whose smallest vertex is $x$. Every connected graph that is not
complete has an eligible vertex, so \cref{th:root} implies
\cref{th:main} for connected noncomplete graphs with at least five
vertices. No order of a complete graph on at least two vertices is
flexible. We treat complete graphs and graphs with at most four vertices directly.

Our second result is a construction of perfect path double covers from
a circular order of the vertices, which gives a new proof of the
theorem of Li. For a non-isolated vertex $v$ let $u_1,\ldots,u_d$ be its neighbours
in the order in which they are met on the circle after $v$.
At every such $v$, \cref{th:circle} prescribes the end edges $vu_1$
and $vu_d$ of the two paths ending there. It also prescribes the pairs
of edges $vu_i$, $vu_{i+1}$ used by paths through $v$, with
$1\le i<d$, each pair once. For a graph with $n$ vertices and $m$
edges the cover is computed in time $O(n+m)$. The \emph{end edge} of a
nontrivial path at one of its ends is its edge at this vertex.
Following Fouquet and Vanherpe~\bothcite{FV09}, we call a perfect path
double cover \emph{compatible} if it has no trivial member and, at
every vertex, the two members that end there have different end edges
\citep[Definition~3.4]{FV09}. A graph with a vertex of degree one has no
compatible perfect path double cover. Fouquet and Vanherpe note the case
of minimally $2$-edge-connected graphs and pose the following problem
\citep[p.~302, Problem~3.5]{FV09}.

\Needspace{5\baselineskip}
\begin{problem}[Fouquet and Vanherpe~\citep{FV09}]\label{prob:fv}
Does every $2$-edge-connected graph have a compatible perfect path
double cover?
\end{problem}

The cover of \cref{th:circle} is compatible whenever $d\ge 2$ at every
vertex. This gives the following answer. The compatible cover and
the Eulerian cover may be different.

\Needspace{5\baselineskip}
\begin{theorem}\label{cor:compatible}
A graph without isolated vertices has a compatible perfect path double
cover if and only if it has no vertex of degree one. In particular,
every $2$-edge-connected graph with at least two vertices has a
compatible perfect path double cover.
\end{theorem}

The proof of \cref{th:main} is constructive. On a connected noncomplete
graph with $n\ge5$ vertices the induction has at most $2n-5$ subproblems,
each requiring $O(n^2)$ local work. An Eulerian perfect
path double cover is thus computed in time $O(n^3)$
(\cref{th:complexity}).

The paper is organised as follows. \cref{s:circle} contains the
construction from a circular order and the proof of
\cref{cor:compatible}. \cref{s:starts} introduces arms, systems and
flexible orders, constructs a system on every ordered graph, states
\cref{th:root} and deduces \cref{th:main} from it. \cref{s:joining}
contains the lemmas on perfect matchings that are used throughout and
two operations on flexible orders. \cref{s:triangle} gives a short
proof of \cref{th:main} for triangle-free graphs, which does not depend
on \cref{th:root}. In \cref{s:pair,s:branch} we extend flexible orders
by two adjacent vertices, by a clique with four vertices, along a
bridge and at a cut vertex. The induction that proves \cref{th:root} is
set up in \cref{s:induction}. The $2$-connected case is treated in
\cref{s:twoconnected}, graphs with a cut vertex are treated in
\cref{s:cuts,s:connectedcut,s:smallcut}, and the remaining graphs with
five and six vertices in \cref{s:finite}. The induction uses three
constructions for graphs that consist of a clique and one further
vertex (\cref{prop:dense}), which are proved in
\cref{s:dense,s:shortclique,s:doubleclique}.
\cref{s:complexity} estimates the running time of the construction,
and \cref{s:programs} describes the programs with which the tables and
the case distinctions were tested.

\adaptivemeasure

\section{Perfect path double covers from a circular order}\label{s:circle}

In this section we construct a perfect path double cover of an arbitrary graph from a
circular order of its vertices. The order determines the edges with which the paths end
at a vertex and the pairs of edges with which they pass through it. The next definition
fixes the circular order and the lists of neighbours that it defines.

\Needspace{5\baselineskip}
\begin{definition}[Circular orders and clockwise lists]\label{circle:def-order}
A \emph{circular order} of a graph $G$ with $n\ge 1$ vertices is a bijection from $V(G)$
onto $\mathbb Z/n$. We use it to identify $V(G)$ with $\mathbb Z/n$, and we call the
passage from $x$ to $x+1$ a \emph{clockwise} step. For distinct vertices $x$ and $y$ let
$\delta(x,y)\in\{1,\ldots,n-1\}$ be the number of clockwise steps from $x$ to $y$, that
is, the integer in this range with $\delta(x,y)\equiv y-x \pmod n$. The
\emph{clockwise list} of a non-isolated vertex $v$ of degree $d$ is the sequence
$u_1,\ldots,u_d$ of all neighbours of $v$ for which
\[
  \delta(v,u_1)<\delta(v,u_2)<\cdots<\delta(v,u_d).
\]
\end{definition}

The following definition describes how the members of a family of paths meet a vertex.

\Needspace{5\baselineskip}
\begin{definition}[End edges and transitions]\label{circle:def-transition}
Let $\mathcal P$ be a family of paths of a graph $G$ and let $v\in V(G)$. If $v$ is an
end of a nontrivial member $P$ of $\mathcal P$, then the edge of $P$ incident with $v$ is
the \emph{end edge} of $P$ at $v$. If $u,v,w$ are consecutive vertices of a member $P$ of
$\mathcal P$, in this order or in the opposite one, then the unordered pair $\{vu,vw\}$ is
a \emph{transition} of $P$ at $v$.
\end{definition}

A path visits $v$ at most once. Hence a nontrivial path through $v$ has either exactly one
end edge at $v$ or exactly one transition at $v$. The next theorem prescribes all end
edges and all transitions of a cover simultaneously.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:circle}
Let $G$ be a graph with a circular order. Then $G$ has a perfect path double cover
$\mathcal P$ with the following properties.
\begin{enumerate}
\item If $v$ is a non-isolated vertex with clockwise list $u_1,\ldots,u_d$, then $v$ is
an end of exactly two members of $\mathcal P$. Both are nontrivial, and their end edges
at $v$ are $vu_1$ for one of them and $vu_d$ for the other. For $d=1$ this means that
$vu_1$ is the end edge at $v$ of both members.
\item In the situation of \textup{(i)}, the transitions at $v$ of the members of
$\mathcal P$ are the pairs $\{vu_i,vu_{i+1}\}$ with $1\le i<d$, and each of these pairs is
a transition of exactly one member.
\item The trivial members of $\mathcal P$ are the paths $v$ for the isolated vertices $v$
of $G$, one for each of them.
\end{enumerate}
\end{theorem}

\begin{proof}
We identify $V(G)$ with $\mathbb Z/n$ as in \cref{circle:def-order}.

\subhead{Copies and traces}
We take two copies $L(e)$ and $R(e)$ of every edge $e$ of $G$; both have the same two
ends as $e$. At every non-isolated vertex $v$ with clockwise list $u_1,\ldots,u_d$ we pair
\begin{equation}\label{circle:eq-pairing}
  R(vu_i)\quad\text{with}\quad L(vu_{i+1})\qquad\text{for } 1\le i<d.
\end{equation}
Thus every copy of an edge at $v$ has at most one partner at $v$, and the only copies
without a partner at $v$ are $L(vu_1)$ and $R(vu_d)$. Every pair consists of an
$L$-copy and an $R$-copy.

A \emph{trace} is a sequence $T=(x_0,c_1,x_1,c_2,\ldots,c_k,x_k)$ with $k\ge 1$ such that
$c_j$ is a copy of an edge with ends $x_{j-1}$ and $x_j$ for $1\le j\le k$, and such that
$c_j$ and $c_{j+1}$ are partners at $x_j$ for $1\le j<k$. Repetitions are allowed in this
definition. The reverse of a trace is a trace, and the copies in a trace are alternately
$L$-copies and $R$-copies.

\begin{figure}[t]
\hypertarget{gp:fig:circle}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \k/\xs in {1/0,2/3.9,3/7.8}{
  \begin{scope}[shift={(\xs,0)}]
  \draw[ge] (0,0) circle (1.15);
  \node[gv] (z) at (205:1.15) {};
  \node[gv] (x) at (135:1.15) {};
  \node[gv] (y) at (40:1.15) {};
  \node[gv] (w) at (-25:1.15) {};
  \node at (205:1.45) {$z$};
  \node at (135:1.45) {$x$};
  \node at (40:1.45) {$y$};
  \node at (-25:1.45) {$w$};
  \draw[pe,-{Stealth[length=5pt]}] (135:0.92) arc (135:44:0.92);
  \ifnum\k>1
    \draw[ne,-{Stealth[length=5pt]}] (40:0.72) arc (40:201:0.72);
  \fi
  \ifnum\k>2
    \draw[pe,-{Stealth[length=5pt]}] (205:0.52) arc (205:-21:0.52);
  \fi
  \end{scope}}
\node at (0,-1.85) {$A_1=[x,y]$};
\node at (3.9,-1.85) {$A_2=[z,y]$};
\node at (7.8,-1.85) {$A_3=[z,w]$};
\end{tikzpicture}
\caption{Three consecutive copies of a trace: an $L$-copy from $x$ to
$y$, an $R$-copy from $y$ to $z$ and an $L$-copy from $z$ to $w$. The
arc of an $L$-copy is drawn as a solid line and the arc of an $R$-copy
as a dashed line. Each arc contains the preceding one, and it ends at a
vertex outside the preceding one.}
\label{fig:circle}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:circle}{}\fi

\subhead{The arcs of a trace}
For distinct vertices $a$ and $b$ let
\[
  [a,b]=\{a,a+1,\ldots,b\}
\]
be the set of the $\delta(a,b)+1$ vertices met on the way clockwise from $a$ to $b$. If
$a,b,c$ are vertices with $a\ne b$ and $a\ne c$, then
\begin{equation}\label{circle:eq-initial}
  \delta(a,b)<\delta(a,c)\quad\Longrightarrow\quad
  [a,b]\subseteq[a,c]\ \text{ and }\ c\notin[a,b],
\end{equation}
because the vertices of $[a,b]$ are $a$ and the vertices $w$ with
$\delta(a,w)\le\delta(a,b)$. In the same way, if $b\ne a$ and $b\ne c$, then
\begin{equation}\label{circle:eq-final}
  \delta(a,b)<\delta(c,b)\quad\Longrightarrow\quad
  [a,b]\subseteq[c,b]\ \text{ and }\ c\notin[a,b],
\end{equation}
because the vertices of $[a,b]$ are $b$ and the vertices $w$ with
$\delta(w,b)\le\delta(a,b)$.

Let $T=(x_0,c_1,x_1,\ldots,c_k,x_k)$ be a trace. For $1\le j\le k$ we put
\[
  A_j=
  \begin{cases}
    [x_{j-1},x_j] & \text{if $c_j$ is an $L$-copy},\\
    [x_j,x_{j-1}] & \text{if $c_j$ is an $R$-copy}.
  \end{cases}
\]
Thus $A_j$ is the set of vertices met on the way from $x_{j-1}$ to $x_j$, clockwise for an
$L$-copy and anticlockwise for an $R$-copy; see Figure~\hyperlink{gp:fig:circle}{1}. We
claim that
\begin{equation}\label{circle:eq-nested}
  A_j\subseteq A_{j+1}\quad\text{and}\quad x_{j+1}\notin A_j
  \qquad\text{for } 1\le j<k.
\end{equation}
Write $x=x_{j-1}$, $y=x_j$ and $z=x_{j+1}$, and let $u_1,\ldots,u_d$ be the clockwise list
of $y$. The copies $c_j$ and $c_{j+1}$ are partners at $y$, and there are two cases.

Suppose first that $c_j=L(xy)$ and $c_{j+1}=R(yz)$. By \eqref{circle:eq-pairing} there is
an index $i$ with $z=u_i$ and $x=u_{i+1}$, so $\delta(y,z)<\delta(y,x)$. Since
$\delta(a,b)+\delta(b,a)=n$ for all distinct $a$ and $b$, this gives
$\delta(x,y)<\delta(z,y)$. Here $A_j=[x,y]$ and $A_{j+1}=[z,y]$, and
\eqref{circle:eq-nested} follows from \eqref{circle:eq-final} with $a=x$, $b=y$ and $c=z$.

Suppose now that $c_j=R(xy)$ and $c_{j+1}=L(yz)$. By \eqref{circle:eq-pairing} there is
an index $i$ with $x=u_i$ and $z=u_{i+1}$, so $\delta(y,x)<\delta(y,z)$. Here $A_j=[y,x]$
and $A_{j+1}=[y,z]$, and \eqref{circle:eq-nested} follows from \eqref{circle:eq-initial}
with $a=y$, $b=x$ and $c=z$.

We now show by induction on $j$ that $x_0,x_1,\ldots,x_j$ are distinct elements of $A_j$.
For $j=1$ this holds because $x_0$ and $x_1$ are the two ends of an edge and both belong
to $A_1$. If it holds for some $j<k$, then $x_0,\ldots,x_j$ are distinct elements of
$A_j$, and hence of $A_{j+1}$, by \eqref{circle:eq-nested}. Moreover $x_{j+1}$ belongs to
$A_{j+1}$ by definition and is different from $x_0,\ldots,x_j$, because it does not belong
to $A_j$. This completes the induction. Consequently
\begin{equation}\label{circle:eq-path}
  \text{the vertices } x_0,x_1,\ldots,x_k \text{ of a trace are distinct},
\end{equation}
and $x_0x_1\cdots x_k$ is a path of $G$. In particular $k\le n-1$, and a trace contains at
most one copy of every edge, at most once.

\subhead{Maximal traces}
Let $c$ be a copy of an edge $xy$. We start with the trace $(x,c,y)$ and extend it at
both ends as long as possible. If the last copy $c_k$ of the current trace has a partner
at the last vertex $x_k$, then this partner is unique, and we append it together with its
other end; otherwise the trace cannot be extended beyond $x_k$. We proceed in the same way
at the first vertex. By \eqref{circle:eq-path} a trace has at most $n-1$ copies, so the
extension stops. The result is a maximal trace, and since every step is forced, it is the
only maximal trace that contains $c$ traversed from $x$ to $y$. Its reverse is the only
maximal trace that contains $c$ traversed from $y$ to $x$. A maximal trace differs from
its reverse, because its first and its last vertex are different.

We select one trace from every pair that consists of a maximal trace and its reverse.
Then every copy lies on exactly one selected trace, and it occurs there exactly once. Let
$\mathcal P$ be the family of the paths $x_0x_1\cdots x_k$ of the selected traces,
together with one trivial path $v$ for every isolated vertex $v$ of $G$. This proves
(iii), since the path of a trace is nontrivial.

\subhead{Verification}
Let $e$ be an edge of $G$. A nontrivial member of $\mathcal P$ contains $e$ if and only if its trace
contains $L(e)$ or $R(e)$. Each of these two copies lies on exactly one selected trace,
and the two traces are different, because a trace that contained both copies would
traverse $e$ twice, contrary to \eqref{circle:eq-path}. Hence $e$ lies on exactly two
members of $\mathcal P$.

Let $v$ be a non-isolated vertex with clockwise list $u_1,\ldots,u_d$. If $v$ is an end of
the path of a selected trace $T$, then we may reverse $T$, if necessary, so that $v=x_0$.
By maximality the first copy $c_1$ of $T$ has no partner at $v$, so $c_1$ is $L(vu_1)$ or
$R(vu_d)$. Conversely, let $c$ be one of these two copies. In the maximal trace that
contains $c$ traversed from $v$ to its other end nothing precedes $c$, so $v$ is an end of
the corresponding member of $\mathcal P$, and its end edge at $v$ is the edge of which $c$
is a copy. The two copies $L(vu_1)$ and $R(vu_d)$ give two different members. Indeed, the
ends of a nontrivial member are different vertices, so its trace has only one direction in which it
begins at $v$, and in this direction it has only one first copy. Therefore
$v$ is an end of exactly two members of $\mathcal P$, with the end edges stated in (i). An
isolated vertex $v$ is an end of the trivial path $v$ only, which counts as two ends at
$v$. Hence $\mathcal P$ is a perfect path double cover of $G$, and (i) holds.

It remains to prove (ii). Let a member of $\mathcal P$ have a transition at $v$. In its
trace the two edges of the transition are represented by consecutive copies $c_j$ and
$c_{j+1}$ with $x_j=v$. These copies are partners at $v$, so by \eqref{circle:eq-pairing}
the transition is $\{vu_i,vu_{i+1}\}$ for some $i$ with $1\le i<d$, and the two copies are
$R(vu_i)$ and $L(vu_{i+1})$. Conversely, let $1\le i<d$. The selected trace that contains
$R(vu_i)$ is maximal, so it contains the partner $L(vu_{i+1})$ of this copy next to it,
with $v$ between them, and its path has the transition $\{vu_i,vu_{i+1}\}$. By the first
part of this argument every member with this transition has a trace that contains
$R(vu_i)$, and there is only one such trace. This proves (ii).
\end{proof}

We now turn to compatible covers. Let $\mathcal P$ be a perfect path double cover
with no trivial members. The two ends of a nontrivial path are different vertices,
so exactly two members of $\mathcal P$ have a given vertex $v$ as an end, and $\mathcal P$
is compatible if and only if the end edges of these two members at $v$ are different for
every vertex $v$.

\begin{proof}[Proof of \cref{cor:compatible}]
Let $G$ be a graph without isolated vertices. Suppose that $G$ has a vertex $v$ of degree
one. Every end edge at $v$ is the unique edge incident with $v$, so no perfect path double
cover of $G$ is compatible.

Suppose now that every vertex of $G$ has degree at least two. If $G$ has no vertices,
the empty family is a compatible cover. Otherwise we choose any circular order
of $G$ and take the cover of \cref{th:circle}. It has no trivial members, because $G$ has
no isolated vertices. At a vertex $v$ with clockwise list $u_1,\ldots,u_d$ the two end
edges are $vu_1$ and $vu_d$, and they are different because $d\ge 2$. Hence the cover is
compatible.

A $2$-edge-connected graph with at least two vertices is connected and has no bridge, so
all its vertices have degree at least two, and the last assertion follows.
\end{proof}

Thus the answer to \cref{prob:fv} is affirmative for every $2$-edge-connected graph with
at least two vertices. The graph with a single vertex has only one perfect path double
cover, which consists of a trivial path.

The cover of \cref{th:circle} can be computed in time $O(n+m)$ for a graph with $n$
vertices and $m$ edges that is given by the list of its edges, each vertex being given by
its position in $\{0,1,\ldots,n-1\}$ on the circle. We number the edges and form the $2m$
triples $(v,u,e)$ in which $e$ is the number of an edge $vu$. Two stable bucket sorts with
$n$ buckets, the first by $u$ and the second by $v$, produce for every vertex $v$ the list
of its neighbours by increasing position. Moving the neighbours at positions smaller than
$v$ behind the others turns this list into the clockwise list of $v$. One pass through all
clockwise lists then records for every copy its partner, if any, at each of its two ends,
and it records all unpaired ends of copies. Starting at each such end whose copy
is still unmarked, we follow the partners to the other end of the maximal trace
and mark every copy visited. This selects exactly one trace from each reversal
pair. We traverse $2m$ copies in all, taking constant time per copy, and add one
trivial path for each isolated vertex.

\section{Arms, systems and flexible orders}\label{s:starts}

In this section we construct perfect path double covers by joining pairs of paths
that start at prescribed vertices of an ordered graph. We show that such systems
exist for every order. We then formulate the
stronger property of an order on which the induction rests, and we deduce
\cref{th:main} from it.

\subsection{Starts, arms and systems}\label{systems:s-arms}

An \emph{ordered graph} is a graph $D$ together with a linear order $<$ on
$V(D)$; we also speak of an \emph{order of} $D$. The words \emph{smaller},
\emph{greater}, \emph{between} and \emph{greatest} refer to this order. A vertex
$w$ lies \emph{strictly between} $u$ and $v$ if $u<w<v$ or $v<w<u$. The
\emph{span} of an edge $uv$ with $u<v$ is the number of vertices $w$ with
$u<w\le v$. When $V(D)=\{0,1,\ldots,n-1\}$ the order is the natural one unless
another order is specified. The \emph{reverse} of an ordered graph has the same
graph and the opposite order.

Every vertex of an ordered graph is the origin of two paths, one through greater
vertices and one through smaller vertices, as the following definition specifies.

\Needspace{5\baselineskip}
\begin{definition}[Starts and arms]\label{def:arm}
Let $D$ be an ordered graph. Its set of \emph{starts} is
\[
  \signset(D)=\{v^-,v^+ : v\in V(D)\},
\]
and $v$ is the \emph{origin} of the starts $v^-$ and $v^+$. An \emph{arm at}
$v^+$ is a path $v_0v_1\cdots v_k$ of $D$ with $v_0=v$ and $v_j>v$ for
$1\le j\le k$. An \emph{arm at} $v^-$ is a path $v_0v_1\cdots v_k$ of $D$ with
$v_0=v$ and $v_j<v$ for $1\le j\le k$. The trivial path $v$ is an arm at both
starts. The last vertex $v_k$ of an arm is its \emph{terminal vertex}, and the
arm \emph{ends at} $v_k$.
\end{definition}

We refer to the condition on $v_1,\ldots,v_k$ in this definition as the \emph{sign
condition} of the start. The next definition describes the families of arms that
correspond to perfect path double covers.

\Needspace{5\baselineskip}
\begin{definition}[Systems]\label{def:system}
A \emph{system} on an ordered graph $D$ is a family
$\Sigma=(\Sigma_s)_{s\in\signset(D)}$ in which $\Sigma_s$ is an arm at $s$ and
\begin{enumerate}
\item every edge of $D$ lies on exactly two of the arms, and
\item every vertex of $D$ is the terminal vertex of exactly two of the arms.
\end{enumerate}
The \emph{terminal matching} $A(\Sigma)$ is the perfect matching of
$\signset(D)$ in which two starts are paired if their arms end at the same
vertex.
\end{definition}

For a finite set $S$ of even size, whose elements we call \emph{ports}, and two
perfect matchings $A$ and $M$ of $S$, let $\Gamma(A,M)$ be the multigraph on $S$
whose edge set is the disjoint union of $A$ and $M$; a pair that belongs to both
matchings gives two parallel edges. Every port has degree two in $\Gamma(A,M)$,
so every component is a cycle whose edges alternate between $A$ and $M$, possibly
of length two.

An arbitrary perfect matching $M$ will describe how the arms of a system are connected
outside $D$. The next definition requires that an order can respond to every such $M$.

\Needspace{5\baselineskip}
\begin{definition}[Closing a matching; flexibility]\label{def:flexible}
Let $A$ and $M$ be perfect matchings of a nonempty finite set $S$. We say that
$A$ \emph{closes} $M$ if $\Gamma(A,M)$ is connected, that is, a single cycle
through all ports. A set $\mathcal A$ of perfect matchings of $S$ is
\emph{flexible} if every perfect matching of $S$ is closed by some member of
$\mathcal A$. A set $\mathfrak S$ of systems on an ordered graph $D$ is
\emph{flexible} if the set $\{A(\Sigma):\Sigma\in\mathfrak S\}$ of perfect
matchings of $\signset(D)$ is flexible, and the order of $D$ is \emph{flexible}
if the set of all systems on $D$ is flexible. In this context a perfect matching
$M$ of $\signset(D)$ that is to be closed is called an \emph{exterior matching}.
\end{definition}

The order is thus fixed before the exterior matching is given, and only the system
may depend on the exterior matching.

On two ports the unique perfect matching closes itself, so every nonempty set of
perfect matchings is flexible. On four ports there are three perfect matchings,
and $A$ closes $M$ exactly when $A\ne M$; hence every set of at least two perfect
matchings of four ports is flexible.

The reverse of a flexible order is flexible. Indeed, let $D'$ be the reverse of $D$ and
let $\varrho$ interchange $v^-$ and $v^+$ for every vertex $v$; a path is an arm at $s$
in $D$ if and only if it is an arm at $\varrho(s)$ in $D'$, and the two conditions of
\cref{def:system} do not involve the order, so $\varrho$ turns the systems on $D$ into
the systems on $D'$ and their terminal matchings $A$ into $\varrho(A)$. Since $\varrho$
permutes the perfect matchings of the set of starts, and $\varrho(A)$ closes
$\varrho(M)$ if and only if $A$ closes $M$, flexibility is preserved.

\subsection{Systems on every ordered graph}\label{systems:s-spans}

We now construct a system on an arbitrary ordered graph. Its arms have the following
special form. A path $v_0v_1\cdots v_k$ of an ordered graph is a \emph{zigzag} if for
$2\le j\le k$ the vertex $v_j$ lies strictly between $v_{j-2}$ and $v_{j-1}$.
Trivial paths and paths of length one are zigzags. The next lemma describes how a
zigzag can be continued.

\Needspace{5\baselineskip}
\begin{lemma}[Continuing a zigzag]\label{lem:zigzag}
Let $W=v_0v_1\cdots v_k$ with $k\ge 1$ be a zigzag in an ordered graph $D$, and
let $Q$ be a path of $D$ that starts at $v_k$ and all of whose other vertices
lie strictly between $v_{k-1}$ and $v_k$. Then $W$ and $Q$ have only the vertex
$v_k$ in common, so that $WQ$ is a path. Every vertex of $WQ$ other than $v_0$
lies on the same side of $v_0$ as $v_1$. In particular, if $W$ is an arm at a
start $s$, then so is $WQ$.
\end{lemma}

\begin{proof}
For $1\le j\le k$ let $I_j$ be the set of vertices strictly between $v_{j-1}$
and $v_j$. For $j<k$ we have $v_{j+1}\in I_j$, so the set $I_{j+1}$ of vertices strictly
between $v_j$ and $v_{j+1}$ is contained in $I_j$. Hence
$I_1\supseteq I_2\supseteq\cdots\supseteq I_k$. Each $v_j$ with $j\ge 1$ is one
of the two bounds of $I_j$, and $v_0$ is a bound of $I_1$, so no vertex of $W$
lies in $I_k$. The vertices of $Q$ other than $v_k$ lie in $I_k$, which proves
the first assertion. All vertices of $I_1$ and the vertex $v_1$ lie on the same
side of $v_0$, and every vertex of $WQ$ other than $v_0$ and $v_1$ lies in $I_1$. This
proves the second assertion, and the third follows from it.
\end{proof}

The following lemma provides a system of zigzags on every ordered graph and records,
for every arm, the direction from which it reaches its terminal vertex.

\Needspace{5\baselineskip}
\begin{lemma}[Decreasing spans]\label{lem:spans}
Let $D$ be an ordered graph. There are a permutation $\pi$ of $\signset(D)$ and
a family $(W_s)_{s\in\signset(D)}$ of zigzags of $D$ with the following
properties.
\begin{enumerate}
\item For every start $s$ the path $W_s$ is an arm at $s$, and its terminal
vertex is the origin of $\pi(s)$.
\item If $W_s$ is trivial, then $\pi(s)=s$. If $W_s=v_0\cdots v_k$ with
$k\ge 1$, then $\pi(s)=v_k^-$ when $v_{k-1}<v_k$ and $\pi(s)=v_k^+$ when
$v_{k-1}>v_k$.
\item Every edge of $D$ lies on exactly two of the paths $W_s$.
\end{enumerate}
In particular $(W_s)$ is a system on $D$, and its terminal matching pairs
$\pi^{-1}(v^-)$ with $\pi^{-1}(v^+)$ for every vertex $v$.
\end{lemma}

\begin{proof}
We regard every start as a \emph{slot} that holds one word at a time. For every start
$s$ there is a word $W_s$, which initially is the trivial word formed by the origin of
$s$ and lies in the slot $s$. We process the edges of $D$ one after another in an order
of non-increasing span. To process an edge $uv$ with $u<v$, we perform the following
exchange:
\begin{itemize}
\item the word in the slot $u^+$ is extended by the letter $v$ and moved to the slot
$v^-$;
\item simultaneously, the word in the slot $v^-$ is extended by the letter $u$ and moved
to the slot $u^+$.
\end{itemize}
The two slots are different and exchange their words, so every slot holds exactly one
word at any time. An edge $uv$ with $u<v$ uses the slots $u^+$ and $v^-$. If two edges
have the same span, then a common smaller vertex would force the same greater vertex and
conversely, so different edges of the same span use disjoint pairs of slots.
Interchanging two such edges that are processed consecutively therefore changes nothing,
and the result does not depend on the order chosen among the edges of equal span.

\narrowmeasure
We claim that the following holds at every moment between two exchanges.
\begin{itemize}
\item[(a)] For every start $s$ the word $W_s$ is a zigzag of $D$ and an arm at $s$, and
all its edges have been processed.
\item[(b)] A trivial word $W_s$ lies in the slot $s$. A word $W_s=v_0\cdots v_k$ with
$k\ge1$ lies in the slot $v_k^-$ if $v_{k-1}<v_k$ and in the slot $v_k^+$ if
$v_{k-1}>v_k$.
\item[(c)] Every processed edge lies on exactly two of the words.
\end{itemize}
We use induction on the number of processed edges. Before the first exchange all words
are trivial and the claim holds. Suppose that it holds before the edge $uv$ with $u<v$
is processed.

Let $W$ be the word in the slot $u^+$. By (b) its last vertex is $u$. If $W$ is trivial,
then $W=W_{u^+}$ by (b), and the extended word $uv$ is a zigzag and an arm at $u^+$. Let
$W=v_0\cdots v_k$ with $k\ge1$ and $v_k=u$. By (b) we have $v_{k-1}>u$, and by (a) the
edge $uv_{k-1}$ has been processed before $uv$. Thus it is different from $uv$ and its
span is at least the span of $uv$. Both edges have the smaller vertex $u$, so
$v_{k-1}>v>u$. Hence $v$ lies strictly between $v_{k-1}$ and $v_k$, and the word
$v_0\cdots v_kv$ satisfies the condition of a zigzag. By \cref{lem:zigzag}, applied with
$Q=uv$, it is a path, and it is an arm at the same start as $W$. The extended word
arrives at $v$ from the smaller vertex $u$, and it is moved to the slot $v^-$, as (b)
requires.

The word $W'$ in the slot $v^-$ is treated in the same way with the order reversed. If
it is trivial, then $W'=W_{v^-}$, and $vu$ is a zigzag and an arm at $v^-$. Otherwise it
arrives at $v$ from a vertex $w<v$, the edge $wv$ has been processed before $uv$ and has
the same greater vertex $v$, so $w<u<v$. Hence $u$ lies strictly between $w$ and $v$, and
by \cref{lem:zigzag} the extended word is a zigzag and an arm at the same start as $W'$.
It arrives at $u$ from the greater vertex $v$ and is moved to the slot $u^+$.

All other words and their slots are unchanged. This proves (a) and (b). By (a) no word
contained the unprocessed edge $uv$ before the exchange, and afterwards exactly the two
extended words contain it. No other edge was added to a word, which proves (c).

After all edges have been processed, let $\pi(s)$ be the slot that holds $W_s$. Since
every slot holds exactly one word, $\pi$ is a permutation of $\signset(D)$. Properties
(i) and (ii) follow from (a) and (b), and property (iii) is (c). By (i) the words that
end at a vertex $v$ are those in the slots $v^-$ and $v^+$. There are exactly two of
them, and they belong to the starts $\pi^{-1}(v^-)$ and $\pi^{-1}(v^+)$. Together with
(i) and (iii) this shows that $(W_s)$ is a system with the stated terminal matching.
\end{proof}

The exchanges have a description in terms of the minimally increasing greedy
trails of Apostolakis~\bothcite{A24}, Section~2A. Form the graph on the slots
with an edge $u^+v^-$ for each edge $uv$ of $D$ with $u<v$, and label its
edges in processing order. Each word follows the first incident edge at its
start and then the next available edge in increasing order at each arrival.
Thus the words are projections of those trails, with trivial words added for
isolated slots. The decreasing spans ensure simplicity after projection.

We apply \cref{lem:spans} also to a spanning subgraph $(V(D),F)$ of an ordered
graph $D$, where $F\subseteq E(D)$, with the order of $D$. The resulting paths
are the \emph{$F$-words} and $\pi$ is the \emph{$F$-permutation}; both are determined by
the procedure in the proof. Let $s$ be a start whose $F$-word $W_s$ is nontrivial, let
$v$ be the terminal vertex of $W_s$ and let $u$ be the vertex that precedes $v$ on
$W_s$. By \cref{lem:zigzag}, the word $W_s$ may be continued by any path $Q$ of $D$ from
$v$ whose other vertices lie strictly between $u$ and $v$, and $W_sQ$ is again an arm at
$s$. By property (ii), such a path $Q$ is an arm at $\pi(s)$. If $W_s$ is trivial, then
$\pi(s)=s$, and $W_s$ may be continued by any arm at $s$.

Systems yield perfect path double covers by joining the two arms at every vertex. The
next lemma also translates the Eulerian property.

\Needspace{5\baselineskip}
\begin{lemma}[From systems to covers]\label{lem:cover}
Let $\Sigma$ be a system on an ordered graph $D$ and put
$P_v=\Sigma_{v^-}^{-1}\,\Sigma_{v^+}$ for $v\in V(D)$. Then
$(P_v)_{v\in V(D)}$ is a perfect path double cover of $D$. Its associated graph
is obtained from $\Gamma(A(\Sigma),M_0)$, where
$M_0=\{\{v^-,v^+\}:v\in V(D)\}$, by contracting every pair of $A(\Sigma)$ to the
common terminal vertex of its two arms. If $D$ is nonempty, the cover is
Eulerian if and only if $A(\Sigma)$ closes $M_0$.
\end{lemma}

\begin{proof}
The arm $\Sigma_{v^-}$ has all its vertices other than $v$ smaller than $v$, and
the arm $\Sigma_{v^+}$ has them greater than $v$, so $P_v$ is a path. The two arms have no
common edge, hence the number of paths $P_v$ through
an edge equals the number of arms through it, which is two. The ends of $P_v$
are the terminal vertices of $\Sigma_{v^-}$ and $\Sigma_{v^+}$, so every vertex
is an end of exactly two of the paths, a trivial path being counted twice. Thus
$(P_v)$ is a perfect path double cover.

The edge of the associated graph that belongs to $P_v$ joins the terminal vertices
of the arms at $v^-$ and $v^+$. Contracting the pairs of $A(\Sigma)$ in
$\Gamma(A(\Sigma),M_0)$ identifies every start with the terminal vertex of its
arm and turns the pair $\{v^-,v^+\}$ of $M_0$ into this edge, which is a loop if the two
starts are paired in $A(\Sigma)$. The result is therefore the associated graph. The
contraction of edges preserves the number of components, and the associated graph is
$2$-regular, so it is a single cycle if and only if $\Gamma(A(\Sigma),M_0)$ is connected.
\end{proof}

In combination with \cref{lem:spans} this gives a second proof of the theorem of Li
\citep{L90} on the existence of perfect path double covers.

\adaptivemeasure
\Needspace{5\baselineskip}
\begin{corollary}\label{systems:existence}
Every ordered graph has a system, and every graph has a perfect path double cover.
\end{corollary}

\begin{proof}
The first assertion is part of \cref{lem:spans}. For the second, choose any order of the
graph and apply \cref{lem:cover} to a system on it.
\end{proof}

We next compare this cover with the one of \cref{th:circle}, in the terms of
\cref{circle:def-transition}. The following proposition says that the procedure of
decreasing spans produces the end edges and the transitions prescribed by a circular
order.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:agree}
Let $D$ be an ordered graph with $n\ge1$ vertices $v_1<v_2<\cdots<v_n$, and let $(P_v)$ be the
cover obtained by \cref{lem:cover} from the system $(W_s)$ constructed in the proof of
\cref{lem:spans}. Then $(P_v)$ has properties \textup{(i)}, \textup{(ii)} and \textup{(iii)} of
\cref{th:circle} with respect to the circular order in which $v_{i+1}$ follows $v_i$
clockwise for $1\le i<n$.
\end{proposition}

\begin{proof}
Let $v$ be a vertex, let $b_1>b_2>\cdots>b_q$ be the neighbours of $v$ that are greater
than $v$ and let $a_1<a_2<\cdots<a_p$ be those that are smaller than $v$; the lists may be
empty. If $v$ is not isolated, its clockwise list is
\begin{equation}\label{systems:list}
  b_q,b_{q-1},\ldots,b_1,a_1,a_2,\ldots,a_p .
\end{equation}

The slot $v^+$ is used exactly by the edges $vb_1,\ldots,vb_q$. Their spans decrease in
this order, so they are processed in this order. Suppose that $q\ge1$. When $vb_1$ is
processed, the slot $v^+$ holds the initial word $W_{v^+}=v$, which leaves $v$ along
$vb_1$, and another word enters the slot along $b_1v$. For $1\le i<q$ the word that
enters along $b_iv$ stays in the slot until $vb_{i+1}$ is processed, and then it leaves
along $vb_{i+1}$; it has the transition $\{vb_i,vb_{i+1}\}$ at $v$. The word that enters
along $b_qv$ stays until the end of the procedure, so it ends at $v$ with the end edge
$vb_q$. If $q=0$, then $W_{v^+}$ remains the trivial word $v$.

In the same way, the slot $v^-$ is used exactly by the edges $va_1,\ldots,va_p$, which
are processed in this order. If $p\ge1$, then $W_{v^-}$ leaves $v$ along $va_1$, for
$1\le i<p$ exactly one word enters along $a_iv$ and leaves along $va_{i+1}$, and one word
enters along $a_pv$ and ends at $v$. If $p=0$, then $W_{v^-}$ remains trivial. A word
receives the letter $v$ only as its initial letter or when it enters one of the slots
$v^+$ and $v^-$, so we have described all occurrences of $v$ on the words.

It remains to join $W_{v^-}^{-1}$ and $W_{v^+}$ to the path $P_v$; the other joins take
place at other vertices and do not affect $v$. If $p=q=0$, then $P_v$ is the trivial path
$v$. If $p+q\ge1$, then $P_v$ is nontrivial. This is property (iii), and we now assume
that $p+q\ge1$. If $p,q\ge1$, then $P_v$ has the
transition $\{va_1,vb_1\}$ at $v$. Hence the end edges at $v$ are $vb_q$ and $va_p$, and
the transitions are the pairs of edges to consecutive vertices of \eqref{systems:list},
each once. If $p=0$, then $P_v=W_{v^+}$ has the end $v$ with the end edge $vb_1$, so the
end edges at $v$ are $vb_q$ and $vb_1$, which belong to the first and the last vertex of
\eqref{systems:list}, and the transitions are again those of consecutive vertices. If
$q=0$, then $P_v=W_{v^-}^{-1}$ has the end $v$ with the end edge $va_1$, and the end edges
at $v$ are $va_1$ and $va_p$, with the same conclusion.
\end{proof}

Like the cover of \cref{th:circle}, the system of \cref{lem:spans} can be computed in
time $O(n+m)$, where $m=|E(D)|$, if the vertices of $D$ are given by their ranks
$1,\ldots,n$ with $n\ge1$. Then the edges are distributed into $n-1$ buckets according to their spans,
every slot stores a pointer to a linked list that contains its word, every edge causes a
constant number of operations, and the words have $2n+2m$ letters in total.

\subsection{The rooted order theorem and the proof of the main
theorem}\label{systems:s-root}

By \cref{lem:cover}, a graph with a flexible order has an Eulerian perfect path double
cover. The induction that produces flexible orders needs control over the smallest
vertex, which is chosen from the vertices described in the next definition.

\Needspace{5\baselineskip}
\begin{definition}[Eligible vertices]\label{def:eligible}
A vertex $x$ of a connected graph $G$ is \emph{eligible} if $G-x$ is connected
and some vertex other than $x$ is not adjacent to $x$.
\end{definition}

The central result of the paper is the following theorem. Its proof extends from
\cref{s:joining} to \cref{s:finite}.

\Needspace{5\baselineskip}
\begin{theorem}[Rooted order theorem]\label{th:root}
Let $G$ be a connected graph with at least five vertices and let $x$ be an
eligible vertex of $G$. Then $G$ has a flexible order whose smallest vertex is
$x$.
\end{theorem}

The next lemma shows that this theorem applies to every connected graph with at least five
vertices that is not complete.

\narrowmeasure
\Needspace{5\baselineskip}
\begin{lemma}\label{lem:eligible}
Every connected graph that is not complete has an eligible vertex.
\end{lemma}

\begin{proof}
Let $G$ be such a graph. Suppose first that $G$ has no cut vertex. Since $G$ is not
complete, it has two distinct non-adjacent vertices $x$ and $y$. The graph $G-x$ is
connected and $y$ is not adjacent to $x$, so $x$ is eligible.

Suppose now that $G$ has a cut vertex $c$, and let $T$ be a spanning tree of $G$. A tree
with at least two vertices has at least two leaves, so $T$ has a leaf $x\ne c$. The tree
$T-x$ is a spanning tree of $G-x$, hence $G-x$ is connected. The graph $G-c$ has at least
two components. Let $y$ be a vertex of a component of $G-c$ that does not contain $x$.
Then $y\ne x$, and $x$ and $y$ are not adjacent. Hence $x$ is eligible.
\end{proof}

We can now deduce the main theorem.

\begin{proof}[Proof of \cref{th:main} from \cref{th:root}]
Let $G$ be a connected graph with $n$ vertices. If $n=1$, then the family that consists
of one trivial path is a perfect path double cover, and its associated graph is a loop,
that is, a cycle of length one through the only vertex. If $n=2$, then $G=K_2$, and two
copies of the path of length one form a perfect path double cover whose associated graph
consists of two parallel edges. We assume from now on that $n\ge3$.

\case{Graphs with at least five vertices that are not complete}
By \cref{lem:eligible} the graph $G$ has an eligible vertex, and by \cref{th:root} it has
a flexible order. Hence there is a system $\Sigma$ on $G$ with this order whose terminal
matching closes $M_0=\{\{v^-,v^+\}:v\in V(G)\}$. By \cref{lem:cover} the graph $G$ has an
Eulerian perfect path double cover. A trivial path in it would give a loop of the
associated graph, which is impossible in a cycle through $n\ge2$ vertices; so all its
paths are nontrivial.

\case{Complete graphs}
Let $G=K_n$ with $n\ge3$. For odd $n$ we use Bondy's construction
\citep[Examples~1.1 and~2.2]{B90} with the residue labels negated. Bondy
credits Seyffarth for the even case \citep[Example~2.2]{B90}. As in
Lemma~8 of MacGillivray and Seyffarth~\bothcite{MS01}, we combine two
Hamilton path decompositions in even order, using a different permutation
for the second. We take the residues modulo $n$ as the vertices. For
$0\le j\le n-1$ let
$z_j=(-1)^j\lceil j/2\rceil$, so that the sequence $z_0,z_1,z_2,\ldots$ begins with
$0,-1,1,-2,2$. The integers $z_0,\ldots,z_{n-1}$ are distinct, and they are the $n$
consecutive integers from $-\lfloor n/2\rfloor$ to $\lceil n/2\rceil-1$. Hence they
represent every residue modulo $n$ exactly once, and $Z=z_0z_1\cdots z_{n-1}$ is a
Hamiltonian path of $K_n$. We call the edge $z_{j-1}z_j$ the \emph{$j$th step} of $Z$, for
$1\le j\le n-1$. Since $\lceil j/2\rceil+\lceil (j-1)/2\rceil=j$, we have
\begin{equation}\label{systems:steps}
  z_j-z_{j-1}=(-1)^jj,\qquad
  z_j+z_{j-1}=\begin{cases}-1&\text{if $j$ is odd},\\ \hphantom{-}0&\text{if $j$ is
  even}.\end{cases}
\end{equation}
For a residue $i$ let $Z+i$ be the Hamiltonian path obtained from $Z$ by adding $i$ to
every vertex.

Let $n=2r+1$ be odd. We take the $n$ paths $Z+i$, where $i$ runs over all residues. For
$1\le\delta\le r$ let $E_\delta$ be the set of edges $\{a,a+\delta\}$ of $K_n$. The sets
$E_1,\ldots,E_r$ partition $E(K_n)$, and each of them consists of $n$ edges, because
$\delta\not\equiv-\delta$ modulo $n$. By \eqref{systems:steps} the $j$th step of $Z$ lies
in $E_\delta$ if and only if $j\equiv\pm\delta$, that is, $j\in\{\delta,n-\delta\}$, and
these two numbers are different. The $n$ translates of an edge of $E_\delta$ are the $n$
edges of $E_\delta$, each once. Hence every edge of $E_\delta$ lies on exactly two of the
paths, once as a translate of the step $\delta$ and once as a translate of the step
$n-\delta$. The ends of $Z+i$ are $i$ and $i+z_{2r}=i+r$. Every residue $v$ is therefore
an end of exactly two of the paths, namely of $Z+v$ and $Z+(v-r)$. The associated graph
has the edges $\{i,i+r\}$. Since $2r+1-2r=1$, the numbers $r$ and $n$ are coprime, so
$0,r,2r,\ldots,(n-1)r$ represent all residues, and the associated graph is a single cycle.

Let $n=2r$ be even, where $r\ge2$. We first show that the $r$ paths $Z+i$ with
$0\le i<r$ partition the edges of $K_n$. For a residue $c$ let $F_c$ be the set of edges
$\{a,b\}$ with $a+b\equiv c$. If $c$ is odd, then $a\ne c-a$ for every residue $a$, so
$|F_c|=r$. If $c$ is even, then $a\equiv c-a$ for exactly two residues $a$, so
$|F_c|=r-1$. The path $Z$ has $r$ steps with odd $j$ and $r-1$ steps with even $j$. By
\eqref{systems:steps} the former are $r$ distinct edges of $F_{-1}$ and the latter are
$r-1$ distinct edges of $F_0$. Hence $E(Z)=F_{-1}\cup F_0$ and
$E(Z+i)=F_{2i-1}\cup F_{2i}$. For $0\le i<r$ the residues $2i-1$ and $2i$ run through all
residues modulo $2r$, each once, and the assertion follows.

\adaptivemeasure
The ends of $Z+i$ are $i$ and $i+z_{2r-1}=i-r\equiv i+r$. The pairs of ends of the $r$
paths therefore form the perfect matching
\[
  N=\{\{i,r+i\}:0\le i<r\}
\]
of the vertex set. Let $\sigma$ be the permutation of $\{0,1,\ldots,2r-1\}$ with
$\sigma(i)=i$ and $\sigma(r+i)=r+i+1$ for $0\le i<r-1$, and with $\sigma(r-1)=r-1$ and
$\sigma(2r-1)=r$. We take the $r$ paths $Z+i$ and their $r$ images under $\sigma$, where
$0\le i<r$. Since $\sigma$ is an automorphism of $K_n$, the images also partition the
edges, so every edge lies on exactly two of the $2r$ paths. Every vertex is an end of
exactly one path $Z+i$ and of exactly one image. The associated graph has the edge set
$N\sqcup\sigma(N)$, where
\[
  \sigma(N)=\{\{i,r+i+1\}:0\le i<r-1\}\cup\{\{r-1,r\}\}.
\]
It is the cycle
\[
  r,\,0,\,r+1,\,1,\,r+2,\,2,\,\ldots,\,2r-1,\,r-1,\,r
\]
through all $2r$ vertices, whose edges belong alternately to $N$ and $\sigma(N)$. For
$n=4$ it is the cycle $2,0,3,1,2$.

\case{Graphs with three or four vertices that are not complete}
If $G$ is a tree, then it has a flexible order by \cref{lem:trees}, and
\cref{lem:cover} gives an Eulerian perfect path double cover as in the first case. Let $G$
contain a cycle. Since $G\ne K_3$, it has four vertices. If $G$ has a cycle of length
four, then $G$ arises from this cycle by adding none, one or both of its two chords. In
the last case $G=K_4$, so $G$ is the $4$-cycle or $K_4$ minus an edge. If $G$ has no
cycle of length four, then it has a triangle. The fourth vertex has a neighbour on the
triangle because $G$ is connected, and it has only one, since two neighbours on the
triangle would give a cycle of length four. So $G$ is a triangle with a pendant edge. For
these three graphs the following table lists four paths and the cycle formed by their
pairs of ends.
\begin{center}\smalltable
\begin{tabular}{@{}llll@{}}
\toprule
Graph & Edges & Paths & Associated graph\\
\midrule
$4$-cycle & \txt{12}, \txt{23}, \txt{34}, \txt{14} &
  \txt{1234}, \txt{412}, \txt{341}, \txt{23} & \txt{14231}\\
Triangle and a leaf & \txt{12}, \txt{13}, \txt{23}, \txt{14} &
  \txt{4123}, \txt{4132}, \txt{12}, \txt{13} & \txt{12431}\\
$K_4$ minus an edge & \txt{12}, \txt{13}, \txt{23}, \txt{24}, \txt{34} &
  \txt{1342}, \txt{3124}, \txt{4321}, \txt{23} & \txt{12341}\\
\bottomrule
\end{tabular}
\end{center}
In every row each listed edge occurs on exactly two of the four paths, the paths use no
other edge, and the pairs of ends of the four paths are the four edges of the cycle in
the last column. This cycle passes through all four vertices, so every vertex is an end
of exactly two paths and the cover is Eulerian.
\end{proof}

\subsection{Universal vertices}\label{s:universal}

We conclude this section with the reason for the second condition in \cref{def:eligible}.
Let $\Sigma$ be a system on an ordered graph $D$ with $n\ge2$ vertices. Every vertex $u$
lies on exactly $d(u)+2$ arms of $\Sigma$. Indeed, an arm through $u$ contains two edges at
$u$, diminished by one if $u$ is its first vertex and by one if $u$ is its terminal vertex;
this is also correct for a trivial arm. If $t$ arms contain $u$, then summation over these
arms gives $2d(u)=2t-2-2$, since every edge at $u$ lies on two arms, two arms have the
origin $u$ and two arms end at $u$. Suppose now that $u$ is \emph{universal}, that is,
adjacent to all other vertices. Then $u$ lies on $n+1$ arms. By the sign condition, the
only arms that can contain $u$ are the two arms at $u$, the arms at $v^+$ for $v<u$ and
the arms at $v^-$ for $v>u$. These are $n+1$ arms, so all of them contain $u$.
Suppose the smallest vertex $0$ of $D$ is universal and denote the second smallest
vertex by $1$. The arm at $1^-$ contains $0$, so it is the path $10$ and ends at
$0$. The arm at $0^-$ is trivial and ends at $0$ as well. Hence $\{0^-,1^-\}$ is a pair of
the terminal matching of every system on $D$. An exterior matching that contains this pair
is closed by no system, because the two ports $0^-$ and $1^-$ then form a component of
$\Gamma(A(\Sigma),M)$ and there are at least four ports. Therefore the smallest vertex of a
flexible order on at least two vertices is never universal, and by reversal neither is the
greatest vertex. In particular, no order of a complete graph with at least two vertices is
flexible.

\section{Choosing and joining local matchings}\label{s:joining}

The systems in this paper are assembled from systems on smaller ordered graphs.
For each smaller graph the exterior matching records how its starts are already
connected through the rest of the construction. Suppose that a system has been
chosen everywhere outside one of the pieces. The exterior matching and the
chosen terminal matchings form chains ending at the ports of the remaining piece,
possibly together with cycles. Provided there is no such cycle, pairing the ends
of each chain gives the exterior matching that the remaining piece has to close.
In this section we prove the
statements about matchings on which this procedure rests, and we apply them to
two operations on flexible orders.

\subsection{Perfect matchings of ports}\label{joining:s-matchings}

The first lemma describes what remains of an exterior matching when a perfect matching
has been fixed on a part of the ports.

\Needspace{5\baselineskip}
\begin{lemma}[Contraction]\label{lem:contract}
Let $S$ be the disjoint union of a nonempty set $S_1$ and a set $S_2$, let $M$
be a perfect matching of $S$ and let $B$ be a perfect matching of $S_2$. In the
multigraph on $S$ with edge set $M\sqcup B$ every port of $S_1$ has degree one
and every port of $S_2$ has degree two, so its components are paths with both
ends in $S_1$ and all inner vertices in $S_2$, and cycles contained in $S_2$.
Let $M/B$ be the perfect matching of $S_1$ that pairs the two ends of each path
component. Then, for every perfect matching $A_1$ of $S_1$, the number of
components of $\Gamma(A_1\cup B,M)$ is the number of components of
$\Gamma(A_1,M/B)$ plus the number of cycle components of $(S,M\sqcup B)$. In
particular $A_1\cup B$ closes $M$ if and only if $(S,M\sqcup B)$ has no cycle
and $A_1$ closes $M/B$.
\end{lemma}

\begin{proof}
The multigraph $\Gamma(A_1\cup B,M)$ is obtained from $(S,M\sqcup B)$ by adding
the edges of $A_1$, which join ports of $S_1$. The cycle components of
$(S,M\sqcup B)$ are therefore components of $\Gamma(A_1\cup B,M)$. Replacing
every path component of $(S,M\sqcup B)$ by a single edge joining its two ends
does not change the number of the remaining components, and it turns their
union into $\Gamma(A_1,M/B)$.
\end{proof}

We call $M/B$ the matching \emph{induced} by $M$ on $S_1$ after contracting $B$.
A pair of $M$ that lies in $S_1$ is a pair of $M/B$. The next lemma chooses matchings on
several groups of ports one after another.

\Needspace{5\baselineskip}
\begin{lemma}[Independent choices]\label{lem:choices}
Let the set $S$ of ports be the disjoint union of nonempty sets
$S_1,\ldots,S_k$ of even size, called \emph{groups}, and let $\mathcal A_i$ be a
flexible set of perfect matchings of $S_i$ for $1\le i\le k$. Let $M$ be a
perfect matching of $S$ such that the graph on $\{1,\ldots,k\}$, in which distinct $i$
and $j$ are adjacent whenever $M$ has a pair with one port in $S_i$ and the
other in $S_j$, is connected. Then there are $A_i\in\mathcal A_i$ for
$1\le i\le k$ such that $A_1\cup\cdots\cup A_k$ closes $M$.
\end{lemma}

\begin{proof}
We use induction on $k$. For $k=1$ this is the flexibility of $\mathcal A_1$.
Let $k\ge 2$, let $T$ be a spanning tree of the graph on $\{1,\ldots,k\}$, and
renumber the groups so that $k$ is a leaf of $T$. Put $S'=S\setminus S_k$,
choose any perfect matching $B$ of $S_k$ and let $M'=M/B$ be the induced
matching on $S'$. Every pair of $M$ inside $S'$ is a pair of $M'$, so the edges
of $T-k$ are edges of the graph defined by $M'$ on $\{1,\ldots,k-1\}$, which is
therefore connected. By induction there are $A_i\in\mathcal A_i$ for $i<k$ such
that $A'=A_1\cup\cdots\cup A_{k-1}$ closes $M'$.

Consider the multigraph $(S,M\sqcup A')$. Suppose that it has a cycle $C$, which
then lies in $S'$. All pairs of $M$ on $C$ lie in $S'$ and are pairs of $M'$, so
$C$ is a component of $\Gamma(A',M')$ and hence contains all ports of $S'$. This
is impossible, because $M$ pairs some port of $S'$ with a port of $S_k$. Thus
$(S,M\sqcup A')$ has no cycle. Let $M''=M/A'$ be the induced matching on $S_k$
and choose $A_k\in\mathcal A_k$ that closes $M''$. By \cref{lem:contract},
applied with $S_1=S_k$ and $B=A'$, the matching $A'\cup A_k$ closes $M$.
\end{proof}

Two sets of ports can be joined through a pair of additional ports, and the next lemma
removes such a pair.

\narrowmeasure
\Needspace{5\baselineskip}
\begin{lemma}[Suppressing a link]\label{lem:link}
Let $S_1$ and $S_2$ be disjoint sets of ports, let $p_1\in S_1$ and
$p_2\in S_2$, and let $A_i$ be a perfect matching of $S_i$ in which $p_i$ is
paired with $q_i$, for $i=1,2$. Put
$S=(S_1\setminus\{p_1\})\cup(S_2\setminus\{p_2\})$ and let $A$ be the perfect
matching of $S$ that consists of the pairs of $A_1$ and $A_2$ other than
$\{p_1,q_1\}$ and $\{p_2,q_2\}$, together with the pair $\{q_1,q_2\}$. Let $M$ be
a perfect matching of $S$. Then $A$ closes $M$ if and only if $A_1\cup A_2$
closes $M\cup\{\{p_1,p_2\}\}$.
\end{lemma}

\begin{proof}
In $\Gamma(A_1\cup A_2,M\cup\{\{p_1,p_2\}\})$ the ports $p_1$ and $p_2$ are the
inner vertices of the path $q_1p_1p_2q_2$. Replacing this path by the edge
$q_1q_2$ gives $\Gamma(A,M)$ and preserves the number of components.
\end{proof}

In the situation of \cref{lem:link} the ports $p_1$ and $p_2$ are
\emph{artificial ports} and the pair $\{p_1,p_2\}$ is an \emph{artificial link}.
The matching $M\cup\{\{p_1,p_2\}\}$ always joins the groups $S_1$ and $S_2$, so
\cref{lem:choices} applies to two flexible sets on $S_1$ and $S_2$ and gives
$A_1$, $A_2$ for which $A$ closes $M$.

\begin{figure}[t]
\hypertarget{gp:fig:exchange}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \xs/\t in {0/0,6.4/1}{
  \begin{scope}[shift={(\xs,0)}]
  \node[ov] (a) at (0,1.1) {$a$};
  \node[ov] (d) at (1.3,1.1) {$d$};
  \node[ov] (e) at (2.5,1.1) {$e$};
  \node[ov] (h) at (3.8,1.1) {$h$};
  \draw[ne] (a) .. controls (0,-.35) and (1.3,-.35) .. (d);
  \draw[ne] (e) .. controls (2.5,-.35) and (3.8,-.35) .. (h);
  \ifnum\t=0
    \draw[pe] (a) -- (d);
    \draw[pe] (e) -- (h);
  \else
    \draw[pe] (d) -- (e);
    \draw[pe] (a) .. controls (.6,2.15) and (3.2,2.15) .. (h);
  \fi
  \end{scope}}
\draw[-{Stealth[length=5pt]},line width=.5pt] (4.7,.9) -- (5.5,.9);
\end{tikzpicture}
\caption{An exchange in the proof of \cref{lem:exchange}. The pairs
$p=\{a,d\}$ and $q=\{e,h\}$ of $A$ lie on different cycles of
$\Gamma(A,M)$, whose remaining parts are drawn as dashed lines. The
matching $A'$ contains the pairs $\{a,h\}$ and $\{d,e\}$, and the two
cycles become one cycle of $\Gamma(A',M)$.}
\label{fig:exchange}
\end{figure}
\ifnum\value{figure}=2\relax\else
  \PackageError{graph-puzzles}{Check references to fig:exchange}{}\fi

The last lemma on matchings gives a criterion for flexibility in terms of local changes
of the members of a set. Its proof is illustrated in
Figure~\hyperlink{gp:fig:exchange}{2}.

\Needspace{5\baselineskip}
\begin{lemma}[Exchanges]\label{lem:exchange}
Let $\mathcal A$ be a nonempty set of perfect matchings of a set $S$ of ports.
For $A\in\mathcal A$ let $X(A)$ be the graph whose vertices are the pairs of
$A$, two pairs $p\ne q$ being adjacent if some $A'\in\mathcal A$ with $A'\ne A$
agrees with $A$ outside the four ports of $p\cup q$. If $X(A)$ is connected for
every $A\in\mathcal A$, then $\mathcal A$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $S$ and choose $A\in\mathcal A$ such that the
number of components of $\Gamma(A,M)$ is as small as possible. Suppose that
there are at least two components. Every component contains a pair of $A$, so
by the connectedness of $X(A)$ there are adjacent pairs $p,q$ of $A$ on
different cycles $C_p,C_q$ of $\Gamma(A,M)$. Let $A'\in\mathcal A$ be as in the
definition of adjacency. Deleting the edge $p$ from $C_p$ and the edge $q$ from
$C_q$ leaves two paths whose ends are the ports of $p$ and the ports of $q$,
respectively. The two pairs of $A'$ on these four ports are different from $p$
and $q$, so each of them joins a port of $p$ to a port of $q$, and the two
paths close up to a single cycle. Thus $\Gamma(A',M)$ has fewer components than
$\Gamma(A,M)$, a contradiction.
\end{proof}

For systems, \cref{lem:exchange} takes the following form. Let $\Sigma$ and
$\Sigma'$ be systems on an ordered graph $D$, and let $a,b$ be starts whose arms
in $\Sigma$ end at different vertices $u$ and $w$. We say that $\Sigma'$ arises
from $\Sigma$ by \emph{exchanging the terminal vertices} of $a$ and $b$, or by an
\emph{exchange between} $u$ and $w$, if the arm of $a$ in $\Sigma'$ ends at $w$,
the arm of $b$ in $\Sigma'$ ends at $u$, and every other start has the same
terminal vertex in $\Sigma$ and in $\Sigma'$. The arms themselves may differ.
Then $A(\Sigma')$ agrees with $A(\Sigma)$ outside the two pairs that belong to
$u$ and $w$, and $A(\Sigma')\ne A(\Sigma)$. Hence \cref{lem:exchange} gives the
following criterion.

\Needspace{5\baselineskip}
\begin{corollary}[Exchanges in a set of systems]\label{cor:exchange}
Let $\mathfrak S$ be a nonempty set of systems on an ordered graph $D$. Suppose
that for every $\Sigma\in\mathfrak S$ the graph on $V(D)$, in which $u$ and $w$
are adjacent whenever some member of $\mathfrak S$ arises from $\Sigma$ by an
exchange between $u$ and $w$, is connected. Then $\mathfrak S$ is flexible.
\end{corollary}

\adaptivemeasure
\subsection{Continued paths and reopened pairs}\label{joining:continued}

\Cref{lem:link} concerns matchings only. In its applications the ports are the
indices of paths, and an artificial link is suppressed by continuing one path
along another. We fix the notation for this step. A family $P=(P_s)_{s\in S}$ of
paths of a graph, indexed by a finite set $S$ of ports, is \emph{paired} if every
vertex of the graph is the terminal vertex of either none or exactly two of the
paths $P_s$; here every path is written as a word and its last vertex is its
terminal vertex. The \emph{terminal matching} $A(P)$ of a paired family is the
perfect matching of $S$ in which two ports are paired if their paths have the
same terminal vertex. A system on an ordered graph $D$ is a paired family indexed
by $\signset(D)$, and the two definitions of the terminal matching agree.

The next lemma describes the family that results when the two artificial ports of a
link are suppressed.

\Needspace{5\baselineskip}
\begin{lemma}[Continuing a path through a link]\label{joining:continue}
Let $P=(P_s)_{s\in S_1}$ and $Q=(Q_s)_{s\in S_2}$ be paired families of paths of a
graph with $S_1\cap S_2=\varnothing$. Let $p_1\in S_1$ and $p_2\in S_2$, let $q_1$
be the port paired with $p_1$ in $A(P)$, and let $u$ be the common terminal vertex
of $P_{p_1}$ and $P_{q_1}$. Suppose that no vertex other than $u$ is the terminal
vertex both of a member of $P$ and of a member of $Q$. Put
$S=(S_1\setminus\{p_1\})\cup(S_2\setminus\{p_2\})$. Let $X$ be a path with the same
terminal vertex as $Q_{p_2}$, and let $Z=(Z_s)_{s\in S}$ be the family with
\[
  Z_{q_1}=X,\qquad
  Z_s=P_s\ \text{ for } s\in S_1\setminus\{p_1,q_1\},\qquad
  Z_s=Q_s\ \text{ for } s\in S_2\setminus\{p_2\}.
\]
\begin{enumerate}
\item The family $Z$ is paired. A perfect matching $M$ of $S$ is closed by $A(Z)$ if
and only if $M\cup\{\{p_1,p_2\}\}$ is closed by $A(P)\cup A(Q)$.
\item Suppose that $P_{p_1}$ is the trivial path $u$, that $Q_{p_2}$ begins at $u$,
that $P_{q_1}$ and $Q_{p_2}$ have only the vertex $u$ in common, and that
$X=P_{q_1}Q_{p_2}$. Then the number of members of $Z$ through an edge $e$ is the sum
of the numbers of members of $P$ and of $Q$ through $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
In passing from $P$ and $Q$ to $Z$, the two terminal incidences of $P$ at $u$ are
removed, and the path $Q_{p_2}$ is replaced by the path $X$ with the same terminal
vertex. Hence the members of $Z$ that end at $u$ are those that correspond to the
members of $Q$ ending at $u$, and their number is zero or two. Every other vertex is
the terminal vertex of members of at most one of the two families, and it keeps
their number. So $Z$ is paired. Let $q_2$ be the port paired with $p_2$ in $A(Q)$.
The pairs of $A(Z)$ are the pairs of $A(P)$ and $A(Q)$ other than $\{p_1,q_1\}$ and
$\{p_2,q_2\}$, together with $\{q_1,q_2\}$, because $Z_{q_1}=X$ and $Z_{q_2}=Q_{q_2}$
end at the same vertex. This is the matching $A$ of \cref{lem:link}, which gives (i).
In the situation of (ii) the word $P_{q_1}Q_{p_2}$ is a path, its edges are those of
$P_{q_1}$ and those of $Q_{p_2}$, and the omitted path $P_{p_1}$ has no edge.
\end{proof}

In several constructions a system on one piece is chosen first, and one pair of its
terminal matching is then broken up, so that the two arms of this pair can be
continued into another piece. The next lemma shows that the remaining ports can
always be dealt with afterwards, whichever pair is broken up.

\Needspace{5\baselineskip}
\begin{lemma}[Reopening a pair]\label{joining:reopen}
Let the set $S$ of ports be the disjoint union of a nonempty set $S_1$ and a set
$S_2$, both of even size, where $S_2$ may be empty. Let $\mathcal A$ be a flexible set
of perfect matchings of $S_1$ and let $M$ be a perfect matching of $S$.
\begin{enumerate}
\item There is $A\in\mathcal A$ such that for every pair $p\in A$ the multigraph
$(S,M\sqcup(A\setminus\{p\}))$ has no cycle.
\item Let $A$ be as in \textup{(i)}, let $p\in A$, and let $\mathcal B$ be a flexible
set of perfect matchings of $S_2\cup p$. Then $(A\setminus\{p\})\cup B$ closes $M$ for
some $B\in\mathcal B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose any perfect matching $B_0$ of $S_2$, and choose $A\in\mathcal A$ that closes
the matching $M/B_0$ of $S_1$ induced by $M$. Let $p\in A$ and suppose that
$(S,M\sqcup(A\setminus\{p\}))$ has a cycle $C$. The ports of $S_2\cup p$ have degree
one in this multigraph, so all ports of $C$ lie in $S_1\setminus p$. The pairs of $M$
on $C$ are therefore pairs of $M$ inside $S_1$, and these belong to $M/B_0$. Hence $C$
is a cycle of the $2$-regular multigraph $\Gamma(A,M/B_0)$ and thus one of its
components. It does not contain the ports of $p$, which contradicts the choice of $A$.
This proves (i).

For (ii) we apply \cref{lem:contract} with the nonempty set $S_2\cup p$ in the role
of $S_1$, the set $S_1\setminus p$ in the role of $S_2$, and the perfect matching
$A\setminus\{p\}$ of $S_1\setminus p$ in the role of $B$. By (i) the multigraph
$(S,M\sqcup(A\setminus\{p\}))$ has no cycle. We choose $B\in\mathcal B$ that closes
the matching $M/(A\setminus\{p\})$ of $S_2\cup p$. By \cref{lem:contract} the matching
$(A\setminus\{p\})\cup B$ closes $M$.
\end{proof}

\subsection{Assignment rows}\label{joining:rows}

At many places a construction leaves a choice of the following kind. Several paths
have arrived at a vertex, and each of them may either end there or be continued along
one of several given paths. The choice is a bijection from the arriving paths to the
possible continuations, and it determines a part of the terminal matching. The next
definition records the combinatorial data of such a choice.

\Needspace{5\baselineskip}
\begin{definition}[Rows and assignments]\label{joining:def-row}
A \emph{row} of size $s\ge1$ consists of a set $X$ of $s$ \emph{sources} and a set $Y$
of $s$ \emph{targets}. Consider one or several rows with pairwise disjoint sets of
sources and pairwise disjoint sets of targets. Every source is a port. Every target is
either itself a port, different from all sources, or a \emph{copy of a stop}, where
every stop has exactly two copies among all targets of the rows. The two copies of a
stop may belong to the same row or to different rows. The \emph{ports of the rows} are
the sources and the targets that are ports. The \emph{label} of a target is the target
itself if it is a port, and the stop if it is a copy of a stop. We regard ports, stops and copies of stops as disjoint types of objects.

An \emph{assignment} $f$ maps the sources of every row bijectively to the targets of
this row. It determines the perfect matching $A(f)$ of the ports of the rows with the
pairs
\begin{itemize}
\item $\{f^{-1}(y),y\}$ for every target $y$ that is a port, and
\item $\{f^{-1}(y),f^{-1}(y')\}$ for the two copies $y,y'$ of every stop.
\end{itemize}
Thus $A(f)$ has exactly one pair for every label.
\end{definition}

In the applications a source is a start whose path has arrived at a vertex $c$, and a
stop is a vertex at which paths end; a source that is assigned a copy of the
stop ends there, and the two sources assigned the two copies end at the same vertex.
A target $y$ that is a port is of one of two kinds. It may be a start whose arm is a
trivial path at a vertex $w$, in which case the source assigned to $y$ is continued
to $w$ and ends there together with the arm at $y$. Or it is an artificial port that is
linked, in the sense of \cref{lem:link}, to a port of another group whose path supplies
the continuation.

Let $\mathcal F$ be a set of assignments of the given rows, the \emph{allowed}
assignments. Two sources $x,x'$ of the same row are \emph{exchangeable} in
$f\in\mathcal F$ if the assignment that arises from $f$ by interchanging the values at
$x$ and $x'$ also belongs to $\mathcal F$. The \emph{exchange graph} of $f$ is the
graph on the set of all labels in which two different labels are adjacent if they are
the labels of $f(x)$ and $f(x')$ for two exchangeable sources $x,x'$. For one row with
target set $Y$, the \emph{target graph} of the row at $f$ is the graph on $Y$ in which
$f(x)$ and $f(x')$ are adjacent for every two exchangeable sources $x,x'$ of this row.
We say that \emph{exchanges connect the row at} $f$ if this graph is connected. The
two copies of a stop are different vertices of the target graph, and they give the same
vertex of the exchange graph.

The following lemma gives the criterion by which rows are used in this paper.

\Needspace{5\baselineskip}
\begin{lemma}[Flexible rows]\label{lem:rows}
Let $\mathcal F$ be a nonempty set of allowed assignments of one or several rows.
\begin{enumerate}
\item If the exchange graph of every $f\in\mathcal F$ is connected, then the set
$\{A(f):f\in\mathcal F\}$ of perfect matchings of the ports of the rows is flexible.
\item Suppose that the assignments of the different rows are chosen independently from
nonempty sets $\mathcal F_1,\ldots,\mathcal F_m$, that for every $i$ exchanges connect
the $i$-th row at every member of $\mathcal F_i$, and that the graph on
$\{1,\ldots,m\}$, in which $i\ne j$ are adjacent if some stop has one copy in the
$i$-th row and one copy in the $j$-th row, is connected. Then the set
$\{A(f):f\in\mathcal F\}$ is flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We apply \cref{lem:exchange} to $\mathcal A=\{A(f):f\in\mathcal F\}$. Let
$f\in\mathcal F$, let $\lambda\ne\mu$ be adjacent in the exchange graph of $f$, and let
$x,x'$ be exchangeable sources such that $f(x)$ has the label $\lambda$ and $f(x')$ has
the label $\mu$. Let $f'\in\mathcal F$ arise from $f$ by interchanging the two values.
The pair of $A(f)$ with the label $\lambda$ is $\{x,z\}$, where $z$ is the port $f(x)$
or the source that is assigned the other copy of the stop $\lambda$. Since
$\lambda\ne\mu$, we have $z\ne x'$, and the pair of $A(f')$ with the label $\lambda$ is
$\{x',z\}$. In the same way the pair $\{x',z'\}$ with the label $\mu$ becomes
$\{x,z'\}$. All other pairs of $A(f)$ and $A(f')$ agree. So $A(f')\ne A(f)$, and
$A(f')$ agrees with $A(f)$ outside the four ports of the two pairs with the labels
$\lambda$ and $\mu$. These two pairs are therefore adjacent in the graph $X(A(f))$ of
\cref{lem:exchange}. Because the labels correspond bijectively to the pairs of $A(f)$
and the exchange graph of $f$ is connected, $X(A(f))$ is connected.

(ii) Here $\mathcal F$ consists of all assignments whose restriction to the $i$-th row
belongs to $\mathcal F_i$ for every $i$. Interchanging two values within one row does
not affect the other rows, so two sources of a row are exchangeable in
$f\in\mathcal F$ if and only if they are exchangeable in the restriction of $f$ to this
row. Consider the disjoint union of the target graphs of all rows at $f$ and identify
the two copies of every stop. Every edge whose two ends receive different labels becomes
an edge of the exchange graph of $f$. The image of each target graph is connected, and
the images of two rows that share a stop have a label in common. Since the graph on the
rows is connected and every label occurs in some row, the exchange graph of $f$ is
connected, and (i) applies.
\end{proof}

A row in which all bijections are allowed satisfies the hypothesis in (ii), because its
target graph is complete at every assignment. In most other rows of this paper
the allowed assignments are described by lists. The next lemma treats the lists that
we shall use.

\Needspace{5\baselineskip}
\begin{lemma}[Nested lists]\label{lem:lists}
Let a row have the sources $x_1,\ldots,x_s$ and the targets $y_1,\ldots,y_s$, and let
the allowed assignments be the bijections that map $x_i$ to one of
$y_1,\ldots,y_{\min(i+1,s)}$ for every $i$. Then there is an allowed assignment, and
exchanges connect the row at every allowed assignment.
\end{lemma}

\begin{proof}
The assignment with $x_i\mapsto y_i$ for all $i$ is allowed. Let $f$ be any allowed
assignment and let $1\le i<s$. The $i$ sources $x_1,\ldots,x_i$ have their values in
$\{y_1,\ldots,y_{i+1}\}$, so exactly one target $y$ of this set is the value of a
source $x_j$ with $j>i$. The source $x_i$ may be mapped to $y$. The list of
$x_j$ contains the list $y_1,\ldots,y_{i+1}$ of $x_i$, because $j>i$, and hence it
contains $f(x_i)$. So $x_i$ and $x_j$ are exchangeable in $f$, and $f(x_i)$ and
$f(x_j)$ are adjacent in the target graph.

Thus for every $i<s$ the target $f(x_i)$ is adjacent to a target $f(x_j)$ with $j>i$.
Repeating this step leads from every target to $f(x_s)$, and the target graph is
connected.
\end{proof}

By \cref{lem:rows}(ii), two rows with nested lists, or more generally two rows that are
connected by exchanges at all their allowed assignments, give one flexible set of
matchings on the union of their ports if some stop has one copy in each of them.

\subsection{Small trees}\label{joining:small-trees}

The induction that proves \cref{th:root} starts at graphs with five vertices. The
next lemma supplies the smaller graphs that are needed as pieces.

\Needspace{5\baselineskip}
\begin{lemma}[Small trees]\label{lem:trees}
\begin{enumerate}
\item Let $m\ge2$. The path $01\cdots m$ is flexible in the order $0,1,\ldots,m$ of its
vertices.
\item Let $T$ be a tree with three or four vertices, and let $l$ and $s$ be two
different leaves of $T$. Then $T$ has a flexible order with smallest vertex $l$ and
greatest vertex $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For every subset $I$ of $\{1,\ldots,m-1\}$ we define arms at the positive starts.
Write $I=\{i_1<\cdots<i_k\}$ and put $i_0=0$ and $i_{k+1}=m$. The arm at $i_j^+$ is the
path $i_j(i_j+1)\cdots i_{j+1}$ for $0\le j\le k$, and the arm at $i^+$ is trivial for
every $i\notin I\cup\{0\}$. These are arms, and together they contain every edge exactly
once. The nontrivial arms end at the vertices of $I\cup\{m\}$, one at each, and the
trivial arms end at the vertices of $\{1,\ldots,m\}\setminus I$, one at each. So one
positive arm ends at each of $1,\ldots,m-1$, two end at $m$, and none ends at $0$.

For a subset $J$ of $\{1,\ldots,m-1\}$ we define the arms at the negative starts by
reflection. If $J\cup\{0,m\}=\{j_0<j_1<\cdots<j_{k'+1}\}$, then the arm at $j_{a+1}^-$ is
the path $j_{a+1}(j_{a+1}-1)\cdots j_a$ for $0\le a\le k'$, and all other negative arms
are trivial. They contain every edge exactly once, one of them ends at each of
$1,\ldots,m-1$, two end at $0$, and none ends at $m$. Hence the positive arms of $I$ and
the negative arms of $J$ form a system $\Sigma^{I,J}$, for every choice of $I$ and $J$.

Let $\mathfrak S$ be the set of these systems. We verify the hypothesis of
\cref{cor:exchange}. Let $1\le i\le m-1$, let $I$ be a set with $i\notin I$, put
$I'=I\cup\{i\}$, and let $a$ be the greatest element of $I\cup\{0\}$ smaller than $i$ and
$b$ the smallest element of $I\cup\{m\}$ greater than $i$. For $I$ the arm at $a^+$ ends
at $b$ and the arm at $i^+$ ends at $i$. For $I'$ the arm at $a^+$ ends at $i$ and the
arm at $i^+$ ends at $b$. All other arms are the same. So $\Sigma^{I,J}$ and
$\Sigma^{I',J}$ arise from each other by an exchange between $i$ and $b$, where $b>i$.
Therefore, at every member of $\mathfrak S$, each of the vertices $1,\ldots,m-1$ is
adjacent to a greater vertex in the graph of \cref{cor:exchange}, and the vertices
$1,\ldots,m$ lie in one component. By reflection, each of the vertices
$1,\ldots,m-1$ is adjacent to a smaller vertex, and $0,\ldots,m-1$ lie in one component.
Since $m\ge2$, the vertex $1$ belongs to both sets, and the graph is connected.
Hence $\mathfrak S$ is flexible.

(ii) If $T$ is a path, then $l$ and $s$ are its two ends, and (i) gives the order. The
only other tree with at most four vertices is the star with three leaves. Let $c$ be its
centre and $r$ its third leaf, and take the order $l,c,r,s$. The arms at $l^-$, $r^+$ and
$s^+$ are trivial. The other five starts begin with the paths
\[
  c^-:\ c,\qquad r^-:\ rc,\qquad s^-:\ sc,\qquad l^+:\ lc,\qquad c^+:\ c,
\]
all of which end at $c$. We consider the two rows
\[
  (c^-,r^-)\longrightarrow(c,l),\qquad (s^-,l^+,c^+)\longrightarrow(c,r,s)
\]
of sources and targets. The target $c$ denotes in each row one of the two copies of the
stop $c$, and the targets $l,r,s$ denote the ports $l^-,r^+,s^+$. A
source that is assigned $c$ keeps its path, and a source that is assigned a leaf is
continued from $c$ to this leaf. In both rows we allow the assignments of
\cref{lem:lists}. Thus both bijections are allowed in the first row, and in the second
row the only restriction is that $s^-$ is not assigned $s$.

We check that every allowed assignment gives a system. The possible words are $c,cl$ at
$c^-$; $rc,rcl$ at $r^-$; $sc,scr$ at $s^-$; $lc,lcr,lcs$ at $l^+$; and $c,cr,cs$ at
$c^+$. All of them are arms at their starts in the order $l,c,r,s$. Each of the three
edges is used once by the arm that begins at its leaf and once by the
source that is assigned this leaf. At each leaf one trivial arm and one source end, and
the two sources that are assigned the copies of $c$ end at $c$. The terminal matching of
the system is the matching $A(f)$ of the assignment $f$, since the source that is
assigned a leaf ends at the same vertex as the trivial arm at the corresponding port. By
\cref{lem:lists} exchanges connect both rows at every allowed assignment, and the rows
share the stop $c$. By \cref{lem:rows}(ii) the set of these systems is flexible.
\end{proof}

\subsection{Operations on the order}\label{joining:operations}

We now turn to operations that produce a flexible order of a graph from flexible orders
of smaller graphs. If $v$ is a vertex of a graph $G$ and $R$ is a set of vertices or an
induced subgraph of $G$ not containing $v$, then $v+R$ denotes the subgraph of $G$ that
is induced by $v$ and the vertices of $R$.

In the first operation the edges between the two pieces are covered by the $F$-words of
\cref{lem:spans}, and every $F$-word is continued by an arm of one of the pieces. The
next lemma describes the effect of this step on the matchings.

\Needspace{5\baselineskip}
\begin{lemma}[Transport along $F$-words]\label{joining:transport}
Let $D$ be a nonempty ordered graph, let $F\subseteq E(D)$, and let $(W_s)$ and $\pi$ be the
$F$-words and the $F$-permutation. Let $\Lambda=(\Lambda_s)_{s\in\signset(D)}$ be a
family of paths such that $\Lambda_s$ begins at the origin of $s$, every edge of
$E(D)\setminus F$ lies on exactly two of the paths, no edge of $F$ lies on any of them,
and every vertex of $D$ is the terminal vertex of exactly two of them. Suppose that for
every start $s$ the paths $W_s$ and $\Lambda_{\pi(s)}$ have only one vertex in common and
that
\[
  \Pi_s=W_s\,\Lambda_{\pi(s)}
\]
is an arm at $s$. Then $\Pi=(\Pi_s)_{s\in\signset(D)}$ is a system on $D$. For a perfect
matching $M$ of $\signset(D)$ put
$\pi(M)=\{\{\pi(a),\pi(b)\}:\{a,b\}\in M\}$. Then $A(\Pi)$ closes $M$ if and only if
$A(\Lambda)$ closes $\pi(M)$.
\end{lemma}

\begin{proof}
By \cref{lem:spans}(i) the terminal vertex of $W_s$ is the origin of $\pi(s)$, where
$\Lambda_{\pi(s)}$ begins, so the concatenation is defined. Since $\pi$ is a permutation,
every path $\Lambda_a$ is used exactly once. The edges of $F$ lie on exactly two of the
words $W_s$ by \cref{lem:spans}(iii) and on none of the paths $\Lambda_a$, and the other
edges lie on exactly two of the paths $\Lambda_a$ and on none of the words $W_s$. The
terminal vertex of $\Pi_s$ is that of $\Lambda_{\pi(s)}$, so every vertex is the terminal
vertex of exactly two of the arms $\Pi_s$. Hence $\Pi$ is a system, and $\{a,b\}$ is a
pair of $A(\Pi)$ if and only if $\{\pi(a),\pi(b)\}$ is a pair of $A(\Lambda)$. Therefore
$\pi$ is an isomorphism from $\Gamma(A(\Pi),M)$ to $\Gamma(A(\Lambda),\pi(M))$.
\end{proof}

The paths $\Lambda_a$ in this lemma need not be arms at $a$. It is sufficient that they
continue the $F$-words that arrive at $a$ to arms at the origins of these words. We shall
use this freedom in some small graphs.

The following lemma appends a set $R$ of vertices to a flexible order of $D$. We state it
for sets of systems, because in some applications additional conditions are imposed on the
systems of the two pieces.

\Needspace{5\baselineskip}
\begin{lemma}[Greatest neighbour]\label{lem:greatest}
Let $G$ be a graph whose vertex set is the disjoint union of two nonempty sets, and let
$D$ and $R$ be the subgraphs induced by them. Let an order of $D$ be given such
that some vertex of $D$ has a neighbour in $R$, and let $h$ be the greatest such vertex.
Let an order of $h+R$ with smallest vertex $h$ be given. Order $G$ by placing the
vertices of $R$, in their order in $h+R$, after all vertices of $D$. Let $F$ be the set
of edges between $V(D)\setminus\{h\}$ and $V(R)$, and let $\pi$ be the $F$-permutation of
$\signset(G)$. Regard $\signset(D)$ and $\signset(h+R)$ as disjoint sets, and denote by
$p_D$ the start $h^+$ in $\signset(D)$ and by $p_R$ the start $h^-$ in $\signset(h+R)$.
\begin{enumerate}
\item Every system $\Sigma$ on $D$ and every system $\Theta$ on $h+R$ determine a system
$\Sigma*\Theta$ on $G$ with the following property. Identify
$(\signset(D)\setminus\{p_D\})\cup(\signset(h+R)\setminus\{p_R\})$ with $\signset(G)$. A
perfect matching $M$ of $\signset(G)$ is closed by $A(\Sigma*\Theta)$ if and only if
$\pi(M)\cup\{\{p_D,p_R\}\}$ is closed by $A(\Sigma)\cup A(\Theta)$.
\item If $\mathfrak S$ is a flexible set of systems on $D$ and $\mathfrak T$ is a flexible
set of systems on $h+R$, then the set
$\{\Sigma*\Theta:\Sigma\in\mathfrak S,\ \Theta\in\mathfrak T\}$ is flexible. In
particular, if the orders of $D$ and of $h+R$ are flexible, then the order of $G$ is
flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
Under the identification in (i) the starts $d^-,d^+$ with $d\in V(D)\setminus\{h\}$ and
the start $h^-$ of $G$ come from $\signset(D)$, and the start $h^+$ and the starts
$r^-,r^+$ with $r\in V(R)$ come from $\signset(h+R)$.

\subhead{The local paths}
Since $h$ is the smallest vertex of $h+R$, the arm $\Theta_{p_R}$ is the trivial path $h$.
Let $q$ be the start paired with $p_R$ in $A(\Theta)$. The arm $\Theta_q$ ends at $h$. Its
vertices lie in $\{h\}\cup V(R)$ and those of $\Sigma_{p_D}$ lie in $D$, so the two paths
have only $h$ in common. We define
\begin{align*}
  \Lambda_q&=\Theta_q\,\Sigma_{p_D},\\
  \Lambda_s&=\Sigma_s &&\text{for } s\in\signset(D)\setminus\{p_D\},\\
  \Lambda_s&=\Theta_s &&\text{for } s\in\signset(h+R)\setminus\{p_R,q\}.
\end{align*}
This is the family of \cref{joining:continue} with $P=\Theta$, $Q=\Sigma$, $p_1=p_R$,
$p_2=p_D$, $q_1=q$ and $u=h$. The hypotheses of that lemma hold, including those of
part (ii), because $h$ is the only common vertex of $D$ and $h+R$. Hence every
edge of $D$ and every edge of $h+R$ lies on exactly two of the paths $\Lambda_s$. These
are the edges of $E(G)\setminus F$. Exactly two of the paths $\Lambda_s$ end at every
vertex of $G$; for $h$ these are the two that correspond to the arms of $\Sigma$ ending
at $h$. Finally, for every perfect matching $M'$ of $\signset(G)$,
\begin{equation}\label{joining:eq-link}
  A(\Lambda)\text{ closes }M'\iff
  A(\Sigma)\cup A(\Theta)\text{ closes }M'\cup\{\{p_D,p_R\}\}.
\end{equation}

\subhead{Paths and signs}
Let $(W_s)$ be the $F$-words. We show that $\Pi_s=W_s\Lambda_{\pi(s)}$ is an arm at $s$
for every $s\in\signset(G)$.

Suppose first that $W_s$ is trivial. Then $\pi(s)=s$ and $\Pi_s=\Lambda_s$. For $s\ne q$
the path $\Lambda_s$ is an arm of $\Sigma$ or of $\Theta$ at the start $s$, and it is an
arm in $G$ because the order of $G$ extends the orders of $D$ and of $h+R$. Let $s=q$.
The arm $\Theta_q$ ends at the smallest vertex $h$ of $h+R$, so either $q=h^+$ and
$\Theta_q$ is trivial, or $q=r^-$ for some $r\in V(R)$. In the first case
$\Lambda_q=\Sigma_{p_D}$ is an arm at $h^+$. In the second case all vertices of
$\Theta_q$ other than $r$ are smaller than $r$, and so are all vertices of $D$.

Suppose now that $W_s=v_0\cdots v_k$ with $k\ge1$. Consecutive vertices of $W_s$ are
joined by edges of $F$, so they lie alternately in $V(D)\setminus\{h\}$ and in $V(R)$. By
\cref{lem:spans} the path $W_s$ is a zigzag and an arm at $s$. By \cref{lem:zigzag} it
suffices to show that all vertices of $\Lambda_{\pi(s)}$ other than $v_k$ lie strictly
between $v_{k-1}$ and $v_k$.
\begin{itemize}
\item Let $v_k\in V(D)\setminus\{h\}$. Then $v_{k-1}\in V(R)$ is greater than $v_k$, and
$\pi(s)=v_k^+$ by \cref{lem:spans}(ii). The path $\Lambda_{\pi(s)}=\Sigma_{v_k^+}$ lies in
$D$, and its vertices other than $v_k$ are greater than $v_k$. They are smaller than
$v_{k-1}$, because all vertices of $D$ are smaller than those of $R$.
\item Let $v_k\in V(R)$. Then $v_{k-1}\in V(D)\setminus\{h\}$ is smaller than $v_k$, and
$\pi(s)=v_k^-$. The vertex $v_{k-1}$ has the neighbour $v_k$ in $R$, so $v_{k-1}<h$ by
the choice of $h$. The path $\Theta_{v_k^-}$ consists of $v_k$ and of vertices of
$\{h\}\cup V(R)$ smaller than $v_k$, all of which are greater than $v_{k-1}$. If
$v_k^-\ne q$, this path is $\Lambda_{\pi(s)}$. If $v_k^-=q$, then $\Lambda_{\pi(s)}$
contains in addition the vertices of $\Sigma_{p_D}$ other than $h$. They are vertices of
$D$ greater than $h$, and hence they lie strictly between $v_{k-1}$ and $v_k$ as well.
\end{itemize}

\subhead{The exterior matching}
By the preceding paragraphs the family $\Lambda$ satisfies the hypotheses of
\cref{joining:transport} for the ordered graph $G$ and the set $F$. We define
$\Sigma*\Theta=\Pi$. By \cref{joining:transport} it is a system on $G$, and
$A(\Sigma*\Theta)$ closes $M$ if and only if $A(\Lambda)$ closes $\pi(M)$. Together with
\eqref{joining:eq-link} for $M'=\pi(M)$ this proves (i).

For (ii) let $M$ be a perfect matching of $\signset(G)$. The perfect matching
$\pi(M)\cup\{\{p_D,p_R\}\}$ of the disjoint union of $\signset(D)$ and $\signset(h+R)$ has
a pair that joins these two groups. The sets $\{A(\Sigma):\Sigma\in\mathfrak S\}$ and
$\{A(\Theta):\Theta\in\mathfrak T\}$ are flexible. By \cref{lem:choices} there are
$\Sigma\in\mathfrak S$ and $\Theta\in\mathfrak T$ such that $A(\Sigma)\cup A(\Theta)$
closes $\pi(M)\cup\{\{p_D,p_R\}\}$. By (i) the matching $A(\Sigma*\Theta)$ closes $M$.
\end{proof}

The second operation adds a leaf next to its neighbour in the order. We first describe the
arms that visit a leaf in an arbitrary system.

\Needspace{5\baselineskip}
\begin{lemma}[Arms at a leaf]\label{joining:leaf}
Let $r$ be a leaf of an ordered graph $D$, let $t$ be its neighbour, and suppose that
$t<r$. In every system on $D$ the arm at $r^+$ is trivial, the arm at $r^-$ is nontrivial
and begins with $rt$, and there is exactly one start with origin different from $r$ whose
arm contains $r$; this arm ends with $tr$. If $t>r$, the same holds with $r^+$ and $r^-$
interchanged.
\end{lemma}

\begin{proof}
The arm at $r^+$ is trivial because $r$ has no greater neighbour. An arm with origin
different from $r$ that contains $r$ reaches $r$ along the edge $tr$ and ends there, since
$r$ has no other neighbour. Two arms end at $r$, and one of them is the arm at $r^+$. If
the arm at $r^-$ were trivial, it would be the second one, and no arm would contain the
edge $rt$. Hence the arm at $r^-$ is nontrivial. It begins with $rt$ and does not end at
$r$, so exactly one arm with origin different from $r$ ends at $r$. For $t>r$ we reverse
the order.
\end{proof}

Let $D$ be an ordered graph and let $t\in V(D)$. Let the ordered graph $G$ arise from
$D$ by adding a vertex $r$ whose only neighbour is $t$ and placing $r$ immediately after
$t$. Let $\Sigma$ be a system on $D$ whose arm at $t^-$ is nontrivial, and let
$\alpha,\beta$ be the two starts whose arms in $\Sigma$ end at $t$. The arm at $t^-$
does not end at $t$, so neither $\alpha$ nor $\beta$ is $t^-$. For each
$\gamma\in\{\alpha,\beta\}$ we define a family $\Sigma^\gamma$ of paths of $G$ by
\[
  \Sigma^\gamma_{r^-}=rt\,\Sigma_{t^-},\qquad
  \Sigma^\gamma_{t^-}=t,\qquad
  \Sigma^\gamma_{r^+}=r,\qquad
  \Sigma^\gamma_\gamma=\Sigma_\gamma\,tr,
\]
and $\Sigma^\gamma_s=\Sigma_s$ for all starts $s$ of $D$ other than $t^-$ and $\gamma$.
The following lemma inserts the leaf $r$. Its hypothesis requires more than the
flexibility of the given order, and its conclusion has the same form for the new leaf.

\Needspace{5\baselineskip}
\begin{lemma}[Inserting a leaf]\label{lem:extreme}
Let $D$, $t$, $r$ and $G$ be as above.
\begin{enumerate}
\item If $\Sigma$ is a system on $D$ whose arm at $t^-$ is nontrivial, then
$\Sigma^\alpha$ and $\Sigma^\beta$ are systems on $G$, and their arms at $r^-$ are
nontrivial.
\item If $\mathfrak S$ is a flexible set of systems on $D$ whose arms at $t^-$ are
nontrivial, then the set of the systems $\Sigma^\alpha$ and $\Sigma^\beta$ with
$\Sigma\in\mathfrak S$ is flexible. In particular, if the set of all systems on $D$ with a
nontrivial arm at $t^-$ is flexible, then the order of $G$ is flexible, and so is the set
of all systems on $G$ with a nontrivial arm at $r^-$.
\end{enumerate}
By reversal, the same statements hold when $r$ is placed immediately before $t$, with
$t^+$ and $r^+$ in place of $t^-$ and $r^-$.
\end{lemma}

\begin{proof}
Let $\Sigma$ be a system on $D$ whose arm at $t^-$ is nontrivial, and let
$\gamma\in\{\alpha,\beta\}$.

\subhead{Paths and signs}
The words are paths, because $r$ is not a vertex of $D$. All vertices of $\Sigma_{t^-}$
other than $t$ are smaller than $t$, and $t<r$, so $\Sigma^\gamma_{r^-}$ is an arm at
$r^-$. Let $a$ be the origin of $\gamma$. If $a\ne t$, then $a$ compares with $r$ in the
same way as with $t$, because $r$ immediately follows $t$; since $\Sigma_\gamma$ is an arm
that contains $t$, the word $\Sigma_\gamma tr$ is an arm at $\gamma$. If $a=t$, then
$\gamma=t^+$, the arm $\Sigma_\gamma$ is trivial, and $tr$ is an arm at $t^+$. All other
words are trivial or are arms of $\Sigma$, and the order of $G$ extends the order of $D$.

\subhead{Edges and terminal vertices}
The edges of $D$ are used as in $\Sigma$, where the arm $\Sigma_{t^-}$ is now a part of
the arm at $r^-$. The edge $rt$ lies on the arms at $r^-$ and at $\gamma$ and on no other.
The arms at $r^+$ and $\gamma$ end at $r$. The arm at $t^-$ and the arm at the start of
$\{\alpha,\beta\}$ different from $\gamma$ end at $t$. The terminal vertex of
$\Sigma_{t^-}$ is different from $t$, and the arm at $r^-$ ends there. At all
vertices of $D$ other than $t$ the number of ending arms is therefore unchanged. So
$\Sigma^\gamma$ is a system on $G$, and its arm at $r^-$ is nontrivial. This proves (i).

\subhead{The exterior matching}
For (ii) let $M$ be a perfect matching of $\signset(G)$. Put $S_2=\{t^-,r^+\}$ and
$S_1=\signset(G)\setminus S_2$. Then $S_1$ arises from $\signset(D)$ by renaming $t^-$ as
$r^-$. For $\Sigma\in\mathfrak S$ let $A'(\Sigma)$ be the perfect matching of $S_1$ that
arises from $A(\Sigma)$ by this renaming. The matchings $A'(\Sigma)$ form a flexible
set. We choose $\Sigma\in\mathfrak S$ such that $A'(\Sigma)$ has the property in
\cref{joining:reopen}(i). The pair $p=\{\alpha,\beta\}$ belongs to $A(\Sigma)$ and to
$A'(\Sigma)$. By the preceding paragraph
\[
  A(\Sigma^\gamma)=(A'(\Sigma)\setminus\{p\})\cup B_\gamma,
\]
where
\[
  B_\alpha=\{\{\alpha,r^+\},\{\beta,t^-\}\},\qquad
  B_\beta=\{\{\beta,r^+\},\{\alpha,t^-\}\}.
\]
These are two different perfect matchings of the four ports of $S_2\cup p$, so
$\{B_\alpha,B_\beta\}$ is flexible. By \cref{joining:reopen}(ii) one of
$A(\Sigma^\alpha)$ and $A(\Sigma^\beta)$ closes $M$.
\end{proof}

If $t$ itself is a leaf of $D$ whose neighbour is smaller than $t$, then the arm at
$t^-$ is nontrivial in every system on $D$ by \cref{joining:leaf}, and in
\cref{lem:extreme} it suffices that the order of $D$ is flexible. The reversed statement
holds in the same way if the neighbour of $t$ is greater than $t$.

\section{Triangle-free graphs}\label{s:triangle}

This section gives a short proof for triangle-free graphs. It uses the words of
\cref{lem:spans} and the passage from systems to covers in \cref{lem:cover}, and it is
independent of \cref{th:root}. The argument is related to a reduction of Bondy
\citep[Proposition~2.2 and Remarks~2.5--2.7]{B90}, which extends covers of the two sides
of an edge cut across the cut when the edges of the cut form a path. Here we reserve
several disjoint paths, whose edges need not form a cut. We take a perfect path double cover of the graph
without the reserved edges and then extend its members by the reserved edges. The
reserved paths are chosen so that they connect the components of the associated graph.
The result is the following proposition.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:triangle}
Every connected triangle-free graph with at least two vertices has an Eulerian perfect
path double cover.
\end{proposition}

Throughout the section $G$ is a connected graph with $n\ge 2$ vertices. We assume that
$G$ is triangle-free only where this is stated.

\subsection{Reserving a linear forest}\label{triangle:reserve}

We construct an order of $G$ together with a partition of $V(G)$ into paths. Let $Z$ be
a nonempty proper subset of $V(G)$ and let $D$ be a component of $G-Z$. Let $B$ be the
set of vertices of $D$ that have a neighbour in $Z$; it is nonempty because $G$ is
connected. The next definition describes the paths that we reserve in $D$.

\Needspace{5\baselineskip}
\begin{definition}[Admissible paths]\label{triangle:admissible}
A path $P$ of $D$, possibly trivial, with first vertex $v$ is \emph{admissible} for
$(Z,D)$ if $v\in B$ and no component of $D-V(P)$ contains both a vertex of $B$ and a
neighbour of $v$.
\end{definition}

Admissible paths exist by the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{triangle:longest}
A longest path among the paths of $D$ whose first vertex lies in $B$ is admissible for
$(Z,D)$.
\end{lemma}

\begin{proof}
Let $P$ be such a longest path and let $v$ be its first vertex. Suppose that a component
$K$ of $D-V(P)$ contains a vertex $b\in B$ and a neighbour $u$ of $v$. Let $Q$ be a path
of $K$ from $b$ to $u$. Then $Q$ followed by the edge $uv$ and the path $P$ is a path of
$D$ that starts in $B$ and is longer than $P$, a contradiction.
\end{proof}

The proof also yields an admissible path without a search for a longest one. Start with
the trivial path at a vertex of $B$, and extend it at its beginning by the path $Q$ and
the edge $uv$ as long as a component $K$ as in the proof exists. This stops after fewer
than $|V(D)|$ extensions.

We now define the order. The first segment is a single vertex $r$, chosen arbitrarily and
placed first. The components of $G-r$ are then arranged one after another, in any
sequence, by the following recursive procedure. It is applied to a component $D$ of
$G-Z$, where $Z$ is the set of vertices placed so far.
\begin{enumerate}
\item Choose an admissible path $P=p_1p_2\cdots p_k$ for $(Z,D)$, and place its vertices
next, in the sequence $p_1,p_2,\ldots,p_k$. We call $P$ the \emph{first segment} of $D$.
\item Let the \emph{first group} consist of the components of $D-V(P)$ that contain a
neighbour of $p_1$, and the \emph{second group} of the other components of $D-V(P)$.
Arrange the members of the first group one after another by this procedure, and after
them the members of the second group in the same way.
\end{enumerate}
When the procedure is called for a component $K$ of $D-V(P)$, the set $Z'$ of placed
vertices consists of $Z$, $V(P)$ and the vertices of some other components of $D-V(P)$.
Since $D$ is a component of $G-Z$ and different components of $D-V(P)$ are not joined by
edges, $K$ is a component of $G-Z'$, as the procedure requires. The same holds for the
components of $G-r$.

An order of $G$ obtained in this way is called a \emph{reserved order}. The sets to
which the procedure is applied are its \emph{pieces}, and the path $r$ and the first
segments of the pieces are its \emph{segments}. The segments partition $V(G)$, and the
vertices of a segment are consecutive in the order. Let $C$ be the subgraph of $G$ with
vertex set $V(G)$ whose edges are the edges of the segments. It is a spanning linear
forest, and its components are the segments. The edges of $C$ are the \emph{reserved}
edges. The two ends of a reserved edge are consecutive in the order. Put
\[
  H=G-E(C),
\]
where $H$ keeps all vertices of $G$. An edge of $G$ that joins two different segments
belongs to $H$.

We shall use the following consequence of admissibility.

\Needspace{5\baselineskip}
\begin{lemma}\label{triangle:group}
Let $P$ be the first segment of a piece $D$ and let $K$ be a member of the first group of
$D$. Then every neighbour of a vertex of $K$ that is placed before $K$ lies on $P$.
\end{lemma}

\begin{proof}
Let $Z$ be the set of vertices placed before $D$. As $P$ is admissible and $K$ contains
a neighbour of the first vertex of $P$, no vertex of $K$ has a neighbour in $Z$. The
other vertices placed before $K$ lie on $P$ or in other components of $D-V(P)$, and the
latter have no neighbour in $K$.
\end{proof}

\subsection{The cover of the remaining graph}\label{triangle:cover}

We fix a reserved order of $G$ and apply \cref{lem:spans} to the spanning subgraph $H$
with this order. Let $(W_s)_{s\in\signset(G)}$ be the resulting zigzags of $H$ and let
$\pi$ be the resulting permutation of $\signset(G)$. By \cref{lem:cover} the paths
\[
  P_v=W_{v^-}^{-1}\,W_{v^+}\qquad(v\in V(G))
\]
form a perfect path double cover of $H$. Let $F$ be its associated graph.

We regard the starts as names for the ends of the paths $P_v$. The start $\pi(v^-)$
names the end of $P_v$ that is the terminal vertex of $W_{v^-}$, and $\pi(v^+)$ names
the end that is the terminal vertex of $W_{v^+}$. By \cref{lem:spans}(i) the named end
is the origin of its name. Since $\pi$ is a permutation, every start names exactly one
end of one path, and the two ends at a vertex $x$ have the names $x^-$ and $x^+$. For a
start $t$ let $P^t$ be the path with the end $t$, read from this end; explicitly,
\begin{equation}\label{triangle:eq-read}
  P^{\pi(v^-)}=W_{v^-}^{-1}\,W_{v^+},\qquad
  P^{\pi(v^+)}=W_{v^+}^{-1}\,W_{v^-}.
\end{equation}

We also need the way in which $\pi$ is obtained in the proof of \cref{lem:spans}. Every
start $s$ first carries the trivial path at its origin. The edges of $H$ are processed
in a sequence of decreasing span. When the edge $ij$ with $i<j$ is processed, the words
at $i^+$ and $j^-$ change places and each of them is extended by the edge $ij$. The word
that was at $s$ initially is at $\pi(s)$ in the end, and it is $W_s$. For an edge $e=ij$
of $H$ with $i<j$ let $\tau_e$ be the transposition of $\signset(G)$ that interchanges
$i^+$ and $j^-$. If $e_1,\ldots,e_m$ is the sequence in which the edges are processed,
then
\begin{equation}\label{triangle:eq-pi}
  \pi=\tau_{e_m}\circ\cdots\circ\tau_{e_2}\circ\tau_{e_1}.
\end{equation}

\subsection{Connectivity of the associated graph and the forest}\label{triangle:colours}

The next lemma is the reason for the choice of the order. It does not need the absence
of triangles.

\Needspace{5\baselineskip}
\begin{lemma}\label{triangle:connected}
Let $G$ be a connected graph with at least two vertices, and let $C$ and $F$ be obtained
from a reserved order of $G$ as above. Then the graph $F\cup C$ on $V(G)$ is connected.
\end{lemma}

\begin{proof}
Colour the vertices of $G$ by the components of $F\cup C$ that contain them, and let
$\gamma(v)$ be the colour of $v$. We have to show that only one colour occurs.

\case{Transport of colours} We give every start a colour, which changes during a
process. Initially the starts $v^-$ and $v^+$ have the colour $\gamma(v)$. We process
the edges of $H$ in the sequence $e_m,\ldots,e_2,e_1$, which has increasing spans. When
$e=ij$ with $i<j$ is processed, the colours of $i^+$ and $j^-$ are interchanged; we call
this the \emph{swap} of $e$. If $\kappa$ is the current colouring, the swap replaces it
by $\kappa\circ\tau_e$. By \eqref{triangle:eq-pi} the final colour of a start $s$ is the
initial colour of $\pi(s)$, which is the colour of the terminal vertex of $W_s$. The
terminal vertices of $W_{v^-}$ and $W_{v^+}$ are joined by an edge of $F$. Hence
\begin{equation}\label{triangle:eq-agree}
  \text{for every vertex $v$ the final colours of $v^-$ and $v^+$ are equal.}
\end{equation}

\case{Rearranging the swaps} Swaps of two edges that involve disjoint pairs of starts
commute. Therefore the final colouring does not change if the sequence of swaps is
rearranged in such a way that, for every start, the swaps involving it keep their
relative order. Indeed, every swap that precedes the first swap of the new sequence in
the old sequence shares no start with it, so this swap can be moved to the front of the
old sequence, and the claim follows by induction on the number of swaps. The swaps involving $i^+$ belong to the edges $ij$ of $H$ with $j>i$,
and they occur in the sequence of increasing $j$. The swaps involving $j^-$ belong to
the edges $ij$ of $H$ with $i<j$, and they occur in the sequence of decreasing $i$. Call
an edge of $H$ \emph{internal} if its ends lie in the same segment, and \emph{external}
otherwise. As the vertices of a segment are consecutive, at every start all swaps of
internal edges come before all swaps of external edges. We may therefore process all
internal edges first, in a sequence of increasing spans, and then the external edges
$ij$ with $i<j$ in the sequence of increasing $j$, those with the same $j$ in the
sequence of decreasing $i$. This keeps the relative order of the swaps at every start.

All vertices of a segment have the same colour, since the segment is a component of $C$. A
swap of an internal edge therefore interchanges two equal colours. Hence after the
internal edges have been processed, the starts $v^-$ and $v^+$ still have the colour
$\gamma(v)$ for every $v$. From now on we consider the process that begins with this
colouring and consists of the swaps of the external edges in the sequence described.
\emph{Processing} a vertex $j$ means processing the external edges $ij$ with $i<j$; the
vertices are processed in increasing order. The colour of $j^-$ changes only while $j$
is processed. The colour of $i^+$ changes only while a neighbour of $i$ in a later segment
is processed.

\case{The pieces} We prove the following assertion for every piece $D$ of the reserved
order, by induction on the number of vertices of $D$.
\begin{quote}
Let $U$ be the set of vertices placed before $D$ that have a neighbour in $D$. Suppose
that, immediately before the vertices of $D$ are processed, all starts $u^+$ with
$u\in U$ have the same colour $c$. Then $\gamma(w)=c$ for every vertex $w$ of $D$, and
immediately after the vertices of $D$ have been processed all starts $u^+$ with $u\in U$
have the colour $c$.
\end{quote}
Let $P=p_1\cdots p_k$ be the first segment of $D$, and let $d$ be the colour of its
vertices. The vertices of $P$ are processed first. We begin with $p_1$. By admissibility
$p_1$ has a neighbour placed before $D$, and all neighbours of $p_1$ that are smaller
than $p_1$ lie in $U$. Let $u_1>u_2>\cdots>u_q$ be these neighbours, where $q\ge 1$. The
start $p_1^-$ has the colour $d$ and is involved in the swaps with
$u_1^+,u_2^+,\ldots,u_q^+$ in this sequence. These starts are distinct, so each of them
has the colour $c$ immediately before its swap with $p_1^-$. Hence $p_1^-$ has the
colour $c$ after the first swap and after every later one. As it is involved in no
further swap,
\begin{equation}\label{triangle:eq-minus}
  \text{the final colour of $p_1^-$ is $c$.}
\end{equation}

While the vertices of $P$ are processed, only starts $p^-$ with $p\in V(P)$ and starts
$u^+$ with $u\in U$ are involved. Afterwards every start $p^+$ with $p\in V(P)$
therefore still has its initial colour $d$. Now the members $K_1,\ldots,K_a$ of the
first group of $D$ are processed in this sequence. We claim that immediately before and
immediately after each of them is processed, all starts $p^+$ with $p\in V(P)$ have the
colour $d$. This holds before $K_1$ is processed. Suppose that it holds before $K_i$ is
processed. By \cref{triangle:group} the vertices placed before $K_i$ that have a
neighbour in $K_i$ lie on $P$. The induction hypothesis for $K_i$ with the colour $d$
shows that their positive starts have the colour $d$ after $K_i$ has been processed. The
positive starts of the other vertices of $P$ are not involved in the processing of
$K_i$. This proves the claim.

All neighbours of $p_1$ that are placed after $P$ belong to $D-V(P)$ and hence to
members of the first group. After the first group has been processed, $p_1^+$ is
therefore involved in no further swap, and its final colour is $d$. By
\eqref{triangle:eq-agree} and \eqref{triangle:eq-minus} we obtain $d=c$.

Consequently, when the vertices of $P$ are processed, every swap interchanges two starts
of colour $c$: before this phase the starts $p^-$ with $p\in V(P)$ have the colour $d=c$
and the starts $u^+$ with $u\in U$ have the colour $c$. After this phase all starts
$u^+$ with $u\in U$ and all starts $p^+$ with $p\in V(P)$ have the colour $c$. The first
group does not affect the starts $u^+$ with $u\in U$ by \cref{triangle:group}, and by
the claim the starts $p^+$ keep the colour $d=c$. By the induction hypothesis all
vertices of the members of the first group have the colour $c$. Finally the members of
the second group are processed one after another. The vertices that are placed before
such a member $K$ and have a neighbour in $K$ lie in $U\cup V(P)$. Hence the induction
hypothesis applies to $K$ with the colour $c$. It shows that all vertices of $K$ have
the colour $c$ and that all starts $u^+$ with $u\in U\cup V(P)$ have the colour $c$
after $K$ has been processed. This completes the proof of the assertion.

\case{Conclusion} The first vertex $r$ is the only vertex that is placed before a
component $D$ of $G-r$ and has a neighbour in $D$. The start $r^+$ has the colour
$\gamma(r)$ at the beginning. We apply the assertion to the components of $G-r$ in the
sequence in which they are arranged, each time with $c=\gamma(r)$. It follows that all
vertices of $G$ have the colour $\gamma(r)$.
\end{proof}

\subsection{The use of triangle-freeness}\label{triangle:omission}

We want to extend the path with the end $t$ at a vertex $x$ by a reserved edge $xy$.
This requires that the path does not contain $y$. The following lemma shows that this is
always so in a triangle-free graph.

\Needspace{5\baselineskip}
\begin{lemma}\label{triangle:omit}
Let $xy$ be a reserved edge whose ends have no common neighbour in $H$. Then neither of
the paths $P^{x^-}$ and $P^{x^+}$ contains $y$.
\end{lemma}

\begin{proof}
We use only parts (i) and (ii) of \cref{lem:spans} and the fact that the paths $W_s$ are
zigzags. These properties are preserved if the order is reversed and the two signs are
interchanged at every vertex. We may therefore assume that $x<y$. Since $xy$ is
reserved, $y$ is the immediate successor of $x$ in the order, and $xy\notin E(H)$. Hence
every vertex $z$ different from $x$ and $y$ satisfies either $z<x$ or $z>y$, and
\begin{equation}\label{triangle:eq-side}
  \text{a vertex $z\ne y$ with $z>x$ satisfies $z>y$.}
\end{equation}

Let $t\in\{x^-,x^+\}$ and let $s=\pi^{-1}(t)$. Write $W_s=v_0v_1\cdots v_k$, so that
$v_k=x$, and let $\bar s$ be the other start with the origin $v_0$. By
\eqref{triangle:eq-read} we have $P^t=W_s^{-1}W_{\bar s}$.

\case{The word is not trivial} Let $k\ge 1$. We first show that $W_s$ does not contain
$y$. As $v_k=x$ and $v_{k-1}x$ is an edge of $H$, neither $v_k$ nor $v_{k-1}$ is $y$.
Let $k\ge 2$. Then $x=v_k$ lies strictly between $v_{k-2}$ and $v_{k-1}$. If
$v_{k-2}=y$, then $v_{k-1}$ is a common neighbour of $x$ and $y$ in $H$, contrary to the
hypothesis. So both $v_{k-2}$ and $v_{k-1}$ are different from $y$, one of them is
smaller than $x$, and the other one is greater than $x$ and hence greater than $y$ by
\eqref{triangle:eq-side}. Thus $y$ lies strictly between $v_{k-2}$ and $v_{k-1}$. For
$1\le j\le k$ let $I_j$ be the set of vertices strictly between $v_{j-1}$ and $v_j$. As
$W_s$ is a zigzag, $v_{j+1}\in I_j$ and therefore $I_{j+1}\subseteq I_j$ for $1\le j<k$.
Now $y\in I_{k-1}$ implies $y\in I_j$ for $1\le j\le k-1$. Since $v_{j-1}$ and $v_j$ do
not belong to $I_j$, none of the vertices $v_0,\ldots,v_{k-1}$ is $y$.

It remains to consider $W_{\bar s}$. Its first vertex $v_0$ is different from $x$ and,
as just shown, from $y$. If $v_0<x$, then $W_s$ is an arm at $v_0^+$, because it
contains the greater vertex $x$. Hence $W_{\bar s}$ is an arm at $v_0^-$, and all its
vertices are at most $v_0$ and so smaller than $y$. If $v_0>x$, then $v_0>y$ by
\eqref{triangle:eq-side}. In this case $W_s$ is an arm at $v_0^-$ and $W_{\bar s}$ is an
arm at $v_0^+$, all of whose vertices are at least $v_0$ and so greater than $y$. In
both cases $W_{\bar s}$ does not contain $y$.

\case{The word is trivial} Let $k=0$. Then $v_0=x$, and $P^t=W_{\bar s}$ is an arm at
one of the starts of $x$. If $\bar s=x^-$, all its vertices are at most $x$ and hence
smaller than $y$. Let $\bar s=x^+$ and write $W_{\bar s}=w_0w_1\cdots w_l$ with $w_0=x$.
If $l=0$, there is nothing to prove. Let $l\ge 1$. Then $w_1>x$, and $w_1\ne y$ because
$xy\notin E(H)$. If $l\ge 2$, then $w_2>x$, and $w_2\ne y$ because otherwise $w_1$ would
be a common neighbour of $x$ and $y$ in $H$. By \eqref{triangle:eq-side} the vertices
$w_1$ and, if $l\ge 2$, $w_2$ are greater than $y$. For $3\le j\le l$ the vertex $w_j$
lies strictly between $w_{j-2}$ and $w_{j-1}$, so by induction it is greater than $y$ as
well. Hence $W_{\bar s}$ does not contain $y$.
\end{proof}

\subsection{Reinserting the forest}\label{triangle:reinsert}

We now add the reserved edges to the paths $P_v$. For every vertex $x$ we define a list
$(t_1(x),t_2(x))$ of two \emph{targets}. If $x$ has two neighbours in $C$, they are the
targets of $x$. If $x$ has exactly one neighbour $y$ in $C$, the targets are $y$ and
$x$. If $x$ is an isolated vertex of $C$, both targets are $x$. The multigraph $J$ on
$V(G)$ has one edge for every vertex $x$, the \emph{switch edge} of $x$, which joins
$t_1(x)$ and $t_2(x)$ and is a loop if $x$ is isolated in $C$.

An \emph{assignment} $\alpha$ assigns the two targets of $x$ to the two starts $x^-$ and
$x^+$, one to each, for every vertex $x$; we write $\alpha(t)$ for the target assigned
to the start $t$. Given an assignment $\alpha$, we extend every path $P_v$ at each of
its two ends as follows. Let $t\in\{\pi(v^-),\pi(v^+)\}$ and let $x$ be the origin of
$t$. If $\alpha(t)=y\ne x$, we append the reserved edge $xy$ at the end $t$ of $P_v$. If
$\alpha(t)=x$, we leave this end unchanged. The result is a walk $P_v^\alpha$ of $G$
with the ends $\alpha(\pi(v^-))$ and $\alpha(\pi(v^+))$. Let $F_\alpha$ be the
multigraph on $V(G)$ with one edge for every vertex $v$, joining the two ends of
$P_v^\alpha$.

The next lemma describes the walks and the graphs $F_\alpha$.

\Needspace{5\baselineskip}
\begin{lemma}\label{triangle:assign}
Suppose that the ends of every reserved edge have no common neighbour in $H$. Then the
following hold for every assignment $\alpha$.
\begin{enumerate}
\item Every edge of $G$ is used exactly twice by the walks $P_v^\alpha$, and every
vertex of $G$ is an end of exactly two of them, where a walk with equal ends is counted
twice. In particular $F_\alpha$ is $2$-regular.
\item If the two ends of $P_v^\alpha$ are different, then $P_v^\alpha$ is a path of
positive length.
\item The multigraph $F_\alpha\cup J$ is connected.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) The edges of $H$ are used twice by the paths $P_v$ and are not used by the
extensions. A reserved edge $xy$ is appended once at an end at $x$, namely at the start
of $x$ to which $y$ is assigned, and once at an end at $y$. These extensions are on
different walks, since by \cref{triangle:omit} the original path ending at $x$ omits $y$.
A vertex $z$ is an end of the walks $P_v^\alpha$ once for every start $t$ with
$\alpha(t)=z$, that is, once for every
occurrence of $z$ in the lists of targets. If $z$ has two neighbours in $C$, it occurs
once in the list of each of them, and it does not occur in its own list. If $z$ has one
neighbour in $C$, it occurs once in the list of this neighbour and once in its own list.
If $z$ is isolated in $C$, it occurs twice in its own list. In all cases $z$ occurs
twice.

(ii) A walk with different ends has positive length. Every vertex $\alpha(t)$ that is
appended to $P_v$ at an end $t$ with the origin $x$ is a neighbour of $x$ in $C$, and it
is not a vertex of $P_v$ by \cref{triangle:omit}. Hence $P_v^\alpha$ is a path if at
most one of the two ends is extended. If both ends are extended, the two appended
vertices are the ends of $P_v^\alpha$; as these are different and not on $P_v$, the walk
is a path.

(iii) Let $Q=q_1q_2\cdots q_k$ be a segment. We show that the switch edges of the vertices
of $Q$ connect $V(Q)$. This is trivial for $k=1$. Let $k\ge 2$. The switch edge of $q_1$
joins $q_1$ and $q_2$, and for $1<i<k$ the switch edge of $q_i$ joins $q_{i-1}$ and
$q_{i+1}$. The latter edges connect all $q_i$ with odd $i$ to each other and all $q_i$
with even $i$ to each other, and the edge $q_1q_2$ connects the two sets. Hence
$F_\alpha\cup J$ is connected if and only if the multigraph obtained from it by
contracting each segment to one vertex is connected. In this contraction the switch edges
become loops. Every target of a vertex $x$ lies in the segment of $x$. Therefore the end
$\alpha(\pi(v^\pm))$ of $P_v^\alpha$ lies in the same segment as the end named $\pi(v^\pm)$ of
$P_v$, and contracting the segments in $F_\alpha$ and in $F$ gives the same multigraph on
the set of segments. It is connected, because $F\cup C$ is connected by
\cref{triangle:connected}.
\end{proof}

It remains to choose the assignment.

\narrowmeasure
\begin{proof}[Proof of \cref{prop:triangle}]
Let $G$ be connected and triangle-free with $n\ge 2$ vertices, and take a reserved order
of $G$. If $z$ were a common neighbour in $H$ of the ends of a reserved edge $xy$, then
$x$, $y$ and $z$ would form a triangle of $G$. So \cref{triangle:assign} applies. By
part (i) every component of $F_\alpha$ is a cycle, where a loop is a cycle of length one
and two parallel edges are a cycle of length two. Choose an assignment $\alpha$ for
which $F_\alpha$ has as few components as possible.

Suppose that $F_\alpha$ has at least two components. By \cref{triangle:assign}(iii)
there is a vertex $x$ whose switch edge joins two different components $Y_1$ and $Y_2$
of $F_\alpha$. Let $t$ and $t'$ be the two starts of $x$, named so that
$\alpha(t)\in V(Y_1)$ and $\alpha(t')\in V(Y_2)$. The path ends named $t$ and $t'$
give incidences of edges $f$ of $Y_1$ and $f'$ of $Y_2$ at $\alpha(t)$ and $\alpha(t')$,
respectively. Write $a$ and $a'$ for the other ends of $f$ and $f'$. Let $\beta$ be the assignment that
arises from $\alpha$ by interchanging the targets of $t$ and $t'$. Then $F_\beta$ arises
from $F_\alpha$ by replacing $f$ and $f'$ by an edge joining $\alpha(t')$ and $a$ and an
edge joining $\alpha(t)$ and $a'$. The graph $Y_1-f$ is a path with the ends $\alpha(t)$
and $a$, which is trivial if $f$ is a loop, and $Y_2-f'$ is a path with the ends
$\alpha(t')$ and $a'$. The two new edges join these paths to one cycle. Hence $F_\beta$
has one component fewer than $F_\alpha$, contrary to the choice of $\alpha$.

Thus $F_\alpha$ is a single cycle through all $n$ vertices. Since $n\ge 2$, it has no
loop, so the two ends of every walk $P_v^\alpha$ are different, and all these walks are
paths of positive length by \cref{triangle:assign}(ii). By \cref{triangle:assign}(i)
they form a perfect path double cover of $G$. Its associated graph is $F_\alpha$, so the
cover is Eulerian.
\end{proof}

\begin{figure}[t]
\hypertarget{gp:fig:triangle}{}%
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node[ov] (z) at (.9,1.35) {$z$};
\node[ov] (x) at (0,0) {$x$};
\node[ov] (y) at (1.8,0) {$y$};
\draw[pe] (z) -- (x);
\draw[pe] (z) -- (y);
\draw[ne] (x) -- (y);
\begin{scope}[shift={(3.5,.65)}]
\node[ov,double] (y1) at (0,0) {$y$};
\node[ov] (x1) at (.95,0) {$x$};
\node[ov] (z1) at (1.9,0) {$z$};
\node[ov,double] (y2) at (2.85,0) {$y$};
\draw[ne] (y1) -- (x1);
\draw[pe] (x1) -- (z1);
\draw[pe] (z1) -- (y2);
\end{scope}
\begin{scope}[shift={(8.1,0)}]
\foreach \r/\a/\b/\c/\s/\u in {1.3/z/x/y/pe/ne, .65/z/y/x/pe/ne, 0/x/z/y/pe/pe}{
  \node[ov] (p) at (0,\r) {$\a$};
  \node[ov] (q) at (.95,\r) {$\b$};
  \node[ov] (r) at (1.9,\r) {$\c$};
  \draw[\s] (p) -- (q);
  \draw[\u] (q) -- (r);}
\end{scope}
\end{tikzpicture}
\caption{The triangle with the reserved edge $xy$, which is dashed
(left). Extending the path $P_y=xzy$ at its end $x$ by the reserved
edge gives a closed walk (middle). Extending $P_x=zx$ and $P_z=zy$ gives
the paths $zxy$, $zyx$ and $xzy$ (right).}
\label{fig:triangle}
\end{figure}
\ifnum\value{figure}=3\relax\else
  \PackageError{graph-puzzles}{Check references to fig:triangle}{}\fi

The proof uses the absence of triangles only through \cref{triangle:omit}. It therefore
gives an Eulerian perfect path double cover of every connected graph with at least two
vertices that has a reserved order in which the ends of every reserved edge have no
common neighbour in $H$. In general the paths of $H$ can obstruct the choice of an
assignment, as the triangle in Figure~\hyperlink{gp:fig:triangle}{3} shows. Take the order $z<x<y$ with
the segments $z$ and $xy$, so that $xy$ is the only reserved edge and $H$ has the edges
$zx$ and $zy$. The cover of \cref{triangle:cover} consists of the paths $P_z=zy$,
$P_x=zx$ and $P_y=xzy$. The end of $P_y$ at $x$ has the name $x^-$, and the end of $P_x$
at $x$ has the name $x^+$. If $y$ is assigned to $x^-$ and $x$ to $y^-$, then $P_y$ is
extended to $yxzy$, which is not a path. If $y$ is assigned to $x^+$ and $x$ to $y^-$,
then $P_x$ and $P_z$ are extended, and the paths $zxy$, $zyx$ and $xzy$ form an Eulerian
perfect path double cover of the triangle. For arbitrary graphs one has to provide
sufficiently many exchanges that keep all members of the family simple, and this is the
purpose of the following sections.

\section{Adding an adjacent pair}\label{s:pair}

In this section we place new vertices after all vertices of a flexibly ordered
graph $D$. The new vertices are two adjacent vertices in \cref{lem:pair} and a
clique on four vertices in \cref{lem:kfour}. In both constructions the arms of a
system on $D$ are reused. The edges outside $D$ are covered by short arms, and
some of these arms are continued by old arms of $D$. We first isolate the part of
the construction that is common to both lemmas.

\subsection{Schemes}\label{pair:s-schemes}

Throughout the section $G$ is an ordered graph whose vertex set is the disjoint
union of two nonempty sets $V(D)$ and $R$, where $D$ is the subgraph induced by
$V(D)$ and every vertex of $R$ is greater than every vertex of $D$. The vertices
of $D$ are called \emph{old} and those of $R$ \emph{new}. An edge of $G$ is
\emph{new} if it is not an edge of $D$. A \emph{contact} is an old vertex with a
neighbour in $R$. For every contact $c$ the old arm at $c^+$ will be handed over
to another start, and the start $c^+$ of $G$ will receive a new word. The following
definition describes the arms that cover the new edges.

\Needspace{5\baselineskip}
\begin{definition}[Schemes]\label{pair:scheme}
Let $T$ be the set that consists of the starts $c^+$ for all contacts $c$ and of
the starts $r^-,r^+$ for all $r\in R$. A \emph{scheme} on $G$ is a family
$\mathcal W=(W_s)_{s\in T}$ with the following properties.
\begin{enumerate}
\item The word $W_s$ is an arm of $G$ at $s$, and all its edges are new.
\item Every new edge lies on exactly two of the words $W_s$.
\item For every contact $c$ exactly one of the words $W_s$ ends at $c$, and all
other old vertices on this word are smaller than $c$.
\item Every new vertex is the terminal vertex of exactly two of the words $W_s$.
\end{enumerate}
If $W_s$ ends at the contact $c$, we say that $s$ \emph{feeds} $c^+$ and that
$W_s$ is the \emph{word feeding} $c^+$. The set of the $2|R|$ starts whose words
end in $R$ is denoted by $S(\mathcal W)$, and $B(\mathcal W)$ is the perfect
matching of $S(\mathcal W)$ in which two starts are paired if their words end at
the same new vertex.
\end{definition}

Several later sections use orders of $D$ that are not flexible, but become so
when some arms at contacts are allowed to violate the sign condition. A
\emph{relaxed system} on $D$ is a family $\Sigma=(\Sigma_s)_{s\in\signset(D)}$ of
paths of $D$ that satisfies conditions (i) and (ii) of \cref{def:system}, in which
$\Sigma_s$ is an arm at $s$ for every start $s$ other than the starts $c^+$ of
contacts $c$, and $\Sigma_{c^+}$ is an arbitrary path of $D$ with first vertex $c$
for every contact $c$. Its terminal matching $A(\Sigma)$ is defined as for systems,
and so is the flexibility of a set of relaxed systems. Every system is a relaxed
system. A scheme $\mathcal W$ \emph{accepts} a path $Q$ of $D$ at $c^+$ if $Q$ has
first vertex $c$ and $W_sQ$ is a path of $G$ and an arm at $s$, where $s$ is the
start that feeds $c^+$. It \emph{accepts} a relaxed system $\Sigma$ if it accepts
$\Sigma_{c^+}$ at $c^+$ for every contact $c$.

For a scheme $\mathcal W$ that accepts the relaxed system $\Sigma$ we define the
family $\mathcal W*\Sigma=(\Sigma'_s)_{s\in\signset(G)}$ by
\[
 \Sigma'_s=
 \begin{cases}
  \Sigma_s & \text{if } s\in\signset(D) \text{ and } s\ne c^+
             \text{ for all contacts } c,\\
  W_s\,\Sigma_{c^+} & \text{if } s\in T \text{ feeds } c^+,\\
  W_s & \text{if } s\in S(\mathcal W).
 \end{cases}
\]
The next lemma shows that this is a system on $G$, and it reduces the closing of
an exterior matching of $\signset(G)$ to the ports of $S(\mathcal W)$.

\Needspace{5\baselineskip}
\begin{lemma}[Combining a scheme with systems on $D$]\label{pair:combine}
Let $\mathcal W$ be a scheme on $G$ and let $M$ be a perfect matching of
$\signset(G)$.
\begin{enumerate}
\item The scheme $\mathcal W$ accepts every system on $D$. If it accepts the
relaxed system $\Sigma$, then $\mathcal W*\Sigma$ is a system on $G$.
\item Let $|R|=2$, let $\mathfrak S$ be a flexible set of relaxed systems on $D$
that $\mathcal W$ accepts, and suppose that some pair of $M$ has exactly one port
in $S(\mathcal W)$ and that no pair of $M$ belongs to $B(\mathcal W)$. Then
$A(\mathcal W*\Sigma)$ closes $M$ for some $\Sigma\in\mathfrak S$.
\item Let $\mathcal W_1,\ldots,\mathcal W_q$ be schemes on $G$ such that every
contact start $c^+$ is fed by the same start in all of them. Then they have a
common set $S=S(\mathcal W_t)$. Suppose that
$\{B(\mathcal W_1),\ldots,B(\mathcal W_q)\}$ is flexible, that $\mathfrak S$ is a
flexible set of relaxed systems on $D$ accepted by all these schemes, and that
some pair of $M$ has exactly one port in $S$. Then $A(\mathcal W_t*\Sigma)$ closes
$M$ for some $t$ and some $\Sigma\in\mathfrak S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $\Sigma$ be a system on $D$, let $c$ be a contact and let $s$ be the start
that feeds $c^+$. All vertices of $\Sigma_{c^+}$ other than $c$ are old and greater
than $c$, whereas the old vertices of $W_s$ other than $c$ are smaller than $c$.
Hence $W_s\Sigma_{c^+}$ is a path. It is an arm at $s$ for the following reasons. If
$s=r^-$ with $r\in R$, then all old vertices are smaller than $r$. The case
$s=r^+$ with $r\in R$ does not occur, since an arm at $r^+$ has only new vertices.
If $s=d^+$ for a contact $d$, then $d\le c$, because $W_s$ is an arm at $d^+$ that
ends at $c$, and all vertices of $\Sigma_{c^+}$ other than $c$ are greater than
$c$. Thus $\mathcal W$ accepts $\Sigma$.

Now let $\Sigma$ be a relaxed system accepted by $\mathcal W$. Every
$\Sigma'_s$ is an arm at $s$, by the definition of a relaxed system, by the
definition of acceptance and by property (i) of a scheme, respectively. By
property (iii) of a scheme each path $\Sigma_{c^+}$ is used for exactly one start.
Hence every edge of $D$ lies on as many arms $\Sigma'_s$ as paths $\Sigma_s$, that
is, on two, and every new edge lies on two arms by property (ii) of a scheme. An
arm $W_s\Sigma_{c^+}$ ends where $\Sigma_{c^+}$ ends. Hence every old vertex is the
terminal vertex of exactly two arms, and every new vertex is so by property (iv).

For the other two parts let $\varphi\colon\signset(D)\to\signset(G)\setminus
S(\mathcal W)$ be the map with $\varphi(c^+)=s$ if $s$ feeds $c^+$, and
$\varphi(s)=s$ for all starts $s$ of $D$ other than those of the form $c^+$ with a
contact $c$. It is a bijection by property (iii) of a scheme. The arm of
$\varphi(s)$ in $\mathcal W*\Sigma$ ends at the terminal vertex of $\Sigma_s$, so
\begin{equation}\label{pair:eq-terminal}
  A(\mathcal W*\Sigma)=\varphi(A(\Sigma))\cup B(\mathcal W).
\end{equation}

(ii) Put $S=S(\mathcal W)$, so that $|S|=4$, and consider the multigraph
$(\signset(G),M\sqcup B(\mathcal W))$. A cycle of it lies in $S$ and alternates
between $M$ and $B(\mathcal W)$. If it has length two, then its pair belongs to $M$
and to $B(\mathcal W)$. If it has length four, then it contains all ports of $S$,
and $M$ pairs them among themselves. Both cases are excluded by the hypotheses, so
there is no cycle. By \cref{lem:contract} the matching
$\varphi(A(\Sigma))\cup B(\mathcal W)$ closes $M$ if and only if
$\varphi(A(\Sigma))$ closes the induced matching $M/B(\mathcal W)$ on
$\signset(G)\setminus S$. Since $\mathfrak S$ is flexible and $\varphi$ is a
bijection, some $\Sigma\in\mathfrak S$ has this property.

(iii) The set $S(\mathcal W_t)$ consists of the starts in $T$ that feed no contact
start, so it does not depend on $t$, and neither does the map $\varphi$. Apply
\cref{lem:choices} to the two groups $S$ and $\signset(G)\setminus S$ with the
flexible sets $\{B(\mathcal W_1),\ldots,B(\mathcal W_q)\}$ and
$\{\varphi(A(\Sigma)):\Sigma\in\mathfrak S\}$. The two groups are joined by a pair
of $M$. The assertion follows from \eqref{pair:eq-terminal}.
\end{proof}

We shall use part (ii) mostly for two schemes at a time. Suppose that $|R|=2$ and
that two schemes $\mathcal W_1,\mathcal W_2$ have the same set $S$, that
$B(\mathcal W_1)$ and $B(\mathcal W_2)$ have no common pair, and that some pair of
$M$ has exactly one port in $S$. Since $|S|=4$, at least two ports of $S$ are then
paired by $M$ with ports outside $S$, so at most one pair of $M$ lies in $S$. This
pair is missing from $B(\mathcal W_1)$ or from $B(\mathcal W_2)$, and part (ii)
applies to one of the two schemes. We refer to this argument as the
\emph{choice between two pairings}. We call a set $S$ of ports \emph{open} if some
pair of $M$ has exactly one port in $S$, and \emph{closed} otherwise.

\subsection{Statement of the lemma on pairs}

We now fix two new vertices that have all the old neighbours, and we name the
different kinds of contacts.

\Needspace{5\baselineskip}
\begin{definition}[Common and exclusive contacts]\label{pair:contacts}
Let $a<b$ be two vertices of $R$ and suppose that no other vertex of $R$ has a
neighbour in $D$. A contact is \emph{common} if it is adjacent to both $a$ and
$b$. A contact is \emph{exclusive to} $a$ if it is adjacent to $a$ and not to $b$,
and \emph{exclusive to} $b$ if it is adjacent to $b$ and not to $a$. The
\emph{last} contact is the greatest contact in the order of $D$, and the
\emph{penultimate} contact is the greatest contact other than the last one.
\end{definition}

The next lemma adds two adjacent vertices to a flexible order.

\Needspace{5\baselineskip}
\begin{lemma}[Upper pair]\label{lem:pair}
Let $G$ be an ordered graph with at least three vertices whose two greatest
vertices $a<b$ are adjacent, and suppose that the order of $D=G-\{a,b\}$ is
flexible. The order of $G$ is flexible in each of the following two situations.
\begin{enumerate}
\item There is a contact that is exclusive to $a$, and the last contact is
exclusive to $a$ or to $b$.
\item There is a contact that is exclusive to $a$, the last contact is common, and
the penultimate contact is exclusive to $b$.
\end{enumerate}
\end{lemma}

The proof occupies the next two subsections. For every exterior matching it chooses
one of a few explicit schemes with $R=\{a,b\}$ and applies \cref{pair:combine}.

\subsection{The sweep}\label{pair:s-sweep}

Let $a<b$ be vertices of $R$ as in \cref{pair:contacts}. In this subsection it does
not matter whether $a$ and $b$ are adjacent and whether $R$ has further vertices. Let
$c_1<c_2<\cdots<c_m$ be the contacts. We construct the words of a scheme by
processing the contacts in increasing order. The next definition describes the
situation after the first $r$ contacts.

\Needspace{5\baselineskip}
\begin{definition}[Partial schemes]\label{pair:partial}
Let $0\le r\le m$. A \emph{partial scheme of level $r$} is a family of arms $W_s$ of
$G$ at the $r+2$ starts $s\in\{a^-,b^-,c_1^+,\ldots,c_r^+\}$ with the following
properties.
\begin{enumerate}
\item The edges of the words $W_s$ are new edges that join $c_1,\ldots,c_r$ to
$\{a,b\}$, each of which lies on exactly two words, and possibly the edge $ab$,
which lies on at most two words.
\item For $1\le p\le r$ exactly one of the words ends at $c_p$, and all other old
vertices on it are smaller than $c_p$.
\item The two remaining words end in $\{a,b\}$, and their old vertices belong to
$\{c_1,\ldots,c_r\}$.
\end{enumerate}
The two words in (iii) are the \emph{waiting words}, and a waiting word is said to
be \emph{at} its terminal vertex. A waiting word is \emph{clean} if it contains
only one of the vertices $a,b$, and it is \emph{full} if it contains both.
\end{definition}

The trivial words $a$ at $a^-$ and $b$ at $b^-$ form the \emph{initial} partial
scheme, which has level $0$ and two clean waiting words. We name a waiting word by
its start. Thus ``the waiting word $s$ at $a$'' is the waiting word $W_s$, and it
ends at $a$. Since an arm at $a^-$ does not contain $b$, a waiting word at $b$ never
has the start $a^-$.

We pass from level $r-1$ to level $r$ by one of two steps. Put $c=c_r$ and let
$\{j,k\}=\{a,b\}$.

\subhead{Exclusive step}
Let $c$ be exclusive to $j$, and let $U$ be a waiting word at $j$. Replace $U$ by
$U\cdot jc$, and let the word at $c^+$ be $cj$. The other waiting word is kept.

\subhead{Common step toward $j$}
Let $c$ be common, let $U$ be a waiting word at $j$, and let the other waiting word
$V$ be clean, be at $k$ and have a start different from $a^-$. Replace $U$ by
$U\cdot jc$, replace $V$ by $V\cdot kcj$, and let the word at $c^+$ be $ck$.

The following lemma states that the two steps are correct.

\Needspace{5\baselineskip}
\begin{lemma}[Steps]\label{pair:steps}
An exclusive step and a common step turn a partial scheme of level $r-1$ into a
partial scheme of level $r$. After an exclusive step the waiting words are the new
clean word $cj$ at $j$ and the waiting word that was kept. After a common step
toward $j$ they are the full word $V\cdot kcj$ at $j$ and the new clean word $ck$
at $k$.
\end{lemma}

\begin{proof}
The old vertices of the waiting words at level $r-1$ are smaller than $c$, by
property (iii). Hence $U\cdot jc$ is a path, and $c$ is greater than all other old
vertices on it. The word $V\cdot kcj$ is a path, because in addition $V$ is clean
and does not contain $j$. The new words are arms. Indeed, if the start is $c_p^+$
with $p<r$, then the added vertices $c$ and $j$ are greater than $c_p$. If the start
is $b^-$, then the added vertices are smaller than $b$, since $b$ is already on
the word. If the start is $a^-$, then the word is $U$, and only the old vertex $c$
is added. The words $cj$ and $ck$ are arms at $c^+$. In the exclusive step the only
new edge at $c$ that joins $c$ to $\{a,b\}$ is $cj$, and it lies on the words of $U$
and of $c^+$. In the common step the edge $cj$ lies on the words of $U$ and of $V$,
and the edge $ck$ lies on the words of $V$ and of $c^+$. The use of $ab$ does not
change. Exactly one word ends at $c$, and the two waiting words are as described.
\end{proof}

It remains to fix the order of steps. The \emph{sweep} starts with the
initial partial scheme and processes $c_1,c_2,\ldots$ as follows. An exclusive
contact is processed by an exclusive step. A common contact $c$ is processed by a
common step toward $a$ if no contact smaller than $c$ is exclusive to $a$. If
some contact smaller than $c$ is exclusive to $a$, let $c'$ be the smallest exclusive
contact greater than $c$, and process $c$ by a common step toward the vertex $j$
to which $c'$ is exclusive. The next lemma shows that all these steps can be
performed as long as the contact $c'$ exists, and it describes the waiting words.

\Needspace{5\baselineskip}
\begin{lemma}[Sweep]\label{pair:sweep}
Suppose that some contact is exclusive to $a$. Let $e$ be the smallest such contact
and let $f\ge e$ be an exclusive contact. The sweep can be performed for all
contacts up to and including $f$. At each level it has one waiting word at $a$ and
one at $b$. Moreover, the following holds.
\begin{enumerate}
\item After $f$ has been processed, both waiting words are clean, and the start of
the waiting word at $a$ is a start $c^+$ of an old vertex $c$.
\item Let $f$ be exclusive to $j$ and let $\{j,k\}=\{a,b\}$. Immediately before
$f$ is processed, the waiting word at $k$ is clean, and its start is not $a^-$.
\end{enumerate}
\end{lemma}

\begin{proof}
Every contact smaller than $e$ is common or exclusive to $b$. We show by induction
that, as long as only such contacts have been processed, there is one waiting word at
$a$ and a clean waiting word at $b$. This holds initially. An exclusive step at $b$
puts a new clean word at $b$ and keeps the word at $a$. A common step toward $a$ can
be performed, since the waiting word at $b$ is clean and has a start different from
$a^-$. It leaves a word at $a$ and puts a new clean word at $b$. This proves (ii)
for $f=e$ and $j=a$. After the exclusive step at $e$ the waiting word at $a$ is the
clean word $ea$ with start $e^+$, and the word at $b$ is still clean. This is (i) for $f=e$.

Now let $f>e$, let $f'$ be the greatest exclusive contact smaller than $f$, and
suppose that (i) holds for $f'$. The contacts between $f'$ and $f$ are common, and
the sweep processes them by common steps toward $j$. Before the first of them both
waiting words are clean, and neither of them has the start $a^-$ by (i) for $f'$. A
common step toward $j$ needs a clean waiting word at $k$ with a start different
from $a^-$, and it puts a new clean word with an old start at $k$ and a word at
$j$. Hence all these steps can be performed, and before $f$ is processed the waiting
word at $k$ is clean and does not have the start $a^-$, which is (ii). The exclusive
step at $f$ puts the clean word $fj$ at $j$ and keeps the clean word at $k$. If $j=a$,
then the word at $a$ has the start $f^+$. If $j=b$, then the word at $a$ is a word
$ca$ that was put there by a common step, or the waiting word at $a$ after $f'$ was
processed. In both cases its start is $c^+$ for an old vertex $c$. This proves (i).
\end{proof}

After an exclusive contact $f\ge e$ the waiting words are therefore clean, and the
waiting word at $b$ may still be the trivial word at $b^-$.

\subsection{Proof of the lemma on pairs}\label{pair:s-proof}

Let now $R=\{a,b\}$ and let $ab$ be an edge, as in \cref{lem:pair}. A partial scheme
is completed to a scheme by words at the starts $a^+$ and $b^+$ and by
continuations of the waiting words. The word at $b^+$ is always the trivial word
$b$, and the word at $a^+$ is $a$ or $ab$. We describe the completions by tables. In
a column headed by a waiting word the entry is the path that is appended to this
word; it begins at the vertex at which the word is waiting, and a single letter
means that the word is left unchanged. In a column headed by a start $c^+$ or
$a^+$ the entry is the word at this start. The last two columns list the pairs
of $B(\mathcal W)$ at $a$ and at $b$.

\begin{proof}[Proof of \cref{lem:pair}]
Let $M$ be an exterior matching of $\signset(G)$, and let $\mathfrak S$ be the
set of all systems on $D$, which is flexible by hypothesis. By
\cref{pair:combine}(i) all schemes accept the members of $\mathfrak S$. It
suffices to find a scheme $\mathcal W$ for which $S(\mathcal W)$ is open and no pair
of $M$ belongs to $B(\mathcal W)$, because \cref{pair:combine}(ii) then gives a
system on $G$ whose terminal matching closes $M$.

\case{Situation (i)}
Let $i$ be the last contact, let $i$ be exclusive to $j$ and let $\{j,k\}=\{a,b\}$.
Perform the sweep for all contacts smaller than $i$. Let $F$ be the start
of the waiting word at $j$, and let $C$ be the start of the waiting word at $k$. By
\cref{pair:sweep}(ii), applied with $f=i$, the word $C$ is clean and
$C\ne a^-$. If $F=a^-$, then $j=a$, because a waiting word at $b$ never has the
start $a^-$. We write $e$ for the smallest contact that is exclusive to $a$. The
following table gives the completions that we use.

\tabletitle{pair:tab-one}{Completions in situation (i). In the rows $\mathrm A_1$ to
$\mathrm A_4$ the contact $i$ is exclusive to $a$, in the rows $\mathrm B_1$ to
$\mathrm B_4$ it is exclusive to $b$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllllll@{}}
\toprule
Row & $F$ & $C$ & $i^+$ & $a^+$ & Pair at $a$ & Pair at $b$\\
\midrule
$\mathrm A_1$ & $ai$ & $ba$ & $iab$ & $a$ & $C\,a^+$ & $i^+b^+$\\
$\mathrm A_2$ & $ai$ & $ba$ & $ia$ & $ab$ & $C\,i^+$ & $a^+b^+$\\
$\mathrm A_3$ & $a$ & $bai$ & $iab$ & $a$ & $F\,a^+$ & $i^+b^+$\\
$\mathrm A_4$ & $a$ & $bai$ & $ia$ & $ab$ & $F\,i^+$ & $a^+b^+$\\
\addlinespace[2pt]
$\mathrm B_1$ & $bi$ & $ab$ & $iba$ & $a$ & $i^+a^+$ & $C\,b^+$\\
$\mathrm B_2$ & $bi$ & $a$ & $iba$ & $ab$ & $C\,i^+$ & $a^+b^+$\\
$\mathrm B_3$ & $b$ & $abi$ & $iba$ & $a$ & $i^+a^+$ & $F\,b^+$\\
$\mathrm B_4$ & $ba$ & $abi$ & $ib$ & $a$ & $F\,a^+$ & $i^+b^+$\\
\bottomrule
\end{tabular}
\end{center}

Row $\mathrm B_4$ is used only if the word $F$ is clean. We verify that every row
gives a scheme. The vertex $i$ is greater than all old vertices of the waiting
words. New vertices are appended only to the word $C$, which is clean, and in
row $\mathrm B_4$ to $F$, which is clean there. Hence all words are paths, and
$i$ is the greatest old vertex of the word that ends at $i$. The vertex $b$ is
appended only to $C$ and only in the rows $\mathrm B_1$, $\mathrm B_3$ and
$\mathrm B_4$, where $C\ne a^-$. Thus all words are arms. In every row the edge $ij$
lies on the word at $i^+$ and on the word that ends at $i$, and the edge $ab$ occurs
in exactly two entries. The new edges at the other contacts are covered twice by
the partial scheme. Exactly one word ends at $i$, and the last two columns list the
words that end at $a$ and at $b$, where $b^+$ has the trivial word. In the rows
$\mathrm A_1,\mathrm A_2,\mathrm B_1,\mathrm B_2$ the set of the starts whose
words end in $R$ is
\[
  S=\{a^+,b^+,C,i^+\},
\]
and in the other rows it is $S'=\{a^+,b^+,F,i^+\}$.

Suppose that $S$ is open. The pairings of the rows $\mathrm A_1$ and $\mathrm A_2$
have no common pair, and the same is true for $\mathrm B_1$ and
$\mathrm B_2$. The choice between two pairings completes the proof in this case.

Suppose that $S$ is closed. Since $F\notin S$, the partner of $F$ in $M$ does not
belong to $S$, and therefore it does not belong to $S'$ either. Hence $S'$ is open.
If $j=a$, the choice between two pairings applies to $\mathrm A_3$ and
$\mathrm A_4$. If $j=b$ and the word $F$ is clean, it applies to $\mathrm B_3$ and
$\mathrm B_4$. Let $j=b$ and let the word $F$ be full. The pair $F\,b^+$ is not in
$M$, because the partner of $F$ lies outside $S'$. Hence row $\mathrm B_3$ has the
required properties unless $\{a^+,i^+\}\in M$.

It remains to treat the case that $j=b$, that $F$ is full, that $S$ is closed and that
$\{a^+,i^+\}\in M$. Then also $\{b^+,C\}\in M$. Let $f'$ be the greatest exclusive
contact smaller than $i$. It exists and satisfies $f'\ge e$, since $i>e$. The two
waiting words after $f'$ are clean by \cref{pair:sweep}(i). As $F$ is full, there
are contacts between $f'$ and $i$, all of them common. Let $d$ be the greatest of
them. The sweep processes them by common steps toward $b$, so $C=d^+$. We now
change the direction of these steps. Start from the partial scheme of the sweep
after $f'$ and process the contacts between $f'$ and $i$ by common steps toward $a$.
This is possible, because before each of these steps the waiting word at $b$ is
clean: after $f'$ this is \cref{pair:sweep}(i), and after each step toward $a$ the
word at $b$ is the new clean word. After the last step the word at $b$ is $db$,
whose start is $d^+=C$, and there is a full word at $a$. Let $F'$ be the start of
this full word. It was the start of the waiting word at $b$ before the step at $d$.
Hence $F'$ is $b^-$ or an old start $c^+$ with $c<d$, and $F'\notin S$. We complete
this partial scheme as follows.
\begin{center}\smalltable
\begin{tabular}{@{}lllllll@{}}
\toprule
Row & $F'$ & $C$ & $i^+$ & $a^+$ & Pair at $a$ & Pair at $b$\\
\midrule
$\mathrm B_5$ & $a$ & $bi$ & $iba$ & $ab$ & $F'\,i^+$ & $a^+b^+$\\
\bottomrule
\end{tabular}
\end{center}
The words are arms, since only the vertex $i$ is appended to a waiting word. The
edge $bi$ lies on the words at $C$ and $i^+$, and $ab$ lies on the words at $i^+$ and
$a^+$. Exactly one word ends at $i$, and its other old vertex is $d<i$. So this is a
scheme with $S(\mathcal W)=\{a^+,b^+,F',i^+\}$. The partner of $b^+$ in $M$ is
$C$, which does not belong to this set, so the set is open. The partner of $a^+$ in
$M$ is $i^+$. Hence neither $\{F',i^+\}$ nor $\{a^+,b^+\}$ is a pair of $M$. This
completes the proof in situation (i).

\case{Situation (ii)}
Let $i$ be the last contact, which is common, and let $h$ be the penultimate contact,
which is exclusive to $b$. The smallest contact $e$ that is exclusive to $a$
satisfies $e<h$. Perform the sweep up to and including $h$. By
\cref{pair:sweep}(i), applied with $f=h$, the waiting words are clean. Let $P$ be
the start of the waiting word at $a$; it is a start $c^+$ of an old vertex. The
waiting word at $b$ is $hb$, with the start $h^+$. In particular $P\ne h^+$. We use the
following completions.

\tabletitle{pair:tab-two}{Completions in situation (ii).}
\begin{center}\smalltable
\begin{tabular}{@{}lllllll@{}}
\toprule
Row & $P$ & $h^+$ & $i^+$ & $a^+$ & Pair at $a$ & Pair at $b$\\
\midrule
$\mathrm C_1$ & $ai$ & $hbia$ & $iba$ & $ab$ & $h^+i^+$ & $a^+b^+$\\
$\mathrm C_2$ & $abi$ & $hbia$ & $iab$ & $a$ & $h^+a^+$ & $i^+b^+$\\
$\mathrm C_3$ & $aib$ & $hbai$ & $iba$ & $a$ & $i^+a^+$ & $P\,b^+$\\
\bottomrule
\end{tabular}
\end{center}

We verify that every row gives a scheme. The word $P$ is clean, so the vertices
appended to it do not lie on it, and the start $P$ is an old start smaller than all
appended vertices. The words at $h^+$ and $i^+$ are paths whose vertices other than
the first are greater than the first one. Exactly one word ends at $i$, and its other
old vertices are smaller than $i$. The edges $ai$, $bi$ and $ab$ are covered
as follows.
\begin{center}\smalltable
\begin{tabular}{@{}llll@{}}
\toprule
Row & Words with $ai$ & Words with $bi$ & Words with $ab$\\
\midrule
$\mathrm C_1$ & $P,\ h^+$ & $h^+,\ i^+$ & $i^+,\ a^+$\\
$\mathrm C_2$ & $h^+,\ i^+$ & $P,\ h^+$ & $P,\ i^+$\\
$\mathrm C_3$ & $P,\ h^+$ & $P,\ i^+$ & $h^+,\ i^+$\\
\bottomrule
\end{tabular}
\end{center}
The words that end at $a$ and at $b$ are those listed in \cref{pair:tab-two}. For the
rows $\mathrm C_1$ and $\mathrm C_2$ the set of starts whose words end in $R$ is
$S=\{a^+,b^+,h^+,i^+\}$, and for $\mathrm C_3$ it is $S'=\{a^+,b^+,P,i^+\}$.

If $S$ is open, the choice between two pairings applies to $\mathrm C_1$ and
$\mathrm C_2$, whose pairings have no common pair. Suppose that $S$ is closed. Since
$P\notin S$, the partner of $P$ in $M$ lies outside $S$ and hence outside $S'$. Thus
$S'$ is open and $\{P,b^+\}\notin M$. Row $\mathrm C_3$ has the required
properties unless $\{a^+,i^+\}\in M$, in which case also $\{b^+,h^+\}\in M$.

It remains to treat the case that $S$ is closed with the pairs $\{a^+,i^+\}$ and
$\{b^+,h^+\}$ in $M$. Let $f'$ be the greatest exclusive contact smaller than $h$. It
exists and satisfies $f'\ge e$. Let $d_1<\cdots<d_q$ be the contacts between $f'$ and
$h$, where $q\ge 0$; all of them are common. Consider the partial scheme of the sweep
after $f'$. By \cref{pair:sweep}(i) its waiting words are clean, and neither of
them has the start $a^-$. We modify it so that both waiting words are at the same
vertex. Put $j_0=b$ if $q$ is even and $j_0=a$ if $q$ is odd, let
$\{j_0,k_0\}=\{a,b\}$, and append the edge $k_0j_0$ to the waiting word at $k_0$. This
gives a partial scheme of the same level, in which $ab$ lies on one word and in which
a full and a clean word are waiting at $j_0$. We process $d_1,\ldots,d_q$ by the
following step. Suppose that a full word $U$ and a clean word $V$ with a
start different from $a^-$ are waiting at $j$, and let $\{j,k\}=\{a,b\}$. For the
next contact $c=d_p$ replace $U$ by $U\cdot jc$, replace $V$ by $V\cdot jck$, and let
the word at $c^+$ be $ck$. The words are arms, because $c$ is greater than all earlier
old vertices, $V$ does not contain $k$, and the start of $V$ is not $a^-$. The edge
$jc$ lies on the words of $U$ and $V$, and the edge $ck$ lies on the words of $V$ and
$c^+$. So the result is a partial scheme of the next level. Its waiting words are
the full word $V\cdot jck$ and the clean word $ck$, both at $k$, and the start of the
clean word is $c^+$. Hence the step can be repeated, and after all $q$ steps a full
word and a clean word are waiting at $b$ by the choice of $j_0$.

Let $E$ be the start of the full word and $F$ the start of the clean word. Then $F$ is
$d_q^+$ if $q\ge 1$, and it is the start of the waiting word at $b$ after $f'$ if
$q=0$. In both cases $F$ is $b^-$ or a start $c^+$ of a contact $c<h$. We complete the
partial scheme by words at $h^+$, $i^+$, $a^+$ and $b^+$ as follows.
\begin{center}\smalltable
\begin{tabular}{@{}llllllll@{}}
\toprule
Row & $E$ & $F$ & $h^+$ & $i^+$ & $a^+$ & Pair at $a$ & Pair at $b$\\
\midrule
$\mathrm C_4$ & $bh$ & $bia$ & $hbi$ & $ia$ & $ab$ & $F\,i^+$ & $a^+b^+$\\
\bottomrule
\end{tabular}
\end{center}
The appended old vertices $h$ and $i$ are greater than the earlier ones, and $a$ is
appended only to the clean word at $b$, so all words are arms. The word of $E$ is the
only one that ends at $h$, the word at $h^+$ is the only one that ends at $i$, and
their other old vertices are smaller than $h$ and $i$, respectively. The edge $bh$
lies on the words of $E$ and $h^+$, the edge $bi$ on those of $h^+$ and $F$, and
the edge $ai$ on those of $F$ and $i^+$. The edge $ab$ lies on one word of the
partial scheme and on the word at $a^+$. So this is a scheme with
$S(\mathcal W)=\{a^+,b^+,F,i^+\}$. The partner of $b^+$ in $M$ is $h^+$, which does
not belong to this set, so the set is open. The partner of $a^+$ in $M$ is $i^+$, so
neither $\{F,i^+\}$ nor $\{a^+,b^+\}$ is a pair of $M$. This completes the proof.
\end{proof}

\subsection{Appending a four-clique}\label{pair:s-kfour}

We now append four mutually adjacent vertices, of which only the smallest and the
greatest have neighbours in $D$. The next lemma shows that this preserves
flexibility under a condition on the contacts of these two vertices.

\Needspace{5\baselineskip}
\begin{lemma}[Appending a four-clique]\label{lem:kfour}
Let $G$ be an ordered graph whose four greatest vertices $y<a<b<x$ are pairwise
adjacent, and let $D=G-\{y,a,b,x\}$ be nonempty with a flexible order. Suppose that
$a$ and $b$ have no neighbours in $D$, that some vertex of $D$ is adjacent to $y$ and
not to $x$, and that the greatest vertex $z$ of $D$ with a neighbour in $\{y,x\}$ is
adjacent to $x$ and not to $y$. Then the order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $R=\{y,a,b,x\}$. We use the notions of \cref{pair:contacts} and the sweep of
\cref{pair:s-sweep} for the two vertices $y<x$, so that $y$ and $x$ take the
places of $a$ and $b$ there. In these terms some contact is exclusive to $y$ and the
last contact $z$ is exclusive to $x$. Perform the sweep for all contacts smaller than
$z$. By \cref{pair:sweep}(ii), applied with $f=z$, the waiting word at $y$ is clean,
and its start $P$ is not $y^-$. Since a clean word at $y$ does not contain $x$, we also
have $P\ne x^-$. Hence $P$ is a start $c^+$ of an old vertex $c$. Let $Q$ be the start
of the waiting word at $x$. This word may be full, and $Q\ne y^-$.

We consider two ways to continue. In both of them the word at $z^+$ begins with
$zx$, and one more waiting word remains, whose start is called $F$.
\begin{enumerate}
\item[(I)] Append $xz$ to the word of $Q$, and put $F=P$. The word of $F$ is at $y$.
\item[(II)] Append $yxz$ to the word of $P$, and put $F=Q$. The word of $F$ is at
$x$.
\end{enumerate}
In both cases each new edge between $D$ and $R$ lies on exactly two words. For $zx$
these are the word at $z^+$ and the word that ends at $z$. No edge of the clique on
$R$ has been used in case (I), and only $yx$ has been used, once, in case (II). The
word that ends at $z$ is an arm. Its other old vertices are smaller than $z$,
and in case (II) the word $P$ is clean and has an old start. The eight starts
\[
  y^+,\ a^-,\ a^+,\ b^-,\ b^+,\ x^+,\ F,\ z^+
\]
feed no contact start. In \cref{pair:tab-kfour} they have the names $0,1,\ldots,7$ in
this order. The letters $0,1,2,3$ in the words of the table stand for the vertices
$y,a,b,x$. For the starts $0$ to $5$ the table gives the whole word. For the
starts $6=F$ and $7=z^+$ it gives a path that begins at $x$. The word at $z^+$ is $zx$
followed by the path in the last column. The word of $F$ is continued as follows: in
case (II) the path in the column $6$ is appended to the waiting word at $x$, and in
case (I) the edge $yx$ followed by this path is appended to the waiting word at $y$.

\tabletitle{pair:tab-kfour}{Eight choices for the four-clique.}
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{\hspace{1.8em}}cccccccc@{}}
\toprule
\multicolumn{4}{c}{Pairs of starts} &\multicolumn{8}{c}{Words of the starts}\\
\cmidrule(r){1-4}\cmidrule(l){5-12}
&&&&0&1&2&3&4&5&6&7\\
\midrule
\txt{13}&\txt{06}&\txt{25}&\txt{47}&
\txt{0231}&\txt{10}&\txt{13}&\txt{210}&\txt{2}&\txt{3}&\txt{321}&\txt{302}\\
\txt{13}&\txt{06}&\txt{27}&\txt{45}&
\txt{021}&\txt{10}&\txt{132}&\txt{210}&\txt{23}&\txt{3}&\txt{31}&\txt{302}\\
\txt{13}&\txt{07}&\txt{24}&\txt{56}&
\txt{0231}&\txt{10}&\txt{132}&\txt{210}&\txt{2}&\txt{3}&\txt{3}&\txt{3021}\\
\txt{13}&\txt{07}&\txt{25}&\txt{46}&
\txt{0231}&\txt{10}&\txt{13}&\txt{210}&\txt{2}&\txt{3}&\txt{32}&\txt{3021}\\
\addlinespace[2pt]
\txt{17}&\txt{24}&\txt{03}&\txt{56}&
\txt{0321}&\txt{10}&\txt{132}&\txt{201}&\txt{2}&\txt{3}&\txt{3}&\txt{3120}\\
\txt{17}&\txt{24}&\txt{05}&\txt{36}&
\txt{03}&\txt{10}&\txt{132}&\txt{201}&\txt{2}&\txt{3}&\txt{321}&\txt{3120}\\
\txt{17}&\txt{25}&\txt{03}&\txt{46}&
\txt{0321}&\txt{10}&\txt{13}&\txt{201}&\txt{2}&\txt{3}&\txt{32}&\txt{3120}\\
\txt{17}&\txt{25}&\txt{04}&\txt{36}&
\txt{032}&\txt{10}&\txt{13}&\txt{201}&\txt{2}&\txt{3}&\txt{321}&\txt{3120}\\
\bottomrule
\end{tabular}
\end{center}

We claim that in each of the cases (I) and (II) every row gives a scheme. The words of
the starts $0$ to $5$ are arms: the word at $y^+$ begins with $0$, the word at $a^-$ is
$\txt{10}$, the words at $a^+$ are $\txt{13}$ and $\txt{132}$, those at $b^-$ are
$\txt{210}$ and $\txt{201}$, those at $b^+$ are $\txt{2}$ and $\txt{23}$, and the
word at $x^+$ is trivial. The word at $z^+$ is an arm, since all vertices of $R$ are
greater than $z$. The paths in the column of $F$ avoid the letter $0$. In case (I)
the word of $P$ contains no new vertex except $y$, so its continuation is a path, and
it is an arm since the start $P$ is old. In case (II) the word of $Q$ contains no
new vertices except $x$ and possibly $y$. The continuation avoids $y$, so the
word is a path, and it is an arm because $Q$ is $x^-$ or an old start. In each row
the edges $\txt{01},\txt{02},\txt{12},\txt{13},\txt{23}$ occur twice in the eight
entries and the edge $\txt{03}$ occurs once. The second use of $yx$ is the edge
appended to $F$ in case (I) and the edge of the word of $P$ that ends at $z$ in case
(II). Finally, in each row exactly two entries end with each of the letters
$0,1,2,3$, and the first four columns list the corresponding pairs. This proves the
claim.

The eight matchings of the table form a flexible set. To see this, let $N$ be a
perfect matching of $\{0,\ldots,7\}$. Four rows contain the pair $17$ and the other
four contain $13$. These pairs have the port $1$ in common, so one of them is
not in $N$, and we restrict ourselves to the four rows with this pair $p_1$. Let
$N_1=N/\{p_1\}$ be the induced matching on the other six ports. If $p_1=13$, then two
of the four rows contain $06$ and two contain $07$. If $p_1=17$, then two contain $24$
and two contain $25$. Again the two pairs share a port, so one of them, $p_2$, is not
in $N_1$. Let $N_2=N_1/\{p_2\}$ be the induced matching on the remaining four ports. The
two rows that contain $p_1$ and $p_2$ induce two different perfect matchings on
these ports, and one of them differs from $N_2$ and therefore closes it. A pair of
ports that does not belong to a matching forms no cycle with it. Hence two applications
of \cref{lem:contract} show that this row closes $N_1$ and then that it closes $N$.

Now let $M$ be an exterior matching of $\signset(G)$. In case (I) the eight schemes
have the same words that end at contacts, and the common set $S(\mathcal W)$ is
\[
  S_{\mathrm I}=\{y^+,a^-,a^+,b^-,b^+,x^+,P,z^+\}.
\]
In case (II) the same is true with the set
$S_{\mathrm{II}}=(S_{\mathrm I}\setminus\{P\})\cup\{Q\}$. If $S_{\mathrm I}$ is open,
we use case (I). If $S_{\mathrm I}$ is closed, then the partner of $Q$ in $M$ does
not belong to $S_{\mathrm I}$, because $Q\notin S_{\mathrm I}$. So it does not belong
to $S_{\mathrm{II}}$, the set $S_{\mathrm{II}}$ is open, and we use case (II). In both
cases \cref{pair:combine}(iii), applied to the eight schemes and to the set of all
systems on $D$, gives a system on $G$ whose terminal matching closes $M$.
\end{proof}

\subsection{Relaxed arms at contacts}\label{pair:s-relaxed}

In some applications the order of $D$ becomes flexible only when an arm at $c^+$, for
some contact $c$, may visit vertices smaller than $c$. This is permitted if the
words that feed $c^+$ in the proofs above accept the additional paths. The following
lemma makes this precise and describes these words. In the case of \cref{lem:kfour}
the letters $a$ and $b$ in part (iii) stand for $y$ and $x$. The \emph{final contacts}
are the following. In \cref{lem:pair}(i) with the last contact exclusive to $a$, and in
\cref{lem:kfour}, only the last contact is final. In \cref{lem:pair}(i) with the last
contact $i$ exclusive to $b$, the final contacts are $i$ and the common contacts
between $i$ and the greatest exclusive contact smaller than $i$. In
\cref{lem:pair}(ii) they are the last contact, the penultimate contact $h$, and the
common contacts between $h$ and the greatest exclusive contact smaller than $h$.

\Needspace{5\baselineskip}
\begin{lemma}[Relaxed arms]\label{pair:relaxed}
Let $G$ and $D$ satisfy the hypotheses of \cref{lem:pair} or of \cref{lem:kfour},
except that the order of $D$ need not be flexible. If there is a flexible set
$\mathfrak S$ of relaxed systems on $D$ accepted by all schemes used in the proof
of the respective lemma, then the order of $G$ is flexible. Independently of
the existence of $\mathfrak S$, the words feeding $c^+$ in these schemes have the
following properties for each contact $c$.
\begin{enumerate}
\item The old vertices of such a word other than $c$ are contacts smaller than $c$,
and its start is $a^-$, $b^-$, or $d^+$ for a contact $d<c$, where $y^-,x^-$ take
the places of $a^-,b^-$ in the case of \cref{lem:kfour}. If $c$ is the first
contact, then the word contains no old vertex except $c$, and every path of $D$ with
first vertex $c$ is accepted at $c^+$ by all the schemes.
\item If $c$ is not a final contact, then $c^+$ is fed in all the schemes by the word
that the sweep produces.
\item If $c$ is not a final contact, is exclusive to $b$, and all smaller contacts
are exclusive to $a$, then $c^+$ is fed by $b^-$ with the word $bc$. If $c$ is not a
final contact, is exclusive to $a$, and all smaller contacts are exclusive to $b$, then
$c^+$ is fed by $a^-$ with the word $ac$.
\end{enumerate}
\end{lemma}

\begin{proof}
The hypothesis on the order of $D$ is used in the two proofs only through
\cref{pair:combine}(ii) and (iii), and these are stated for flexible sets of
relaxed systems accepted by the schemes. This proves the first assertion.

(i) All old vertices of a word of a scheme are contacts, because its edges are new
and join old vertices to $R$ or two vertices of $R$. By property (iii) of
\cref{pair:scheme} those of a word that ends at $c$ are at most $c$. The start of the
word is $d^+$ for a contact $d$, or $r^{\pm}$ for a new vertex $r$. The first case
requires $d<c$, since the words at the starts $d^+$ in our schemes are not trivial. An
arm at $r^+$ contains no old vertex, and in the schemes for \cref{lem:kfour} the
words at the starts of the two middle vertices of the clique end in $R$. If $c$ is
the first contact, then no contact is smaller than $c$, so the start is one of the
two negative starts and $c$ is the only old vertex of the word. The word may then be
followed by any path of $D$ with first vertex $c$, because all old vertices are
smaller than the new ones.

(ii) In all schemes the contacts that are not final are processed by the steps of
the sweep, and later steps and completions only change words that are waiting at
that moment. A word that ends at a contact is never changed again.

(iii) In both cases all contacts smaller than $c$ are exclusive to the
vertex of $\{a,b\}$ that is not adjacent to $c$. The exclusive steps at these
contacts keep the trivial initial word at the other vertex. By (ii) this word feeds
$c^+$.
\end{proof}

\section{Bridges and cut vertices}\label{s:branch}

In this section we join flexible orders along a bridge or at a cut vertex. Each side of
the bridge, and each component at the cut vertex, is ordered as an interval, and its
arms are continued by arms of the other parts. The bookkeeping of these continuations
is done with artificial ports, which are removed at the end by the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}[Removing artificial links]\label{branch:suppress}
Let the set $P$ of ports be the disjoint union of a nonempty set $S$ and a set $S'$, let
$A$ be a perfect matching of $P$, let $M$ be a perfect matching of $S$ and let $\Lambda$
be a perfect matching of $S'$. If $A$ closes $M\cup\Lambda$, then the multigraph
$(P,A\sqcup\Lambda)$ has no cycle, and the matching $A/\Lambda$ induced by $A$ on $S$
after contracting $\Lambda$ closes $M$.
\end{lemma}

\begin{proof}
The relation ``closes'' is symmetric, because $\Gamma(A,M\cup\Lambda)$ and
$\Gamma(M\cup\Lambda,A)$ are the same multigraph. Hence $M\cup\Lambda$ closes $A$, and
\cref{lem:contract}, applied with $S_1=S$, $S_2=S'$, $B=\Lambda$, $A_1=M$ and with $A$
as the matching of the whole set, gives both assertions.
\end{proof}

As in \cref{lem:link}, the ports of $S'$ are called \emph{artificial ports} and the
pairs of $\Lambda$ are called \emph{artificial links}. The matching $A/\Lambda$ pairs two
ports of $S$ if they are the ends of a path whose edges belong alternately to $A$ and
$\Lambda$.

\subsection{One excluded pair}\label{branch:s-excluded}

Some small orders respond to all exterior matchings except those that contain one
particular pair. We first define this property and then show that it suffices when the
order is linked to a flexible one.

\Needspace{5\baselineskip}
\begin{definition}[Flexibility up to a pair]\label{branch:upto}
Let $i\ne d$ be ports of a finite set $S$. A set $\mathcal A$ of perfect matchings of
$S$ is \emph{flexible up to the pair} $\{i,d\}$ if every perfect matching $M$ of $S$ with
$\{i,d\}\notin M$ is closed by some member of $\mathcal A$. A set of systems on an
ordered graph $D$ is flexible up to $\{i,d\}$ if the set of its terminal matchings is,
and the order of $D$ is flexible up to $\{i,d\}$ if the set of all systems on $D$ is.
\end{definition}

The next lemma combines a set of matchings of this kind with a flexible set.

\Needspace{5\baselineskip}
\begin{lemma}[One excluded pair]\label{lem:conditional}
Let $S_1$ and $S_2$ be disjoint nonempty sets of ports of even size with $|S_1|\ge4$.
Let $\mathcal A_1$ be a set of perfect matchings of $S_1$ that is flexible up to the pair
$\{i,d\}$, and let $\mathcal A_2$ be a flexible set of perfect matchings of $S_2$. Let
$M$ be a perfect matching of $S_1\cup S_2$ that pairs $d$ with a port of $S_2$ and pairs
some port $j\in S_1\setminus\{i,d\}$ with a port of $S_2$. Then there are
$A_1\in\mathcal A_1$ and $A_2\in\mathcal A_2$ such that $A_1\cup A_2$ closes $M$.
\end{lemma}

\begin{proof}
Put $T=S_1\setminus\{i,d\}$. Since $d$ is paired with a port of $S_2$, the pair $\{i,d\}$
is not in $M$, and we may form the matching $M'=M/\{\{i,d\}\}$ induced by $M$ on
$T\cup S_2$. We claim that $M'$ pairs at least two ports of $T$ with ports of $S_2$. If
$M$ pairs $i$ with a port of $S_2$, then the pairs of $M'$ between $T$ and $S_2$ are those
of $M$. There is at least one, namely the pair of $j$, and their number is even because
$|T|$ is even. If $M$ pairs $i$ with a port $i'\in T$, then $M'$ pairs $i'$ with the
partner of $d$, which lies in $S_2$, and it pairs $j\ne i'$ with a port of $S_2$. This
proves the claim.

Let $r_1,\ldots,r_{2m}$ with $m\ge1$ be the ports of $T$ that $M'$ pairs with ports of
$S_2$, and let $\{p_1,q_1\},\ldots,\{p_k,q_k\}$ be the pairs of $M'$ inside $T$. If $k\ge1$,
let $B'$ consist of the pairs
\[
  \{r_1,p_1\},\ \{q_1,p_2\},\ \ldots,\ \{q_{k-1},p_k\},\ \{q_k,r_2\},\
  \{r_3,r_4\},\ \ldots,\ \{r_{2m-1},r_{2m}\},
\]
and if $k=0$, let $B'=\{\{r_1,r_2\},\ldots,\{r_{2m-1},r_{2m}\}\}$. Every component of
$(T\cup S_2,M'\sqcup B')$ that meets $T$ is a path with both ends in $S_2$, so this
multigraph has no cycle. Put $B=B'\cup\{\{i,d\}\}$, a perfect matching of $S_1$. Then
$(S_1\cup S_2,M\sqcup B)$ has no cycle, and $M/B=M'/B'$. Choose $A_2\in\mathcal A_2$ that
closes $M/B$. By \cref{lem:contract} the matching $A_2\cup B$ closes $M$.

A cycle of $(S_1\cup S_2,M\sqcup A_2)$ would lie in $S_2$ and would be a component of
$\Gamma(A_2\cup B,M)$, which is impossible because the only component contains $S_1$. So
\cref{lem:contract}, applied with the roles of $S_1$ and $S_2$ exchanged, shows that $B$
closes the matching $M''=M/A_2$ of $S_1$. If $\{i,d\}$ belonged to $M''$, then
$\Gamma(B,M'')$ would have the component $\{i,d\}$, contrary to $|S_1|\ge4$. Hence some
$A_1\in\mathcal A_1$ closes $M''$, and $A_1\cup A_2$ closes $M$ by \cref{lem:contract}.
\end{proof}

\subsection{A triangle with an artificial leaf}\label{branch:s-triangle}

The first order of this kind arises from a triangle, to which we attach a leaf at one of
its vertices. The next lemma identifies its excluded pair.

\Needspace{5\baselineskip}
\begin{lemma}[Triangle with a leaf]\label{branch:triangle-leaf}
Let $K$ be the graph that consists of a triangle on $a,b,c$ and a leaf $z$ at $c$, in the
order $z<c<a<b$. This order is flexible up to the pair $\{c^+,z^+\}$.
\end{lemma}

\begin{proof}
Divide the starts into
\[
  U=\{z^-,c^-,a^-,b^-\}\qquad\text{and}\qquad V=\{z^+,c^+,a^+,b^+\},
\]
and let $M$ be a perfect matching of $\signset(K)$ with $\{c^+,z^+\}\notin M$.

\case{$M$ has a pair between $U$ and $V$}
Assign to $z^-,a^+,b^+$ the trivial paths $z,a,b$. Assign to $c^-,a^-,b^-$ the paths
$c,ac,bac$ and extend one of these three by the edge $cz$. Assign to $c^+,z^+$ the paths
$cb,zcb$ and extend one of these two by the edge $ba$. The resulting words are paths. The
arms at $c^-,a^-,b^-$ visit only vertices smaller than their origins, and the arms at
$c^+,z^+$ visit only greater ones. The edge $ac$ lies on the arms at $a^-,b^-$, the edge
$cb$ on the arms at $c^+,z^+$, the edge $ab$ on the arm at $b^-$ and on the extended arm
of $V$, and the edge $cz$ on the arm at $z^+$ and on the extended arm of $U$. The arms at
$z^-$ and at the extended start of $U$ end at $z$, and those at the other two starts of
$U$ end at $c$. The arms at $a^+$ and at the extended start of $V$ end at $a$, and those
at $b^+$ and at the other start of $V$ end at $b$. So these are systems. The choice
in $U$ realises all three perfect matchings of $U$, and the choice in $V$ realises two
perfect matchings of $V$. Both sets are flexible, since $|U|=|V|=4$, and $M$ joins the two
groups. By \cref{lem:choices} one of the systems closes $M$.

\case{$M$ has no pair between $U$ and $V$}
Then $\{a^+,b^+\}\notin M$, since the pair of $M$ that is disjoint from $\{a^+,b^+\}$ in
$V$ would be $\{c^+,z^+\}$. Let $p,q$ be the starts $c^-,a^-$ in an order for which
$\{z^-,p\}\notin M$. Assign to $c^-,a^-$ the paths $c,ac$ and extend the path at $p$ by
$cz$. Assign to $b^-,a^+,c^+,z^+$ the paths $bca,ab,c,zcba$, and to $z^-,b^+$ the trivial
paths. All words are paths that satisfy the sign conditions. The edge $ac$ lies on the
arms at $a^-,b^-$, the edge $bc$ on those at $b^-,z^+$, the edge $ab$ on those at
$a^+,z^+$, and the edge $cz$ on those at $p,z^+$. The pairs of starts whose arms end at
$z,c,a,b$ are
\[
  \{z^-,p\},\quad \{q,c^+\},\quad \{b^-,z^+\},\quad \{a^+,b^+\},
\]
respectively. So we have a system. Since $\{z^-,p\}\notin M$, the pairs of $M$ in $U$
together with $\{z^-,p\}$ form a path with ends $q$ and $b^-$. Since $\{a^+,b^+\}\notin M$,
the pairs of $M$ in $V$ together with $\{a^+,b^+\}$ form a path with ends $c^+$ and $z^+$.
The pairs $\{q,c^+\}$ and $\{b^-,z^+\}$ join these two paths to a single cycle.
\end{proof}

\subsection{Joining two sides of a bridge}\label{branch:s-bridge}

We next replace a leaf of an ordered graph by an interval. This uses the behaviour of a
system at a leaf, which the following lemma describes.

\Needspace{5\baselineskip}
\begin{lemma}[Starts at a leaf]\label{branch:leaf}
Let $w$ be a leaf of an ordered graph $K$ and let $v$ be its neighbour. Let $I_w=w^+$ and
$O_w=w^-$ if $w<v$, and $I_w=w^-$ and $O_w=w^+$ if $v<w$. In every system on $K$ the arm
at $O_w$ is trivial, the arm at $I_w$ begins with the edge $wv$, and there is exactly one
start $q\notin\{I_w,O_w\}$ whose arm ends at $w$. The last edge of the arm at $q$ is $vw$,
no arm other than those at $I_w$, $O_w$ and $q$ contains $w$, and $q$ is paired with $O_w$
in the terminal matching. If $w$ is the greatest vertex of $K$, then $q$ is a positive
start, and if $w$ is the smallest vertex of $K$, then $q$ is a negative start.
\end{lemma}

\begin{proof}
A nontrivial arm at $w^{\pm}$ has $v$ as its second vertex, so the arm at $O_w$ is trivial
by the sign condition. A path that contains the leaf $w$ has $w$ as its first or last
vertex. Hence each of the two occurrences of the edge $wv$ is the first edge of the arm at
$I_w$ or the last edge of an arm that ends at $w$. The first possibility accounts for at
most one occurrence. The arm at $O_w$ ends at $w$, so at most one other arm ends at $w$,
and the second possibility also accounts for at most one occurrence. Both therefore occur
exactly once. The arm at $q$ is nontrivial and contains $w$. If $w$ is the greatest or the
smallest vertex, then the sign condition shows that $q$ is positive or negative,
respectively.
\end{proof}

We call $I_w$ the \emph{inward} start and $O_w$ the \emph{outward} start of the leaf $w$.
The next lemma joins two ordered graphs by a bridge. Each of them carries an artificial
leaf that represents the other one.

\Needspace{5\baselineskip}
\begin{lemma}[Joining a bridge]\label{lem:bridge}
Let a graph $G$ consist of two disjoint graphs $D$ and $B$ and an edge $uv$ with $u\in D$
and $v\in B$. Let $D_z$ arise from $D$ by adding a leaf $z$ at $u$, and let $B_w$ arise
from $B$ by adding a leaf $w$ at $v$. Suppose that $D_z$ has an order in which $z$ is
extreme, that $B_w$ has an order, and that one of these two orders is flexible and the
other one is flexible or is flexible up to a pair that contains exactly one of the two
starts of its artificial leaf. Reverse the order of $D_z$, if necessary, so that $z$ is
its greatest vertex if $w<v$ and its smallest vertex if $v<w$. In the order of $B_w$
replace $w$ by the interval $V(D)$ in this order. The resulting order of $G$ is flexible.

In particular, if $D$ is a triangle and the order of $B_w$ is flexible, then the order of
$D_z$ may be the one of \cref{branch:triangle-leaf} or its reverse. If $B$ is a triangle
and the order of $D_z$ is flexible, then the same holds for $B_w$.
\end{lemma}

\begin{proof}
The hypotheses are preserved by reversing all orders, so we may assume that $w<v$ and that
$z$ is the greatest vertex of $D_z$. Then $I_z=z^-$, $O_z=z^+$, $I_w=w^+$ and $O_w=w^-$.
Let $M$ be a perfect matching of $\signset(G)=\signset(D)\cup\signset(B)$. We regard the
four starts of $z$ and $w$ as artificial ports with the artificial links
\[
  \Lambda=\bigl\{\{O_z,I_w\},\{O_w,I_z\}\bigr\}.
\]

\subhead{The choice of the systems}
We claim that there are systems $\Sigma^1$ on $D_z$ and $\Sigma^2$ on $B_w$ such that
$A=A(\Sigma^1)\cup A(\Sigma^2)$ closes $M\cup\Lambda$. The two pairs of $\Lambda$ join
$\signset(D_z)$ and $\signset(B_w)$. If both orders are flexible, the claim follows from
\cref{lem:choices}. Otherwise one of them is flexible up to a pair $\{i,d\}$ in which $d$ is
a start of its artificial leaf and $i$ is not. The start $d$ and the other start of this
leaf are both linked by $\Lambda$ to the other group, and the second one is different from
$i$ and $d$. Each group has at least four ports, so \cref{lem:conditional} applies.

\subhead{The system on $G$}
By \cref{branch:leaf} there are unique starts $p\in\signset(D)$ and $q\in\signset(B)$ whose
arms end at $z$ and $w$, and we may write
\[
  \Sigma^1_p=Xuz,\qquad \Sigma^1_{I_z}=zu\,Y,\qquad
  \Sigma^2_q=X'vw,\qquad \Sigma^2_{I_w}=wv\,Y'.
\]
Here $Xu$ is the arm without its last vertex, and $uY$ is the arm at $I_z$ without its
first vertex, and similarly for $X'v$ and $vY'$. Define
\[
  \Sigma_p=XuvY',\qquad \Sigma_q=X'vuY,
\]
let $\Sigma_s=\Sigma^1_s$ for the other starts $s$ of $D$ and $\Sigma_s=\Sigma^2_s$ for the
other starts $s$ of $B$. The two new words are paths because $D$ and $B$ are disjoint.

We verify the sign conditions. The start $p$ is positive because $z$ is greatest in $D_z$,
and $Xu$ satisfies its sign condition. The vertices of $vY'$ are greater than $w$ in $B_w$,
because they lie on the arm at $w^+$, so in $G$ they are greater than all vertices of $D$.
The vertices of $uY$ lie in $D$, hence in the interval that replaces $w$, and $w$ satisfies
the sign condition of $q$ in $B_w$. For all other starts the arm lies in $D$ or in $B$,
where the order is unchanged.

By \cref{branch:leaf} the two occurrences of $uz$ and the two occurrences of $vw$ are the
ones removed, and $uv$ lies on the two new arms. Every edge of $D$ or $B$ is used as often
as before. We define $\tau(s)$ for every port $s$ as follows. For $s\in\signset(G)$ it is
the terminal vertex of $\Sigma_s$, for $s\in\{I_w,O_z\}$ it is the terminal vertex of
$\Sigma^2_{I_w}$, and for $s\in\{I_z,O_w\}$ it is the terminal vertex of $\Sigma^1_{I_z}$.
Then $\tau$ is constant on the pairs of $\Lambda$. It is also constant on the pairs of $A$.
Indeed $\{p,O_z\}$ and $\{q,O_w\}$ are pairs of $A$ on which $\tau$ is constant by the
definition of $\Sigma_p$ and $\Sigma_q$, and for every port $s$ in another pair of $A$ the
value $\tau(s)$ is the terminal vertex of the arm at $s$ in $\Sigma^1$ or $\Sigma^2$.
Every vertex $x$ of $G$ is the terminal vertex of two arms of $\Sigma^1$ or of $\Sigma^2$.
Replacing $I_w$ by $p$ and $I_z$ by $q$ among their starts gives the starts whose arms in
$\Sigma$ end at $x$, since the arms at $p$ and $q$ in $\Sigma^1$ and $\Sigma^2$ end at $z$
and $w$. So $\Sigma$ is a system.

By \cref{branch:suppress} the matching $A/\Lambda$ closes $M$. Two starts paired by
$A/\Lambda$ are joined by a path of edges in $A\cup\Lambda$, so their arms in $\Sigma$ end
at the same vertex. Hence $A/\Lambda=A(\Sigma)$, and $\Sigma$ closes $M$.

\subhead{Triangles}
The pair $\{c^+,z^+\}$ of \cref{branch:triangle-leaf} contains exactly one start of the
leaf $z$, and $z$ is extreme in that order. This proves the last assertions.
\end{proof}

In our applications both sides have at least two vertices. The side with a
flexible augmented order must have at least two vertices by \cref{s:universal}.
The option of an excluded pair will also be used for the paw in the order of
\cref{lem:four}.

\subsection{Arrivals and departures at a cut vertex}\label{s:units}

Let $v$ be a vertex and let $D$ be a nonempty ordered graph that does not contain $v$. We
join $v$ to a nonempty set of vertices of $D$ and denote the resulting graph by $v+D$. The
edges at $v$ are called \emph{spokes}, and $v,D$ denotes the order of $v+D$ in which $v$
comes first and is followed by $D$ in its order. In the applications $v$ is a cut vertex
of $G$ and $D$ is a component of $G-v$, or a union of components, placed to the right of
$v$. Paths that start outside $D$ may enter $D$ from $v$, and paths that start in $D$ may
leave it through $v$. The next definition describes the part of a system that lies in
$v+D$ when $k$ paths enter and $k$ paths leave.

\Needspace{5\baselineskip}
\begin{definition}[Unit systems]\label{branch:unit-system}
Let $k\in\{1,2\}$, and let $F_1,\ldots,F_k$ be ports that do not belong to $\signset(D)$,
called \emph{departures}. A \emph{$k$-fold unit system} on $v,D$ is a family $U$ of paths
of $v+D$, indexed by $\signset(D)\cup\{F_1,\ldots,F_k\}$, with the following properties.
\begin{enumerate}
\item Every $U_{F_i}$ is a nontrivial path that starts at $v$.
\item For $s\in\signset(D)$ the path $U_s$ is an arm at $s$ in the ordered graph $v,D$.
\item Every edge of $v+D$ lies on exactly two of the paths.
\item Every vertex of $D$ is the last vertex of exactly two of the paths, and $v$ is the
last vertex of exactly $k$ of them.
\end{enumerate}
The $k$ starts whose paths end at $v$ are the \emph{arrivals} of $U$.
\end{definition}

Since $U_{F_i}$ is nontrivial, it does not end at $v$, so the arrivals belong to
$\signset(D)$. Their arms contain the smallest vertex $v$, hence they are negative starts.
An arm at a negative start may also pass through $v$, and an arm at a positive start lies
in $D$.

Let $E_1,\ldots,E_k$ be further ports, called \emph{arrival ports}. For a $k$-fold unit
system $U$ and a bijection $\beta$ from the arrivals of $U$ to $\{E_1,\ldots,E_k\}$ let
$A(U,\beta)$ be the perfect matching of
\[
  \signset(D)\cup\{F_1,\ldots,F_k\}\cup\{E_1,\ldots,E_k\}
\]
that pairs every arrival $a$ with $\beta(a)$ and pairs two of the remaining starts and
departures if their paths end at the same vertex of $D$. We need sets of unit systems
that respond to all exterior matchings. The following definition distinguishes two ways
in which this can happen.

\Needspace{5\baselineskip}
\begin{definition}[Units]\label{branch:unit}
A nonempty set $\mathfrak U$ of $k$-fold unit systems on $v,D$ is a \emph{unit} on $v,D$
if at least one of the following two conditions holds.
\begin{enumerate}
\item All members of $\mathfrak U$ have the same arrivals $a_1,\ldots,a_k$, and the
matchings of
\[
  \bigl(\signset(D)\setminus\{a_1,\ldots,a_k\}\bigr)\cup\{F_1,\ldots,F_k\}
\]
that pair two ports if their paths in $U$ end at the same vertex, for $U\in\mathfrak U$,
form a flexible set. In this case we say that $\mathfrak U$ has \emph{fixed arrivals}.
\item The matchings $A(U,\beta)$, for all $U\in\mathfrak U$ and all $\beta$, form a flexible
set. In this case we say that $\mathfrak U$ is \emph{fully linked}.
\end{enumerate}
The unit is \emph{single} if $k=1$ and \emph{double} if $k=2$. A unit to the left of $v$ is
defined by reversing the order. Its order is $D,v$ and its arrivals are positive starts.
\end{definition}

For later use we group the ports of a unit. A fully linked unit has one group, called its
\emph{main group}, which contains all its ports. For a unit with fixed arrivals we fix the
bijection $\beta(a_i)=E_i$. Its main group is the set displayed in (i), and each pair
$\{a_i,E_i\}$ is a further group with its unique perfect matching. In both cases every
group carries a flexible set of matchings, and every independent choice in the groups is
the matching $A(U,\beta)$ of some $U\in\mathfrak U$. The main group always contains all
departures, and it contains the arrival ports if the unit is fully linked.

We now give four constructions of units. The first one starts from a flexible order.

\Needspace{5\baselineskip}
\begin{lemma}[Units from flexible orders]\label{branch:flexible-unit}
Let $D$ be an ordered graph whose order is flexible, and let $N$ be the set of neighbours
of $v$ in $D$. If $|N|\ge1$, then there is a single unit with fixed arrival on $v,D$. If
$|N|\ge2$, then for every partition of $N$ into two nonempty sets $N_1,N_2$ there is a
double unit with fixed arrivals on $v,D$, whose arrivals are the negative starts of the
smallest vertices of $N_1$ and $N_2$.
\end{lemma}

\begin{proof}
Put $N_1=N$ and $k=1$ in the first case and $k=2$ in the second case. For $1\le j\le k$
write $N_j=\{i_{j,1}>i_{j,2}>\cdots>i_{j,s_j}\}$. Let $\Sigma$ be a system on $D$ and define
\begin{align*}
  U_{F_j}&=v\,\Sigma_{i_{j,1}^-},\\
  U_{i_{j,t}^-}&=i_{j,t}\,v\,\Sigma_{i_{j,t+1}^-}\qquad(1\le t<s_j),\\
  U_{i_{j,s_j}^-}&=i_{j,s_j}\,v,
\end{align*}
and $U_s=\Sigma_s$ for all other starts $s$ of $D$. The arm $\Sigma_{i_{j,t+1}^-}$ lies in
$D$, and all its vertices are at most $i_{j,t+1}$ and hence smaller than $i_{j,t}$. So all
these words are paths that satisfy the sign conditions.

Let $a_j=i_{j,s_j}^-$ and let $\varphi$ be the bijection from
$(\signset(D)\setminus\{a_1,\ldots,a_k\})\cup\{F_1,\ldots,F_k\}$ to $\signset(D)$ with
$\varphi(F_j)=i_{j,1}^-$, with $\varphi(i_{j,t}^-)=i_{j,t+1}^-$ for $t<s_j$ and with
$\varphi(s)=s$ otherwise. For every port $s$ in the domain, $U_s$ ends with the arm
$\Sigma_{\varphi(s)}$, preceded by a path whose edges are spokes. Hence every edge of $D$
lies on exactly two of the paths, every vertex of $D$ is the last vertex of exactly two,
and $v$ is the last vertex exactly of the paths at $a_1,\ldots,a_k$. The spoke
$vi_{j,t}$ lies on the path at $i_{j,t}^-$ and on the path at $F_j$ if $t=1$ or at
$i_{j,t-1}^-$ if $t>1$, and on no other. So $U$ is a $k$-fold unit system. The bijection
$\varphi$ maps its matching on the main group to $A(\Sigma)$, and the set of all matchings
$A(\Sigma)$ is flexible.
\end{proof}

The lemma includes a component $D$ with a single vertex $y$. Its order is flexible because
$\signset(D)$ has two ports, and the unit consists of the paths $vy$, $yv$ and $y$ at
$F_1$, $y^-$ and $y^+$. The second construction concerns a component with two adjacent
vertices.

\Needspace{5\baselineskip}
\begin{definition}[Bare double]\label{branch:bare}
Let $D$ consist of an edge $ab$ with $a<b$, and let $v$ be adjacent to $a$ and $b$. The
\emph{bare double} on $v,D$ is the set of the two families
\[
  U_{a^+}=a,\quad U_{b^+}=b,\quad U_{a^-}=av,\quad U_{b^-}=bv,\quad
  \{U_{F_1},U_{F_2}\}=\{vba,vab\}.
\]
\end{definition}

Each family is a two-fold unit system. The spoke $va$ lies on $av$ and $vab$, the spoke
$vb$ on $bv$ and $vba$, and the edge $ab$ on $vab$ and $vba$. The paths $a$ and $vba$ end
at $a$, the paths $b$ and $vab$ end at $b$, and the paths $av$ and $bv$ end at $v$. The
arrivals are $a^-$ and $b^-$ in both families. On the main group $\{a^+,b^+,F_1,F_2\}$ the
two families give two different perfect matchings of four ports. So the bare double is a
double unit with fixed arrivals.

The third construction gives a fully linked single unit. A system on the ordered graph
$v,D$ has a trivial arm at $v^-$, because $v$ is the smallest vertex.

\Needspace{5\baselineskip}
\begin{lemma}[Single units from orders of $v+D$]\label{branch:single}
Suppose that the set $\mathfrak S$ of all systems on $v,D$ in which the arm at $v^+$ is
nontrivial is flexible. For $\Sigma\in\mathfrak S$ let $U_{F_1}=\Sigma_{v^+}$ and
$U_s=\Sigma_s$ for $s\in\signset(D)$. These families form a fully linked single unit.
\end{lemma}

\begin{proof}
Let $\Sigma\in\mathfrak S$. The arm at $v^-$ is the trivial path $v$, so exactly one further
arm ends at $v$, and it is not the one at $v^+$. Properties (i)--(iv) of
\cref{branch:unit-system} with $k=1$ follow from the properties of a system. The arrival is
the start that is paired with $v^-$ in $A(\Sigma)$. Renaming $v^-$ as $E_1$ and $v^+$ as
$F_1$ therefore turns $A(\Sigma)$ into the matching $A(U,\beta)$.
\end{proof}

The fourth construction gives fully linked double units. Its hypothesis is the following
strengthening of flexibility, in which $v$ has two positive starts and no negative one.

\Needspace{5\baselineskip}
\begin{definition}[Strong double systems]\label{branch:strong}
A \emph{strong double system} on $v,D$ is a set $\mathfrak S$ of two-fold unit systems on
$v,D$ for which the set of the following perfect matchings $A(U)$, for $U\in\mathfrak S$, is
flexible. The matching $A(U)$ is defined on $\signset(D)\cup\{F_1,F_2\}$, and it pairs two
ports if their paths in $U$ end at the same vertex of $v+D$. In particular it pairs the two
arrivals.
\end{definition}

If an additional condition is imposed on the paths, for instance that the path at $F_1$
visits a given vertex, we say that the strong double system satisfies this condition if
all members of $\mathfrak S$ do.

We shall often cut one pair of a matching and continue its two ports separately. The next
lemma shows that this preserves flexibility.

\Needspace{5\baselineskip}
\begin{lemma}[Splitting a pair]\label{lem:split}
Let $\mathcal A$ be a flexible set of perfect matchings of a set $S$ of ports, and for
every $A\in\mathcal A$ let a pair $\{\gamma_A,\delta_A\}$ of $A$ be given. Let $p,q\notin S$
be two new ports. Then the matchings
\[
(A\setminus\{\{\gamma_A,\delta_A\}\})\cup\{\{\gamma_A,p\},\{\delta_A,q\}\},\qquad
(A\setminus\{\{\gamma_A,\delta_A\}\})\cup\{\{\gamma_A,q\},\{\delta_A,p\}\}
\]
with $A\in\mathcal A$ form a flexible set of perfect matchings of $S\cup\{p,q\}$.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $S\cup\{p,q\}$. If $\{p,q\}\in M$, choose $A\in\mathcal A$
that closes $M\setminus\{\{p,q\}\}$. In the cycle $\Gamma(A,M\setminus\{\{p,q\}\})$ replace
the edge $\gamma_A\delta_A$ of $A$ by the path $\gamma_A,p,q,\delta_A$. The result is a
single cycle, and it is $\Gamma(A',M)$ for the first of the two matchings $A'$ that belong
to $A$.

Let $\{p,q\}\notin M$. Then $(S\cup\{p,q\},M\sqcup\{\{p,q\}\})$ has no cycle. Choose
$A\in\mathcal A$ that closes the matching $M/\{\{p,q\}\}$ of $S$. By \cref{lem:contract} the
matching $A\cup\{\{p,q\}\}$ closes $M$. Delete the edges $\gamma_A\delta_A$ and $pq$ from the
cycle $\Gamma(A\cup\{\{p,q\}\},M)$. Two paths remain, one of which joins $\gamma_A$ to one of
$p,q$, say to $r$, while the other joins $\delta_A$ to the other one, say to $r'$. Adding
the edges $\gamma_Ar'$ and $\delta_Ar$ gives a single cycle, which is $\Gamma(A',M)$ for one
of the two matchings $A'$ that belong to $A$.
\end{proof}

For a strong double system the pair that we split is the pair of arrivals. This replaces
it by two pairs with separate arrival ports.

\Needspace{5\baselineskip}
\begin{lemma}[Exposing two arrivals]\label{lem:expose}
Every strong double system $\mathfrak S$ on $v,D$ is a fully linked double unit. Thus, for
every perfect matching $M$ of $\signset(D)\cup\{F_1,F_2,E_1,E_2\}$, there are
$U\in\mathfrak S$ and a bijection $\beta$ from its arrivals to $\{E_1,E_2\}$ such that
$A(U,\beta)$ closes $M$.
\end{lemma}

\begin{proof}
For $U\in\mathfrak S$ with arrivals $a,a'$ and for the two bijections $\beta$, the matchings
$A(U,\beta)$ arise from $A(U)$ by replacing the pair $\{a,a'\}$ by $\{a,E_1\},\{a',E_2\}$ or
by $\{a,E_2\},\{a',E_1\}$. The matchings $A(U)$ with $U\in\mathfrak S$ form a flexible set.
For each of these matchings we choose one member $U$ that has it, and we let its pair of
arrivals be the pair given for this matching. The assertion is \cref{lem:split} with
$p=E_1$ and $q=E_2$.
\end{proof}

\subsection{Assignments at the centre}\label{s:star}

We now place several units around $v$ and connect their arrivals to their departures. The
next definition fixes the notation.

\Needspace{5\baselineskip}
\begin{definition}[Arrangements]\label{branch:arrangement}
Let $v$ be a vertex of a graph $G$ and let $V(G)\setminus\{v\}$ be the disjoint union of
nonempty sets $D_1,\ldots,D_m$ such that $G$ has no edge between different sets. An
\emph{arrangement} at $v$ consists of an order of $G$ in which every $D_j$ is an interval
on one side of $v$, and of a unit $\mathfrak U_j$ on $v,D_j$ or on $D_j,v$ for every $j$,
according to the side. A single unit occupies one \emph{place} and a double unit occupies
two consecutive places. The places are listed in the order of $G$ as
\[
  L_1,\ldots,L_l,\ v,\ R_1,\ldots,R_r .
\]
\end{definition}

Thus $R_1$ and $L_l$ are the places closest to $v$. We number the departures and the arrival
ports of each unit by its places. The departure of a place $X$ is denoted by $F_X$ and its
arrival port by $E_X$. We introduce a \emph{source} $X$ and a \emph{target} $X^*$ for every
place $X$, and we also call $v^-$ and $v^+$ sources. The source $X$ stands for the arrival
at place $X$, which has reached $v$ and is to be continued, and the target $X^*$ stands for
a path that enters a unit from $v$.

An \emph{assignment} is a bijection $\sigma$ from the set of $l+r+2$ sources to the set that
consists of the $l+r$ targets and two copies of a symbol $\bullet$, called \emph{stops}. It
is \emph{admissible} if the following rules hold.
\begin{enumerate}
\item The source $v^+$ is assigned a stop or a target $R_j^*$, and $v^-$ is assigned a stop
or a target $L_i^*$.
\item A source $R_j$ is assigned a stop, a target $L_i^*$, or a target $R_i^*$ with $i<j$
whose place belongs to a different unit.
\item A source $L_j$ is assigned a stop, a target $R_i^*$, or a target $L_i^*$ with $i>j$
whose place belongs to a different unit.
\end{enumerate}
Let $A_\sigma$ be the perfect matching of the set of all sources and targets that pairs every
target with the source to which it is assigned, and that pairs the two sources that are
assigned the stops.

The next lemma reduces flexibility of the order of $G$ to a choice of assignments in
groups. In it a pair of artificial ports is \emph{linked} if it is one of the pairs
$\{E_X,X\}$ and $\{F_X,X^*\}$, for all places $X$.

\Needspace{5\baselineskip}
\begin{lemma}[Composition of units]\label{branch:composition}
Consider an arrangement at $v$. Let the set of all sources and targets be partitioned into
groups $P_1,\ldots,P_h$. For $1\le t\le h$ let $\mathcal A_t$ be a flexible set of perfect
matchings of $P_t$. Suppose that for all $A_t\in\mathcal A_t$ the union
$A_1\cup\cdots\cup A_h$ is the matching $A_\sigma$ of an admissible assignment $\sigma$.
Suppose further that the graph is connected whose vertices are $P_1,\ldots,P_h$ and the main groups
of the units, and in which two groups are adjacent if a port of one is linked to a port of
the other. Then the order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. Let $\Lambda$ be the set of the linked pairs
$\{E_X,X\}$ and $\{F_X,X^*\}$ for all places $X$. We consider the groups $P_t$ and all groups
of the units. Together they contain every start of $G$ and every artificial port exactly
once, and $M\cup\Lambda$ is a perfect matching of their union. A group $\{a,E_X\}$ of a
unit with fixed arrivals is adjacent to the group that contains the source $X$. Hence the
graph of all groups is connected, and \cref{lem:choices} gives matchings in the groups whose
union $A$ closes $M\cup\Lambda$. Let $\sigma$ be the assignment of these choices, let
$U^j\in\mathfrak U_j$ be the unit system that gives the matching in the groups of
$\mathfrak U_j$, and let $\beta_j$ be the corresponding bijection.

\subhead{The arms}
For a start $s$ of $D_j$ that is not an arrival of $U^j$ put $\Sigma_s=U^j_s$. Let $a$ be an
arrival of $U^j$ and let $\beta_j(a)=E_X$. If $\sigma(X)$ is a stop, put $\Sigma_a=U^j_a$. If
$\sigma(X)=Y^*$ and the place $Y$ belongs to $\mathfrak U_i$, let $\Sigma_a$ be the
concatenation $U^j_a\,U^i_{F_Y}$. Finally let $\Sigma_{v^{\pm}}$ be the trivial path $v$ if
$\sigma(v^{\pm})$ is a stop, and let $\Sigma_{v^{\pm}}=U^i_{F_Y}$ if $\sigma(v^{\pm})=Y^*$ and
$Y$ belongs to $\mathfrak U_i$.

In the concatenation we have $i\ne j$ by the rules (ii) and (iii), so the two paths have
only $v$ in common. The sign conditions hold for the arms of the unit systems. A path
$U^i_{F_Y}$ has all vertices other than $v$ in $D_i$, so the arms at $v^{\pm}$ satisfy their
sign conditions by rule (i). Let $a=x^-$ with $x\in D_j$ to the right of $v$. If $D_i$ lies to
the left of $v$, all its vertices are smaller than $v<x$. If $D_i$ lies to the right, it is
an interval between $v$ and $D_j$ by rule (ii), and its vertices are again smaller than
$x$. The case of an arrival on the left is symmetric.

\subhead{Edges and terminal vertices}
Every edge of $G$ belongs to exactly one graph $v+D_j$. Every path of $U^j$ is used exactly
once as a part of an arm, the paths at departures by the bijectivity of $\sigma$. So every
edge lies on exactly two arms. A vertex $x\in D_j$ is the last vertex of exactly two paths
of $U^j$, neither of which belongs to an arrival, and each of them is the last part of
exactly one arm. The arms that end at $v$ are those of the two sources that are assigned
the stops, where the source $X$ represents the arrival $\beta_j^{-1}(E_X)$. So $\Sigma$ is a
system on $G$.

\subhead{The terminal matching}
For every port $s$ we define a vertex $\tau(s)$. If $s$ is a start of $G$, it is the terminal
vertex of $\Sigma_s$. If $s\in\{X,E_X\}$, it is the terminal vertex of the arm at the arrival
that is mapped to $E_X$. If $s\in\{Y^*,F_Y\}$, it is the last vertex of the path of the unit
system at $F_Y$. Then $\tau$ is constant on the pairs of $\Lambda$ by definition. It is
constant on the pairs of the matchings $A(U^j,\beta_j)$, since a pair of ports other than
$\{a,\beta_j(a)\}$ consists of starts and departures whose paths in $U^j$ end at the same
vertex. It is constant on the pairs of $A_\sigma$, since the arm of a source with target
$Y^*$ ends with the path at $F_Y$ and the arms of the sources with stops end at $v$. By
\cref{branch:suppress} the matching $A/\Lambda$ closes $M$, and any two starts paired by it
have the same value of $\tau$. Hence $A/\Lambda=A(\Sigma)$, and $\Sigma$ closes $M$.
\end{proof}

By construction, the arm at a start $s$ of $D_j$ begins with the path $U^j_s$. If all members
of $\mathfrak U_j$ have a nontrivial path at $s$, then so do all systems used in the proof.
The order of $G$ then remains flexible when the arm at $s$ is required to be nontrivial. This
will be needed for \cref{lem:extreme}.

The sets $\mathcal A_t$ will be obtained from sets of assignments by exchanges, in the way
stated next. A \emph{partial assignment} on a set $P$ of sources and targets is a bijection
from the sources in $P$ to the targets in $P$ together with either no stop or two stops,
and its matching is defined as for $A_\sigma$. The \emph{label} of a source is the target
assigned to it, or the common symbol $\bullet$ if a stop is assigned to it.

\Needspace{5\baselineskip}
\begin{lemma}[Exchanges of assignments]\label{branch:rows}
Let $\Omega$ be a nonempty set of partial assignments on $P$. Suppose that for every
$\sigma\in\Omega$ the following graph on the set of labels is connected. Two different
labels $\lambda,\mu$ are adjacent if there are a source with label $\lambda$ and a source
with label $\mu$ such that exchanging the values of these two sources gives a member of
$\Omega$. Then the set of matchings of the members of $\Omega$ is flexible.
\end{lemma}

\begin{proof}
The pairs of the matching of $\sigma$ correspond to the labels. Exchanging the values of a
source with label $\lambda$ and a source with label $\mu\ne\lambda$ changes only the two pairs
that correspond to $\lambda$ and $\mu$, and it changes the matching, since at least one of
$\lambda,\mu$ is a target and this target is assigned to a different source. So
\cref{lem:exchange} applies.
\end{proof}

If $\Omega$ consists of all bijections, the graph is complete, and the lemma applies. We can
now state the arrangements that will be used. For an arrangement with $l$ places on the left
and $r$ places on the right we say that a place is single or double according to its unit.

\Needspace{5\baselineskip}
\begin{lemma}[Star assignments]\label{lem:star}
Consider an arrangement at $v$ with the places $L_1,\ldots,L_l$ on the left and the places
$R_1,\ldots,R_r$ on the right. The order of $G$ is flexible in each of the following cases.
\begin{enumerate}
\item $l=r\ge1$.
\item $l,r\ge3$, or $l=2$, $r=3$ and $R_1$ is single, or $l=1$, $r=2$ and both $R_1$ and $R_2$
are single.
\item $l=1$, $r=2$, the two places on the right belong to one double unit, and at least one of
the two units is fully linked.
\item $l=2$, $r=4$, each of the pairs $L_1,L_2$ and $R_1,R_2$ and $R_3,R_4$ belongs to a double
unit, and the unit at $R_3,R_4$ is fully linked.
\item $l=3$, $r=2$, the place $L_1$ is single, and each of the pairs $L_2,L_3$ and $R_1,R_2$
belongs to a double unit.
\end{enumerate}
The same holds for the reversed arrangements.
\end{lemma}

\begin{proof}
The last assertion follows by reversing the order of $G$. In each case we describe sets of
partial assignments, and we verify the hypotheses of \cref{branch:composition}, namely that
the assignments are admissible, that they give flexible sets of matchings, and that the
groups are connected by links.

\case{Case (i)}
We use one group that contains all sources and targets. Assign the sources
$L_1,\ldots,L_l,v^+$ to $R_1^*,\ldots,R_r^*,\bullet$ by any bijection, and independently
assign $R_1,\ldots,R_r,v^-$ to $L_1^*,\ldots,L_l^*,\bullet$ by any bijection. All these
assignments are admissible. Any two sources in the same row may exchange their values. So
all labels of the first row are pairwise adjacent, as are those of the second row, and both
rows contain the label $\bullet$. By \cref{branch:rows} the set of matchings is flexible. The
main group of every unit contains its departures, which are linked to targets. Hence the
graph of groups is connected.

\case{Case (ii)}
We again use one group. The sources are divided into two rows, and the $i$-th source of a row
of length $s$ may be assigned the first $\min(i+1,s)$ entries in the list of targets of the
same row. The choices in the two rows are independent. The rows are the following.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Places & Sources in order & Targets in order\\
\midrule
$l,r\ge3$ & $v^+,L_l,L_{l-1},\ldots,L_1$ &
$\bullet,R_r^*,R_{r-1}^*,R_{r-2}^*,L_l^*,L_{l-1}^*,\ldots,L_4^*$\\
& $v^-,R_1,R_2,\ldots,R_r$ & $\bullet,L_1^*,L_2^*,L_3^*,R_1^*,R_2^*,\ldots,R_{r-3}^*$\\
\addlinespace[2pt]
$l=2$, $r=3$ & $v^+,L_2,L_1$ & $\bullet,R_3^*,R_2^*$\\
& $v^-,R_1,R_2,R_3$ & $\bullet,L_1^*,L_2^*,R_1^*$\\
\addlinespace[2pt]
$l=1$, $r=2$ & $v^-,R_1$ & $\bullet,L_1^*$\\
& $R_2,L_1,v^+$ & $\bullet,R_1^*,R_2^*$\\
\bottomrule
\end{tabular}
\end{center}
In each of the three cases every source occurs once, every target occurs once, and there is
one stop in each row. The two rows of the first case have $l+1$ and $r+1$ entries.

We verify that the assignments are admissible. A source $v^+$ or $v^-$ in the first position
may be assigned the first two targets, which are a stop and a target on its own side. In the
last row the source $v^+$ in the third position may be assigned a stop, $R_1^*$ or $R_2^*$. A
source $L_j$ or $R_j$ may be assigned a stop and every target on the opposite side. It remains
to consider targets on its own side. Let $l,r\ge3$. The source $L_j$ is in position $l+2-j$ of
the first row, and the target $L_i^*$ is in position $l+5-i$. If $L_i^*$ is among the first
$l+3-j$ targets, then $i\ge j+2$. Similarly $R_j$ is in position $j+1$ of the second row and
$R_i^*$ is in position $i+4$, and if $R_i^*$ is among the first $j+2$ targets, then
$i\le j-2$. In both situations the target is closer to $v$ and its place is not adjacent to
the place of the source. Since a unit occupies at most two consecutive places, the two places
belong to different units. For $l=2$, $r=3$ the only target on the side of its sources is
$R_1^*$, which is admissible for $R_2$ and $R_3$ because $R_1$ is single. The source $R_1$ is
in the second position and is assigned one of the first three targets, so it is not assigned
$R_1^*$. For $l=1$, $r=2$ the only such possibility is $R_2$ with $R_1^*$, which is admissible
because both units are single.

By \cref{lem:lists}, for every assignment the exchanges within a row connect all the entries
of its list of targets. The two rows have the common label $\bullet$, so the graph of
\cref{branch:rows} is connected, and the set of matchings is flexible. The groups are
connected for the same reason as in case (i).

\case{Case (iii)}
We use two groups. The first one consists of the sources $L_1,v^+$ and the targets
$R_1^*,R_2^*$ with both bijections. The second one consists of the sources $R_1,R_2,v^-$ and
the target $L_1^*$, and its partial assignments are all bijections to
$L_1^*,\bullet,\bullet$. All assignments are admissible, and both sets of matchings are
flexible by \cref{branch:rows}. The departures of the double unit are linked to the first
group, and the departure of the single unit is linked to the second group. If the double unit
is fully linked, its main group is also linked to the second group, by the ports $E_{R_1}$ and
$E_{R_2}$. If the single unit is fully linked, its main group is also linked to the first
group, by the port $E_{L_1}$. In both cases the graph of groups is connected.

\case{Case (iv)}
We use three groups with all bijections in each of them, as follows.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Group & Sources & Targets\\
\midrule
$P_1$ & $R_4$ & $R_1^*$\\
$P_2$ & $L_1,L_2,v^+$ & $R_2^*,R_3^*,R_4^*$\\
$P_3$ & $R_1,R_2,R_3,v^-$ & $L_1^*,L_2^*,\bullet,\bullet$\\
\bottomrule
\end{tabular}
\end{center}
The value $R_1^*$ of $R_4$ is admissible, since $R_1$ is closer to $v$ and belongs to a
different unit. The other values are stops or targets on the opposite side, or targets on the
right for $v^+$ and on the left for $v^-$. The sets of matchings are flexible by
\cref{branch:rows}. The main group of the fully linked unit at $R_3,R_4$ is linked to $P_1$ by
$E_{R_4}$, to $P_2$ by $F_{R_3}$ and to $P_3$ by $E_{R_3}$. The main groups of the other two
units are linked to $P_1$ and to $P_3$ by $F_{R_1}$ and $F_{L_1}$, respectively. So the graph
of groups is connected.

\case{Case (v)}
We use two groups. The first one consists of the source $L_1$ and the target $L_2^*$, with the
unique assignment. The second one contains all other sources and targets. In it, the sources
$L_2,L_3,v^+$ are assigned to $R_1^*,R_2^*,\bullet$ by any bijection, and independently the
sources $R_1,R_2,v^-$ are assigned to $L_1^*,L_3^*,\bullet$ by any bijection. The value $L_2^*$
of $L_1$ is admissible, since $L_2$ is closer to $v$ and belongs to a different unit, and all
other values are stops or targets on the permitted opposite side, or on the own side for
$v^{\pm}$. The set of matchings of the second group is flexible as in case (i). The main
group of the unit at $L_2,L_3$ contains both $F_{L_2}$ and $F_{L_3}$, so it is linked to the
first and to the second group. The main groups of the other two units are linked to the
second group by $F_{L_1}$ and $F_{R_1}$. So the graph of groups is connected.
\end{proof}

\subsection{Gluing at a cut vertex}\label{branch:s-glue}

The last operation replaces an artificial leaf at $v$, placed last, by a component. In the
next lemma the unit on the right of $v$ is combined with an arbitrary ordered graph that
contains $v$, whose vertices may lie on both sides of $v$.

\Needspace{5\baselineskip}
\begin{lemma}[Gluing at a cut vertex]\label{lem:glue}
Let $G$ be the union of a graph $B$ that contains the vertex $v$ and a graph $v+D$ with
$V(B)\cap V(v+D)=\{v\}$, and let an order of $D$ be given. Let $B_w$ arise from $B$ by adding
a leaf $w$ at $v$, and suppose that $B_w$ has a flexible order in which $w$ is the greatest
vertex. Delete $w$ from this order and append $D$ in its order. The resulting order of $G$ is
flexible if one of the following conditions holds.
\begin{enumerate}
\item The order of $D$ is flexible.
\item There is a fully linked single unit on $v,D$.
\item There is a strong double system on $v,D$.
\end{enumerate}
If $B$ is a triangle on $a,b,v$, we need no hypothesis on the order of $B_w$.
Then the order $a,b,v$ followed by $D$ is flexible if (ii) or (iii) holds, or
if (i) holds and $v$ has at least two neighbours in $D$.
\end{lemma}

In (i) the vertex $v$ has at least one neighbour in $D$ by the definition of $v+D$. The proof
of (iii) uses only that there is a fully linked double unit on $v,D$.

\begin{proof}
\case{A triangle}
We use an arrangement at $v$ with the edge $ab$ on the left and $D$ on the right. On the left
we take the bare double of \cref{branch:bare}, so that $l=2$. In case (i) we take on the right
a double unit from \cref{branch:flexible-unit}, and in case (iii) we take the strong double
system, which is a double unit by \cref{lem:expose}. Then $r=2$ and \cref{lem:star}(i)
applies. In case (ii) we take the fully linked single unit on the right, and the reverse of
\cref{lem:star}(iii) applies.

\subhead{Notation for the remaining cases}
Let $I=w^-$ and $O=w^+$ be the inward and the outward start of $w$ in
$B_w$, and let $M$ be a perfect matching of $\signset(G)=\signset(B)\cup\signset(D)$. All
vertices of $D$ are greater than all vertices of $B$. For a system $\Sigma^1$ on $B_w$ let $Q$
be the start in $\signset(B)$ whose arm ends at $w$. It exists, is unique and is positive by
\cref{branch:leaf}. We write
\[
  \Sigma^1_Q=X\,w,\qquad \Sigma^1_I=w\,Y,
\]
where $X$ is a path that ends at $v$ and $Y$ is a path of $B$ that starts at $v$.

\case{Single units, (i) and (ii)}
In case (i) let $\mathfrak U$ be the single unit of \cref{branch:flexible-unit}, and in case
(ii) let $\mathfrak U$ be a fully linked single unit. Let $F$ be its departure and $E$ its
arrival port. We use the artificial links $\Lambda=\{\{I,E\},\{O,F\}\}$. The set
$\signset(B_w)$ carries the flexible set of the matchings $A(\Sigma^1)$. The main group of
$\mathfrak U$ contains $F$ and is therefore linked to $\signset(B_w)$. If $\mathfrak U$ has a
fixed arrival $a$, then the group $\{a,E\}$ is linked to $\signset(B_w)$ as well. By
\cref{lem:choices} there are a system $\Sigma^1$ on $B_w$ and a member $U$ of $\mathfrak U$
with arrival $a$ and $\beta(a)=E$ such that $A=A(\Sigma^1)\cup A(U,\beta)$ closes
$M\cup\Lambda$. Define
\[
  \Sigma_Q=X\,U_F,\qquad \Sigma_a=U_a\,Y,
\]
let $\Sigma_s=\Sigma^1_s$ for the other starts of $B$ and $\Sigma_s=U_s$ for the other starts
of $D$.

The two concatenations are paths, because $B$ and $v+D$ have only $v$ in common. The start $Q$
is positive, and the vertices of $U_F$ other than $v$ lie in $D$ and are greater than all
vertices of $B$. The start $a$ is negative with its origin in $D$, and all vertices of $Y$ lie
in $B$. So the sign conditions hold. By \cref{branch:leaf} the two occurrences of $vw$ are the
ones removed from $\Sigma^1$, so every edge of $B$ and every edge of $v+D$ lies on exactly two
arms. A vertex of $D$ is the last vertex of two paths of $U$, and it is the terminal vertex of
the corresponding arms, where $Q$ takes the place of $F$. A vertex of $B$ is the terminal
vertex of two arms of $\Sigma^1$, neither of which is the arm at $Q$, and it is the terminal
vertex of the corresponding arms of $\Sigma$, where $a$ takes the place of $I$. So $\Sigma$ is
a system. Let $\tau(s)$ be the terminal vertex of $\Sigma_s$ for $s\in\signset(G)$, and put
$\tau(I)=\tau(E)=\tau(a)$ and $\tau(O)=\tau(F)=\tau(Q)$. Then $\tau$ is constant on the pairs
of $A$ and of $\Lambda$. As in the proof of \cref{lem:bridge} it follows from
\cref{branch:suppress} that $A(\Sigma)=A/\Lambda$ closes $M$.

\case{A strong double system, (iii)}
Let $\mathfrak U$ be a fully linked double unit on $v,D$, which exists by \cref{lem:expose}. We
write $N$ for the start $v^+$ of $B_w$ and $p$ for the start $v^+$ of $G$, and we treat $N$ and
$p$ as different ports. The start $v^-$ of $B_w$ is identified with the start $v^-$ of $G$.
Put $S=\signset(B)\setminus\{v^+\}$. Then
\[
  \signset(B_w)=S\cup\{N,I,O\},\qquad \signset(G)=S\cup\{p\}\cup\signset(D).
\]

\subhead{The system on $B_w$}
Let $I'$ be a further port, put $K=\signset(D)\cup\{p,I'\}$, and let $B_0$ be any perfect
matching of $K$. Then $M^+=M\cup\{\{I,I'\},\{O,N\}\}$ is a perfect matching of
$\signset(B_w)\cup K$. Let $M_1=M^+/B_0$ be the matching induced on $\signset(B_w)$, and let
$\Sigma^1$ be a system on $B_w$ whose terminal matching $A_1$ closes $M_1$. Since
$\{O,N\}\in M_1$ and $|\signset(B_w)|\ge4$, the pair $\{O,N\}$ is not in $A_1$. By
\cref{branch:leaf} the start $Q$ is paired with $O$ in $A_1$, so $Q\ne N$ and $Q\in S$.

Put $A_1'=A_1\setminus\{\{Q,O\}\}$ and consider the multigraph $\Theta$ with vertex set
$S\cup\{N,I,p\}\cup\signset(D)$ and edge set $M\sqcup A_1'$. In $\Theta$ the ports of
\[
  K_2=\signset(D)\cup\{p,Q,N,I\}
\]
have degree one and all other ports have degree two. We claim that $\Theta$ has no cycle. A
cycle of $\Theta$ would lie in $S\setminus\{Q\}$ and would be a component of
$\Gamma(A_1\cup B_0,M^+)$. By \cref{lem:contract} the components of this multigraph are the
cycles of $(\signset(B_w)\cup K,M^+\sqcup B_0)$, which lie in $K$, and one further component,
which contains all ports of $\signset(B_w)$ and in particular $O$. This proves the claim. So
the components of $\Theta$ are paths, and pairing the ends of each path gives a perfect
matching $M_2$ of $K_2$.

\subhead{The unit system}
We identify the departures $F_1,F_2$ of $\mathfrak U$ with $p,Q$ and the arrival ports $E_1,E_2$
with $N,I$. Since $\mathfrak U$ is fully linked, there are $U\in\mathfrak U$ with arrivals
$a_1,a_2$ and a bijection $\beta$, where $\beta(a_1)=N$ and $\beta(a_2)=I$ in suitable
notation, such that $A_2=A(U,\beta)$ closes $M_2$. Replacing the edges of $M_2$ by the path
components of $\Theta$ shows that the multigraph with vertex set $S\cup\{N,I,p\}\cup\signset(D)$
and edge set $M\sqcup A_1'\sqcup A_2$ is a single cycle. In this cycle $N$ and $I$ are
incident with one edge of $A_1'$ and one edge of $A_2$, and every other port is incident
with one edge of $M$ and one edge of $A_1'\cup A_2$. Replacing every maximal path with all
inner vertices in $\{N,I\}$ by an edge that joins its ends, we obtain $\Gamma(A,M)$ for a
perfect matching $A$ of $\signset(G)$. Thus $A$ closes $M$.

\subhead{The system on $G$}
Define
\[
  \Sigma_{p}=U_{F_1},\qquad \Sigma_Q=X\,U_{F_2},\qquad
  \Sigma_{a_1}=U_{a_1}\,\Sigma^1_N,\qquad \Sigma_{a_2}=U_{a_2}\,Y,
\]
let $\Sigma_s=\Sigma^1_s$ for the other starts $s\in S$ and $\Sigma_s=U_s$ for the other starts
$s$ of $D$. Since $Q\ne N$, the arm $\Sigma^1_N$ does not contain $w$ and lies in $B$. The
concatenated paths have only $v$ in common, so all words are paths. The sign conditions hold
for $p=v^+$ and for the positive start $Q$, because $D$ lies above $B$, and for the negative
starts $a_1,a_2$, because $\Sigma^1_N$ and $Y$ lie in $B$. The two occurrences of $vw$ in
$\Sigma^1$ have been removed, so every edge of $B$ and every edge of $v+D$ lies on exactly two
arms. A vertex of $D$ is the last vertex of two paths of $U$, and it is the terminal vertex of
the corresponding arms, where $p$ and $Q$ take the places of $F_1$ and $F_2$. A vertex of $B$
is the terminal vertex of two arms of $\Sigma^1$, neither of which is the arm at $Q$, and it is
the terminal vertex of the corresponding arms of $\Sigma$, where $a_1$ and $a_2$ take the
places of $N$ and $I$. So $\Sigma$ is a system on $G$.

Finally let $\tau(s)$ be the terminal vertex of $\Sigma_s$ for $s\in\signset(G)$ and put
$\tau(N)=\tau(a_1)$ and $\tau(I)=\tau(a_2)$, which are the terminal vertices of $\Sigma^1_N$ and
$\Sigma^1_I$. Then $\tau$ is constant on the pairs of $A_1'$ and on the pairs of $A_2$, hence
on the pairs of $A$. So $A=A(\Sigma)$, and $\Sigma$ closes $M$.
\end{proof}

As in the case of arrangements, the arm at every start $s$ of $D$ in these systems begins with
the path $U_s$ of the unit system. The order of the vertices of $D$ is the given one, so the
greatest vertex of $D$ is the greatest vertex of $G$.

\subsection{Three graphs of order four}\label{s:four}

A \emph{paw} consists of a triangle and one further vertex that is adjacent to exactly one
vertex of the triangle. A \emph{diamond} is $K_4$ without one edge, and a \emph{square} is a
cycle of length four. In tables with vertices $0,1,2,\ldots$ we write $L_i$ and $R_i$ for the
arms at the starts $i^-$ and $i^+$, and we write a path as the word of its vertices.
The next lemma gives an order of each of these three graphs that is flexible up to one pair.
For the paw we also describe a relaxation of the sign conditions that removes
the exception.

\Needspace{5\baselineskip}
\begin{lemma}[One excluded pair at order four]\label{lem:four}
In the order $0,1,2,3$ denote the starts $0^-$, $0^+$, $1^-$, $1^+$, $2^-$, $2^+$, $3^-$,
$3^+$ by $a$, $b$, $c$, $d$, $e$, $f$, $g$, $h$, respectively. For each graph in the following table the order is flexible up to the
indicated pair.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Graph & Edges & Excluded pair\\
\midrule
Square & $01,12,23,03$ & $\{a,c\}=\{0^-,1^-\}$\\
Paw & $02,12,13,23$ & $\{a,g\}=\{0^-,3^-\}$\\
Diamond & $01,02,12,13,23$ & $\{c,e\}=\{1^-,2^-\}$\\
\bottomrule
\end{tabular}
\end{center}
For the paw, let a \emph{relaxed system} be defined like a system, except that the path at
$1^+$ may be any path of the paw that starts at $1$, so that it may visit $0$. Then every
perfect matching of the eight starts is closed by the terminal matching of some relaxed
system.
\end{lemma}

\begin{proof}
In all systems of \cref{branch:t-four} the arms at $a$ and $h$ are the trivial paths $0$ and
$3$. The table lists the other arms and the four pairs of the terminal matching. In every row each word is a
path of the graph, the arms at $c,e,g$ visit only smaller vertices than their origins, the
arms at $b,d,f$ visit only greater ones, with the exception of $d$ in the rows
$Q_1,\ldots,Q_4$, every edge lies on exactly two arms, and the listed pairs consist of the
two starts whose arms end at the same vertex.

\tabletitle{branch:t-four}{Systems on the square, the paw and the diamond, and relaxed systems
on the paw. The arms at $a$ and $h$ are $0$ and $3$.}
\begin{center}\smalltable
\begin{tabular}{@{}llccccccl@{}}
\toprule
Graph & Row & $b$ & $c$ & $d$ & $e$ & $f$ & $g$ & Pairs\\
\midrule
Square & $S_1$ & \txt{0321} & \txt{10} & \txt{12} & \txt{2} & \txt{23} & \txt{301} & $ac,bg,de,fh$\\
& $S_2$ & \txt{0321} & \txt{10} & \txt{1} & \txt{2} & \txt{23} & \txt{3012} & $ac,bd,eg,fh$\\
& $S_3$ & \txt{032} & \txt{10} & \txt{123} & \txt{21} & \txt{2} & \txt{301} & $ac,bf,dh,eg$\\
& $S_4$ & \txt{0321} & \txt{10} & \txt{123} & \txt{2} & \txt{2} & \txt{301} & $ac,bg,dh,ef$\\
\addlinespace[2pt]
Paw & $P_1$ & \txt{02} & \txt{1} & \txt{132} & \txt{21} & \txt{23} & \txt{3120} & $ag,bd,ce,fh$\\
& $P_2$ & \txt{0231} & \txt{1} & \txt{12} & \txt{2} & \txt{23} & \txt{3120} & $ag,bc,de,fh$\\
& $P_3$ & \txt{023} & \txt{1} & \txt{132} & \txt{21} & \txt{2} & \txt{3120} & $ag,bh,ce,df$\\
& $P_4$ & \txt{0231} & \txt{1} & \txt{123} & \txt{2} & \txt{2} & \txt{3120} & $ag,bc,dh,ef$\\
\addlinespace[2pt]
Diamond & $D_1$ & \txt{0231} & \txt{1} & \txt{12} & \txt{210} & \txt{23} & \txt{3102} & $ae,bc,dg,fh$\\
& $D_2$ & \txt{0231} & \txt{10} & \txt{12} & \txt{21} & \txt{23} & \txt{3102} & $ac,be,dg,fh$\\
& $D_3$ & \txt{0231} & \txt{1} & \txt{123} & \txt{210} & \txt{2} & \txt{3102} & $ae,bc,dh,fg$\\
& $D_4$ & \txt{0231} & \txt{10} & \txt{123} & \txt{21} & \txt{2} & \txt{3102} & $ac,be,dh,fg$\\
& $D_5$ & \txt{0132} & \txt{1} & \txt{12} & \txt{201} & \txt{23} & \txt{3120} & $ag,bd,ce,fh$\\
& $D_6$ & \txt{0132} & \txt{1} & \txt{123} & \txt{201} & \txt{2} & \txt{3120} & $ag,bf,ce,dh$\\
\addlinespace[2pt]
Relaxed paw & $Q_1$ & \txt{02} & \txt{1} & \txt{1320} & \txt{21} & \txt{23} & \txt{312} & $ad,bg,ce,fh$\\
& $Q_2$ & \txt{023} & \txt{1} & \txt{1320} & \txt{21} & \txt{2} & \txt{312} & $ad,bh,ce,fg$\\
& $Q_3$ & \txt{021} & \txt{1} & \txt{1320} & \txt{2} & \txt{23} & \txt{312} & $ad,bc,eg,fh$\\
& $Q_4$ & \txt{0213} & \txt{1} & \txt{1320} & \txt{2} & \txt{2} & \txt{321} & $ad,bh,cg,ef$\\
\bottomrule
\end{tabular}
\end{center}

Let $M$ be a perfect matching of the eight starts. We write pairs without braces. We use the
following two facts about perfect matchings of six ports.
\begin{enumerate}
\item If $A'$ and $M'$ are perfect matchings of six ports, then $A'$ closes $M'$ if and only
if they have no pair in common. Indeed, if $\Gamma(A',M')$ is disconnected, then one of its
components has only two ports, and this component is a common pair.
\item Let $A'$ and $A''$ be perfect matchings of six ports that have exactly one pair $\pi$ in
common. If neither of them closes $M'$, then $\pi\in M'$. Indeed, otherwise by (i) the
matching $M'$ contains a pair of $A'$ and a pair of $A''$ other than $\pi$. These are
different pairs of $M'$, hence disjoint. This is impossible, since on the four ports outside
$\pi$ the matchings $A'$ and $A''$ induce two different perfect matchings, and each pair of
one of them meets each pair of the other.
\end{enumerate}

\case{Square}
Let $ac\notin M$. All rows contain $ac$. By \cref{lem:contract}, with the group $\{a,c\}$
contracted, a row closes $M$ if and only if its other three pairs close the induced matching
$M'=M/\{ac\}$ on $\{b,d,e,f,g,h\}$. The rows $S_1$ and $S_2$ have exactly the pair $fh$ in
common after the removal of $ac$, and $S_3$ and $S_4$ have exactly the pair $dh$ in common. If
no row closed $M$, then (ii) would give $fh,dh\in M'$, a contradiction.

\case{Paw}
Let $ag\notin M$. All rows $P_1,\ldots,P_4$ contain $ag$, and we use $M'=M/\{ag\}$ on
$\{b,c,d,e,f,h\}$. After the removal of $ag$, the rows $P_1$ and $P_3$ have exactly the pair
$ce$ in common, and $P_2$ and $P_4$ have exactly the pair $bc$ in common. If no row closed $M$,
then $M'$ would contain $ce$ and $bc$, a contradiction.

\case{Diamond}
Let $ce\notin M$. The rows $D_1,\ldots,D_4$ combine the two matchings $\{ae,bc\}$ and
$\{ac,be\}$ of $\{a,b,c,e\}$ independently with the two matchings $\{dg,fh\}$ and $\{dh,fg\}$ of
$\{d,f,g,h\}$. Both sets are flexible. If $M$ has a pair between the two groups, then one of
the four rows closes $M$ by \cref{lem:choices}.

Suppose that $M$ has no such pair. Since $ce\notin M$, the pairs of $M$ in $\{a,b,c,e\}$ are
$ac,be$ or $ae,bc$. In both cases the matching $M'=M/\{ce\}$ on $\{a,b,d,f,g,h\}$ contains
$ab$, and its other two pairs are the pairs of $M$ in $\{d,f,g,h\}$. The rows $D_5$ and
$D_6$ contain $ce$, and their remaining pairs are $ag,bd,fh$ and $ag,bf,dh$. The pairs
$ag,bd,bf$ do not belong to $M'$. By (i) the row $D_5$ closes $M$ if $fh\notin M$, and $D_6$
closes $M$ if $dh\notin M$. At least one of these two conditions holds.

\case{Relaxed paw}
Every system is a relaxed system, so we may assume that $ag\in M$. Let $M_0$ be the set of the
other three pairs of $M$, a perfect matching of $\{b,c,d,e,f,h\}$. For a row $Q_i$ with
terminal matching $A$, \cref{branch:suppress}, together with its converse from
\cref{lem:contract}, shows that $A$ closes $M$ if and only if the matching $A/\{ag\}$ closes
$M_0$. The matchings $A/\{ag\}$ of the rows $Q_1,Q_2,Q_3,Q_4$ are
\[
  bd,ce,fh;\qquad bh,ce,df;\qquad bc,de,fh;\qquad bh,cd,ef .
\]
If neither $Q_1$ nor $Q_2$ closes $M$, then $ce\in M_0$ by (ii). In this case let $M_1$ be the
set of the other two pairs of $M_0$. Contracting $ce$ in the last two matchings gives
\[
  bd,fh\qquad\text{and}\qquad df,bh ,
\]
and $Q_3$ or $Q_4$ closes $M$ if the first or the second of these matchings closes $M_1$,
respectively. They are two different perfect matchings of the four ports $b,d,f,h$, so at
least one of them closes $M_1$.
\end{proof}

In each of the three excluded pairs at least one of the two starts is a negative start at a
vertex smaller than $3$. The lemma will be combined with \cref{lem:conditional}, where such a
start provides the first of the two required links to a second group.

\section{Induction and a prescribed leaf}\label{s:induction}

This section sets up the induction that proves \cref{th:root}, states the facts about
complete graphs on which it depends, and treats two situations: a bridge with at least
two vertices on each side, and a prescribed vertex of degree one.

\subsection{The induction}\label{ind:setup}

We prove \cref{th:root} by strong induction on the number $n\ge5$ of vertices. For the
rest of the proof we fix $n$, a connected graph $G$ with $n$ vertices and an eligible
vertex $x$ of $G$, and we assume the following.
\begin{equation}\label{ind:IH}
\parbox{.84\linewidth}{If $G'$ is a connected graph with $5\le|V(G')|<n$ and $x'$ is an
eligible vertex of $G'$, then $G'$ has a flexible order whose smallest vertex is $x'$.}
\end{equation}
For $n=5$ this assumption is empty. The reverse of a flexible order is flexible, so
\eqref{ind:IH} also gives a flexible order of $G'$ whose greatest vertex is $x'$, and it
suffices to find a flexible order of $G$ in which $x$ is the smallest or the greatest
vertex. Whenever we appeal to \eqref{ind:IH} we verify that the graph is connected, that
it has at least five and fewer than $n$ vertices, and that the prescribed vertex is
eligible in it. Trees with three or four vertices have flexible orders by
\cref{lem:trees}, in which any two distinct leaves can be prescribed as the smallest and
the greatest vertex; this does not use the induction.

We write an order as the sequence of its vertices. If $D$ and $R$ are orders of disjoint
sets, then $D,R$ is the order in which all vertices of $D$ precede those of $R$.

When no vertex is prescribed, \cref{lem:eligible} makes \eqref{ind:IH} applicable to
every connected noncomplete graph with at least five and fewer than $n$ vertices.

A \emph{side} of a bridge $e$ of $G$ is a component of $G-e$. The next lemma lists the
cases of the proof. In its part (d), for a cut vertex $v$ of $G$ with $v\ne x$, we
denote by $Y$ the component of $G-v$ that contains $x$, and we put $J=Y-x$.

\Needspace{5\baselineskip}
\begin{lemma}[Case distinction]\label{ind:cases}
Exactly one of the following statements holds.
\begin{enumerate}[label=\textnormal{(\alph*)}]
\item $G$ has a bridge both of whose sides have at least two vertices.
\item Every bridge of $G$ has a side with exactly one vertex, and $d(x)=1$.
\item $G$ is $2$-connected and $n\ge7$.
\item Every bridge of $G$ has a side with exactly one vertex, $d(x)\ge2$, and $G$ has a
cut vertex.
\item $G$ is $2$-connected and $n\in\{5,6\}$.
\end{enumerate}
In case (d) let $v$ be any cut vertex of $G$. Then $v\ne x$ and $J\neq\varnothing$, and
exactly one of the following holds: $J$ is disconnected and $n\ge7$; $J$ is connected
and $|J|\ge4$; or $2\le|Y|\le4$ and either $J$ is connected or $n\le6$.
\end{lemma}

\begin{proof}
A $2$-connected graph with at least five vertices has no bridge and has minimum degree at
least two. Hence (c) and (e) exclude (a) and (b), and they exclude (d) and each other by
definition. The statements (a), (b) and (d) exclude each other by their wording. Suppose
that neither (a) nor (b) holds. Since $G$ is connected, $d(x)\ge1$, and since (a) fails,
every bridge has a side with exactly one vertex; hence $d(x)\ge2$. If $G$ has a cut
vertex, then (d) holds. Otherwise $G$ is $2$-connected, and (c) or (e) holds.

In case (d) the vertex $x$ is not a cut vertex, because it is eligible. Hence $v\ne x$.
At most one of the at least two neighbours of $x$ is $v$, and the others lie in $J$. If
$J$ is disconnected, then the first alternative holds for $n\ge7$. For $n\le6$ the third
one holds, since $|Y|\ge2$ and at least two vertices, namely $v$ and a vertex of another
component of $G-v$, lie outside $Y$, so that $|Y|\le4$. If $J$ is connected, then the
second alternative holds for $|J|\ge4$, and the third one for $1\le|J|\le3$, where
$2\le|Y|\le4$. The three alternatives exclude each other: a disconnected $J$ is
compatible with the first one only for $n\ge7$ and with the third one only for $n\le6$,
and a connected $J$ is compatible with the second one only for $|J|\ge4$ and with the
third one only for $|J|\le3$.
\end{proof}

\cref{ind:plan} shows where each case is treated. \cref{s:finite} also contains the two
exceptional configurations of triangles that arise in \cref{ind:bridge} and in
\cref{s:smallcut}.

\tabletitle{ind:plan}{The cases of \cref{ind:cases}.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Case & Method & Section\\
\midrule
(a) bridge with two non-trivial sides & joining along the bridge &
  \cref{ind:bridgesec}\\
(b) $x$ is a leaf & star at the neighbour of $x$ & \cref{s:leaf}\\
(c) $2$-connected, $n\ge7$ & non-separating edge, end blocks & \cref{s:twoconnected}\\
(d) cut vertex, $J$ disconnected, $n\ge7$ & decomposition of $Y$ & \cref{s:cuts}\\
(d) cut vertex, $J$ connected, $|J|\ge4$ & decomposition of $Y$ &
  \cref{s:connectedcut}\\
(d) remaining cut cases, $|Y|\le4$ & small $Y$ & \cref{s:smallcut}\\
(e) $2$-connected, $n\in\{5,6\}$ & explicit systems & \cref{s:finite}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Clique constructions}\label{ind:cliques}

We use the notions of \cref{s:units}. Let $v$ be a vertex adjacent to at least one vertex of
an ordered graph $D$ with $v\notin V(D)$, and let $v,D$ be the order of $v+D$ in which $v$
is the smallest vertex. A two-fold unit system on $v,D$ (\cref{branch:unit-system}) has a
path for every start in $\signset(D)$ and for each of two departures $F_1,F_2$. The path at
a departure is non-trivial and starts at $v$, so it is an arm at $v^+$ in the order $v,D$.
The path at a start $s$ of $D$ is an arm at $s$. Every edge lies on exactly two of the
paths, and every vertex, including $v$, is the last vertex of exactly two of them. A strong
double system on $v,D$ (\cref{branch:strong}) is a set of two-fold unit systems on $v,D$
whose terminal matchings form a flexible set. It \emph{ends at} the greatest vertex of the
order $v,D$. By \cref{lem:expose} it is a fully linked double unit on $v,D$.

The next proposition collects the facts about complete graphs that are used in the
induction. Its proof occupies the appendices, \cref{s:dense,s:shortclique,s:doubleclique},
and does not use \cref{th:root}.

\Needspace{5\baselineskip}
\begin{proposition}[Clique constructions]\label{prop:dense}
\begin{enumerate}
\item Let $m\ge4$. The natural order of the graph obtained from the complete graph on
$\{0,1,\ldots,m\}$ by deleting the edge $0m$ is flexible.
\item Let $m\ge4$, let $K$ be a complete graph with $m$ vertices, and add to $K$ a new
vertex $u$ whose set $N$ of neighbours satisfies $\varnothing\ne N\subsetneq V(K)$. The
resulting graph has a flexible order whose smallest vertex is $u$. If $m\in\{4,5\}$, then
any vertex of $V(K)\setminus N$ can be prescribed as the greatest vertex of such an order.
If $m\ge6$ and $E_0$ is a set of pairwise disjoint edges of $K$ with all ends in $N$, then
the graph obtained by deleting $E_0$ also has a flexible order whose smallest vertex is
$u$.
\item Let $K$ be a complete graph with at least three vertices, and let $v\notin V(K)$ be
adjacent to at least two vertices of $K$, one of which is $r$. Then there is a strong
double system on $v,K$ ending at $r$, for a suitable order of $K$. If $v$ is adjacent to
all vertices of $K$ or $|V(K)|=4$, then the order and the strong double system can be
chosen such that the path at $F_1$ visits $r$ in all its members. If $|V(K)|=3$ and $v$ is
adjacent to all vertices of $K$, then they can be chosen such that the paths at $F_1$ and
at $F_2$ begin with the edge $vr$ in all members.
\end{enumerate}
\end{proposition}

\subsection{Bridges with two non-trivial sides}\label{ind:bridgesec}

The following lemma settles case (a) of \cref{ind:cases}.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:bridge}
If $G$ has a bridge both of whose sides have at least two vertices, then $G$ has a
flexible order whose smallest vertex is $x$.
\end{lemma}

\begin{proof}
Let $uv$ be such a bridge, let $D$ and $B$ be its sides, and choose the names such that
$u\in D$ and $v,x\in B$. The graph $G-v$ is disconnected, since $u$ and the vertices of
$B-v$ lie in different components. As $x$ is eligible, $x\ne v$. Let $D^z$ be obtained
from $D$ by adding a leaf $z$ at $u$, and let $B^w$ be obtained from $B$ by adding a leaf
$w$ at $v$. Because $|D|,|B|\ge2$, both graphs have at least three and at most $n-1$
vertices. The graph $B-x$ is connected, since a path of $G-x$ between two vertices of $B$
cannot use the bridge.

If $D$ and $B$ are both triangles, then $n=6$ and $x$ is one of the two vertices of $B$
different from $v$. A flexible order of $G$ with smallest vertex $x$ is given in
\cref{s:barbell}. Assume that this is not the case.

\case{The side of $x$}
If $|B|\ge4$, then $B^w$ is connected with at least five and fewer than $n$ vertices. The
graph $B^w-x$ is connected, because $B-x$ is connected and contains $v$, and $x$ is not
adjacent to $w$. By \eqref{ind:IH} the graph $B^w$ has a flexible order with smallest
vertex $x$. If $B$ is a tree with two or three vertices, then $x$ is a leaf of $B$,
because $B-x$ is connected. Since $x\ne v$, it is also a leaf of the tree $B^w$, which
has a flexible order with smallest vertex $x$ by \cref{lem:trees}. If $B$ is a triangle
with vertices $v,x,b$, we use the order $x,b,v,w$ of $B^w$. It is the reverse of the
order $w,v,b,x$ of \cref{branch:triangle-leaf}.

\case{The other side}
If $|D|\ge4$, then $D^z$ is connected with at least five and fewer than $n$ vertices, and
its leaf $z$ is eligible in it. By \eqref{ind:IH} it has a flexible order with smallest
vertex $z$. If $D$ is a tree with two or three vertices, then such an order exists by
\cref{lem:trees}. If $D$ is a triangle with vertices $u,a,b$, we use the order
$z,u,a,b$ of \cref{branch:triangle-leaf}.

By assumption at most one side is a triangle, so at least one of the two orders is
flexible, and \cref{lem:bridge} applies. It replaces
$w$ in the order of $B^w$ by the order of $D^z$ without $z$ or by its reverse, and the
result is flexible. Its smallest vertex is $x$, because $x$ is the smallest vertex of
$B^w$ and $x\ne w$.
\end{proof}

By \cref{ind:bridge} we may assume from now on that
\begin{equation}\label{ind:bridges}
\text{every bridge of $G$ has a side with exactly one vertex.}
\end{equation}
The next lemma states the form in which this assumption is used.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:contacts}
Assume \eqref{ind:bridges}, and let $v$ be a cut vertex of $G$. Then $v$ has at least two
neighbours in every component of $G-v$ that has more than one vertex.
\end{lemma}

\begin{proof}
Let $C$ be a component of $G-v$. Since $G$ is connected, $v$ has a neighbour in $C$. If
it has only one neighbour $u$ in $C$, then $uv$ is a bridge with the sides $C$ and $G-C$.
The side $G-C$ contains $v$ and a further component of $G-v$, so $C$ has exactly one
vertex by \eqref{ind:bridges}.
\end{proof}

\subsection{Two small strong double systems}\label{s:lower}

We write $L_i$ and $R_i$ for the arms at $i^-$ and $i^+$. The term \emph{exchange between
$u$ and $w$} is used for two-fold unit systems as for systems. Their terminal matchings are
perfect matchings of a finite set of ports, so \cref{lem:exchange} applies to them. Hence a
non-empty set $\mathfrak S$ of two-fold unit systems is a strong double system if, for each
of its members, the exchanges within $\mathfrak S$ connect all vertices of $v+D$.

Squares, diamonds and paws were defined in \cref{s:four}. The first explicit double
system is given on a diamond.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:diamond}
Let $D$ be a triangle, and let $v$ be adjacent to exactly two of its vertices, so that
$v+D$ is a diamond. In the order $0,1,2,3$ with $v=0$, in which $0$ and $3$ are the
non-adjacent vertices, there is a strong double system on $v,D$ in which the arm at
$3^-$ is non-trivial in every member.
\end{lemma}

\begin{proof}
The edges are $01,02,12,13,23$. Put $R_3=3$ and make the following three choices
independently of each other.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Starts & First option & Second option\\
\midrule
$F_1,\ F_2$ & \txt{0132}, \txt{021} & \txt{021}, \txt{0132}\\
$L_1,\ L_2,\ L_3$ & \txt{10}, \txt{20}, \txt{31} & \txt{1}, \txt{20}, \txt{310}\\
$R_1,\ R_2$ & \txt{123}, \txt{2} & \txt{12}, \txt{23}\\
\bottomrule
\end{tabular}
\end{center}
Each word is a path of the diamond and satisfies the sign condition of its start. In both
options the words of the first row use the edges $01,13,23,02,12$ once each, those of the
second row use $01,02,13$ once each, and those of the third row use $12,23$ once each.
Hence every edge lies on exactly two arms. The terminal vertices are $2,1$ in some order
in the first row, $0,0,1$ in some order in the second, and $3,2$ in some order in the
third, and $R_3$ ends at $3$. So every vertex is the terminal vertex of exactly two arms.
The paths at $F_1$, $F_2$ and $3^-$ are non-trivial. So all eight families are two-fold unit
systems.

Changing the option in the first, second and third row is an exchange between $1$ and
$2$, between $0$ and $1$, and between $2$ and $3$, respectively. These exchanges are
available for each of the eight families and connect the four vertices. Hence the set is a
strong double system.
\end{proof}

The second construction is used when a component with four vertices is completely joined
to a cut vertex.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:fourfull}
Let $D$ be a square, a diamond or a paw, and let $v$ be adjacent to all vertices of $D$.
Then there is a strong double system on $v,D$.
\end{lemma}

\begin{proof}
Let $v=1$ and $V(D)=\{2,3,4,5\}$, with the edges of $D$ as in \cref{ind:tabfull}. Put
$L_2=\txt{21}$ and $R_5=\txt{5}$, choose independently
\[
 (L_3,L_4)\in\{(\txt{31},\txt{412}),(\txt{312},\txt{41})\},\qquad
 (R_3,R_4)\in\{(\txt{345},\txt{4}),(\txt{34},\txt{45})\},
\]
and choose one of the two columns of \cref{ind:tabfull} for the four remaining arms,
where the words of $F_1$ and $F_2$ may be interchanged in either column.

\tabletitle{ind:tabfull}{The arms $F_1,F_2,L_5,R_2$ for $v$ adjacent to all of $D$.}
\begin{center}\smalltable
\begin{tabular}{@{}llll@{}}
\toprule
$D$ & Edges of $D$ & First column & Second column\\
\midrule
square & $23,25,34,45$ & \txt{152}, \txt{1543}, \txt{52314}, \txt{23} &
  \txt{152}, \txt{15234}, \txt{5413}, \txt{23}\\
diamond & $23,25,34,35,45$ & \txt{1532}, \txt{1543}, \txt{52314}, \txt{253} &
  \txt{1532}, \txt{15234}, \txt{5413}, \txt{253}\\
paw & $23,34,35,45$ & \txt{1532}, \txt{1543}, \txt{5314}, \txt{23} &
  \txt{1532}, \txt{1534}, \txt{5413}, \txt{23}\\
\bottomrule
\end{tabular}
\end{center}

Each word is a path of $v+D$ and satisfies the sign condition of its start. The arms
outside the table use $12$ twice and each of $13,14,34,45$ once, for each of the four
choices. The four words of each of the six entries of the table use each of $13,14,34,45$
once, each of $15$ and $23$ twice, and each of $25$ and $35$ twice if it is an edge of
$D$. Hence every edge lies on exactly two arms. The terminal vertices of the arms outside
the table are $1,1,2$ for $L_2,L_3,L_4$ and $4,5,5$ for $R_3,R_4,R_5$, each time in some
order. Before the optional interchange, those of $F_1,F_2,L_5,R_2$ are $2,3,4,3$ in the first column and $2,4,3,3$ in the
second. So every vertex is the terminal vertex of exactly two arms. The arms at $F_1$ and
$F_2$ are non-trivial.

The choice for $(L_3,L_4)$ gives an exchange between $1$ and $2$, and the choice for
$(R_3,R_4)$ an exchange between $4$ and $5$. Changing the column, with the word of $F_1$ or
$F_2$ that ends at $2$ kept at its start, is an exchange between $3$ and $4$. Interchanging
the words of $F_1$ and $F_2$ is an exchange between $2$ and $3$ in the first column and
between $2$ and $4$ in the second. For each member of the set these exchanges connect the
five vertices, so the set is a strong double system.
\end{proof}

\subsection{Components with four vertices}\label{s:4cycle}

A connected graph with four vertices is a tree, a square, a paw, a diamond or complete.
The next lemma treats the three graphs in this list that are neither trees nor complete,
when they occur as a component at a cut vertex that does not contain $x$. In part (ii) the
component is a fully linked single unit at $v$ by \cref{branch:single}.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:four}
Assume \eqref{ind:IH}. Let $v$ be a cut vertex of $G$, and let $D$ be a component of
$G-v$ that does not contain $x$, is a square, a paw or a diamond, and contains at least
two neighbours of $v$. Then $n\ge6$ and at least one of the following statements holds.
\begin{enumerate}
\item The vertex $v$ is adjacent to all vertices of $D$, and there is a strong double
system on $v,D$.
\item The graph $v+D$ has a flexible order with smallest vertex $v$, and the arm at $v^+$
is non-trivial in every system on this order.
\item The graph $G$ has a flexible order whose smallest vertex is $x$.
\item $n=6$, the vertex $x$ is a leaf at $v$, and $D$ is a paw with triangle $a,b,c$ and
leaf $d$ at $a$, where $v$ is adjacent to $b$ and $c$ and not adjacent to $a$.
\end{enumerate}
\end{lemma}

\begin{proof}
As $x$ is eligible, $x\ne v$. The vertices $x$ and $v$ lie outside $D$, so $n\ge6$. If $v$
is adjacent to all vertices of $D$, then (i) holds by \cref{ind:fourfull}. Assume that
$v$ is not adjacent to some vertex of $D$.

Suppose that $v+D$ has a vertex $u$ that is adjacent to all others. Then $u\in D$. The
graph $v+D$ is connected and has five vertices, which is fewer than $n$. The vertex $v$ is
eligible in it, because $D$ is connected and $v$ has a non-neighbour in $D$. By
\eqref{ind:IH} there is a flexible order of $v+D$ with smallest vertex $v$. By
\cref{s:universal} every arm of a system on this order whose sign allows it to visit $u$
does so. Since $v<u$, the arm at $v^+$ visits $u$ and is non-trivial. Hence (ii) holds.

Suppose now that no vertex of $v+D$ is adjacent to all others. We select an edge $e$ of
$D$ with an end adjacent to $v$ and denote by $a_1,a_2$ the other two vertices of $D$. We
consider $G'=G-\{a_1,a_2\}$. Contacts of $\{a_1,a_2\}$ in $G'$ are common or exclusive as in
\cref{pair:contacts}. All contacts lie in $\{v\}\cup e$.
\begin{itemize}
\item Let $D$ be a square. Since $D$ is connected and $v$ is adjacent to some but not all
of its vertices, $D$ has an edge $e=pq$ with $p$ adjacent to $v$ and $q$ not adjacent to
$v$. Let $p,q,a_1,a_2$ be the cyclic order of $D$. Then $a_1a_2$ is an edge, $q$ is
exclusive to $a_1$ and $p$ is exclusive to $a_2$. At most the contact $v$ is common.
\item Let $D$ be a diamond with non-adjacent vertices $c,d$ and further vertices $a,b$.
Each of $a$ and $b$ is adjacent to all other vertices of $D$, so by assumption neither is
adjacent to $v$. Hence the neighbours of $v$ in $D$ are $c$ and $d$. Put $e=ac$, $a_1=b$
and $a_2=d$. Then $a_1a_2$ is an edge, $a$ is a common contact, $c$ is exclusive to $a_1$
and $v$ is exclusive to $a_2$.
\item Let $D$ be a paw with triangle $a,b,c$ and leaf $d$ at $a$. The vertex $a$ is
adjacent to all other vertices of $D$, so it is not adjacent to $v$. As $v$ has at least
two neighbours in $D$, it is adjacent to $b$ or $c$. Put $e=bc$, $a_1=a$ and $a_2=d$. Then
$a_1a_2$ is an edge, $b$ and $c$ are exclusive to $a_1$, and $v$, if it is a contact, is
exclusive to $a_2$.
\end{itemize}

We claim that $G$ has a flexible order with smallest vertex $x$ whenever $G'$ has one.
Take such an order of $G'$ and append $a_1$ and $a_2$ in a suitable order. In each case
$a_1$ has an exclusive contact. If the greatest contact is exclusive, then
\cref{lem:pair}(i) applies to the order in which $a_1$ precedes $a_2$. If the greatest
contact is common, then $D$ is a square or a diamond. In both cases there is only one
common contact, and both $a_1$ and $a_2$ have exclusive contacts. The second greatest
contact is therefore exclusive to one of $a_1,a_2$, and \cref{lem:pair}(ii) applies if
this vertex is put last. The smallest vertex of the new order is $x$. This proves the
claim.

It remains to order $G'$. The graph $G'$ is connected, because $G-D$ is connected and an
end of $e$ is adjacent to $v$. The same argument shows that $G'-x$ is connected: the graph
$G-x$ is connected and $D$ is attached to the rest of it only at $v$, so
$(G-x)-D$ is connected and contains $v$. The vertex $x$ is not adjacent to the ends of
$e$. Hence $x$ is eligible in $G'$. If $n\ge7$, then $5\le n-2<n$, and \eqref{ind:IH}
gives a flexible order of $G'$ with smallest vertex $x$. So (iii) holds.

Let $n=6$. Then $V(G)=V(D)\cup\{v,x\}$ and $x$ is a leaf at $v$. If exactly one end $p$ of
$e=pq$ is adjacent to $v$, then $G'$ is the path $xvpq$, whose order $x,v,p,q$ is flexible
by \cref{lem:trees}, and (iii) holds. This is the case for the square by the choice of
$e$, and for the diamond because $a$ is not adjacent to $v$. For the paw it is the case
unless $v$ is adjacent to $b$ and to $c$, and then (iv) holds.
\end{proof}

\subsection{A prescribed leaf}\label{s:leaf}

We now settle case (b) of \cref{ind:cases}. The configuration left open in
\cref{ind:four}(iv) needs one more explicit double system.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:paw}
Let $D$ be a paw with triangle $a,b,c$ and leaf $d$ at $a$, and let $v$ be adjacent to
$b,c,d$ and not adjacent to $a$. Then there is a strong double system on $v,D$ for the
order $b,c,a,d$ of $D$.
\end{lemma}

\begin{proof}
Write $1,2,3,4,5$ for $v,b,c,a,d$. The edges are $12,13,15,23,24,34,45$. Put
$L_4=\txt{4213}$, $L_5=\txt{51}$, $R_5=\txt{5}$, and make the following three choices
independently of each other. In addition the words of $F_1$ and $F_2$ may be interchanged.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Starts & First option & Second option\\
\midrule
$L_2,\ L_3$ & \txt{21}, \txt{32} & \txt{2}, \txt{321}\\
$R_3,\ R_4$ & \txt{345}, \txt{4} & \txt{34}, \txt{45}\\
$F_1,\ F_2,\ R_2$ & \txt{132}, \txt{154}, \txt{243} & \txt{1543}, \txt{1324}, \txt{2}\\
\bottomrule
\end{tabular}
\end{center}
Each word is a path of $v+D$ and satisfies the sign condition of its start. The arms
$L_4,L_5$ use $24,12,13,15$ once each. In both options the first row uses $12,23$ once
each, the second row uses $34,45$ once each, and the third row uses $13,23,15,45,24,34$
once each. Hence every edge lies on exactly two arms. The arms $L_4,L_5,R_5$ end at
$3,1,5$. The terminal vertices are $1,2$ in some order in the first row, $4,5$ in some
order in the second, and $2,3,4$ in some order in the third. So every vertex is the
terminal vertex of exactly two arms, and the arms at $F_1$ and $F_2$ are non-trivial.

The first two rows give an exchange between $1$ and $2$ and one between $4$ and $5$. In
the third row consider first a member of the set with $R_2=\txt{243}$. Interchanging the
words of $F_1$ and $F_2$ is an exchange between $2$ and $4$. One of the two assignments of
\txt{1543} and \txt{1324} to $F_1$ and $F_2$ keeps the terminal vertex $4$ at its start.
With $R_2=\txt{2}$ it is an exchange between $2$ and $3$. For a member with $R_2=\txt{2}$,
interchanging the words of $F_1$ and $F_2$ is an exchange between $3$ and $4$, and one of
the two assignments of \txt{132} and \txt{154} with $R_2=\txt{243}$ is an exchange between
$2$ and $3$. In both situations the exchanges connect $2,3,4$, and together with the first
two rows they connect all five vertices. Hence the set is a strong double system.
\end{proof}

The following proposition completes case (b).

\Needspace{5\baselineskip}
\begin{proposition}\label{ind:leaf}
Assume \eqref{ind:IH} and \eqref{ind:bridges}. If $d(x)=1$, then $G$ has a flexible order
whose smallest vertex is $x$.
\end{proposition}

\begin{proof}
Let $v$ be the neighbour of $x$ and put $J=G-\{x,v\}$, so that $|J|=n-2\ge3$. The vertex
$v$ is a cut vertex, and the components of $G-v$ are $\{x\}$ and the components of $J$.
Since $G$ is connected, every component of $J$ contains a neighbour of $v$. By
\cref{ind:contacts} it contains at least two neighbours of $v$ if it has more than one
vertex. We use the units at $v$ defined in \cref{s:units} and the placements of
\cref{lem:star}. The set $\{x\}$ is a single unit by \cref{branch:flexible-unit}, since
the only order of a graph with one vertex is flexible.

\case{$J$ is connected}
Suppose first that $J$ is a tree or that $J$ is not complete and has at least five
vertices. Then $J$ has a flexible order. This follows from \cref{lem:trees} if $J$ is a
tree with three or four vertices. Otherwise $J$ is not complete and has $n-2\ge5$ vertices,
it has an eligible vertex by \cref{lem:eligible}, and \eqref{ind:IH} applies. We append
$v,x$ to this order. The contacts are the neighbours of $v$ in $J$. There is at least one,
and all of them are exclusive to $v$. By \cref{lem:pair}(i), with $a=v$ and $b=x$, the
order $J,v,x$ is flexible. Its reverse has the smallest vertex $x$.

Suppose next that $J$ is complete. Since $|J|\ge3$ and $v$ has at least two neighbours in
$J$, \cref{prop:dense}(iii) gives a strong double system on $v,J$, and by \cref{lem:expose}
$J$ is a fully linked double unit. We place $\{x\}$ on the left of $v$ and $J$ on the
right. The order $x,v,J$ is flexible by \cref{lem:star}(iii).

In the remaining case $J$ is connected with four vertices, has a cycle and is not
complete. So $J$ is a square, a paw or a diamond, $n=6$, and \cref{ind:four} applies with
$D=J$. If (i) of that lemma holds, then $J$ is a fully linked double unit by
\cref{lem:expose}, and $x,v,J$ is flexible by \cref{lem:star}(iii). If (ii) holds, then
$J$ is a single unit at $v$ by \cref{branch:single}, and $x,v,J$ is flexible by
\cref{lem:star}(i) with one place on each side. If (iii) holds, there is nothing to prove.

Suppose that (iv) holds, with the notation used there. If $v$ is adjacent to $d$, then $J$
is a fully linked double unit by \cref{ind:paw,lem:expose}, and the order $x,v,b,c,a,d$ is
flexible by \cref{lem:star}(iii). If $v$ is not adjacent to $d$, consider first the graph
$G-d$. The vertex $v$ is adjacent to exactly two vertices of the triangle $a,b,c$, namely
$b$ and $c$. By \cref{ind:diamond} there is a strong double system for the order $v,b,c,a$
in which the arm at $a^-$ is always non-trivial. By \cref{lem:star}(iii) the order
$x,v,b,c,a$ is flexible. In the systems constructed there every arm at a start $s$ of a
unit begins with the path of the unit system at $s$, as stated after
\cref{branch:composition}. So the systems on $x,v,b,c,a$ with a non-trivial arm at $a^-$
form a flexible set. By \cref{lem:extreme}, applied with $t=a$ and the leaf $d$, the order
$x,v,b,c,a,d$ is flexible.

\case{$J$ is disconnected}
Every component $C$ of $J$ has at most $n-3$ vertices. We assign to $C$ a unit at $v$ or
finish the proof directly, as follows.
\begin{enumerate}[label=\textnormal{(\arabic*)}]
\item If $|C|=1$, or if $C$ is a tree with three or four vertices, or if $C$ is not
complete and has at least five vertices, then $C$ has a flexible order. In the second case
this is \cref{lem:trees}, and in the third case it follows from \cref{lem:eligible} and
\eqref{ind:IH}, since $5\le|C|<n$. So $C$ is a single unit by \cref{branch:flexible-unit}.
\item If $|C|=2$, then both vertices of $C$ are adjacent to $v$, and $C$ is a bare double
(\cref{branch:bare}).
\item If $C$ is complete with at least three vertices, then it contains at least two
neighbours of $v$. It is a fully linked double unit by \cref{prop:dense}(iii) and
\cref{lem:expose}.
\item If $C$ is a square, a paw or a diamond, we apply \cref{ind:four} with $D=C$. Since
$J$ has a further component, $n\ge7$, and part (iv) does not occur. If (iii) holds, the
proof is finished. In case (i) the component is a fully linked double unit by
\cref{lem:expose}, and in case (ii) it is a single unit by \cref{branch:single}.
\end{enumerate}
These cases cover all connected graphs $C$. So we may assume that every component of $J$
is a single or a double unit, where every double unit is bare or fully linked. We count a
single unit as one place and a double unit as two places. Let $N$ be the total number of
places, including the place of $\{x\}$. As $J$ has at least two components, $N\ge3$. In
each of the following placements $\{x\}$ is the first unit on the left of $v$, so that $x$
is the smallest vertex.
\begin{itemize}
\item Let $N\ge6$. On the left we place $\{x\}$, followed by one double unit if there is
one, and by two single units otherwise. In the latter case there are at least five single
units besides $\{x\}$. All other units are placed on the right. There are three places on
the left and $N-3\ge3$ on the right, and \cref{lem:star}(ii) applies.
\item Let $N=3$. Then $J$ has two components, both of which are single units. We place
$\{x\}$ on the left and the other two units on the right, and \cref{lem:star}(ii) applies
with one and two places.
\item Let $N=4$. The components of $J$ occupy three places and there are at least two of
them, so there is a single unit among them. We place $\{x\}$ and this unit on the left.
The remaining two places are on the right, and \cref{lem:star}(i) applies.
\item Let $N=5$, and suppose that some component of $J$ is a single unit. We place $\{x\}$
and this unit on the left. The remaining three places belong to three single units or to a
single and a double unit. We place them on the right, with the double unit last if there
is one. The first unit on the right is then single, and \cref{lem:star}(ii) applies with
two and three places.
\item Let $N=5$, and suppose that no component of $J$ is a single unit. Then $J$ has
exactly two components, both of which are double units. We place $\{x\}$ and one of them
on the left and the other one on the right, and \cref{lem:star}(v) applies.
\end{itemize}
In all cases the resulting order of $G$ is flexible and has the smallest vertex $x$.
\end{proof}

\section{The 2-connected case}\label{s:twoconnected}

This section treats case (c) of \cref{ind:cases}. The result is the following proposition.

\Needspace{5\baselineskip}
\begin{proposition}\label{ind:twoconn}
Assume \eqref{ind:IH}. If $G$ is $2$-connected and $n\ge7$, then $G$ has a flexible order
whose smallest vertex is $x$.
\end{proposition}

Throughout the section let $G$ be $2$-connected with $n\ge7$, and put
\[
  H=G-x,\qquad Y=N(x),\qquad Z=V(H)\setminus Y .
\]
Then $H$ is connected with $n-1\ge6$ vertices, $|Y|\ge2$, and $Z\ne\varnothing$ because
$x$ is eligible. The proposition follows from \cref{ind:Htwo} if $H$ is $2$-connected and
from \cref{ind:Hcut} if $H$ has a cut vertex.

Both parts repeatedly append two vertices, the greater of which is $x$. The next lemma
records this step.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:append}
Let $y,z\in Y$ be distinct and non-adjacent. Suppose that $H-y$ and $H-\{y,z\}$ are
connected, that $z$ has a non-neighbour in $H$ other than $y$ and $z$, and that $y$ has a
neighbour in $Z$. Then $G$ has a flexible order whose smallest vertex is $x$.
\end{lemma}

\begin{proof}
The graph $H-y$ is connected with $n-2\ge5$ vertices, and $z$ is eligible in it. By
\eqref{ind:IH} it has a flexible order with greatest vertex $z$. We append $y,x$ to this
order and apply \cref{lem:pair}(i) with $a=y$ and $b=x$. These vertices are adjacent. A
neighbour of $y$ in $Z$ is a contact exclusive to $y$. The greatest vertex $z$ is adjacent
to $x$ and not to $y$, so it is the last contact and is exclusive to $x$. Hence the new
order of $G$ is flexible, and its reverse has the smallest vertex $x$.
\end{proof}

\subsection{Deletion leaving a 2-connected graph}\label{ind:Htwosec}

We call an edge of $H$ \emph{mixed} if it has one end in $Y$ and the other in $Z$. The
following lemma provides a mixed edge whose ends can be placed directly after $x$.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:nonsep}
Let $H$ be a $2$-connected graph whose vertex set is the disjoint union of non-empty sets
$Y$ and $Z$. Then $H$ has an edge $yz$ with $y\in Y$ and $z\in Z$ such that $H-\{y,z\}$ is
connected.
\end{lemma}

\begin{proof}
Since $H$ is connected, it has a mixed edge. Suppose that $H-\{y,z\}$ is disconnected for
every mixed edge $yz$. Among all mixed edges $yz$ and all components of $H-\{y,z\}$ choose
an edge $yz$ and a component $C$ with $|C|$ minimum. Every component of $H-\{y,z\}$
contains a neighbour of $y$ and a neighbour of $z$, since otherwise $y$ or $z$ would be a
cut vertex of $H$.

Suppose that $C$ contains both ends of a mixed edge $y'z'$. The vertices $y$ and $z$ are
adjacent, and every component of $H-\{y,z\}$ other than $C$ contains a neighbour of $y$.
So the vertices outside $C$ induce a connected subgraph of $H-\{y',z'\}$. As
$H-\{y',z'\}$ is disconnected, it has a component that is contained in
$C\setminus\{y',z'\}$ and is smaller than $C$, a contradiction.

Hence $V(C)$ is contained in $Y$ or in $Z$. One of $y,z$ lies in the other set. Denote it
by $s$ and the other one by $s'$. The vertex $s$ has a neighbour $c$ in $C$, and $sc$ is a
mixed edge. Every component of $H-\{y,z\}$ other than $C$ contains a neighbour of $s'$, so
the vertices outside $V(C)\cup\{s\}$ induce a connected subgraph of $H-\{s,c\}$. As
$H-\{s,c\}$ is disconnected, it has a component contained in $C-c$, which is again smaller
than $C$, a contradiction.
\end{proof}

With this lemma we treat the first half of the $2$-connected case.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:Htwo}
If $H$ is $2$-connected, then $G$ has a flexible order whose smallest vertex is $x$.
\end{lemma}

\begin{proof}
Let $U$ be the set of vertices of $Z$ that have a neighbour in $Y$, and put
$W=Z\setminus U$. Since $H$ is connected, $U\ne\varnothing$. We call a vertex
\emph{universal} if it is adjacent to all other vertices of $H$.

\case{Some vertex of $U$ is not universal}
We first find a mixed edge $yz$ with $z\in U$ not universal and $H-\{y,z\}$ connected,
where $y\in Y$. If no vertex of $U$ is universal, we take the edge from \cref{ind:nonsep};
its end in $Z$ belongs to $U$. If $U$ contains a universal vertex $u_0$, let $z\in U$ be a
vertex that is not universal, and let $y$ be a neighbour of $z$ in $Y$. Then $u_0$ is a
vertex of $H-\{y,z\}$ adjacent to all others, so this graph is connected.

Put $R=H-\{y,z\}$. Then $|R|=n-3\ge4$. The vertices $x,y,z$ form an induced path, because
$x$ is not adjacent to $z$, and the order $x,y,z$ is flexible by \cref{lem:trees}. The
graph $z+R$ has $n-2\ge5$ vertices. It is connected, since $R$ is connected and $z$ has
degree at least two in the $2$-connected graph $H$ and thus a neighbour in $R$. A
non-neighbour of $z$ in $H$ is different from $y$ and lies in $R$. Hence $z$ is eligible
in $z+R$, and \eqref{ind:IH} gives a flexible order $z,R$ of this graph. The greatest
vertex of the order $x,y,z$ with a neighbour in $R$ is $z$. By \cref{lem:greatest} the
order $x,y,z,R$ of $G$ is flexible.

From now on every vertex of $U$ is universal.

\case{A vertex of $Y$ with a non-neighbour in $Y$ and a second non-neighbour}
Suppose that $z\in Y$ is not adjacent to $a\in Y$ and not adjacent to a further vertex of
$H$. We apply \cref{ind:append} with $y=a$. A vertex $u\in U$ is universal and belongs to
$Z$. It lies in $H-a$ and in $H-\{a,z\}$, so both graphs are connected, and it is a
neighbour of $a$ in $Z$. The other hypotheses hold by assumption.

From now on every vertex of $Y$ that has a non-neighbour in $Y$ has no other
non-neighbour in $H$.

\case{$W=\varnothing$}
Then $Z=U$ consists of universal vertices. Hence every pair of non-adjacent vertices of
$H$ is contained in $Y$, and by the last assumption these pairs are pairwise disjoint. So
$H$ arises from a complete graph with $n-1\ge6$ vertices by deleting pairwise disjoint
edges with ends in $Y$. Since $\varnothing\ne Y\subsetneq V(H)$, \cref{prop:dense}(ii)
with $u=x$, $N=Y$ and $m=n-1$ gives a flexible order of $G$ with smallest vertex $x$.

\case{$W\ne\varnothing$}
No vertex of $W$ has a neighbour in $Y$. So every vertex of $Y$ has a non-neighbour in
$W$, and by the last assumption it has none in $Y$. Hence $Y$ induces a complete graph.
The set $U$ separates $Y$ from $W$ in the $2$-connected graph $H$, so $|U|\ge2$. Choose
$y\in Y$, $u\in U$ and $w\in W$. The vertices $x,y,u,w$ form an induced path in this order,
since $x$ has no neighbour in $Z$ and $y$ has none in $W$.

Suppose that $n\ge8$. Put $R=H-\{y,u,w\}$, so that $|R|=n-4\ge4$. The set $R$ contains a
vertex of $U$, which is adjacent to all other vertices of $R$ and to $w$. Hence $R$ and
$w+R$ are connected. The set $R$ also contains a vertex of $Y$, which is not adjacent to
$w$. So $w$ is eligible in $w+R$, a graph with $n-3\ge5$ vertices, and by \eqref{ind:IH}
there is a flexible order $w,R$. The order $x,y,u,w$ is flexible by \cref{lem:trees}, and
$w$ is its greatest vertex with a neighbour in $R$. By \cref{lem:greatest} the order
$x,y,u,w,R$ is flexible.

Suppose that $n=7$. Then $|Y|+|U|+|W|=6$ with $|Y|,|U|\ge2$ and $|W|\ge1$, so
$(|Y|,|U|,|W|)$ is $(2,3,1)$, $(3,2,1)$ or $(2,2,2)$. Let $y'\in Y\setminus\{y\}$ and
$u'\in U\setminus\{u\}$. We claim that the graph $G_5=G-\{y',u'\}$ has a flexible order
with smallest vertex $x$ and greatest vertex $w$. Given this, the greatest vertex $w$ of
the order is adjacent to $u'$, and $w,u',y'$ is an induced path in this order, because
$u'$ is universal and $w$ is not adjacent to $y'$. Its order is flexible by
\cref{lem:trees}. By \cref{lem:greatest} the order $G_5,u',y'$ is flexible, and its
smallest vertex is $x$. We prove the claim in each case, with $Y=N(x)$ and the
adjacencies in $H$ described above.
\begin{itemize}
\item $(2,3,1)$. Let $u_1$ be the third vertex of $U$. In $G_5$ the vertex $x$ is a leaf
at $y$, and $y,u,u_1,w$ induce a diamond in which $y$ and $w$ are not adjacent. By
\cref{ind:diamond} and \cref{lem:expose} the triangle $u,u_1,w$ is a fully linked double
unit at $y$ in the order $u,u_1,w$. By \cref{lem:star}(iii) the order $x,y,u,u_1,w$ is
flexible.
\item $(3,2,1)$. Let $y_1$ be the third vertex of $Y$. In $G_5$ the vertex $w$ is a leaf
at $u$, and $x,y,y_1,u$ induce a diamond in which $x$ and $u$ are not adjacent. As in the
preceding case, with $w,u,x$ in the roles of $x,y,w$, the order $w,u,y,y_1,x$ is flexible.
Its reverse is $x,y_1,y,u,w$.
\item $(2,2,2)$ with $W=\{w,w'\}$ and $w,w'$ not adjacent. Then $G_5-x$ is a star with
centre $u$ and leaves $y,w,w'$. It has a flexible order with smallest vertex $y$ and
greatest vertex $w$ by \cref{lem:trees}. In every system on this order the arm at $y^+$ is
non-trivial. Indeed, the arm at $y^-$ is trivial, because $y$ is the smallest vertex. If
the arm at $y^+$ were trivial too, then no other arm would end at the leaf $y$. No arm
contains $y$ as an inner vertex, so the edge $yu$ would lie on no arm, a contradiction.
By the reversed form of \cref{lem:extreme}, the leaf $x$ at $y$ can be inserted
immediately before $y$. This gives a flexible order of $G_5$ with smallest vertex $x$ and
greatest vertex $w$.
\item $(2,2,2)$ with $W=\{w,w'\}$ and $ww'$ an edge. Then $G_5$ consists of the edge $xy$
and the triangle $u,w,w'$, joined by the bridge $yu$. The path $x,y$ with an additional
leaf $w^*$ at $y$ has the flexible order $x,y,w^*$ by \cref{lem:trees}. For the triangle
with an additional leaf $z^*$ at $u$ we use the order $z^*,u,w',w$ of
\cref{branch:triangle-leaf}. By
\cref{lem:bridge} we may replace $w^*$ by $u,w',w$, and the order $x,y,u,w',w$ is
flexible.
\end{itemize}
This proves the claim and the lemma.
\end{proof}

\subsection{Deletion creating a cut vertex}\label{ind:Hcutsec}

We now suppose that $H$ has a cut vertex. A \emph{block} of $H$ is a maximal connected
subgraph without a cut vertex of its own, so a bridge with its ends is a block. An
\emph{end block} is a block that contains exactly one cut vertex of $H$. A connected graph
with a cut vertex has at least two end blocks. Its non-cut vertices lie in exactly one
block each. If $B$ is an end block with cut vertex $c$, then $B-c$ is a component of
$H-c$; its vertices are called the \emph{inner vertices} of $B$, and they have no
neighbours in $H$ outside $B$.

Let $c$ be a cut vertex of $H$. Since $G-c$ is connected, every component of $H-c$
contains a neighbour of $x$. In particular
\begin{equation}\label{ind:endblocks}
\text{every end block of $H$ has an inner vertex in $Y$.}
\end{equation}

One graph with eight vertices is treated separately. The order that is needed for its
subgraph on four vertices is flexible only in the relaxed sense of \cref{lem:four}.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:eight}
Let $G$ have the vertices $w,p,t,q,y,a,b,x$. Suppose that $\{p,t,q\}$ and $\{y,a,b\}$
induce triangles, that $w$ is adjacent to $t$ and $y$, that $x$ is adjacent to all vertices
except $w$, and that there are no further edges except possibly $yt$. Then the order
$w,p,t,q,y,a,b,x$ is flexible.
\end{lemma}

\begin{proof}
Let $D$ be the subgraph induced by $w,p,t,q$, in this order. We verify the hypotheses of
\cref{lem:kfour} other than the flexibility of $D$. The vertices $y,a,b,x$ are pairwise
adjacent, and $a$ and $b$ have no neighbours in $D$. The vertex $w$ is adjacent to $y$ and
not to $x$. The greatest vertex $q$ of $D$ is adjacent to $x$ and not to $y$, so it is the
last contact and is exclusive to $x$.

The edges of $D$ are $wt,pt,pq,tq$. So $D$ is the paw of \cref{lem:four}, where the labels
$0,1,2,3$ correspond to $w,p,t,q$. By the last statement of that lemma there is a flexible
set $\mathfrak S$ of families that satisfy the conditions on systems on $D$, except that the
path at $p^+$ may be any path of $D$ with first vertex $p$. We show that $\mathfrak S$ is
accepted by all schemes in the proof of \cref{lem:kfour}. At the contacts $w$, $t$ and $q$
the paths of the members of $\mathfrak S$ are arms at $w^+$, $t^+$ and $q^+$, and these are
accepted by every scheme as in \cref{pair:combine}(i). The contact $p$ is exclusive to $x$
and is not the last contact, and the only smaller contact $w$ is exclusive to $y$. By
\cref{pair:relaxed}(iii), with $y,x$ in the roles of $a,b$, the start $p^+$ is fed in all
these schemes by $x^-$ with the word $xp$. For every path $Q$ of $D$ with first vertex $p$
the word $(xp)Q$ is a path, all of whose vertices other than $x$ are smaller than $x$. So it
is an arm at $x^-$, and $Q$ is accepted at $p^+$. By \cref{pair:relaxed} the order
$w,p,t,q,y,a,b,x$ of $G$ is flexible.
\end{proof}

We can now complete the proof of \cref{ind:twoconn}.

\Needspace{5\baselineskip}
\begin{lemma}\label{ind:Hcut}
If $H$ has a cut vertex, then $G$ has a flexible order whose smallest vertex is $x$.
\end{lemma}

\begin{proof}
We distinguish whether some vertex of $Y$ with a neighbour in $Z$ is a non-cut vertex
of~$H$.

\case{A non-cut vertex $y\in Y$ of $H$ has a neighbour in $Z$}
The vertex $y$ lies in exactly one block of $H$, so there is an end block $B$ that does not
contain $y$. Let $c$ be the cut vertex of $H$ in $B$, and let $z\in Y$ be an inner vertex
of $B$, which exists by \eqref{ind:endblocks}. The neighbours of $z$ in $H$ lie in $B$, so
$z$ is not adjacent to $y$. The graph $H-y$ is connected. We show that $H-\{y,z\}$ is
connected. As $B$ is a block, $B-z$ is connected, and it contains $c$. A vertex of $H-y$
outside $B$ is joined to $c$ by a path of $H-y$. The part of this path up to its first
vertex in $B$ avoids $z$, and this first vertex is $c$, since inner vertices of $B$ have no
neighbours outside $B$. Hence $H-\{y,z\}$ is connected.

If $z$ has a non-neighbour in $H$ other than $y$ and $z$, then \cref{ind:append} applies.
Suppose that $z$ is adjacent to all vertices of $H-y$ other than itself. Since the
neighbours of $z$ lie in $B$, we have $V(H)=V(B)\cup\{y\}$. The inner vertices of $B$ have
no neighbour outside $B$, so $y$ is a leaf of $H$ at $c$. The vertex $y$ has a neighbour in
$Z$, hence $c\in Z$. The block $B$ has $n-2\ge5$ vertices and is $2$-connected, so $c$ is
the only cut vertex of $H$. Since $B$ is connected, $z\in Y$ and $c\in Z$, there is an edge
$y'z'$ of $B$ with $y'\in Y$ and $z'\in Z$. We apply \cref{ind:append} with $y'$ in place
of $y$ and $y$ in place of $z$. The vertices $y'$ and $y$ belong to $Y$. They are not
adjacent, because $y'\ne c$. As $y'\neq c$, the graph $H-y'$ is connected, and it remains
connected after the deletion of its leaf $y$. The leaf $y$ has a non-neighbour in $H$ other
than $y$ and $y'$, since $|V(H)|\ge6$. Finally $y'$ has the neighbour $z'$ in $Z$.

From now on every vertex of $Y$ that has a neighbour in $Z$ is a cut vertex of $H$.

\case{The sets $K_y$}
Let $W$ be a component of the subgraph of $H$ induced by $Z$, and let $C$ be the set of
vertices of $Y$ with a neighbour in $W$. No vertex of $W$ is adjacent to $x$, so $C$
separates $W$ from $x$ in $G$. Since $G$ is $2$-connected, $|C|\ge2$. For $y\in C$ let
$D_y$ be the component of $H-y$ that contains $W$, and put $K_y=H-V(D_y)$. By assumption
$y$ is a cut vertex of $H$. So $K_y$ consists of $y$ and at least one further component of
$H-y$, each of which contains a neighbour of $y$. Hence $K_y$ is connected with at least
two vertices, and all edges of $H$ between $K_y$ and $D_y$ are incident with $y$.

Let $t\in C$ with $t\ne y$. The vertex $y$ has a neighbour in $W$, so $y\in D_t$ and
$y\notin K_t$. The graph $K_t$ is connected, avoids $y$ and contains the vertex $t$, which
has a neighbour in $W$. Hence $V(K_t)\subseteq V(D_y)$. In particular the sets $V(K_y)$ for
$y\in C$ are pairwise disjoint, they are disjoint from $W$, and
$V(W)\cup(C\setminus\{y\})\subseteq V(D_y)$.

\case{Some $K_y$ is not a triangle and $|D_y|\ge4$}
The graph $x+D_y$ is connected, because $x$ is adjacent to the vertices of
$C\setminus\{y\}\ne\varnothing$ in the connected graph $D_y$. It has at least five vertices
and fewer than $n$. The vertex $x$ is eligible in it, since $D_y$ is connected and $x$ has
no neighbour in $W$. By \eqref{ind:IH} there is a flexible order $x,D_y$. Let $h$ be its
greatest vertex with a neighbour in $K_y$. As $y$ has a neighbour in $W$, some vertex of
$D_y$ has a neighbour in $K_y$, so $h\ne x$. The only neighbour of $h$ in $K_y$ is $y$.
Thus $h+K_y$ is the graph $K_y$ with an additional leaf $h$ at $y$. If $|K_y|\ge4$, this
graph is connected with at least five vertices, and with fewer than $n$ because
$|D_y|\ge4$. Its leaf $h$ is eligible, and \eqref{ind:IH} gives a flexible order with
smallest vertex $h$. If $|K_y|\le3$, then $K_y$ is a tree with two or three vertices, and
$h+K_y$ is a tree with three or four vertices with leaf $h$. It has a flexible order with
smallest vertex $h$ by \cref{lem:trees}. In both cases \cref{lem:greatest} appends $K_y$ to
$x,D_y$ and gives a flexible order of $G$ with smallest vertex $x$.

\case{Reduction to triangles}
Choose $y\in C$ with $|K_y|$ minimum. Since $|C|\ge2$ and $W$ is non-empty,
$2|K_y|\le|V(H)|-1=n-2$. Hence $|D_y|=n-1-|K_y|\ge n/2>3$, so $|D_y|\ge4$. If $K_y$ is not
a triangle, the preceding case applies. If $K_y$ is a triangle, then for every
$t\in C\setminus\{y\}$ the graph $D_t$ contains $K_y$ and $W$, so $|D_t|\ge4$, and the
preceding case applies if $K_t$ is not a triangle. So we may assume that $K_y$ is a
triangle for every $y\in C$.

Let $y\in C$ and $V(K_y)=\{y,a,b\}$. Then $\{a,b\}$ is the vertex set of a component of
$H-y$. Since $G-y$ is connected, $a$ or $b$ belongs to $Y$. Neither $a$ nor $b$ is a cut
vertex of $H$. If exactly one of them belonged to $Y$, then it would be a non-cut vertex of
$H$ in $Y$ with a neighbour in $Z$, contrary to our assumption. Hence $a,b\in Y$.

\case{All $K_y$ are triangles, $n\ge9$}
Let $y,t\in C$ be distinct, let $V(K_y)=\{y,a,b\}$, and let $z$ be a vertex of $K_t$ other
than $t$. The graph $D_y$ is connected with $n-4\ge5$ vertices. It contains $K_t$, and the
neighbours of $z$ in it are the other two vertices of the triangle $K_t$. As these are
adjacent, $D_y-z$ is connected, and $z$ has a non-neighbour in $D_y$. So $z$ is eligible in
$D_y$, and by \eqref{ind:IH} there is a flexible order of $D_y$ with greatest vertex $z$.

We append $y,a,b,x$ by \cref{lem:kfour}. These vertices induce a complete graph, since
$y,a,b\in Y$. The vertices $a$ and $b$ have no neighbours in $D_y$. A neighbour of $y$ in
$W$ is not adjacent to $x$, so $y$ has an exclusive contact. The greatest vertex $z$ of
$D_y$ belongs to $Y$ and is not adjacent to $y$, so it is the last contact and is exclusive
to $x$. Hence the order $D_y,y,a,b,x$ of $G$ is flexible. Its reverse has the smallest
vertex $x$.

\case{All $K_y$ are triangles, $n\le8$}
The graph $H$ contains the disjoint triangles $K_y$ and $K_t$ for distinct $y,t\in C$ and
the non-empty set $W$, so $|V(H)|\ge7$ and $n=8$. Hence $C=\{y,t\}$ and $W$ has a single
vertex $w$. Let $V(K_y)=\{y,a,b\}$ and $V(K_t)=\{t,p,q\}$. All edges of $H$ that leave
$K_y$ are incident with $y$, and those that leave $K_t$ are incident with $t$. So the edges
of $H$ outside the two triangles are $wy$, $wt$ and possibly $yt$. The vertex $x$ is
adjacent to $y,a,b,t,p,q$ and not adjacent to $w$. This is the graph of \cref{ind:eight},
which gives a flexible order with greatest vertex $x$. Its reverse has the smallest vertex
$x$.
\end{proof}

\begin{proof}[Proof of \cref{ind:twoconn}]
The graph $H$ is connected and has at least six vertices. If it has no cut vertex, it is
$2$-connected, and the assertion is \cref{ind:Htwo}. Otherwise it is \cref{ind:Hcut}.
\end{proof}

\section{Traversing the branch of the prescribed vertex}\label{s:cuts}

This section and the next two treat the graphs with a cut vertex in the inductive
proof of \cref{th:root}. We keep the notation of \cref{ind:setup}: $n\ge5$, the graph $G$
is connected and has $n$ vertices, $x$ is an eligible vertex of $G$, and \eqref{ind:IH}
holds, to which we refer as the \emph{induction hypothesis}. By \cref{s:induction} we may
assume that
\begin{equation}\label{cuts:eq-standing}
  d(x)\ge 2,\quad\text{and every bridge of $G$ has a side with exactly one vertex.}
\end{equation}
Let $v$ be a cut vertex of $G$. Since $G-x$ is connected, $x\ne v$. Let $Y$ be the vertex
set of the component of $G-v$ that contains $x$, and put
\[
J=Y\setminus\{x\},\qquad B=V(G)\setminus Y,\qquad W=B\setminus\{v\},\qquad H=G-x .
\]
We use the same letters for the subgraphs induced by these sets. The set $W$ is nonempty
because $v$ is a cut vertex, and $J$ is nonempty because $d(x)\ge2$. We shall use the
following three consequences.
\begin{enumerate}[label=\textnormal{(C\arabic*)},ref=\textnormal{(C\arabic*)}]
\item\label{cuts:C1} The graph $B$ is connected, $|B|\ge2$, and every neighbour of a vertex
of $W$ lies in $B$. In particular no vertex of $Y$ is adjacent to a vertex of $W$.
\item\label{cuts:C2} Every component of $J$ contains a neighbour of $x$, because $Y$ is
connected, and a neighbour of $v$, because $H$ is connected.
\item\label{cuts:C3} If $c$ is a cut vertex of $G$ and $C$ is a component of $G-c$ with at
least two vertices, then $c$ has at least two neighbours in $C$. Otherwise the edge from
$c$ to its only neighbour in $C$ would be a bridge both of whose sides have at least two
vertices. In particular $v$ has at least two neighbours in $Y$.
\end{enumerate}

For a vertex $u$ and a set or subgraph $D$ not containing $u$, the \emph{contacts of $u$
in $D$} are the neighbours of $u$ in $D$, and $u$ is \emph{complete to} $D$ if every
vertex of $D$ is a contact of $u$. If $D_1,\dots,D_k$ are disjoint ordered graphs or
single vertices, then the \emph{order} $D_1,\dots,D_k$ is the order of their union in
which every vertex of $D_i$ precedes every vertex of $D_j$ for $i<j$ and which agrees with
the given order on every $D_i$. An ordered graph written in this way always carries all
edges of $G$ between its vertices.

A flexible order of $G$ with $x$ as greatest vertex gives one with $x$ as smallest
vertex by reversal. The aim of this section is to find such an order when $J$ is
disconnected and $n\ge7$ (\cref{cuts:disconnected}). The auxiliary results
\cref{cuts:glue,cuts:sweep,cuts:stack,cuts:twomarks,cuts:singleton} hold without
these two restrictions and are used again in \cref{s:connectedcut,s:smallcut}, where
$J$ is connected or $n\le6$.

\subsection{Double systems and links}\label{cuts:s:double}

Several constructions replace the two starts at $v$ by two positive starts, as in the
two-fold unit systems of \cref{branch:unit-system}. In this section we use the following
names for them.

\Needspace{5\baselineskip}
\begin{definition}[Double systems]\label{cuts:def-double}
Let $Q$ be a nonempty ordered graph and let $v$ be a vertex outside $Q$ with a neighbour
in $Q$. A \emph{double system} on the order $v,Q$ is a two-fold unit system $\Sigma$ on
$v,Q$. We write $F$ and $G$ for its departures, so that its ports are $F$, $G$ and the
starts of $Q$, and its terminal matching $A(\Sigma)$ pairs two ports whose paths end at the
same vertex. The order $v,Q$ is \emph{strongly double} if the set of all double systems on
it is a strong double system in the sense of \cref{branch:strong}, that is, if their
terminal matchings form a flexible set.

Let $x$ be the greatest vertex of $Q$ and let $vx$ be an edge. The order $v,Q$ is strongly
double \emph{with one mark} if the double systems $\Sigma$ in which $\Sigma_F$ visits $x$
already form a flexible set. It is strongly double \emph{with two marks} if this holds for
the double systems in which both $\Sigma_F$ and $\Sigma_G$ begin with the edge $vx$.
\end{definition}

A set of systems that contains a flexible set is flexible. Hence the order $v,Q$ is
strongly double if and only if there is a strong double system on $v,Q$. The paths
$\Sigma_F$ and $\Sigma_G$ are nontrivial paths that start at the smallest vertex $v$, so
they are arms at $v^+$ and do not end at $v$, and the positive arms at the vertices of $Q$
avoid $v$. Hence the two ports whose arms end at $v$ are negative starts of vertices of
$Q$. They are the \emph{arrivals} of $\Sigma$.

The combination of several sets of systems follows one pattern, which we describe now.
Let a set $P$ of ports be the disjoint union of groups $S_1,\dots,S_k$, and let $L$ be a
set of disjoint pairs of ports of $P$. The pairs in $L$ are called \emph{links}, the ports
in them \emph{artificial}, and the set $S$ of the remaining ports is assumed to be
nonempty. For a perfect matching $A$ of $P$ let $A/L$ be the matching of $S$ induced by
$A$ after contracting $L$, as in \cref{lem:contract}. Thus $q,q'\in S$ are paired in $A/L$
if $(P,A\sqcup L)$ has a path
\begin{equation}\label{cuts:chain}
q=q_0,\,q_1,\,q_2,\dots,q_{2m+1}=q',
\end{equation}
in which $q_{2i}q_{2i+1}\in A$ and $q_{2i-1}q_{2i}\in L$. The next lemma chooses the
matchings in all groups together.

\Needspace{5\baselineskip}
\begin{lemma}[Linked groups]\label{cuts:linked}
Let $P=S_1\sqcup\dots\sqcup S_k$, $L$ and $S$ be as above, let $\mathcal A_i$ be a set of
perfect matchings of $S_i$, and let $M$ be a perfect matching of $S$. Suppose that one of
the following holds.
\begin{enumerate}
\item Every $\mathcal A_i$ is flexible, and the graph on $\{1,\dots,k\}$ in which $i$ and
$j$ are adjacent whenever $M\cup L$ has a pair between $S_i$ and $S_j$ is connected.
\item $k=2$, the set $\mathcal A_2$ is flexible, $|S_1|\ge4$, and there are ports $i,d$ of
$S_1$ such that $\mathcal A_1$ closes every perfect matching of $S_1$ that does not contain
$\{i,d\}$. Moreover $M\cup L$ pairs $d$ with a port of $S_2$, and it pairs a port of
$S_1\setminus\{i,d\}$ with a port of $S_2$.
\end{enumerate}
Then there are $A_i\in\mathcal A_i$ such that, for $A=A_1\cup\dots\cup A_k$, the multigraph
$(P,A\sqcup L)$ has no cycle and $A/L$ closes $M$.
\end{lemma}

\begin{proof}
By \cref{lem:choices} in case (i) and by \cref{lem:conditional} in case (ii) there are
$A_i\in\mathcal A_i$ whose union $A$ closes the perfect matching $M\cup L$ of $P$. Since
$\Gamma(A,M\cup L)=\Gamma(M\cup L,A)$, the assertion follows from \cref{lem:contract}, in
which $S$, $L$, $A$ and $M$ play the roles of $S_1$, $B$, $M$ and $A_1$.
\end{proof}

If all sets $\mathcal A_i$ are flexible and $L$ alone connects the groups, then
\cref{cuts:linked}(i) applies to every $M$, so the matchings $A/L$ form a flexible set.
This is how the lemma is used most often.

We often cut the pair of ports whose paths end at $v$ and continue the two paths
separately, by \cref{lem:split}. When this lemma is applied to the terminal matchings of a
set of double systems, $\{\gamma_A,\delta_A\}$ is always the pair of arrivals. More precisely, we then choose one
double system for every matching in the set, so that arrivals are assigned to matchings. We
proceed in the same way for other families of paths with exactly two paths that end at $v$.

\subsection{Extending an order beyond the cut vertex}\label{cuts:s:glue}

We now reduce our task to one component at a cut vertex. The vertices outside this
component are treated once and for all by the next two lemmas. The first one supplies
orders in which a new leaf is extreme.

\Needspace{5\baselineskip}
\begin{lemma}[A new leaf]\label{cuts:leaf-order}
Let $K$ be a connected graph with $2\le|V(K)|\le n-2$ that is not a triangle, and let
$K'$ be obtained from $K$ by adding a new vertex $w$ and one edge from $w$ to a vertex
of $K$. Then $K'$ has a flexible order with smallest vertex $w$ and a flexible order
with greatest vertex $w$.
\end{lemma}

\begin{proof}
It suffices to find one of the two orders, since the reverse of a flexible order is
flexible. If $|V(K)|\ge4$, then $K'$ is a connected graph with at least five and at most
$n-1$ vertices, $K'-w=K$ is connected, and $w$ has only one neighbour. Hence $w$ is
eligible in $K'$, and the induction hypothesis applies. If $|V(K)|\le3$, then $K$ is a
tree, because it is connected and not a triangle. So $K'$ is a tree with three or four
vertices, $w$ is one of its leaves, and $K'$ has another leaf. The assertion follows
from \cref{lem:trees}.
\end{proof}

The second lemma is the form of \cref{lem:glue} that we use. It is stated for an
arbitrary cut vertex $c$, since we shall sometimes replace $v$ by another one. For a
component $D$ of $G-c$ with a given order, $c,D$ denotes the order of the graph induced by
$\{c\}\cup V(D)$ in which $c$ is the smallest vertex. We say that the order $c,D$
\emph{gives a fully linked single unit} if the set of all systems on $c,D$ whose arm at
$c^+$ is nontrivial is flexible; by \cref{branch:single} these systems then form a fully
linked single unit on $c,D$.

\Needspace{5\baselineskip}
\begin{lemma}[Cut gluing]\label{cuts:glue}
Let $c$ be a cut vertex of $G$ and let $D$ be a component of $G-c$ with at least two
vertices. Let an order of $D$ be given, and suppose that one of the following holds.
\begin{enumerate}
\item The order of $D$ is flexible.
\item The order $c,D$ gives a fully linked single unit.
\item The order $c,D$ is strongly double.
\end{enumerate}
Then $G$ has a flexible order in which the vertices of $D$ are greater than all others
and appear in the given order. In particular, for $c=v$ and an order of $D=Y$ with
greatest vertex $x$, the graph $G$ has a flexible order with greatest vertex $x$.
\end{lemma}

\begin{proof}
Put $K=G-V(D)$. This graph is connected and contains $c$ and at least one other vertex.
It has at most $n-2$ vertices, and $K$ and the graph induced by $\{c\}\cup V(D)$ have only
the vertex $c$ in common, with no other edges between $K$ and $D$. The three hypotheses
are the conditions (i), (ii) and (iii) of \cref{lem:glue}. If $K$ is not a triangle, then
by \cref{cuts:leaf-order} the graph obtained from $K$ by adding a leaf $w$ at $c$ has a
flexible order with greatest vertex $w$, and \cref{lem:glue} gives the assertion. If $K$
is a triangle, the assertion is the last part of \cref{lem:glue}. The additional
requirement in (i), that $c$ have two neighbours in $D$, is satisfied by \ref{cuts:C3}.
\end{proof}

\subsection{Two sweeps with a common last neighbour}\label{s:sweep}

We now construct a strongly double order in which all contacts of $v$ and of $x$ in a
graph $J$ are used one after another. The contacts of $x$ are treated in increasing order
by positive arms that pass through $x$. The contacts of $v$ are treated in decreasing order
by negative arms that pass through $v$. If an arm of the new system is a concatenation
$Q\Sigma_t$ of a path $Q$ and the arm $\Sigma_t$ of a given system, we say that the start of
$Q$ \emph{feeds} the start $t$. The next lemma allows, besides flexible orders, the three
orders of \cref{lem:four}.

\Needspace{5\baselineskip}
\begin{lemma}[Two sweeps]\label{cuts:sweep}
Let $J$ be an ordered graph with greatest vertex $j$, and let $v,x$ be two adjacent
vertices outside $J$, both adjacent to $j$ and each with at least one further contact in
$J$. Suppose that
\begin{enumerate}
\item the order of $J$ is flexible, or
\item $J$ is a square, a paw or a diamond with four vertices, ordered as in
\cref{lem:four}, and $v$ and $x$ are complete to $J$.
\end{enumerate}
Then the order $v,J,x$ is strongly double with one mark. More precisely, the double systems
in which the arm at $F$ begins with the edge $vx$ form a flexible set.
\end{lemma}

\begin{proof}
Write the contacts other than $j$ as
\[
N_J(x)\setminus\{j\}=\{t_1<\dots<t_s\},\qquad N_J(v)\setminus\{j\}=\{u_1>\dots>u_r\},
\]
where $r,s\ge1$. Let $\Sigma$ be a system on $J$. We make two further choices. The first is
an option $\mathrm A$ or $\mathrm B$. The second is a bijection $\rho$ from the set
\[
R=\{u_r^-,\dots,u_1^-,x^-,j^-\}
\]
of \emph{sources} to the set $\{\eta',\eta'',e_r,\dots,e_1\}$ of \emph{targets}, where
\begin{equation}\label{cuts:row}
\rho(u_i^-)\in\{\eta',\eta'',e_r,\dots,e_{i+1}\}\qquad(1\le i\le r).
\end{equation}
The target $\eta'$ or $\eta''$ means that the arm stops at $v$, and $e_m$ means that it
feeds $u_m^-$.

\subhead{The arms}
The positive starts of the contacts of $x$, the starts at $x$ and $j$ and the ports $F,G$
receive the following paths. For both options
\[
\Phi_F=vxt_1\,\Sigma_{t_1^+},\qquad
\Phi_{t_i^+}=t_ixt_{i+1}\,\Sigma_{t_{i+1}^+}\ (1\le i<s),\qquad
\Phi_{x^+}=x .
\]
The arm $\Sigma_{j^+}$ is trivial because $j$ is the greatest vertex of $J$. The other
paths depend on the option. In the last two rows $Q_{x^-}$ and $Q_{j^-}$ are initial
segments that end at $v$.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Path & Option $\mathrm A$ & Option $\mathrm B$\\
\midrule
$\Phi_{t_s^+}$ & $t_sxj\,\Sigma_{j^+}=t_sxj$ & $t_sx$\\
$\Phi_{j^+}$ & $jx$ & $\Sigma_{j^+}=j$\\
$\Phi_G$ & $vj\,\Sigma_{j^-}$ & $vxj\,\Sigma_{j^-}$\\
$Q_{x^-}$ & $xv$ & $xjv$\\
$Q_{j^-}$ & $jv$ & $jv$\\
\bottomrule
\end{tabular}
\end{center}
Put $Q_{u_i^-}=u_iv$. For a source $b\in R$ let
\[
\Phi_b=Q_b\ \text{ if }\rho(b)\in\{\eta',\eta''\},\qquad
\Phi_b=Q_b\,vu_m\,\Sigma_{u_m^-}\ \text{ if }\rho(b)=e_m .
\]
All other starts of vertices of $J$ keep their arms in $\Sigma$.

\subhead{Paths and signs}
The arm $\Sigma_{t_{i+1}^+}$ consists of $t_{i+1}$ and larger vertices of $J$. As
$t_i<t_{i+1}$ and $v,x\notin J$, the words $\Phi_F$ and $\Phi_{t_i^+}$ are paths whose
vertices after the first are greater than the first. The same holds for the three positive
words $t_sxj$, $t_sx$ and $jx$. The words $vj\Sigma_{j^-}$ and $vxj\Sigma_{j^-}$ are paths,
because $\Sigma_{j^-}$ lies in $J$, and they are arms at $v^+$, because $v$ is the smallest
vertex. The arm $\Sigma_{u_m^-}$ consists of $u_m$ and smaller vertices of $J$. If
$b=u_i^-$ feeds $u_m^-$, then $m>i$ by \eqref{cuts:row}, so $u_m<u_i$ and $\Phi_b$ is an arm
at $u_i^-$. If $b\in\{x^-,j^-\}$ feeds $u_m^-$, then the vertices of $Q_b$ belong to
$\{x,j,v\}$ and $u_m<j$, so $\Phi_b$ is an arm at $b$. The arms $\Phi_F$ and $\Phi_G$ are
nontrivial, and $\Phi_F$ begins with $vx$.

\subhead{Edges}
In the new family the arm $\Sigma_{t_i^+}$ occurs in $\Phi_F$ or $\Phi_{t_{i-1}^+}$, the arm
$\Sigma_{j^-}$ in $\Phi_G$, the arm $\Sigma_{u_m^-}$ in the arm of the source $\rho^{-1}(e_m)$,
and every other arm of $\Sigma$ is kept, where $\Sigma_{j^+}$ has no edges. So every edge
of $J$ is used twice. The edge $xt_i$ is used once by the arm that feeds $t_i^+$ and once at
the beginning of $\Phi_{t_i^+}$. The edge $vu_m$ is used once in $Q_{u_m^-}$ and once by the
source that feeds $u_m^-$. For the remaining edges the uses are as follows.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Edge & Option $\mathrm A$ & Option $\mathrm B$\\
\midrule
$vx$ & $\Phi_F,\ Q_{x^-}$ & $\Phi_F,\ \Phi_G$\\
$vj$ & $\Phi_G,\ Q_{j^-}$ & $Q_{x^-},\ Q_{j^-}$\\
$xj$ & $\Phi_{t_s^+},\ \Phi_{j^+}$ & $\Phi_G,\ Q_{x^-}$\\
\bottomrule
\end{tabular}
\end{center}

\subhead{Terminal vertices}
We describe the terminal matching with the help of three groups of ports. The first group
$S_J$ consists of disjoint copies of the starts of $J$, with matching $A(\Sigma)$.
For fixed feeders we use the following names. The copies of $t_1^+$,
$t_{i+1}^+$ for $1\le i<s$, and $j^-$ stand for $F$, $t_i^+$ and $G$,
respectively. The copies of $j^+,u_1^-,\dots,u_r^-$ are artificial,
and every other copy stands for its original start. The
second group is $T=\{t_s^+,j^+,x^+,e_0\}$, with the matching
\[
A_{\mathrm A}=\{\{t_s^+,e_0\},\{x^+,j^+\}\}\quad\text{or}\quad
A_{\mathrm B}=\{\{j^+,e_0\},\{x^+,t_s^+\}\}
\]
according to the option. The third group is $R\cup\{e_1,\dots,e_r\}$. Its matching $A_\rho$
contains $\{b,e_m\}$ whenever $\rho(b)=e_m$, and it contains the pair of the two sources
that are mapped to $\eta'$ and $\eta''$. The set $L$ of links consists of the pair of $e_0$
and the name $j^+$ and of the pairs of $e_m$ and the name $u_m^-$ for $1\le m\le r$. The ports
outside the links are exactly the ports $F$, $G$ and the starts of $J$ and $x$.

Along a path \eqref{cuts:chain} every link leads from a target to the name that is fed, and
the arm of the feeding start ends where the local arm of this name ends. Hence two ports
that are paired in $(A(\Sigma)\cup A_{\mathrm A}\cup A_\rho)/L$, or in the corresponding
matching for option $\mathrm B$, have arms with the same terminal vertex. At $x$ exactly the
two arms of the pair of $T$ that contains $x^+$ end. At $v$ exactly the two arms with targets
$\eta',\eta''$ end. At a vertex of $J$ exactly two arms end, since two arms of $\Sigma$ end
there and each of them is either kept or replaced by the arm that feeds it. In option
$\mathrm A$ the name $j^+$ is fed by $t_s^+$, and in option $\mathrm B$ it is fed by $j^+$
itself. Thus $\Phi$ is a double system on $v,J,x$ with the matching just described.

\subhead{Exterior matchings}
Let $M$ be a perfect matching of the ports of the double systems on $v,J,x$. Choose the
option such that the pair of $T$ that contains $x^+$, which is $\{x^+,j^+\}$ or
$\{x^+,t_s^+\}$, does not belong to $M$, and let $A_T$ be the matching of $T$ for this
option. The port $e_0$ is linked to a port outside $T$. Therefore a cycle of
$A_T\sqcup(M\cup L)$ contained in $T$ would consist of the two ports of the pair that
contains $x^+$, and this is excluded by the choice of the option. By \cref{lem:contract} it
is enough to find $A(\Sigma)$ and $A_\rho$ whose union closes $N=(M\cup L)/A_T$. The pairs
$\{e_m,u_m^-\}$ with $1\le m\le r$ do not meet $T$, so they belong to $N$.

The matchings $A_\rho$ form a flexible set. To see this, list the sources as
$u_r^-,\dots,u_1^-,x^-,j^-$ and the targets as $\eta',\eta'',e_r,\dots,e_1$. By
\eqref{cuts:row} the source $u_i^-$, which is in position $r+1-i$, may be mapped to the
first $r+2-i$ targets. The sources $x^-$ and $j^-$ may be mapped to all $r+2$ targets. This
is the situation of \cref{lem:lists} for a single row whose targets are the ports
$e_r,\dots,e_1$ and the two copies $\eta',\eta''$ of the stop $v$, and $A_\rho$ is the matching
of this row. So exchanges connect the row at every admissible $\rho$, and by
\cref{lem:rows}(ii) the set of the matchings $A_\rho$ is flexible.

In case (i) the two groups $S_J$ and $R\cup\{e_1,\dots,e_r\}$ have flexible sets of matchings
and are connected by the pair $\{e_1,u_1^-\}$ of $N$, so \cref{lem:choices} gives the
required union. In case (ii) the vertices of $J$ are $0,1,2,3$ with $j=3$ and
$u_1,u_2,u_3=2,1,0$. By \cref{lem:four} the systems on $J$ close every perfect matching that
does not contain one particular pair, which is
\[
\{0^-,1^-\},\qquad\{0^-,3^-\},\qquad\{1^-,2^-\}
\]
for the square, the paw and the diamond, respectively. Each of these pairs contains one of
the names $0^-,1^-,2^-$, which $N$ pairs with ports of the other group, and at least one of
these three names lies outside the pair. Hence \cref{lem:conditional} applies with the
group $S_J$ of eight ports and gives the required union.
\end{proof}

\subsection{Inserting further components between $v$ and $x$}\label{s:stack}

Suppose now that $vx$ is an edge and that $J$ is disconnected. We call the components of
$J$ \emph{pieces}. The orders that we construct have the form $v,D_1,\dots,D_l,P,x$, where
$D_1,\dots,D_l,P$ are the pieces. The pieces $D_1,\dots,D_l$ are traversed by two paths that
enter them from $v$ and one path that enters them from $x$. The following definition
describes what these paths have to achieve in the union $K$ of the lower pieces.

\Needspace{5\baselineskip}
\begin{definition}[Relays]\label{cuts:def-relay}
Let $K$ be a nonempty ordered graph and let $v,x$ be two vertices outside $K$ that both
have contacts in $K$. Let $t$ be the greatest contact of $x$ in $K$ and put $\tau=t^+$. Let
$\alpha,\beta,\varphi$ be three further ports. A \emph{relay} on $K$ is a family $\Lambda$ of
paths, indexed by $\{u^-,u^+:u\in V(K)\}\cup\{\alpha,\beta,\varphi\}$, with the following
properties.
\begin{enumerate}
\item $\Lambda_\alpha$ and $\Lambda_\beta$ start at $v$, $\Lambda_\varphi$ is nontrivial and
starts at $x$, and all other vertices of these three paths lie in $K$.
\item For $u\in V(K)$ the path $\Lambda_{u^\pm}$ is an arm at $u^\pm$ in the order $v,K,x$,
and $\Lambda_\tau$ ends at $x$.
\item Every edge of $K$ and every edge between $\{v,x\}$ and $K$ lies on exactly two of the
paths, and the edge $vx$, if present, lies on none of them.
\item Every vertex of $\{v\}\cup V(K)$ is the terminal vertex of exactly two of the paths
other than $\Lambda_\tau$.
\end{enumerate}
The \emph{ports} of the relay are the indices other than $\tau$, and its terminal matching
$A(\Lambda)$ pairs two ports whose paths end at the same vertex. The ordered graph $K$ is
\emph{relayed} if the set of terminal matchings of its relays is flexible.
\end{definition}

A relay has $2|K|+2$ ports, and by (iv) the paths of all of them end in $\{v\}\cup V(K)$.
Property (iii) holds automatically for the edge $vx$, as (i) and (ii) show: the paths at
$\alpha,\beta$ and the negative arms avoid $x$, and the others avoid $v$.

The next lemma lists the pieces for which relays are available. The letters (a) to (d)
are used in the rest of the section.

\Needspace{5\baselineskip}
\begin{lemma}[Relays on one piece]\label{cuts:single}
Let $D$ be an ordered graph and let $v,x\notin D$ be two vertices with contacts in $D$. Then
$D$ is relayed in each of the following cases.
\begin{enumerate}[label=\textnormal{(\alph*)}]
\item The order of $D$ is flexible. This includes a single vertex.
\item The order $v,D$ of the graph induced by $\{v\}\cup V(D)$ is flexible.
\item $D$ is a triangle, and its smallest vertex is the only contact of $v$ in $D$.
\item The order $v,D$ is strongly double.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $t_1<\dots<t_k$ be the contacts of $x$ and $i_1>\dots>i_r$ the contacts of $v$ in $D$.
Then $k,r\ge1$ and $\tau=t_k^+$. Let $\Sigma$ be a system on $D$ in case (a), a system on
$v,D$ in cases (b) and (c), and a double system on $v,D$ in case (d). In all cases the
positive arms of the vertices of $D$ lie in $D$. We define
\[
\Lambda_\varphi=xt_1\,\Sigma_{t_1^+},\qquad
\Lambda_{t_m^+}=t_mxt_{m+1}\,\Sigma_{t_{m+1}^+}\ (1\le m<k),\qquad
\Lambda_\tau=t_kx,
\]
and $\Lambda_{u^+}=\Sigma_{u^+}$ for every vertex $u\in V(D)$ that is no contact of $x$.
Since $\Sigma_{t_{m+1}^+}$ consists of $t_{m+1}>t_m$ and larger vertices of $D$, these words
are paths and satisfy (i) and (ii) of \cref{cuts:def-relay}. Every arm $\Sigma_{t_m^+}$ occurs
once, and every edge $xt_m$ is used twice, once before $\Sigma_{t_m^+}$ and once at the
beginning of $\Lambda_{t_m^+}$. The port that feeds $t_m^+$ ends where $\Sigma_{t_m^+}$ ends.
We identify the name $t_m^+$ of a start for $\Sigma$ with the port that feeds it, that is,
with $\varphi$ for $m=1$ and with the port $t_{m-1}^+$ for $m\ge2$. This accounts for all
positive starts of $D$ other than $\tau$, and for $\varphi$. We turn to the negative starts
and to $\alpha,\beta$.

\case{(d)} Put $\Lambda_\alpha=\Sigma_F$, $\Lambda_\beta=\Sigma_G$ and
$\Lambda_{u^-}=\Sigma_{u^-}$ for $u\in V(D)$. All properties of a relay follow from those of
the double system $\Sigma$, and $A(\Lambda)$ is $A(\Sigma)$ up to the names of the ports.
Hence $D$ is relayed.

\case{(a)} Let $\{\lambda,\mu\}=\{\alpha,\beta\}$, in one of the two possible ways. Put
\[
\Lambda_\lambda=vi_1\,\Sigma_{i_1^-},\quad \Lambda_\mu=v,\quad
\Lambda_{i_m^-}=i_mvi_{m+1}\,\Sigma_{i_{m+1}^-}\ (1\le m<r),\quad
\Lambda_{i_r^-}=i_rv,
\]
and $\Lambda_{u^-}=\Sigma_{u^-}$ for every $u\in V(D)$ that is no contact of $v$. Since
$i_{m+1}<i_m$ and the vertices of $\Sigma_{i_{m+1}^-}$ are at most $i_{m+1}$, these words are
paths with the required signs. Every edge $vi_m$ is used twice and every arm of $\Sigma$
once. The paths that end at $v$ are those of $\mu$ and $i_r^-$, and every vertex of $D$ is
the terminal vertex of two paths as in $\Sigma$. So $\Lambda$ is a relay.

For the terminal matching we use a group with the names of the starts of $D$ and the
matching $A(\Sigma)$, and the group $\{\alpha,\beta,p,i_r^-\}$ with one of the matchings
\begin{equation}\label{cuts:fourports}
\{\{\alpha,p\},\{\beta,i_r^-\}\},\qquad \{\{\beta,p\},\{\alpha,i_r^-\}\}
\end{equation}
for $\lambda=\alpha$ and $\lambda=\beta$, respectively. In the first group the name
$i_{m+1}^-$ stands for the port $i_m^-$ that feeds it, for $1\le m<r$, and the name $i_1^-$ is
artificial and linked to $p$. Then $A(\Lambda)$ is the matching induced after contracting
this link. The first group is flexible by assumption and the second one because its two
matchings are different. As the link joins the groups, $D$ is relayed by
\cref{cuts:linked}(i).

\case{(b) and (c)} Again let $\{\lambda,\mu\}=\{\alpha,\beta\}$. Put
$\Lambda_\lambda=\Sigma_{v^+}$, $\Lambda_\mu=v$ and $\Lambda_{u^-}=\Sigma_{u^-}$ for
$u\in V(D)$. The arm $\Sigma_{v^-}$ is trivial because $v$ is the smallest vertex, and it is
replaced by the trivial path of $\mu$. Hence all properties of a relay hold. We use the
group with the names of the starts of $v$ and $D$ and the matching $A(\Sigma)$, and the group
$\{\alpha,\beta,p,q\}$ with the matching $\{\{\lambda,p\},\{\mu,q\}\}$. The links are
$\{p,v^+\}$ and $\{q,v^-\}$. If $\{v^-,b\}\in A(\Sigma)$ with $b\ne v^+$, then $\mu$ is paired
with $b$ after contracting the links, and both end at $v$. If $\{v^-,v^+\}\in A(\Sigma)$, then
$\lambda$ is paired with $\mu$, and both paths are the trivial path $v$. Every other pair is
inherited from $A(\Sigma)$ with $\lambda$ in the place of $v^+$. So $A(\Lambda)$ is the
matching induced after contracting the two links. In case (b) \cref{cuts:linked}(i) shows
that $D$ is relayed.

In case (c) let $c$ be the smallest vertex of $D$. The graph induced by $\{v\}\cup V(D)$ is a
triangle with a leaf $v$ at $c$, in the order $v,c,a,b$ of \cref{branch:triangle-leaf}. By
that lemma its systems close every perfect matching of the eight starts that does not
contain $\{c^+,v^+\}$. We apply \cref{cuts:linked}(ii) with $i=c^+$ and $d=v^+$. The port
$v^+$ is linked to $p$, and $v^-\notin\{i,d\}$ is linked to $q$. Hence $D$ is relayed.
\end{proof}

The name $c^+$ in the last paragraph stands for the port that feeds $c^+$ if $c$ is a contact
of $x$, and for $c^+$ itself otherwise. This does not affect the argument. The next lemma
puts relays on top of each other.

\Needspace{5\baselineskip}
\begin{lemma}[Composition of relays]\label{cuts:compose}
Let $K_1$ and $K_2$ be disjoint relayed ordered graphs with respect to the same vertices
$v,x$, and suppose that there are no edges between $K_1$ and $K_2$. Then the order $K_1,K_2$
is relayed.
\end{lemma}

\begin{proof}
Let $\Lambda^i$ be a relay on $K_i$. We mark its additional ports and the start $\tau$ by the
index $i$. Let $\{\gamma,\delta\}$ be the pair of $A(\Lambda^2)$ whose paths end at $v$. The
path $\Lambda^2_{\varphi_2}$ and the positive arms avoid $v$, so $\gamma$ and $\delta$ belong
to $\{\alpha_2,\beta_2\}$ or are negative starts of vertices of $K_2$. After naming them in one
of the two possible ways, let
\[
\Lambda_\gamma=\Lambda^2_\gamma\,\Lambda^1_{\alpha_1},\qquad
\Lambda_\delta=\Lambda^2_\delta\,\Lambda^1_{\beta_1},\qquad
\Lambda_{\tau_1}=\Lambda^1_{\tau_1}\,\Lambda^2_{\varphi_2},\qquad
\Lambda_{\varphi}=\Lambda^1_{\varphi_1},
\]
and let all other starts of $K_1$ and $K_2$ and the ports $\alpha=\alpha_2$ and
$\beta=\beta_2$ keep their paths if they have not been assigned one yet. The greatest contact
of $x$ is the one in $K_2$, so $\tau=\tau_2$.

The two parts of $\Lambda_\gamma$ have only $v$ in common, since the first lies in
$\{v\}\cup K_2$ and the second in $\{v\}\cup K_1$. If $\gamma$ is a negative start of $K_2$,
then all vertices of $\{v\}\cup K_1$ are smaller than its origin, so $\Lambda_\gamma$ is an arm
at $\gamma$. If $\gamma\in\{\alpha_2,\beta_2\}$, then $\Lambda^2_\gamma$ starts and ends at $v$
and is trivial, so $\Lambda_\gamma=\Lambda^1_{\alpha_1}$. The same holds for $\delta$. The two
parts of $\Lambda_{\tau_1}$ lie in $K_1\cup\{x\}$ and $\{x\}\cup K_2$, and all vertices of the
second part are greater than the origin of $\tau_1$. So (i) and (ii) of
\cref{cuts:def-relay} hold. Every path of the two relays has been used once, which gives
(iii). At a vertex of $K_1$ or $K_2$ two paths end as before, where $\gamma$, $\delta$ and
$\tau_1$ end where $\alpha_1$, $\beta_1$ and $\varphi_2$ ended. At $v$ the two paths end that
ended there in $\Lambda^1$, with $\gamma$ and $\delta$ in the places of $\alpha_1$ and
$\beta_1$. Hence $\Lambda$ is a relay.

Apply \cref{lem:split} to the terminal matchings of the relays on $K_2$ with the pair
$\{\gamma,\delta\}$ and two new ports $p,q$. This gives a flexible set. The terminal matching
of $\Lambda$ is obtained from such a matching and $A(\Lambda^1)$ by contracting the links
$\{p,\alpha_1\}$ and $\{q,\beta_1\}$ and by writing $\tau_1$ for $\varphi_2$ and $\varphi$ for
$\varphi_1$. The links join the two groups. By \cref{cuts:linked}(i) the order $K_1,K_2$ is
relayed.
\end{proof}

By induction, the order $D_1,\dots,D_l$ is relayed whenever $D_1,\dots,D_l$ are pieces of the
types in \cref{cuts:single}. We now place a relayed graph below a strongly double order.

\Needspace{5\baselineskip}
\begin{lemma}[Stacking]\label{cuts:stack}
Let $v,Q$ be a strongly double order with one mark, and let $x$ be the greatest vertex of
$Q$. Let $K$ be a relayed ordered graph disjoint from $Q\cup\{v\}$, and suppose that $x$ is
the only vertex of $Q$ with neighbours in $K$. Then the order $v,K,Q$ is strongly double
with one mark.
\end{lemma}

\begin{proof}
Let $\Sigma$ be a double system on $v,Q$ whose arm $\Sigma_F$ visits $x$, and write
$\Sigma_F=UU'$, where $U$ ends and $U'$ starts at $x$. Let $\Lambda$ be a relay on $K$ and let
$\gamma,\delta$ be the arrivals of $\Sigma$, named in one of the two possible ways. Put
\[
\Phi_F=U\Lambda_\varphi,\qquad \Phi_\tau=\Lambda_\tau U',\qquad
\Phi_\gamma=\Sigma_\gamma\Lambda_\alpha,\qquad \Phi_\delta=\Sigma_\delta\Lambda_\beta ,
\]
$\Phi_u=\Lambda_u$ for the other starts $u$ of $K$, and $\Phi_u=\Sigma_u$ for $G$ and the
other starts $u$ of $Q$.

The path $U$ lies in $\{v\}\cup Q$ and $\Lambda_\varphi$ in $\{x\}\cup K$, so $\Phi_F$ is a
path. It is an arm at $v^+$ because $v$ is the smallest vertex, and it is nontrivial and
visits $x$. The path $\Lambda_\tau$ lies in $K\cup\{x\}$, and $U'$ lies in $Q$, which is
greater than $K$. So $\Phi_\tau$ is an arm at $\tau$. The arrival $\gamma$ is a negative
start of a vertex of $Q$, the path $\Sigma_\gamma$ lies in $\{v\}\cup Q$, and
$\Lambda_\alpha$ lies in $\{v\}\cup K$, all of whose vertices are smaller than the origin of
$\gamma$. So $\Phi_\gamma$ is an arm at $\gamma$, and $\Phi_\delta$ is an arm at $\delta$ for the
same reason. Every path of $\Sigma$ and $\Lambda$ has been used once, and by
\cref{cuts:def-relay}(iii) every edge of the graph induced by $\{v\}\cup K\cup Q$ is used
twice. At every vertex of $Q$ two paths end as in $\Sigma$, with $\tau$ in the place of $F$.
At every vertex of $\{v\}\cup K$ two paths end as in $\Lambda$, with $F,\gamma,\delta$ in the
places of $\varphi,\alpha,\beta$. Hence $\Phi$ is a double system.

By \cref{lem:split} the matchings that arise from the matchings $A(\Sigma)$ by splitting the
pair of arrivals with two new ports $p,q$ form a flexible set. The matching $A(\Phi)$ is
obtained from such a matching and $A(\Lambda)$ by contracting the links $\{p,\alpha\}$ and
$\{q,\beta\}$ and by writing $\tau$ for the port $F$ of $\Sigma$ and $F$ for $\varphi$. The
links join the two groups, so \cref{cuts:linked}(i) gives the assertion.
\end{proof}

For a two-vertex piece complete to $v$, both the piece and its union with
$v$ are complete, so neither has a flexible order by \cref{s:universal}.
In every double system the two negative starts of the piece must be
the two arrivals and hence form a fixed pair. Thus none of the cases
of \cref{cuts:single} applies. The next lemma inserts such pieces with
the help of two marks.

\Needspace{5\baselineskip}
\begin{lemma}[Inserting an edge]\label{cuts:twomarks}
Let $v,Q$ be a strongly double order with two marks, and let $x$ be the greatest vertex of
$Q$. Let $ab$ be an edge disjoint from $Q\cup\{v\}$ such that $v$ and $x$ are adjacent to both
$a$ and $b$ and no other vertex of $Q$ is adjacent to $a$ or $b$. Then the order $v,a,b,Q$ is
strongly double with two marks.
\end{lemma}

\begin{proof}
Let $\Sigma$ be a double system on $v,Q$ with $\Sigma_F=vx\,U_F$ and $\Sigma_G=vx\,U_G$, where
$U_F$ and $U_G$ start at $x$. Name the arrivals of $\Sigma$ in one of the two possible ways as
$\gamma,\delta$, let $\{\lambda,\mu\}=\{F,G\}$ and $\{\nu,\nu'\}=\{F,G\}$, each in one of the
two possible ways, and put
\begin{align*}
\Phi_\gamma&=\Sigma_\gamma\,vba, & \Phi_\delta&=\Sigma_\delta, & \Phi_{b^-}&=bva, &
\Phi_{a^-}&=av,\\
\Phi_\lambda&=vxab, & \Phi_\mu&=vx\,U_\nu, & \Phi_{a^+}&=axb, & \Phi_{b^+}&=bx\,U_{\nu'} .
\end{align*}
All other starts of $Q$ keep their arms.

The arm $\Sigma_\gamma$ lies in $\{v\}\cup Q$ and its origin is greater than $a$ and $b$, so
$\Phi_\gamma$ is an arm at $\gamma$. The words $bva$ and $av$ are arms at $b^-$ and $a^-$, and
$vxab$, $vxU_\nu$, $axb$ and $bxU_{\nu'}$ are arms at $v^+$, $v^+$, $a^+$ and $b^+$, because
$v<a<b<Q$ and $U_\nu,U_{\nu'}$ lie in $Q$. Both $\Phi_F$ and $\Phi_G$ begin with $vx$. The edges
inside $\{v\}\cup Q$ are used as in $\Sigma$. In particular $vx$ is used by $\Phi_F$ and
$\Phi_G$. The other edges are used as follows: $ab$ by $\Phi_\gamma,\Phi_\lambda$; $va$ by
$\Phi_{b^-},\Phi_{a^-}$; $vb$ by $\Phi_\gamma,\Phi_{b^-}$; $xa$ by $\Phi_\lambda,\Phi_{a^+}$;
and $xb$ by $\Phi_{a^+},\Phi_{b^+}$. The arms that end at $a$ are those of $\gamma,b^-$, at $b$
those of $\lambda,a^+$, and at $v$ those of $\delta,a^-$. At a vertex of $Q$ two arms end as in
$\Sigma$, with $\mu$ and $b^+$ in the places of $\nu$ and $\nu'$. Hence $\Phi$ is a double
system.

For the terminal matching consider two disjoint groups, using distinct
copies of $F,G$ in the two groups. The first one contains the ports of $\Sigma$
together with $a^-$ and $b^-$. Its matching is obtained from $A(\Sigma)$ by replacing the pair
$\{\gamma,\delta\}$ by $\{\gamma,b^-\}$ and $\{\delta,a^-\}$. By \cref{lem:split} the set of
these matchings is flexible. The second group is $\{F,G,a^+,b^+,f,g\}$ with the matching
\[
\{\{\lambda,a^+\},\{\mu,o\},\{b^+,o'\}\},
\]
where $\{o,o'\}=\{f,g\}$, and $o=f$ if and only if $\nu=F$. The links join $f$ and $g$ to the
ports $F$ and $G$ of the first group, respectively. Then $A(\Phi)$ is the matching induced
after contracting the two links. In the second group, interchanging $\lambda$ and $\mu$
changes exactly the pairs $\{\lambda,a^+\}$ and $\{\mu,o\}$, and interchanging $o$ and $o'$
changes exactly the pairs $\{\mu,o\}$ and $\{b^+,o'\}$. By \cref{lem:exchange} its four
matchings form a flexible set. The links join the groups, and \cref{cuts:linked}(i) gives
the assertion.
\end{proof}

The last construction has a single vertex $j$ above the relayed graph. The triangle $vjx$
itself has no strongly double order, so the relay and the triangle are treated together.

\Needspace{5\baselineskip}
\begin{lemma}[A single vertex on top]\label{cuts:singleton}
Let $vjx$ be a triangle and let $K$ be a relayed ordered graph with respect to $v,x$, disjoint
from $\{v,j,x\}$, such that $j$ has no neighbours in $K$. Then the order $v,K,j,x$ is
strongly double.
\end{lemma}

\begin{proof}
Let $\Lambda$ be a relay on $K$. Let $\{\lambda,\mu\}=\{F,G\}$ in one of the two possible ways,
and choose an option $\mathrm A$ or $\mathrm B$. Put
\[
\Phi_\lambda=vx\,\Lambda_\varphi,\qquad \Phi_{j^-}=jv\,\Lambda_\beta,\qquad \Phi_{x^+}=x,
\]
let all starts of $K$ other than $\tau$ keep their paths in $\Lambda$, and define the
remaining arms by the following table.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Arm & Option $\mathrm A$ & Option $\mathrm B$\\
\midrule
$\Phi_\tau$ & $\Lambda_\tau\,xj$ & $\Lambda_\tau$\\
$\Phi_{j^+}$ & $jx$ & $j$\\
$\Phi_\mu$ & $vj$ & $vxj$\\
$\Phi_{x^-}$ & $xv\,\Lambda_\alpha$ & $xjv\,\Lambda_\alpha$\\
\bottomrule
\end{tabular}
\end{center}
The paths $\Lambda_\alpha$ and $\Lambda_\beta$ lie in $\{v\}\cup K$, the path $\Lambda_\varphi$
lies in $\{x\}\cup K$, and $\Lambda_\tau$ lies in $K\cup\{x\}$ and ends at $x$. As
$v<K<j<x$, all words are paths and satisfy the sign conditions, and $\Phi_F,\Phi_G$ are
nontrivial. The edges inside $K$ and between $K$ and $\{v,x\}$ are used as in $\Lambda$. In
option $\mathrm A$ the edge $vx$ is used by $\Phi_\lambda,\Phi_{x^-}$, the edge $vj$ by
$\Phi_\mu,\Phi_{j^-}$, and $xj$ by $\Phi_\tau,\Phi_{j^+}$. In option $\mathrm B$ the edge $vx$ is
used by $\Phi_\lambda,\Phi_\mu$, the edge $vj$ by $\Phi_{x^-},\Phi_{j^-}$, and $xj$ by
$\Phi_\mu,\Phi_{x^-}$. In option $\mathrm A$ the arms of $\tau,\mu$ end at $j$ and those of
$x^+,j^+$ at $x$. In option $\mathrm B$ the arms of $j^+,\mu$ end at $j$ and those of
$x^+,\tau$ at $x$. At the vertices of $\{v\}\cup K$ two arms end as in $\Lambda$, with
$\lambda,x^-,j^-$ in the places of $\varphi,\alpha,\beta$. So $\Phi$ is a double system.

Its terminal matching is the union of a matching of the group
\[
T_\mu=\{\tau,\mu,x^+,j^+\},
\]
which is $\{\{\tau,\mu\},\{x^+,j^+\}\}$ or $\{\{j^+,\mu\},\{x^+,\tau\}\}$, and of the
matching $A(\Lambda)$ on the remaining ports, where $\lambda,x^-,j^-$ are written for
$\varphi,\alpha,\beta$. For fixed $\lambda$ and $\mu$ both groups have flexible sets of
matchings. Let $M$ be an exterior matching. By \cref{lem:choices} some choice of the
option and of $\Lambda$ closes $M$ if $M$ has a pair with exactly one port in $T_\mu$. Suppose
that this fails for $\mu=G$. Then the port that $M$ pairs with $G$ belongs to
$\{\tau,x^+,j^+\}\subseteq T_F$, while $G\notin T_F$. Hence $M$ has a pair with exactly one port
in $T_F$, and the choice $\mu=F$ is possible.
\end{proof}

\subsection{Disconnected $J$ and at least seven vertices}\label{s:disconnected}

We return to the graph $G$ and the notation fixed at the beginning of the section. The next
proposition settles all graphs with $n\ge7$ in which $J$ is disconnected.

\Needspace{5\baselineskip}
\begin{proposition}[Disconnected $J$]\label{cuts:disconnected}
In the situation fixed at the beginning of this section, let $n\ge7$ and suppose that $J$
is disconnected. Then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

The proof occupies the rest of this section. We use two consequences of the definition of a
piece. Different pieces are not joined by edges, and the neighbours of a piece $D$ outside
$D$ are $x$, $v$ or both, where both occur. Hence for every set $D'$ of vertices of $J$ the
graph $H-D'$ is connected if every component of $D\setminus D'$ contains a contact of $v$ for
each piece $D$. In particular, if a vertex $y$ of a piece is no cut vertex of $H$, then every
component of this piece minus $y$ contains a contact of $v$. A vertex $z$ of another piece
that is no cut vertex of $H$ is therefore no cut vertex of $H-y$.

We say that we \emph{append} a set $R$ to an ordered graph $D$ if we apply
\cref{lem:greatest}. For this we have to exhibit the greatest vertex $h$ of $D$ with a
neighbour in $R$ and a flexible order of the graph induced by $\{h\}\cup R$ with smallest
vertex $h$. We \emph{append a pair} $a,b$ if we apply \cref{lem:pair}(i). For this $a$ and
$b$ must be adjacent, $a$ must have a neighbour in $D$ that is no neighbour of $b$, and the
greatest vertex of $D$ with a neighbour in $\{a,b\}$ must be adjacent to exactly one of them.

\begin{proof}[Proof of \cref{cuts:disconnected}]
In each of the following steps we either find the required order or obtain further
properties of $G$, which are assumed from then on.

\case{Large pieces with a non-neighbour of $x$}
Let $D$ be a piece with $|D|\ge4$ that contains a non-neighbour of $x$. The graph induced by
$\{x\}\cup D$ is connected, has at least five vertices and fewer than $n$, because $v$ is
missing. The vertex $x$ is eligible in it, since $D$ is connected and contains a
non-neighbour of $x$. By the induction hypothesis it has a flexible order with smallest
vertex $x$. Put $K=H-D$. It contains $v$, the set $W$ and another piece, and it is connected.
A vertex of $D$ has a neighbour in $K$ if and only if it is a contact of $v$, and then $v$ is
its only neighbour in $K$. Such a vertex exists and is greater than $x$. So the greatest
vertex $h$ of $\{x\}\cup D$ with a neighbour in $K$ lies in $D$, and $\{h\}\cup K$ induces the
graph $K$ with a leaf $h$ at $v$. If $|K|\ge4$, this graph is connected with at least five
and fewer than $n$ vertices, and the leaf $h$ is eligible in it. The induction hypothesis
gives a flexible order with smallest vertex $h$. If $|K|=3$, then $K$ consists of $v$ and
two non-adjacent neighbours of $v$, so $\{h\}\cup K$ induces a tree with four vertices and
leaf $h$, and \cref{lem:trees} gives such an order. We append $K$.

\case{Large pieces with a non-neighbour of $v$}
Let $D$ be a piece with $|D|\ge4$ that contains a non-neighbour of $v$. The graph induced by
$\{v\}\cup D$ is connected, has at least five vertices and fewer than $n$, because $x$ is
missing, and $v$ is eligible in it, since $D$ is connected. By the induction hypothesis
there is a flexible order $v,D$. The graph $G-D$ contains $x$, $v$, the set $W$ and another
piece, so it has at least four vertices. It is connected, and so is $G-D-x$. The neighbours
of $D$ in $G-D$ are $x$ and $v$. Hence, whenever $G-D$ has a flexible order with smallest
vertex $x$, the greatest vertex with a neighbour in $D$ is $v$, and we can append $D$ in the
order $v,D$.

If $|G-D|\ge5$, such an order exists by the induction hypothesis, since $|G-D|<n$ and $x$ is
eligible in $G-D$, having no neighbour in $W$. If $|G-D|=4$, then $W=\{w\}$, and $D$ and a
single vertex $j$ are the only pieces. The vertex $w$ is a leaf at $v$, and $j$ is adjacent
to $v$ and $x$. If $vx$ is no edge, then $G-D$ is the path $xjvw$, whose path order is
flexible by \cref{lem:trees}. If $vx$ is an edge, then $D$ is relayed by
\cref{cuts:single}(b), the order $v,D,j,x$ is strongly double by \cref{cuts:singleton}, and
\cref{cuts:glue}(iii) gives the required order after reversal.

From now on $v$ and $x$ are complete to every piece with at least four vertices. No vertex
of such a piece is a cut vertex of $H$.

\case{A cut vertex of $H$ in a small piece}
Let $C$ be a piece with at most three vertices that contains a cut vertex $a$ of $H$. Let $X$
be the vertex set of the component of $H-a$ that contains $v$, and let $K=H-X$. Then $K$ is
connected, because it consists of $a$ and the other components of $H-a$. All vertices of
$W$ and of the other pieces belong to $X$, so $K\subseteq C$ and $2\le|K|\le3$. The vertex $x$
has a contact in $X$, in another piece, and it has the non-neighbours $W\subseteq X$. The
vertex $a$ is the only vertex of $K$ with neighbours in $X$. As $X$ contains $v$, a vertex of
$W$ and a vertex of another piece, $|X|\ge3$.

Suppose first that $|X|=3$. Then $X=\{v,w,j\}$ with $W=\{w\}$ and a piece $\{j\}$. Since $n\ge7$
and $n=1+|X|+|K|$, we have $n=7$, $|K|=3$ and $K=C$. The graph induced by $\{x\}\cup X$ is the
path $xjvw$, or it contains in addition the edge $vx$. If $vx$ is an edge, then $K$ is
relayed. Indeed, $K$ is either a path, whose path order is flexible by \cref{lem:trees}, or a
triangle in which $a$ is the only contact of $v$, so \cref{cuts:single}(a) or (c) applies.
The order $v,K,j,x$ is strongly double by \cref{cuts:singleton}, and \cref{cuts:glue}(iii)
gives the required order.

In all remaining cases of this step the graph induced by $\{x\}\cup X$ has a flexible order
with smallest vertex $x$. For $|X|=3$ this is the path order of $xjvw$. For $|X|\ge4$ the graph
is connected with at least five and fewer than $n$ vertices, and $x$ is eligible in it since
$X$ is connected, so the induction hypothesis applies. In this order the greatest vertex $h$
with a neighbour in $K$ belongs to $X$, because $a$ has a neighbour in $X$ and $x$ is the
smallest vertex. Its only neighbour in $K$ is $a$. If $K$ is a tree, then $\{h\}\cup K$ induces
a tree with three or four vertices and leaf $h$, and we append $K$ by \cref{lem:trees}.

There remains the case that $K$ is a triangle $\{a,b,c\}$. Then $K=C$, and $a$ is the only
contact of $v$ in this piece. Depending on the contacts of $x$ in $\{b,c\}$ there are three
possibilities.

If $x$ is adjacent to neither $b$ nor $c$, then $x$ is adjacent to $a$, since every piece
contains a contact of $x$. The vertex $a$ is a cut vertex of $G$, and $G$ is the union of the
triangle $abc$ and of the graph induced by $\{a,x\}\cup X$, which have only $a$ in common. The
graph induced by $\{x\}\cup X$ has a flexible order with greatest vertex $x$, the reverse of
the one above, and $a$ has the two contacts $v$ and $x$ in it. The triangle clause of
\cref{lem:glue} with \cref{lem:glue}(i), applied at the cut vertex $a$, shows that the order
$b,c,a$ followed by this order is flexible. Its greatest vertex is $x$.

If $x$ is adjacent to exactly one of $b,c$, let this be $b$. The graph $H-b$ is connected and
has $n-2\ge5$ vertices. The vertex $c$ is a leaf of it, with neighbour $a$, so $c$ is
eligible. By the induction hypothesis $H-b$ has a flexible order with greatest vertex $c$. We
append the pair $b,x$. The vertex $c$ is adjacent to $b$ and not to $x$, and it is the
greatest vertex of the order, so the requirements are satisfied. The greatest vertex of the
new order is $x$.

If $x$ is adjacent to both $b$ and $c$, we proceed to the next step. Thus from now on every
piece $C$ satisfies one of the following two conditions.
\begin{enumerate}[label=\textnormal{(\Roman*)}]
\item No vertex of $C$ is a cut vertex of $H$.
\item $C$ is a triangle $\{a,b,c\}$ in which $a$ is the only contact of $v$, and $b$ and $c$
are adjacent to $x$.
\end{enumerate}
In case (II) the vertices $b,c$ are no cut vertices of $H$. So every piece contains a
neighbour of $x$ that is no cut vertex of $H$.

\case{A neighbour of $x$ with a neighbour outside $N(x)$}
Suppose that some $y\in J$ is a neighbour of $x$, is no cut vertex of $H$ and has a neighbour
$y'$ in $H$ that is not adjacent to $x$. Let $z$ be a neighbour of $x$ in another piece that
is no cut vertex of $H$. Then $H-y$ is connected and has $n-2\ge5$ vertices, and $H-y-z$ is
connected by the remark before the proof. As $z$ has no neighbour in $W$, it is eligible in
$H-y$. By the induction hypothesis $H-y$ has a flexible order with greatest vertex $z$. We
append the pair $y,x$. The vertex $y'$ is adjacent to $y$ and not to $x$, and the greatest
vertex $z$ is adjacent to $x$ and not to $y$, since $y$ and $z$ lie in different pieces. The
new order has greatest vertex $x$.

We may therefore assume that there is no such vertex $y$. Then $x$ is complete to every
piece $C$. Otherwise the connected graph $C$ has an edge $yy'$ with $y\in N(x)$ and
$y'\notin N(x)$. In case (I) the vertex $y$ is no cut vertex of $H$. In case (II) we have
$y'=a$, and $y\in\{b,c\}$ is no cut vertex of $H$. Both contradict the assumption.

\case{The edge $vx$ is absent}
Every contact $y$ of $v$ in $J$ is a neighbour of $x$ and has the neighbour $v\notin N(x)$. By
the assumption it is a cut vertex of $H$. Since every piece has a contact of $v$, all pieces
satisfy (II). Let $\{a,b,c\}$ be a piece with contact $a$ of $v$, and let $z$ be a vertex of
another piece that is not adjacent to $v$. The graph $D=H-\{a,b,c\}$ is connected and
contains $v$, a vertex of $W$ and another triangle, so it has at least five and fewer than
$n$ vertices. The graph $D-z$ is connected, and $z$ is not adjacent to $v$, so $z$ is eligible
in $D$. By the induction hypothesis $D$ has a flexible order with greatest vertex $z$. The
vertices $a,b,c,x$ induce a complete graph, and we apply \cref{lem:kfour} with $a,b,c,x$ in the
places of $y,a,b,x$. The vertices $b$ and $c$ have no neighbours in $D$. The only neighbour of
$a$ in $D$ is $v$, which is not adjacent to $x$. The greatest vertex $z$ is adjacent to $x$ and
not to $a$. Hence the order $D,a,b,c,x$ is flexible.

\case{The edge $vx$ is present}
Now $x$ is complete to all pieces. We show that the graph induced by $\{v\}\cup Y$ has a
strongly double order $v,Y$ with greatest vertex $x$; then \cref{cuts:glue}(iii) completes
the proof. We first describe the pieces with at least three vertices, and simultaneously
two ways to use them.

A piece $C$ with two vertices satisfies (I), so both of its vertices are adjacent to $v$,
since otherwise the only contact of $v$ would be a cut vertex of $H$. Every other piece is
relayed for a suitable order, and every piece $P$ with at least three vertices has an order
such that $v,P,x$ is strongly double with one mark. We verify this for all possible pieces.
\begin{itemize}
\item \emph{A single vertex} is relayed by \cref{cuts:single}(a).
\item \emph{A path with three vertices} satisfies (I), so both of its ends are adjacent to
$v$; if one of them were not, the middle vertex would be a cut vertex of $H$. The path order
is flexible by \cref{lem:trees}, so the path is relayed by \cref{cuts:single}(a). Its last
vertex is adjacent to $v$ and $x$, and both have a further contact in the path. By
\cref{cuts:sweep}(i) the order $v,P,x$ is strongly double with one mark.
\item \emph{A triangle with one contact of $v$}, placed first in its order, is relayed by
\cref{cuts:single}(c). \emph{A complete graph with at least three vertices of which at least
two are contacts of $v$} is relayed by \cref{cuts:single}(d), because
\cref{prop:dense}(iii), applied with one of the contacts of $v$ as last vertex, gives a
strongly double order.
\item Let $P$ be \emph{a complete graph with at least three vertices} and consider $v,P,x$.
Then $P\cup\{x\}$ induces a complete graph with at least four vertices, and $v$ is adjacent to
$x$ and to a vertex of $P$. If $|P|=3$, this complete graph has four vertices. If $|P|\ge4$,
then $v$ is complete to $P\cup\{x\}$. In both cases \cref{prop:dense}(iii) gives an order of
$P\cup\{x\}$ with greatest vertex $x$ such that $v,P,x$ is strongly double and one specified
port, which we call $F$, may be required to visit $x$. So the order is strongly double with
one mark.
\item All other pieces have at least four vertices, are not complete, and $v$ and $x$ are
complete to them. \emph{A tree with four vertices} has a flexible order by \cref{lem:trees}.
\emph{A piece with at least five vertices} has fewer than $n$ vertices and, being connected
and not complete, contains an eligible vertex. So it has a flexible order by the induction
hypothesis. In both cases the piece is relayed by \cref{cuts:single}(a), and $v,P,x$ is
strongly double with one mark by \cref{cuts:sweep}(i).
\item The remaining connected graphs with four vertices are \emph{the square, the paw and
the diamond}. By \cref{ind:fourfull} the order $v,P$ is strongly double for a suitable
order of $P$, so $P$ is relayed by \cref{cuts:single}(d). By \cref{cuts:sweep}(ii) the order
$v,P,x$ is strongly double with one mark, for the order of $P$ in \cref{lem:four}.
\end{itemize}

It remains to combine the pieces, of which there are at least two. The hypotheses on the
absence of edges in \cref{cuts:compose,cuts:stack,cuts:twomarks,cuts:singleton} hold because
different pieces are not joined by edges.

Suppose that some piece $\{a,b\}$ has two vertices. The set $\{a,b,x\}$ induces a triangle to
which $v$ is complete. By \cref{prop:dense}(iii) it has an order with greatest vertex $x$ such
that $v,\{a,b\},x$ is strongly double with two marks. We insert all other pieces with two
vertices one after another by \cref{cuts:twomarks}. The resulting order is strongly double
with two marks, and therefore also with one mark. If there are further pieces, they are
relayed, the union of all of them is relayed in a suitable order by \cref{cuts:compose}, and
\cref{cuts:stack} places it immediately after $v$.

Suppose that no piece has two vertices and that some piece consists of a single vertex $j$.
The union of the other pieces is nonempty and relayed in a suitable order $K$ by
\cref{cuts:compose}. As $vjx$ is a triangle, the order $v,K,j,x$ is strongly double by
\cref{cuts:singleton}.

Suppose finally that all pieces have at least three vertices. Choose any piece $P$ and an
order for which $v,P,x$ is strongly double with one mark. The union $K$ of the other pieces is
relayed in a suitable order by \cref{cuts:compose}. By \cref{cuts:stack} the order
$v,K,P,x$ is strongly double.

In all three cases we have found a strongly double order of $\{v\}\cup Y$ with smallest vertex
$v$ and greatest vertex $x$, as required.
\end{proof}

\section{A connected branch after deleting the root}\label{s:connectedcut}

In this section and the next one we continue the induction at a cut vertex, in the
situation fixed at the beginning of \cref{s:cuts}. Thus $G$ is a connected graph with
$n\ge5$ vertices, $x$ is an eligible vertex, the induction hypothesis and
\eqref{cuts:eq-standing} hold, $v$ is a cut vertex of $G$, and $Y$, $J$, $B$, $W$ and $H$
are defined there. We write $v+D$ for the subgraph induced by $\{v\}\cup D$. Our aim is a
flexible order of $G$ with smallest vertex $x$ or, equivalently, with greatest vertex $x$.
In this section we construct it when $J$ is connected and has at least four vertices
(\cref{cutsb:long}). The case $n\ge7$ with disconnected $J$ was settled in
\cref{cuts:disconnected}, and all remaining cases follow in \cref{s:smallcut}.

\subsection{A triangle attached beside the root}

The first lemma puts a triangle and the vertex $x$ in front of a flexible order. It will
be used when the graph $B$ is a triangle.

\Needspace{5\baselineskip}
\begin{lemma}[A triangle beside the root]\label{lem:paw}
Let $T$ be an ordered graph with smallest vertex $v$ whose order is flexible. Put
$J=V(T)\setminus\{v\}$ and suppose that $v$ has a neighbour in $J$. Let $G^*$ be
obtained from $T$ by adding three new vertices $x,s,t$, the edges $vs,vt,st$ of a
triangle, the edge $xv$, and the edges from $x$ to the vertices of an arbitrary subset
$N$ of $J$. Then the order of $G^*$ that consists of $x,s,v,t$, followed by $J$ in the
order of $T$, is flexible.
\end{lemma}

\begin{proof}
Let $F$ be the set of the edges from $x$ to $N$, and let $j_1<\cdots<j_k$ be the
vertices of $N$, where $k\ge0$. We first remove the edges of $F$ from the problem.

\subhead{Local systems}
A \emph{local system} is a family $\Lambda=(\Lambda_r)_{r\in\signset(G^*)}$ with the
following properties: $\Lambda_r$ is an arm of $G^*$ at $r$; every edge of $G^*$ that is
not in $F$ lies on exactly two of the arms, and no edge of $F$ lies on any of them;
every vertex is the terminal vertex of exactly two of the arms; the arm $\Lambda_{j^-}$
does not contain $x$ for $j\in J$; and all vertices of $\Lambda_{x^+}$ lie in
$\{x,s,v,t\}$. Its terminal matching $A(\Lambda)$ is defined as for systems.

Define words $W_r$ and a permutation $\pi$ of $\signset(G^*)$ as follows. If $k\ge1$,
let
\[
\begin{aligned}
  W_{x^+}&=x\,j_k, &\quad W_{j_1^-}&=j_1\,x, &\quad
     W_{j_i^-}&=j_i\,x\,j_{i-1}\quad(2\le i\le k),\\
  \pi(x^+)&=j_k^-, & \pi(j_1^-)&=x^+, & \pi(j_i^-)&=j_{i-1}^-\quad(2\le i\le k).
\end{aligned}
\]
For every other start $r$, and for all starts if $k=0$, let $W_r$ be trivial and
$\pi(r)=r$. If $k=0$, then $F$ is empty and $\Sigma=\Lambda$ already gives
the required conversion of every local system into a system. For $k\ge1$,
the edge $xj_i$ with $i<k$ lies on $W_{j_i^-}$ and $W_{j_{i+1}^-}$, and
$xj_k$ lies on $W_{j_k^-}$ and $W_{x^+}$, and on no other word. The terminal vertex of
$W_r$ is the origin of $\pi(r)$.

Let $\Lambda$ be a local system. We claim that the family $\Sigma$ with
$\Sigma_r=W_r\,\Lambda_{\pi(r)}$ is a system on $G^*$. For $k\ge1$, the path $\Lambda_{j_k^-}$ avoids
$x$, so $x\,j_k\Lambda_{j_k^-}$ is a path, and it is an arm at $x^+$ because $x$ is the
smallest vertex. The path $\Lambda_{x^+}$ has no vertex in $J$, and all its vertices are
smaller than $j_1$, so $j_1\,x\Lambda_{x^+}$ is an arm at $j_1^-$. For $i\ge2$ the path
$\Lambda_{j_{i-1}^-}$ avoids $x$, and all its vertices are at most $j_{i-1}<j_i$, so
$j_i\,x\,j_{i-1}\Lambda_{j_{i-1}^-}$ is an arm at $j_i^-$. For all other starts
$\Sigma_r=\Lambda_r$. Every edge of $F$ lies on two of the words $W_r$, and every other
edge lies on two of the arms $\Lambda_r$. Since $\Sigma_r$ ends where $\Lambda_{\pi(r)}$
ends, every vertex is the terminal vertex of two arms, and $\pi$ maps $A(\Sigma)$ to
$A(\Lambda)$. Hence $A(\Sigma)$ closes a perfect matching $M'$ of $\signset(G^*)$ if and
only if $A(\Lambda)$ closes $\pi(M')$. It therefore suffices to prove that
\begin{equation}\label{cutsb:eq-local}
  \text{every perfect matching $M$ of $\signset(G^*)$ is closed by $A(\Lambda)$ for
  some local system $\Lambda$.}
\end{equation}

\subhead{The two parts of a local system}
The edges of $G^*$ outside $F$ are the four edges $xv,sv,st,vt$ of the subgraph $P$
induced by $\{x,s,v,t\}$ and the edges of $T$. We rename $x,s,v,t$ as $0,1,2,3$ when we
write words of $P$. Then $P$ is the paw with the edges $02,12,13,23$ in the order of
\cref{lem:four}, and we name its starts as in that lemma:
\[
  a=x^-,\quad b=x^+,\quad c=s^-,\quad d=s^+,\quad e=v^-,\quad f,\quad
  g=t^-,\quad h=t^+ .
\]
Here $f$ denotes the start $v^+$ of $P$. It is an artificial port. In $\signset(T)$ we
write $p$ for the start $v^+$ and $o$ for the start $v^-$, and $o$ is an artificial port
as well. The other ports are the starts of $G^*$: the start $v^-$ of $G^*$ is $e$, and
the start $v^+$ of $G^*$ is $p$. Thus
\[
  \signset(G^*)=\{a,b,c,d,e,g,h\}\cup\{p\}\cup\{j^-,j^+:j\in J\}.
\]

Let $\Pi$ be a system on $P$ and $\Theta$ a system on $T$. The arm $\Theta_o$ is
trivial, since $v$ is the smallest vertex of $T$. Let $q$ be the partner of $o$ in
$A(\Theta)$, so that $\Theta_q$ ends at $v$. The arm $\Pi_f$ is $v$ or $vt$, because $t$
is the only vertex of $P$ greater than $v$. We define $\Pi*\Theta$ to be the family that
consists of the arms $\Pi_r$ for $r\in\{a,b,c,d,e,g,h\}$, the arm $\Theta_q\Pi_f$ at
$q$, and the arms $\Theta_r$ for all other starts $r$ of $T$ different from $o$.

This is a local system. If $q=p$, then $\Theta_q$ is trivial and $\Theta_q\Pi_f=\Pi_f$
is an arm at $v^+$. If $q\ne p$, then $q=j^-$ for some $j\in J$, since $v<j$ for all
$j\in J$, and $\Theta_q\Pi_f$ is an arm at $j^-$ that avoids $x$. All other conditions
on the arms hold because $x\notin V(T)$ and because the arm at $b$ lies in $P$. Every
edge outside $F$ is an edge of exactly one of $P$ and $T$ and lies on two arms. The
starts $o$ and $q$ are the two starts of $T$ whose arms end at $v$. After $o$ has been
omitted and $\Theta_q$ has been continued by $\Pi_f$, the vertices $x,s,v,t$ are
terminal vertices of two arms each by the property of $\Pi$, and every vertex of $J$ by
the property of $\Theta$.

By \cref{lem:link}, applied with the artificial link $\{f,o\}$, the matching
$A(\Pi*\Theta)$ closes $M$ if and only if
\begin{equation}\label{cutsb:eq-paw-link}
  A(\Pi)\cup A(\Theta)\quad\text{closes}\quad M^+=M\cup\{\{f,o\}\}.
\end{equation}

\subhead{The matchings closed by the paw}
We claim that every perfect matching of $\{a,\ldots,h\}$ other than
\begin{equation}\label{cutsb:eq-exceptional}
  \{ag,\ bc,\ df,\ eh\}
\end{equation}
is closed by $A(\Pi)$ for some system $\Pi$ on $P$. By \cref{lem:four} this holds for
every matching that does not contain $ag$. For the others we use three systems, in all
of which the arms at $a$, $c$, $h$ are the trivial paths $0$, $1$, $3$.
\begin{center}\smalltable
\begin{tabular}{@{}llllllll@{}}
\toprule
Row & $b$ & $d$ & $e$ & $f$ & $g$ & Terminal matching & After contraction of $ag$\\
\midrule
1 & \txt{0231} & \txt{12} & \txt{20} & \txt{23} & \txt{312}
  & $ae,\ bc,\ dg,\ fh$ & $de,\ bc,\ fh$\\
2 & \txt{0231} & \txt{123} & \txt{20} & \txt{2} & \txt{312}
  & $ae,\ bc,\ dh,\ fg$ & $ef,\ bc,\ dh$\\
3 & \txt{0213} & \txt{132} & \txt{20} & \txt{2} & \txt{321}
  & $ae,\ bh,\ cg,\ df$ & $ce,\ bh,\ df$\\
\bottomrule
\end{tabular}
\end{center}
Every word is an arm at its start. In each row the edge $02$ lies on the arms at $b$ and
$e$. The remaining edges $12,13,23$ lie on the arms at $\{d,g\}$, $\{b,g\}$, $\{b,f\}$
in row 1, on those at $\{d,g\}$, $\{b,g\}$, $\{b,d\}$ in row 2, and on those at
$\{b,g\}$, $\{b,d\}$, $\{d,g\}$ in row 3. Together with the trivial arms the terminal
vertices give the pairs in the seventh column, so each vertex is a terminal vertex
twice. The last column lists the matching $A'$ of the six ports $b,c,d,e,f,h$ for which
$A(\Pi)$ closes a matching $\{ag\}\cup N'$ if and only if $A'$ closes $N'$; it is the
matching induced on these ports when the pair $ag$ of $N'\cup\{ag\}$ is contracted.

On six ports $A'$ closes $N'$ if and only if the two matchings have no common pair,
since a multigraph $\Gamma(A',N')$ with two or more components has a component with only
two ports. Let $N'$ be a perfect matching of $\{b,c,d,e,f,h\}$. Suppose first that
$bc\notin N'$. The pairs $de$ and $fh$ of row 1 both meet each of the pairs $ef$ and
$dh$ of row 2. Hence $N'$ does not contain a pair of row 1 and at the same time a pair
of row 2, and one of these two rows closes $N'$. Suppose now that $bc\in N'$ and
$df\notin N'$. Then $N'$ contains neither $ce$ nor $bh$, and row 3 closes $N'$. The only
remaining matching is $N'=\{bc,df,eh\}$. This proves the claim.

\subhead{The choice of the two systems}
Let $M$ be a perfect matching of $\signset(G^*)$. A \emph{crossing} is a pair of $M^+$
with one port in $\{a,\ldots,h\}$ and the other in $\signset(T)$. The pair $\{f,o\}$ is
a crossing. Since $\{a,\ldots,h\}$ has eight elements, the number of crossings is even,
so there is at least one more.

\case{Some crossing contains a port of $P$ other than $d$ and $f$}
By the claim, the set of all systems on $P$ closes every matching that does not contain
the pair $df$. The port $f$ belongs to a crossing, and by assumption so does a port
different from $d$ and $f$. By \cref{lem:conditional}, applied to the group
$\{a,\ldots,h\}$ with the excluded pair $df$ and to the flexible group $\signset(T)$,
there are systems $\Pi$ and $\Theta$ that satisfy \eqref{cutsb:eq-paw-link}.

\case{The crossings are exactly the pairs of $f$ and $d$}
Let $q_0$ be the partner of $d$ in $M$; it is a port of $T$ different from $o$. The
matching $M$ pairs the six ports $a,b,c,e,g,h$ among themselves. Let $M_6$ be the
matching of these six ports.

Suppose first that $M_6\ne\{ag,bc,eh\}$. By the claim there is a system $\Pi$ on $P$
such that $A(\Pi)$ closes $M_6\cup\{df\}$. Consequently the multigraph on
$\{a,\ldots,h\}$ with the edge set $M_6\sqcup A(\Pi)$ is a path from $d$ to $f$ through
all eight ports. The multigraph with edge set $M^+\sqcup A(\Pi)$ on all ports has
therefore no cycle, and $M^+$ induces on $\signset(T)$ the matching that consists of the
pairs of $M$ inside $\signset(T)$ and the pair $\{q_0,o\}$. As the order of $T$ is
flexible, some system $\Theta$ closes this matching. By \cref{lem:contract} the systems
$\Pi$ and $\Theta$ satisfy \eqref{cutsb:eq-paw-link}.

Suppose now that $M_6=\{ag,bc,eh\}$. In this case we do not use the family $\Pi*\Theta$.
Let $M_T$ be the perfect matching of $\signset(T)$ that consists of the pairs of $M$
inside $\signset(T)$ and the pair $\{o,q_0\}$, and let $\Theta$ be a system on $T$ such
that $A(\Theta)$ closes $M_T$. Let $q$ be the partner of $o$ in $A(\Theta)$. In both of
the following constructions we put
\begin{equation}\label{cutsb:eq-paw-fixed}
  \Lambda_a=0,\quad \Lambda_c=1,\quad \Lambda_h=3,\quad
  \Lambda_b=\txt{02},\quad \Lambda_e=\txt{20},\quad \Lambda_g=\txt{312}.
\end{equation}

\emph{First construction: $q\ne p$.} Then $q=j^-$ for some $j\in J$, and $\Theta_q$ is a
path from $j$ to $v=2$ in $T$. Put
\[
  \Lambda_q=\Theta_q\cdot\txt{231},\qquad \Lambda_d=\txt{123},
\]
and $\Lambda_r=\Theta_r$ for all starts $r$ of $T$ other than $o$ and $q$. The path
$\Lambda_q$ is an arm at $j^-$ and avoids $x$, since $1,2,3$ are smaller than $j$ and
$1,3\notin V(T)$. The edge $02$ lies on the arms at $b,e$, the edge $12$ on those at
$g,d$, the edge $13$ on those at $g,q$, and the edge $23$ on those at $q,d$. The edges
of $T$ lie on the same arms as in $\Theta$. The arms that end at $0,1,2,3$ are those at
$\{a,e\}$, $\{c,q\}$, $\{b,g\}$, $\{d,h\}$, respectively, and the terminal vertices in
$J$ are those of $\Theta$. Hence $\Lambda$ is a local system. The cycle
$\Gamma(A(\Theta),M_T)$ becomes a path from $o$ to $q$ through all ports of $T$ when the
pair $\{o,q\}$ of $A(\Theta)$ is deleted. We replace $o$ by $d$ in it, which turns the
pair $\{o,q_0\}$ into the pair $\{d,q_0\}$ of $M$. The remaining edges of
$\Gamma(A(\Lambda),M)$ form the path
\[
  q,\ c,\ b,\ g,\ a,\ e,\ h,\ d,
\]
whose edges belong to $A(\Lambda)$ and $M$ alternately. The two paths have the same ends
$d$ and $q$ and no other common port, so $A(\Lambda)$ closes $M$.

\emph{Second construction: $q=p$.} Then $\Theta_p$ ends at its origin, so it is trivial,
and $\Theta_o$ and $\Theta_p$ are the only arms of $\Theta$ that end at $v$. By
hypothesis $T$ has an edge at $v$. This edge lies on an arm of $\Theta$, which neither
starts nor ends at $v$. Thus there is a start $q_1$ whose arm contains $v$ as an inner
vertex. We write $\Theta_{q_1}=Q\,S$, where $Q$ ends at $v$ and $S$ starts at $v$; both
paths are nontrivial. Since $v$ is the smallest vertex of $T$, we have $q_1=j^-$ for
some $j\in J$, and all vertices of $S$ other than $v$ belong to $J$. Let $r_1$ be the
partner of $q_1$ in $A(\Theta)$. Put
\[
  \Lambda_{q_1}=Q\cdot\txt{231}
\]
and choose one of the two possibilities
\begin{equation}\label{cutsb:eq-paw-two}
  \text{(I)}\quad \Lambda_d=\txt{123},\ \ \Lambda_p=S,\qquad\qquad
  \text{(II)}\quad \Lambda_d=\txt{12}\cdot S,\ \ \Lambda_p=\txt{23}.
\end{equation}
For all other starts $r$ of $T$ except $o$ put $\Lambda_r=\Theta_r$. As before,
$\Lambda_{q_1}$ is an arm at $j^-$ that avoids $x$. The paths $S$ and \txt{23} are arms
at $v^+$, and \txt{123} and $\txt{12}\cdot S$ are arms at $1^+=s^+$, since all vertices
of $S$ are greater than $s$. The edge $02$ lies on the arms at $b,e$, the edge $12$ on
those at $g,d$, the edge $13$ on those at $g,q_1$, and the edge $23$ on that at $q_1$
and on that at $d$ in (I) or at $p$ in (II). The edges of $S$ have been moved from the
arm at $q_1$ to the arm at $p$ or $d$, and all other edges of $T$ are used as in
$\Theta$. The arms that end at $0,1,2$ are those at $\{a,e\}$, $\{c,q_1\}$, $\{b,g\}$.
The arms that end at $3$ are those at $h$ and $z$, where $z=d$ in (I) and $z=p$ in (II).
Let $z'$ be the other element of $\{d,p\}$. The arm at $z'$ ends at the terminal vertex
of $S$, where also the arm at $r_1$ ends. All other terminal vertices are those of
$\Theta$. Hence $\Lambda$ is a local system in both cases.

Delete the pairs $\{o,p\}$ and $\{q_1,r_1\}$ of $A(\Theta)$ from the cycle
$\Gamma(A(\Theta),M_T)$ and replace $o$ by $d$. This leaves two disjoint paths which
together contain $d$ and all ports of $T$ except $o$, and whose ends are $d,p,q_1,r_1$.
Neither path joins $d$ to $p$, since otherwise this path and the pair $\{o,p\}$ would
form a cycle that does not contain all ports of $T$. Hence the two paths join $d$ to one
of $q_1,r_1$ and $p$ to the other one. The remaining edges of $\Gamma(A(\Lambda),M)$
form the path
\[
  q_1,\ c,\ b,\ g,\ a,\ e,\ h,\ z
\]
and the edge $r_1z'$. If the two paths join $d$ to $r_1$ and $p$ to $q_1$, we choose
(I), that is, $z=d$ and $z'=p$. If they join $d$ to $q_1$ and $p$ to $r_1$, we choose
(II), that is, $z=p$ and $z'=d$. In both cases the four paths form a single cycle
through all ports, so $A(\Lambda)$ closes $M$.

In all cases \eqref{cutsb:eq-local} holds, which proves the lemma.
\end{proof}

\subsection{First segments of an order}\label{cutsb:s-tools}

The next two lemmas provide the beginning of an order. The first one treats the case in
which $x$ can be placed directly at $v$, in front of $B$.

\Needspace{5\baselineskip}
\begin{lemma}\label{cutsb:append-J}
Suppose that $vx$ is an edge and that $v+J$ has a flexible order with smallest vertex
$v$. Then $G$ has a flexible order with smallest vertex $x$.
\end{lemma}

\begin{proof}
The vertex $v$ has a neighbour in $J$ by \ref{cuts:C2}.
If $B$ is a triangle with vertices $v,s,t$, then $G$ is the graph $G^*$ of
\cref{lem:paw} for $T=v+J$ and $N=N(x)\cap J$, and \cref{lem:paw} gives the order.
Suppose that $B$ is not a triangle. In the subgraph induced by $B\cup\{x\}$ the vertex
$x$ is a leaf at $v$, and $2\le|B|\le n-2$. By \cref{cuts:leaf-order} this subgraph has
a flexible order with smallest vertex $x$. Its vertices with a neighbour in $J$ are $v$
and possibly $x$, so $v$ is the greatest of them. We append $J$ by \cref{lem:greatest},
using the given order of $v+J$.
\end{proof}

The next lemma gives a first segment of an order when $x$ and $v$ are
not adjacent.

\Needspace{5\baselineskip}
\begin{lemma}\label{cutsb:prefix}
Suppose that $vx$ is not an edge and that $y\in J$ is adjacent to $x$ and to $v$. Then
the subgraph induced by $\{x,y\}\cup B$ has a flexible order whose two smallest vertices
are $x$ and $y$, in this order.
\end{lemma}

\begin{proof}
In this subgraph the edge $yv$ is a bridge with the sides $\{x,y\}$ and $B$, because
$vx$ is not an edge and no vertex of $W$ has a neighbour in $Y$. We apply
\cref{lem:bridge}. On the side $\{x,y\}$ we add an artificial leaf $z$ at $y$. The path
$xyz$ is flexible in the order $x,y,z$ by \cref{lem:trees}, and $z$ is its greatest
vertex. On the side $B$ we add an artificial leaf $w$ at $v$. If $B$ is not a triangle,
then the enlarged graph has a flexible order with smallest vertex $w$ by
\cref{cuts:leaf-order}. If $B$ is a triangle, \cref{lem:bridge} allows the order
$w,v,v_1,v_2$, where $W=\{v_1,v_2\}$, in the place of a flexible one. In both cases
$w<v$, so \cref{lem:bridge} replaces $w$ by the interval $x,y$.
\end{proof}

\subsection{A connected graph $J$ with at least four vertices}\label{s:long}

The following proposition is the main result of this section.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:long}
Suppose that $J$ is connected and has at least four vertices. Then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

\begin{proof}
We have $|Y|\ge5$ and $|B|\ge2$, hence $n\ge7$. Suppose first that $x$ has a
non-neighbour in $J$. The graph $Y$ is connected and has at least five and at most $n-2$
vertices, and $Y-x=J$ is connected, so $x$ is eligible in $Y$. By the induction
hypothesis $Y$ has a flexible order with greatest vertex $x$, and \cref{cuts:glue}(i),
applied with $c=v$ and $D=Y$, gives the assertion. From now on we assume that
\begin{equation}\label{cutsb:eq-complete}
  x\text{ is adjacent to every vertex of }J.
\end{equation}
Put $U=N(v)\cap J$. This set is nonempty by \ref{cuts:C2}. If $vx$ is not an edge,
then $|U|\ge2$ by \ref{cuts:C3}.

\case{$vx$ is an edge and $U\ne J$}
The graph $v+J$ is connected and has at least five and at most $n-2$ vertices. The graph
$J$ is connected, and $v$ has a non-neighbour in $J$. Hence $v$ is eligible in $v+J$,
and by the induction hypothesis $v+J$ has a flexible order with smallest vertex $v$. The
assertion follows from \cref{cutsb:append-J}.

\case{$vx$ is an edge and $U=J$}
Suppose first that $J$ is complete. Then $Y$ is a clique with at least five vertices,
all of which are adjacent to $v$. By \cref{prop:dense}(iii) there is a strong double
system on $v,Y$ with greatest vertex $x$, and \cref{cuts:glue}(iii) applies.

Suppose that $J$ is not complete. We show that the order $v,J,x$ is strongly double for
a suitable order of $J$, by \cref{cuts:sweep}. The vertices $v$ and $x$ are adjacent, and
every vertex of $J$ is a common neighbour of them, so it remains to choose the order of
$J$. If $|J|\ge5$, then $J$ has an eligible vertex by \cref{lem:eligible}, and the
induction hypothesis gives a flexible order of $J$, since $|J|\le n-3$. If $|J|=4$ and
$J$ is a tree, then \cref{lem:trees} gives a flexible order. In these cases
\cref{cuts:sweep}(i) applies. Otherwise $J$ is a connected graph with four vertices that
is neither a tree nor complete, that is, a square, a paw or a diamond. We order it as in
\cref{lem:four}, and \cref{cuts:sweep}(ii) applies. In all cases the greatest vertex of
the order $J,x$ of $Y$ is $x$, and \cref{cuts:glue}(iii) applies.

\case{$vx$ is not an edge and $U=J$}
Suppose first that $J$ is not complete, and let $y,z\in J$ be two non-adjacent vertices.
The graph $H-y$ has $n-2\ge5$ vertices. The graphs $H-y$ and $H-y-z$ are connected,
because $B$ is connected and $v$ is adjacent to all vertices of $J$. The vertex $z$ has
no neighbour in $W$. Hence $z$ is eligible in $H-y$, and by the induction hypothesis
$H-y$ has a flexible order with greatest vertex $z$. We append $y,x$ in this order. They
are adjacent by \eqref{cutsb:eq-complete}. Among the vertices of $H-y$, the vertex $v$
is adjacent to $y$ and not to $x$, and the greatest vertex $z$ is adjacent to $x$ and
not to $y$. So \cref{lem:pair}(i) applies, and the new order is flexible and has
greatest vertex $x$.

Suppose that $J$ is complete. By \eqref{cutsb:eq-complete} the graph $v+Y$ is a complete
graph on $|Y|+1\ge6$ vertices without the edge $vx$. By \cref{prop:dense}(i) it has a
flexible order with smallest vertex $v$ and greatest vertex $x$. Every vertex $u\in J$
is universal in $v+Y$ and greater than $v$, so by \cref{s:universal} the arm at $v^+$ of
every system contains $u$ and is nontrivial. Therefore this order gives a fully linked
single unit, and \cref{cuts:glue}(ii) applies.

In the remaining cases $vx$ is not an edge and
\begin{equation}\label{cutsb:eq-U}
  2\le|U|<|J| .
\end{equation}

\case{$|J|\ge5$, and some $y\in U$ is not a cut vertex of $J$}
Then $n\ge8$. By \eqref{cutsb:eq-complete} the vertex $y$ is adjacent to $x$ and to $v$,
so \cref{cutsb:prefix} gives a flexible order of the subgraph induced by $\{x,y\}\cup B$
with smallest vertices $x,y$. Put $T=J-y$. The vertices of this subgraph with a
neighbour in $T$ belong to $\{x,y,v\}$, and $v$ is one of them since $|U|\ge2$. Thus $v$
is the greatest of them. The graph $T$ is connected and has at least four vertices.
Hence $v+T$ is connected and has at least five and at most $n-3$ vertices, and $v$ is
eligible in it, because $T$ is connected and the nonempty set $J\setminus U\subseteq
V(T)$ consists of non-neighbours of $v$. By the induction hypothesis $v+T$ has a
flexible order with smallest vertex $v$. We append $T$ by \cref{lem:greatest} and obtain
a flexible order of $G$ with smallest vertex $x$.

\case{Every vertex of $U$ is a cut vertex of $J$}
Here $|J|\ge4$. Choose a spanning tree of $J$ and let $S$ be its smallest subtree that
contains $U$. All leaves of $S$ belong to $U$, and $S$ has at least two leaves, since
$|U|\ge2$. Let $y$ and $t$ be two leaves of $S$. The tree $S-y$ is connected and
contains $U\setminus\{y\}$. Hence $U\setminus\{y\}$ lies in one component $C_y$ of
$J-y$. Put $K_y=J-V(C_y)$, and define $C_t$ and $K_t$ in the same way. The graph $K_y$
consists of $y$ and of the components of $J-y$ other than $C_y$, each of which contains
a neighbour of $y$. So $K_y$ is connected, and it has at least two vertices because $y$
is a cut vertex of $J$. The same holds for $K_t$. Since $y\in U\setminus\{t\}\subseteq
V(C_t)$, the connected graph $K_t$ does not contain $y$. It contains $t\in V(C_y)$, and
therefore $V(K_t)\subseteq V(C_y)$. By symmetry $V(K_y)\subseteq V(C_t)$.

Put $D_y=H-V(K_y)$, which is the subgraph induced by $B\cup V(C_y)$. It is connected,
since $v$ is adjacent to $t\in V(C_y)$, and it has at least $|B|+|V(K_t)|\ge4$ vertices.
The subgraph $x+D_y$ has at least five and at most $n-2$ vertices. It is connected,
because $D_y$ is connected and $x$ is adjacent to $t$. As $D_y$ is connected and $x$ is
not adjacent to $v$, the vertex $x$ is eligible in $x+D_y$, and by the induction
hypothesis there is a flexible order of $x+D_y$ with smallest vertex $x$. A vertex of
$K_y-y$ belongs neither to $U$ nor to $C_y$, so all its neighbours lie in
$V(K_y)\cup\{x\}$. The vertex $v$ is adjacent to $y$. Consequently the greatest vertex
$h$ of $x+D_y$ with a neighbour in $K_y$ is different from $x$, and $y$ is its only
neighbour in $K_y$. The graph $h+K_y$ is $K_y$ with a leaf $h$ added at $y$. If $K_y$ is
not a triangle, then \cref{cuts:leaf-order} gives a flexible order of $h+K_y$ with
smallest vertex $h$, and \cref{lem:greatest} appends $K_y$. This proves the assertion.
By symmetry the assertion also holds if $K_t$ is not a triangle.

Suppose that $K_y$ and $K_t$ are triangles, and let $K_y=\{y,a,b\}$. Then $D_y$ has
$n-4\ge|B|+3\ge5$ vertices. Let $z$ be a vertex of $K_t$ other than $t$. Its neighbours
in $D_y$ are the other two vertices of $K_t$, which are adjacent, so $D_y-z$ is
connected. Also $z$ is not adjacent to $v$. Hence $z$ is eligible in $D_y$, and the
induction hypothesis gives a flexible order of $D_y$ with greatest vertex $z$. We append
$y,a,b,x$ by \cref{lem:kfour}. These four vertices are pairwise adjacent by
\eqref{cutsb:eq-complete}. The vertices $a$ and $b$ have no neighbours in $D_y$. The
vertex $v$ is adjacent to $y$ and not to $x$. The greatest vertex $z$ of $D_y$ is
adjacent to $x$, and it is not adjacent to $y$, since all neighbours of $z$ in $J$
belong to $K_t$. So the hypotheses of \cref{lem:kfour} are satisfied, and we obtain a
flexible order of $G$ with greatest vertex $x$.

\case{$|J|=4$}
By \eqref{cutsb:eq-U} we have $|U|\in\{2,3\}$, and $n\ge7$. If $J$ is complete, then $Y$
is a clique with five vertices, and the neighbours of $v$ in $Y$ form the nonempty
proper subset $U$, which does not contain $x$. By \cref{prop:dense}(ii) with $m=5$ the
graph $v+Y$ has a flexible order with smallest vertex $v$ and greatest vertex $x$. Every
vertex of $U$ is universal in $v+Y$, so by \cref{s:universal} the arm at $v^+$ is
nontrivial in every system. Thus the order gives a fully linked single unit, and
\cref{cuts:glue}(ii) applies. From now on $J$ is not complete.

We use the following test. Let $y\in U$ and $z\in J$ be non-adjacent, let $r,s$ be the
two other vertices of $J$, and suppose that the subgraph induced by $\{v,r,s\}$ is
connected. Then $G$ has a flexible order with greatest vertex $x$. Indeed, $H-y-z$ is
connected, since it is the union of $B$ and the subgraph induced by $\{v,r,s\}$. As $J$
is connected and $z$ is not adjacent to $y$, the vertex $z$ is adjacent to $r$ or $s$,
so $H-y$ is connected as well. It has $n-2\ge5$ vertices, and $z$ has no neighbour in
$W$. So $z$ is eligible in $H-y$, and the induction hypothesis gives a flexible order of
$H-y$ with greatest vertex $z$. The vertex $v$ is adjacent to $y$ and not to $x$, and
$z$ is adjacent to $x$ and not to $y$. We append $y,x$ by \cref{lem:pair}(i).

Let $|U|=3$ and let $q$ be the vertex of $J\setminus U$. If $q$ is not adjacent to some
$y\in U$, then the test applies to $y$ and $z=q$, because the two other vertices of $J$
belong to $U$. If $q$ is adjacent to all vertices of $U$, then there are two
non-adjacent vertices $y,z\in U$, since $J$ is not complete. The two other vertices of
$J$ are the third vertex of $U$ and its neighbour $q$, and the test applies again.

Let $|U|=2$, and write $U=\{a,b\}$ and $J\setminus U=\{c,d\}$. If $ac$ is not an edge
and $bd$ is an edge, the test applies with $y=a$ and $z=c$. If $bd$ is not an edge and
$ac$ is an edge, it applies with $y=b$ and $z=d$. So we may assume that either both or
none of $ac$ and $bd$ are edges. By the same argument with $c$ and $d$ interchanged,
either both or none of $ad$ and $bc$ are edges. Since $J$ is connected, one of these two
pairs consists of edges, and by the symmetry between $c$ and $d$ we may assume that $ac$
and $bd$ are edges.

\emph{The pair $ad,bc$ consists of non-edges and $cd$ is an edge.} By
\cref{cutsb:prefix} with $y=a$ the subgraph induced by $\{x,a\}\cup B$ has a flexible
order with smallest vertex $x$ and second smallest vertex $a$. The greatest of its
vertices with a neighbour in $\{b,c,d\}$ is $v$, since $v$ is adjacent to $b$ and no
vertex of $W$ has such a neighbour. The subgraph induced by $\{v,b,c,d\}$ is the path
$vbdc$, which is flexible in the order $v,b,d,c$ by \cref{lem:trees}. We append $b,d,c$
by \cref{lem:greatest}.

\emph{None of $ad$, $bc$, $cd$ is an edge.} Then $ab$ is an edge, because $J$ is
connected, and $J$ is the path $cabd$. Both vertices of $U$ are cut vertices of $J$, and
this case has been settled above.

\emph{The pair $ad,bc$ consists of edges and $cd$ is not an edge.} We use the same first
segment on $\{x,a\}\cup B$. The subgraph induced by $\{v,b,c,d\}$ is the star with
centre $b$ and leaves $v,c,d$. By \cref{lem:trees} it has a flexible order with smallest
vertex $v$, and \cref{lem:greatest} appends $b,c,d$ in the order that they have there.

\emph{All of $ad$, $bc$, $cd$ are edges.} Then $ab$ is not an edge, because $J$ is not
complete. The graph $H-a$ consists of $B$ and the triangle $dbc$, joined by the edge
$vb$, since $b$ is the only neighbour of $v$ in $\{b,c,d\}$. We claim that $H-a$ has a
flexible order in which the vertices of $\{v,d,b,c\}$ appear in the order $v,d,b,c$. If
$B$ is not a triangle, then by \cref{cuts:leaf-order} the graph $B$ with a leaf added
at $v$ has a flexible order in which this leaf is the greatest vertex. The triangle $dbc$
with a leaf $w$ added at $b$ is, in the order $w,d,b,c$, the paw of \cref{lem:four}, whose
order is flexible up to the pair $\{w^-,c^-\}$; this pair contains exactly one start of
$w$. Hence \cref{lem:bridge}, applied to the bridge $vb$, gives the order $B,d,b,c$ of
$H-a$. If $B$ is a triangle
with the vertices $l,v,r$, then $H-a$ consists of two triangles joined by a bridge, and
by \cref{finite:barbell} the order $l,v,d,b,r,c$ is flexible. This proves the claim. We
append $a,x$ in this order. They are adjacent. The old vertices adjacent to at least one
of them are $v,d,b,c$. The vertex $v$ is adjacent to $a$ only, the vertex $b$ is
adjacent to $x$ only, and $c$ and $d$ are adjacent to both. Hence there is a contact
exclusive to $a$, the last contact $c$ is common, and the penultimate contact $b$ is
exclusive to $x$. By \cref{lem:pair}(ii) the new order is flexible, and its greatest
vertex is $x$. This completes the proof.
\end{proof}

\section{Small branches at a cut vertex}\label{s:smallcut}

We now finish the case of a cut vertex, in the situation fixed at the beginning of
\cref{s:cuts}. By \cref{cutsb:long} the case that $J$ is connected and has at least four
vertices is settled, and by \cref{cuts:disconnected} so is the case that $J$ is
disconnected and $n\ge7$. The remaining
possibilities are the following.
\begin{enumerate}
\item $|Y|=2$. This is \cref{cutsb:edge}.
\item $J$ is connected and has two vertices. This is \cref{cutsb:order-two}.
\item $J$ is disconnected and $n\le6$. This is \cref{cutsb:disconnected}.
\item $J$ is connected and has three vertices. These are \cref{cutsb:K3,cutsb:P3}.
\end{enumerate}
In each of them we construct a flexible order of $G$ with smallest or greatest vertex
$x$.

\subsection{Two vertices on the prescribed side}

Suppose that $|Y|=2$. We begin with the graph that consists of three triangles with a
common vertex, which needs a separate construction.

\Needspace{5\baselineskip}
\begin{lemma}[Three triangles with a common vertex]\label{cutsb:three-triangles}
Let $G$ consist of the triangles $a_ivb_i$ for $1\le i\le3$, which have only the vertex
$v$ in common. Then the order $a_1,a_2,a_3,v,b_1,b_2,b_3$ is flexible.
\end{lemma}

\begin{proof}
Let $\varphi$ and $\psi$ be bijections from $\{0,1,2,3\}$ onto itself such that
\begin{equation}\label{cutsb:eq-derange}
  \varphi(i)\ne i\quad\text{and}\quad\psi(i)\ne i\qquad\text{for } i\in\{1,2,3\}.
\end{equation}
The cyclic shift $0\mapsto1\mapsto2\mapsto3\mapsto0$ shows that such bijections exist.
Let $\beta_0=\alpha_0=v$ be the trivial path, and let $\beta_i=vb_i$ and $\alpha_i=va_i$
for $i\ge1$. For $1\le i\le3$ we define the arms
\[
  a_i^-:\ a_i,\qquad b_i^+:\ b_i,\qquad
  a_i^+:\ a_ib_iv\cdot\beta_{\varphi(i)},\qquad
  b_i^-:\ b_ia_iv\cdot\alpha_{\psi(i)},
\]
and we let the arms at $v^+$ and $v^-$ be $\beta_{\varphi(0)}$ and $\alpha_{\psi(0)}$.
By \eqref{cutsb:eq-derange} the words at $a_i^+$ and $b_i^-$ are paths. All vertices
after the first one are greater than $a_i$ or smaller than $b_i$, respectively, since
the $a_j$ are smaller than $v$ and the $b_j$ are greater. The edge $a_ib_i$ lies on the
arms at $a_i^+$ and $b_i^-$. The edge $vb_i$ lies on the arm at $a_i^+$ and on the arm
that contains $\beta_i$. The edge $va_i$ lies on the arm at $b_i^-$ and on the arm that
contains $\alpha_i$. The vertex $b_i$ is the terminal vertex of the trivial arm and of
the arm that contains $\beta_i$, the vertex $a_i$ is that of the trivial arm and of the
arm that contains $\alpha_i$, and $v$ is that of the two arms that contain $\beta_0$ and
$\alpha_0$. So we have a system $\Sigma(\varphi,\psi)$ for all $\varphi,\psi$.

We verify the hypothesis of \cref{cor:exchange} for the set of these systems. Fix
$\Sigma(\varphi,\psi)$. Let $i$ and $k$ be two elements of $\{0,1,2,3\}$. If ($i=0$ or
$\varphi(k)\ne i$) and ($k=0$ or $\varphi(i)\ne k$), then the values of $\varphi$ at $i$
and $k$ may be interchanged without violating \eqref{cutsb:eq-derange}. This is an
exchange between the terminal vertices of $\beta_{\varphi(i)}$ and $\beta_{\varphi(k)}$.
Let $T_\varphi$ be the graph on $\{0,1,2,3\}$ in which $\varphi(i)$ and $\varphi(k)$ are
adjacent whenever this interchange is possible. We show that $T_\varphi$ is connected.
The value $\varphi(0)$ may be interchanged with $\varphi(k)$ for all $k\ne0$ with
$\varphi(0)\ne k$. If $\varphi(0)=0$, then $\varphi(0)$ is adjacent to all other values.
Let $\varphi(0)=i\ne0$. Then $\varphi(0)$ is adjacent to all values except $\varphi(i)$.
Of the two elements $k\in\{1,2,3\}\setminus\{i\}$ at least one satisfies $\varphi(i)\ne
k$, and $\varphi(k)\ne i$ because $\varphi(0)=i$. So $\varphi(i)$ and $\varphi(k)$ may
be interchanged, and $T_\varphi$ is connected. Consequently the exchanges that change
only $\varphi$ connect the vertices $v,b_1,b_2,b_3$. In the same way the exchanges that
change only $\psi$ connect $v,a_1,a_2,a_3$. Both sets contain $v$, so
\cref{cor:exchange} applies.
\end{proof}

The next proposition settles the case $|Y|=2$ for every $n\ge5$.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:edge}
If $|Y|=2$, then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

\begin{proof}
Let $Y=\{x,j\}$. The neighbours of $x$ belong to $\{j,v\}$, so $d(x)\ge2$ implies that
$x$ is adjacent to both. By \ref{cuts:C3}, also $j$ is adjacent to $v$.
We take the bare double of \cref{branch:bare} on $v,j,x$ and reverse it
to obtain a double unit on $x,j,v$. In every placement below $Y$ occupies
the first two places $L_1,L_2$, with $x$ the smallest vertex of the whole
order. We refer to the parts of \cref{lem:star}.

Let $C_1,\ldots,C_k$ be the other components of $G-v$, where $k\ge1$. Each has at most
$n-3$ vertices, and by \ref{cuts:C3} the vertex $v$ has at least two neighbours in
every $C_i$ with $|C_i|\ge2$. We determine the units that a component $C=C_i$ offers.
\begin{itemize}
\item Suppose that $C$ has a flexible order or is a single vertex. Then $C$ gives a
single unit. If $|C|\ge2$, then the list of the neighbours of $v$ in $C$ can be split
into two nonempty lists, and $C$ also gives a double unit. A flexible order exists if
$C$ is a tree with three or four vertices, by \cref{lem:trees}, and if $C$ has at least
five vertices and is not complete, by \cref{lem:eligible} and the induction hypothesis.
\item If $|C|=2$, then $C$ gives a bare double unit.
\item If $C$ is complete and $|C|\ge3$, then \cref{prop:dense}(iii), applied with some
neighbour of $v$ in $C$ in the place of $x$, gives a strong double system on $v,C$. By
\cref{lem:expose} it gives a fully linked double unit.
\item Otherwise $C$ is a square, a paw or a diamond, and $n\ge7$. We apply
\cref{ind:four} to $D=C$. Its statement (iv) does not occur, because $n\ge7$. In the case
of statement (i) the component $C$ gives a fully linked double unit by \cref{lem:expose},
and in the case of statement (ii) it gives a fully linked single unit by
\cref{branch:single}. In the case of statement (iii) the graph $G$ has a flexible order
with smallest vertex $x$.
\end{itemize}
In the last case of the last item nothing remains to be proved, and we exclude it from
now on. We call $C$ of \emph{type~$1$} if the constructions just listed
supply a single unit, and of \emph{type~$2$} otherwise. A component of
type~$2$ gives a double unit, bare if $|C|=2$ and fully linked if $|C|\ge3$.

\case{$k\ge3$}
Let every component of type~$1$ give a single unit and every other component a double
unit, and let $\varrho$ be the total number of places of these units. Then $\varrho\ge
k\ge3$. If $\varrho=3$, then there are three single units. We place all of them on the
right of $v$, and the numbers of places are $2$ and $3$ with $R_1$ single. If
$\varrho\ge4$ and some unit is single, we place one single unit on the left between $Y$
and $v$ and all others on the right. The numbers of places are $3$ and $\varrho-1\ge3$.
If all units are double, then $\varrho=2k\ge6$. We place one double unit on the left
between $Y$ and $v$ and all others on the right, and the numbers of places are $4$ and
$\varrho-2\ge4$. In each case \cref{lem:star}(ii) applies.

\case{$k=1$}
Since $n\ge5$, we have $|C_1|=n-3\ge2$. If the listed constructions
supply a double unit for $C_1$, we place it on the
right. Then there are two places on each side, and \cref{lem:star}(i) applies. Otherwise
$C_1$ gives a fully linked single unit. We place it on the right, opposite the double
unit $Y$, and \cref{lem:star}(iii) applies after reversal of the order.

\case{$k=2$}
If both components are of type~$1$, we place two single units on the right and apply
\cref{lem:star}(i) with two places on each side. If exactly one component is of
type~$1$, we place its single unit first and the double unit of the other component
after it, both on the right. The numbers of places are $2$ and $3$ with $R_1$ single,
and \cref{lem:star}(ii) applies. Suppose that both components are of type~$2$. If one of
them has at least three vertices, its double unit is fully linked. We place both double
units on the right, this one last, and apply \cref{lem:star}(iv). If both components
have two vertices, then $G$ consists of three triangles with the common vertex $v$, and
\cref{cutsb:three-triangles} with $a_1=x$ gives the order.
\end{proof}

\subsection{A connected graph $J$ with two vertices}

The next proposition treats the smallest connected graph $J$ with more than one vertex.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:order-two}
If $J$ is connected and has two vertices, then $G$ has a flexible order with greatest
vertex $x$.
\end{proposition}

\begin{proof}
The vertex $x$ has a neighbour in $J$. If it has exactly one, then $Y$ is a path with
three vertices in which $x$ is a leaf. It is flexible in path order by \cref{lem:trees},
with greatest vertex $x$, and \cref{cuts:glue}(i) applies. Otherwise $Y$ is a triangle.
If $vx$ is an edge, then $v$ is adjacent to $x$ and, by \ref{cuts:C3}, to a further
vertex of $Y$. By \cref{prop:dense}(iii) there is a strong double system on $v,Y$ with
greatest vertex $x$. If $vx$ is not an edge, then $v$ is adjacent to both vertices of
$J$, and $v+Y$ is a complete graph on four vertices without the edge $vx$. By
\cref{ind:diamond}, with $v,x$ in the places of $0,3$, there is a strong double system on
$v,Y$ with greatest vertex $x$. In both cases \cref{cuts:glue}(iii) applies.
\end{proof}

\subsection{A disconnected graph $J$ and at most six vertices}

We now treat the graphs with disconnected $J$ that are too small for
\cref{cuts:disconnected}. If $J$ consists of isolated vertices and $vx$ is not an edge,
then $v+Y$ is a complete bipartite graph. The next lemma gives strong double systems for
it.

\Needspace{5\baselineskip}
\begin{lemma}\label{cutsb:K2p}
Let $p\in\{2,3\}$, and let $K$ be the graph with the vertices $0,1,\ldots,p+1$ in which
each of $1,\ldots,p$ is adjacent to $0$ and to $p+1$ and there are no other edges. There
is a strong double system on $K$ in its natural order, with the smallest vertex $0$ in
the place of $c$.
\end{lemma}

\begin{proof}
Put $m=p+1$ and let $L_i$ and $R_i$ denote the arms at $i^-$ and $i^+$. Let $R_m$ be the
trivial path $m$, and for $p=3$ let $R_2=\txt{243}$. The other arms are chosen from the
following table, where the three choices in the last three columns are independent.
\begin{center}\smalltable
\begin{tabular}{@{}clll@{}}
\toprule
$p$ & $L_1,\ldots,L_m$ & $F_1,\ R_1$ & $F_2,\ R_p$\\
\midrule
$2$ & \txt{10}, \txt{20}, \txt{31} & \txt{0132}, \txt{1} & \txt{023}, \txt{2}\\
    & or \txt{1}, \txt{20}, \txt{310} & or \txt{01}, \txt{132} & or \txt{02}, \txt{23}\\
\addlinespace[2pt]
$3$ & \txt{10}, \txt{20}, \txt{302}, \txt{41} & \txt{0142}, \txt{1} & \txt{034}, \txt{3}\\
    & or \txt{1}, \txt{20}, \txt{302}, \txt{410} & or \txt{01}, \txt{142} & or \txt{03}, \txt{34}\\
\bottomrule
\end{tabular}
\end{center}
For $p=3$ we moreover allow the arms at $F_1$ and $F_2$ to be interchanged. All words
are paths of $K$ and satisfy the sign conditions, and the arms at $F_1$ and $F_2$ are
nontrivial.

The two choices in a column use the same edges with the same multiplicities. For $p=2$
the columns contribute the edges $01,02,13$, then $01,13,23$, then $02,23$, once each,
so that each of the four edges is used twice. For $p=3$ they contribute $01,02,03,14$
with $02$ twice and the others once, then $01,14,24$ once each, then $03,34$ once each.
The arm $R_2$ contributes $24$ and $34$. So each of the six edges is used twice. The
terminal vertices are as follows, in both choices.
\begin{center}\smalltable
\begin{tabular}{@{}cllll@{}}
\toprule
$p$ & First column & Second column & Third column & Fixed arms\\
\midrule
$2$ & $0,0,1$ & $1,2$ & $2,3$ & $3$ at $R_3$\\
$3$ & $0,0,1,2$ & $1,2$ & $3,4$ & $3$ at $R_2$, and $4$ at $R_4$\\
\bottomrule
\end{tabular}
\end{center}
Thus every vertex is the terminal vertex of two arms.

Changing the choice in the first, second or third column exchanges the terminal vertices
$0$ and $1$, or $1$ and $2$, or $p$ and $p+1$, respectively, of two arms. For $p=2$
these exchanges connect $0,1,2,3$. For $p=3$ one of the arms at $F_1,F_2$ ends at $1$ or
$2$ and the other one at $3$ or $4$, so interchanging them is an exchange between one of
$1,2$ and one of $3,4$. Together with the exchanges between $0,1$, between $1,2$ and
between $3,4$ it connects all five vertices. These exchanges are available for every
member of the set. By \cref{lem:exchange} the set is flexible.
\end{proof}

The next proposition uses these systems and settles all graphs with disconnected $J$ and
at most six vertices.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:disconnected}
If $J$ is disconnected and $n\le6$, then $G$ has a flexible order with greatest vertex
$x$.
\end{proposition}

\begin{proof}
Since $|B|\ge2$, we have $2\le|J|\le3$. By \ref{cuts:C2}
each component of $J$ contains a neighbour of $x$ and a neighbour of $v$.

\case{All components of $J$ are single vertices}
Then $J$ consists of $p\in\{2,3\}$ vertices, each adjacent to $v$ and to $x$. Suppose
that $vx$ is an edge. Let $j$ be one vertex of $J$ and let $K$ consist of the other ones,
in any order. A single vertex is relayed by \cref{cuts:single}(a), and so is $K$ by
\cref{cuts:compose}. As $vjx$ is a triangle and $j$ has no neighbour in $K$, the order
$v,K,j,x$ is strongly double by \cref{cuts:singleton}. If $vx$ is not an edge, then
\cref{cutsb:K2p}, with $v=0$ and $x=p+1$, gives a strong double system on $v,Y$ with
greatest vertex $x$. In both cases \cref{cuts:glue}(iii) applies.

\case{$J$ has an edge}
Then $|J|=3$, $n=6$ and $B=\{v,w\}$, where $w$ is a leaf at $v$. The graph $J$ consists
of an edge $ab$ and a vertex $c$ that is adjacent to $v$ and to $x$ and to no other
vertex.

\emph{The vertex $v$ is adjacent to exactly one of $a,b$.} Let $a$ be this vertex. If
$vx$ is not an edge, then $H-c$ is the path $wvab$, which is flexible in the order
$w,v,a,b$ by \cref{lem:trees}. We append $c,x$, which are adjacent. The neighbour of $c$
among the old vertices is $v$, and the neighbours of $x$ belong to $\{a,b\}$. So no
contact is common, and $v$ is exclusive to $c$. By \cref{lem:pair}(i) the order
$w,v,a,b,c,x$ is flexible. Suppose that $vx$ is an edge. The subgraph induced by
$\{v,a,b\}$ is the path $vab$, whose order $v,a,b$ is flexible by \cref{lem:trees}, so
the piece $\{a,b\}$ is relayed in the order $a,b$ by \cref{cuts:single}(b). As $vcx$ is a
triangle and $c$ has no neighbour in $\{a,b\}$, the order $v,a,b,c,x$ is strongly double
by \cref{cuts:singleton}, and \cref{cuts:glue}(iii) applies.

\emph{The vertex $v$ is adjacent to $a$ and $b$.} One of $a,b$ is adjacent to $x$, and
we may assume that it is $a$. The graph $H-a$ is the star with centre $v$ and leaves
$w,b,c$. By \cref{lem:trees} any of its leaves is the greatest vertex of a flexible
order.

If $vx$ is not an edge, we choose the order with greatest vertex $c$ and append $a,x$.
The vertex $v$ is adjacent to $a$ and not to $x$. The greatest vertex $c$ is adjacent to
$x$ and not to $a$. So \cref{lem:pair}(i) applies.

If $vx$ is an edge and $x$ is not adjacent to $b$, we choose the order with greatest
vertex $b$ and append $a,x$. The vertex $b$ is adjacent to $a$ and not to $x$, and it is
the last contact. So \cref{lem:pair}(i) applies.

If $vx$ is an edge and $x$ is adjacent to $b$, then $\{a,b,x\}$ is a triangle, all
vertices of which are adjacent to $v$. By \cref{prop:dense}(iii) there is a strong
double system on $v$ and this triangle, with greatest vertex $x$, in which the path at
$F_1$ visits $x$ in all members. So, for a suitable order $Q$ of the triangle, the order
$v,Q$ is strongly double with one mark. The single vertex $c$ is relayed by
\cref{cuts:single}(a), and $x$ is its only neighbour in $Q$. By \cref{cuts:stack} the
order $v,c,Q$ is strongly double, and \cref{cuts:glue}(iii) applies.
\end{proof}

\subsection{A test for pairs}\label{cutsb:s-pairtest}

It remains to treat connected graphs $J$ with three vertices. In several cases we remove
$x$ and one vertex of $J$, order the remaining graph, and append the two vertices by
\cref{lem:pair}. For $n=6$ the remaining graph may be a paw in an order that is not
flexible, and we then use \cref{pair:relaxed} in the place of \cref{lem:pair}.

The next lemma states the test. It refers to a connected graph $J$ with three vertices,
for which $n\ge6$.

\Needspace{5\baselineskip}
\begin{lemma}[Pair test]\label{cutsb:pairtest}
Let $J=\{y,p,q\}$ be connected, and suppose that the following conditions hold.
\begin{enumerate}
\item The vertex $y$ is adjacent to $x$, the vertex $p$ is adjacent to $v$, and $pq$ is
an edge.
\item The vertex $p$ is adjacent to at least one of $y$ and $x$, and $q$ is adjacent to
exactly one of them.
\item Some vertex of $H-y$ is adjacent to $y$ and not to $x$.
\end{enumerate}
Then $G$ has a flexible order with greatest vertex $x$.
\end{lemma}

\begin{proof}
The vertex set of $H-y$ is $B\cup\{p,q\}$. In all cases we use an order of $H-y$ with
greatest vertex $q$ and append $y,x$. These vertices are adjacent by (i). By (iii) some
contact is exclusive to $y$. By (ii) the vertex $q$ is a contact and is exclusive to $y$
or to $x$, and since it is the greatest vertex of $H-y$, it is the last contact.

\case{$n\ge7$}
The graph $H-y$ has $n-2\ge5$ vertices. It is connected, since $v$ is adjacent to $p$
and $p$ to $q$. After deletion of $q$ it is still connected, and $q$ has no neighbour in
$W$. So $q$ is eligible in $H-y$, and by the induction hypothesis $H-y$ has a flexible
order with greatest vertex $q$. Now \cref{lem:pair}(i) applies.

\case{$n=6$}
Then $B=\{v,w\}$, where $w$ is a leaf at $v$. If $vq$ is not an edge, then $H-y$ is the
path $wvpq$. It is flexible in the order $w,v,p,q$ by \cref{lem:trees}, and
\cref{lem:pair}(i) applies.

If $vq$ is an edge, we use the order $w,p,v,q$ of $H-y$. Under the renaming of these
vertices as $0,1,2,3$ the edges are $02,12,13,23$, so $H-y$ is the paw of
\cref{lem:four} in the order considered there. By that lemma the order becomes flexible
if the arm at $1^+=p^+$ is also allowed to visit $0=w$, that is, if this arm may be any
path that starts at $p$. These families are relaxed systems in the sense of
\cref{pair:s-relaxed}. The vertex $w$ is adjacent neither to $y$ nor to $x$, and $p$ is a
contact by (ii). Hence $p$ is the first contact, and by \cref{pair:relaxed}(i) every path
of $H-y$ with first vertex $p$ is accepted at $p^+$ by all schemes. The hypotheses of
\cref{lem:pair}(i) other than the flexibility of the order of $H-y$ were verified above,
so \cref{pair:relaxed} shows that the order $w,p,v,q,y,x$ is flexible.
\end{proof}

\subsection{A connected graph $J$ with three vertices}

In this subsection $|J|=3$ and $J$ is connected, so $n\ge6$. We put
\[
  A=N(x)\cap J,\qquad U=N(v)\cap J .
\]
Both sets are nonempty by \ref{cuts:C2}. If $vx$ is not
an edge, then
\begin{equation}\label{cutsb:eq-two}
  |A|\ge2\quad\text{and}\quad|U|\ge2,
\end{equation}
by $d(x)\ge2$ and by \ref{cuts:C3}. There are two possibilities for $J$, a triangle
and a path. The first proposition deals with the triangle.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:K3}
If $J$ is a triangle, then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

\begin{proof}
We distinguish whether $x$ is adjacent to all vertices of $J$ or not.

\case{$A=J$}
Then $Y$ is a clique with four vertices. If $vx$ is an edge, then $v$ is adjacent to $x$
and to at least one more vertex of $Y$. By \cref{prop:dense}(iii) there is a strong
double system on $v,Y$ with greatest vertex $x$, and \cref{cuts:glue}(iii) applies. If
$vx$ is not an edge, then $U$ is a nonempty proper subset of $Y$. By
\cref{prop:dense}(ii) with $m=4$ the graph $v+Y$ has a flexible order with smallest
vertex $v$ and greatest vertex $x$. Every vertex of $U$ is universal in $v+Y$, so by
\cref{s:universal} the arm at $v^+$ is nontrivial in every system. Hence the order gives
a fully linked single unit, and \cref{cuts:glue}(ii) applies.

\case{$A\ne J$}
One of the sets $A$ and $J\setminus A$ has two elements and the other one has one.
Suppose that some $p\in U$ belongs to the set with two elements. Let $y$ be the element
of $A\setminus\{p\}$ and $q$ the element of $(J\setminus A)\setminus\{p\}$; both are
determined uniquely. The conditions of \cref{cutsb:pairtest} are satisfied: $y$ is
adjacent to $x$, and $p$ to $v$; all edges of $J$ are present; and $q$ is adjacent to
$y$ and not to $x$, which also gives condition (iii). Hence \cref{cutsb:pairtest} proves
the assertion.

Otherwise $U$ is the set with one element, say $U=\{u\}$. By \eqref{cutsb:eq-two} the
edge $vx$ is present. There are two cases.

\emph{$U=A=\{u\}$.} Let $J=\{u,c,d\}$. The vertices $c$ and $d$ have no neighbours
outside $J$. The vertices $v,x,u$ form a triangle, and $x$ has no neighbours other than
$v$ and $u$. We use the cut vertex $u$. The component of $G-u$ that contains $x$ has the
vertex set $B\cup\{x\}$, and $x$ is a leaf at $v$ in it. The other component is
$\{c,d\}$. If $B$ is not a triangle, then by \cref{cuts:leaf-order} the subgraph
induced by $B\cup\{x\}$ has a flexible order with greatest vertex $x$, and
\cref{cuts:glue}(i) with the cut vertex $u$ and $D=B\cup\{x\}$ applies. If $B$ is a
triangle with the vertices $a,v,b$, then $G$ consists of the triangles $avb$, $xvu$ and
$cud$, and by \cref{finite:chain} the order $x,a,v,c,u,b,d$ is flexible.

\emph{$U=J\setminus A=\{u\}$.} Let $A=\{a,b\}$. We construct a strong double system on
$v,u,b,a,x$ in this order. We rename these vertices as $0,1,2,3,4$. The edges of $v+Y$
are then
\[
  01,\ 04,\ 12,\ 13,\ 23,\ 24,\ 34 .
\]
Let $L_i$ and $R_i$ denote the arms at $i^-$ and $i^+$. We put $F_1=\txt{01342}$,
$L_4=\txt{40}$ and $R_4=\txt{4}$. For the other arms we choose, independently of each
other, one of the two options in each of the first two rows and one of the four options
in the last row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{}}
\toprule
Arms & Option 1 & Option 2 & Option 3 & Option 4\\
\midrule
$R_2,\ R_3$ & \txt{234}, \txt{3} & \txt{23}, \txt{34}\\
Terminal vertices & $4,3$ & $3,4$\\
\addlinespace[2pt]
$L_1,\ L_2$ & \txt{10}, \txt{21} & \txt{1}, \txt{210}\\
Terminal vertices & $0,1$ & $1,0$\\
\addlinespace[2pt]
$F_2,\ L_3,\ R_1$ & \txt{0423}, \txt{31}, \txt{12} & \txt{042}, \txt{321}, \txt{13}
  & \txt{0421}, \txt{32}, \txt{13} & \txt{0423}, \txt{312}, \txt{1}\\
Terminal vertices & $3,1,2$ & $2,1,3$ & $1,2,3$ & $3,2,1$\\
\bottomrule
\end{tabular}
\end{center}
All words are paths and satisfy the sign conditions, and $F_1$ and $F_2$ are nontrivial.
The arm $F_1$ uses $01,13,34,24$, the arm $L_4$ uses $04$, each option for $R_2,R_3$
uses $23,34$, each option for $L_1,L_2$ uses $01,12$, and each option in the last row
uses $04,24,12,13,23$, always once each. Together every edge is used twice. The arm
$F_1$ ends at $2$, $L_4$ at $0$ and $R_4$ at $4$. With the terminal vertices in the
table each of $0,1,2,3,4$ is a terminal vertex of two arms.

The two options for $R_2,R_3$ differ by an exchange between $3$ and $4$, and the two
options for $L_1,L_2$ by an exchange between $0$ and $1$. In the cyclic order of the
four options of the last row, passing from option 1 to option 2 is an exchange between
$2$ and $3$, from 2 to 3 between $1$ and $2$, from 3 to 4 between $1$ and $3$, and from
4 to 1 between $1$ and $2$. So for each option the two neighbouring options give two
different exchanges among the vertices $1,2,3$, which connect these three vertices.
Hence the exchanges connect all five vertices for every member of the set, and by
\cref{lem:exchange} the set is a strong double system. Its greatest vertex is $x$, and
\cref{cuts:glue}(iii) applies.
\end{proof}

The second proposition deals with the path and completes the case of a cut vertex.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:P3}
If $J$ is a path with three vertices, then $G$ has a flexible order with smallest vertex
$x$.
\end{proposition}

\begin{proof}
Let $J$ be the path $abc$, so that $ac$ is not an edge.

\case{$|A|=1$}
Then $Y$ is a tree with four vertices in which $x$ is a leaf. By \cref{lem:trees} it has
a flexible order with greatest vertex $x$, and \cref{cuts:glue}(i) applies.

\case{$|A|\ge2$ and $|U|=1$}
By \eqref{cutsb:eq-two} the edge $vx$ is present. The graph $v+J$ is a tree with four
vertices in which $v$ is a leaf, so it has a flexible order with smallest vertex $v$ by
\cref{lem:trees}. The assertion follows from \cref{cutsb:append-J}.

From now on $|A|\ge2$ and $|U|\ge2$.

\case{$A=J$ and $vx$ is an edge}
Since $|U|\ge2$, one of the leaves $a,c$ of $J$ belongs to $U$. The path $J$ is flexible
in the path order that ends at this vertex, by \cref{lem:trees}, and this vertex is
adjacent to $v$ and to $x$. Both $v$ and $x$ have at least two neighbours in $J$. Hence
the order $v,J,x$ is strongly double by \cref{cuts:sweep}(i), and \cref{cuts:glue}(iii)
applies.

\case{$A=J$, $vx$ is not an edge and $b\in U$}
By symmetry we may assume that $a\in U$. We apply \cref{cutsb:pairtest} with $y=a$,
$p=b$ and $q=c$. The vertex $a$ is adjacent to $x$, the vertex $b$ to $v$, and $bc$ is
an edge. The vertex $b$ is adjacent to $a$, and $c$ is adjacent to $x$ and not to $a$.
The vertex $v$ is adjacent to $a$ and not to $x$. So all conditions hold.

\case{$A=J$, $vx$ is not an edge and $U=\{a,c\}$}
The vertex $a$ is adjacent to $x$ and to $v$. By \cref{cutsb:prefix} with $y=a$ the
subgraph induced by $\{x,a\}\cup B$ has a flexible order with smallest vertices $x,a$.
The greatest of its vertices with a neighbour in $\{b,c\}$ is $v$, since $v$ is adjacent
to $c$. The subgraph induced by $\{v,b,c\}$ is the path $vcb$, which is flexible in the
order $v,c,b$ by \cref{lem:trees}. We append $c,b$ by \cref{lem:greatest}. The smallest
vertex of the resulting order is $x$.

\case{$A=\{a,c\}$}
Since $|U|\ge2$, one of $a,c$ belongs to $U$, and by symmetry we may assume that $c\in
U$. We apply \cref{cutsb:pairtest} with $y=a$, $p=c$ and $q=b$. The vertex $a$ is
adjacent to $x$, the vertex $c$ to $v$, and $cb$ is an edge. The vertex $c$ is adjacent
to $x$, and $b$ is adjacent to $a$ and not to $x$. The last property also gives
condition (iii).

By the symmetry of the path, the only remaining possibility is $A=\{a,b\}$. We
distinguish the possibilities for $U$.

\case{$A=\{a,b\}$ and $a,c\in U$}
The graph $H-b$ consists of $B$ and the two vertices $a,c$, which are leaves at $v$ in
it. It has $n-2$ vertices. If $n\ge7$, then $c$ is eligible in $H-b$, and by the
induction hypothesis $H-b$ has a flexible order with greatest vertex $c$. If $n=6$, then
$H-b$ is a star with centre $v$ and three leaves, and \cref{lem:trees} gives such an
order. We append $b,x$, which are adjacent. The greatest vertex $c$ is adjacent to $b$
and not to $x$. So it is the last contact and it is exclusive to $b$, and
\cref{lem:pair}(i) applies. The greatest vertex of the resulting order is $x$.

\case{$A=\{a,b\}$, $U=\{b,c\}$ and $vx$ is not an edge}
The neighbours of $x$ are $a$ and $b$, and those of $a$ are $x$ and $b$. Hence $b$ is a
cut vertex of $G$, and the component of $G-b$ that contains $x$ has the vertex set
$\{x,a\}$. The assumptions on $G$ and $x$ at the beginning of \cref{s:cuts} do not depend on
the choice of the cut vertex. So \cref{cutsb:edge}, applied with $b$ in the place of
$v$, gives the assertion.

\case{$A=\{a,b\}$, $U=\{b,c\}$ and $vx$ is an edge}
The graph $G-\{a,b\}$ consists of $B$ and the two vertices $x,c$, which are leaves at
$v$ in it. It has $n-2$ vertices. If $n\ge7$, then $x$ is eligible in it, and the
induction hypothesis gives a flexible order with smallest vertex $x$. If $n=6$, then it
is a star with centre $v$ and three leaves, and \cref{lem:trees} gives such an order. We
append $b,a$ in this order. They are adjacent. The old neighbours of $b$ are $x,v,c$,
and the only old neighbour of $a$ is $x$. Since $x$ is the smallest vertex, the last
contact is $v$ or $c$, and it is exclusive to $b$. By \cref{lem:pair}(i), with $b,a$ in
the places of $a,b$ there, the new order is flexible. Its smallest vertex is $x$.

\case{$A=U=\{a,b\}$}
The only neighbour of $c$ is $b$. Hence $b$ is a cut vertex of $G$, and the component of
$G-b$ that contains $x$ is the subgraph $Y'$ induced by $B\cup\{a,x\}$. It has $n-2$
vertices.

If $n\ge7$, then $Y'$ has at least five vertices. It is connected, and it remains
connected after deletion of $x$, since $a$ is adjacent to $v$. The vertex $x$ has no
neighbour in $W$. So $x$ is eligible in $Y'$, and by the induction hypothesis $Y'$ has a
flexible order with greatest vertex $x$. If $n=6$ and $vx$ is not an edge, then $Y'$ is
the path $wvax$, where $B=\{v,w\}$, and its path order is flexible by \cref{lem:trees}.
In both cases \cref{cuts:glue}(i), applied with the cut vertex $b$ and $D=Y'$, gives a
flexible order of $G$ with greatest vertex $x$.

Finally let $n=6$ and let $vx$ be an edge. Then $\{v,a,b,x\}$ is a clique with four
vertices, and $G$ is obtained from it by adding the leaf $w$ at $v$ and the leaf $c$ at
$b$. By \cref{prop:dense}(ii) with $m=4$ the graph $G-c$ has a flexible order with
smallest vertex $w$ and greatest vertex $x$. The vertex $v$ is universal in $G-c$. If
$v<b$, then by \cref{s:universal} the arm at $b^-$ contains $v$ in every system, so it
is nontrivial. By \cref{lem:extreme} we may insert $c$ immediately after $b$. If $b<v$,
then in the same way the arm at $b^+$ is always nontrivial, and by the reversed form of
\cref{lem:extreme} we may insert $c$ immediately before $b$. Since $b\ne x$, the
greatest vertex of the resulting flexible order of $G$ is $x$.
\end{proof}

We summarise the case of a cut vertex in the following statement, which combines the
results of \cref{s:cuts,s:connectedcut,s:smallcut}.

\Needspace{5\baselineskip}
\begin{proposition}\label{cutsb:summary}
Assume \eqref{ind:IH}, and suppose that $G$ has a cut vertex and that
\eqref{cuts:eq-standing} holds. Then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

\begin{proof}
Let $v$ be a cut vertex of $G$, and define $Y$ and $J$ as at the beginning of
\cref{s:cuts}. If $J$ is disconnected, the assertion is \cref{cuts:disconnected} for
$n\ge7$ and
in \cref{cutsb:disconnected} for $n\le6$. If $J$ is connected, it follows from
\cref{cutsb:edge} for $|J|=1$, from \cref{cutsb:order-two} for $|J|=2$, from
\cref{cutsb:K3,cutsb:P3} for $|J|=3$, and from \cref{cutsb:long} for $|J|\ge4$. In the
results that give an order with greatest vertex $x$ we reverse this order.
\end{proof}

\section{Two triangles and the smallest 2-connected graphs}\label{s:finite}

This section treats the graphs that the general steps of the induction leave open:
two triangles joined by a bridge, one graph on seven vertices built from three
triangles, and the $2$-connected graphs with five or six vertices. In each case we
name an order and a set of systems, and we show that every exterior matching is
closed by one of these systems. We begin with four facts about matchings that are
used throughout the section.

\subsection{Suppression, identification and six ports}\label{finite:s-ports}

Let $\Sigma$ be a system on an ordered graph $D$. The pair of $A(\Sigma)$ formed by
the two starts whose arms end at a vertex $v$ is called the \emph{pair at} $v$. The
next lemma describes two ways of removing ports from a matching problem.

\Needspace{5\baselineskip}
\begin{lemma}[Suppression and identification]\label{finite:suppress}
Let $A$ and $M$ be perfect matchings of a finite set $S$ of ports.
\begin{enumerate}
\item Let $B$ be a proper subset of $A$ such that the multigraph $(S,M\sqcup B)$ has
no cycle, and let $S_1$ be the set of ports that are not covered by $B$. Then $A$
closes $M$ if and only if the matching $A\setminus B$ of $S_1$ closes $M/B$. If $B$
consists of a single pair, then $(S,M\sqcup B)$ has no cycle exactly when this pair
does not belong to $M$.
\item Let $\{a,b\}\in M$, and let $\{a,a'\}$ and $\{b,b'\}$ be two different pairs
of $A$. Then $A$ closes $M$ if and only if the matching
\[
  (A\setminus\{\{a,a'\},\{b,b'\}\})\cup\{\{a',b'\}\}
\]
of $S\setminus\{a,b\}$ closes $M\setminus\{\{a,b\}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first assertion of (i) is \cref{lem:contract}, applied with the set $S_2$ of
ports covered by $B$. If $B=\{\{p,q\}\}$, then a cycle of $(S,M\sqcup B)$ is
contained in $\{p,q\}$, hence it consists of two parallel edges, and this occurs
exactly when $\{p,q\}\in M$. Part (ii) is \cref{lem:link}, applied to the groups
$\{a,a'\}$ and $S\setminus\{a,a'\}$ with the artificial ports $a$ and $b$.
\end{proof}

When we pass from $A$ and $M$ to $A\setminus B$ and $M/B$ as in (i), we say that we
\emph{suppress} the pairs of $B$. When we pass to the matchings in (ii), where $A$ is
the terminal matching of a system and the arms at $a$ and $b$ end at $u$ and $w$, we
say that we \emph{identify} the vertices $u$ and $w$: the two starts $a$ and $b$
disappear, and the remaining start at $u$ is paired with the remaining start at $w$.
Several such steps may be carried out one after another. The matching of the
remaining ports that has replaced $M$ is called the \emph{current matching}, and
each condition on exterior pairs in a later step refers to the current matching.

The next lemma is the form of \cref{cor:exchange} that applies after a suppression.

\Needspace{5\baselineskip}
\begin{lemma}[Exchanges after a suppression]\label{finite:exchange}
Let $\mathfrak S$ be a nonempty set of systems on an ordered graph $D$, let $U$ be a
nonempty subset of $V(D)$, and suppose that all members of $\mathfrak S$ have the
same pairs at the vertices outside $U$. Let $B$ be the set of these pairs. Suppose
that for every $\Sigma\in\mathfrak S$ the graph on $U$, in which $u$ and $w$ are
adjacent whenever some member of $\mathfrak S$ arises from $\Sigma$ by an exchange
between $u$ and $w$, is connected. Then every exterior matching $M$ for which
$(\signset(D),M\sqcup B)$ has no cycle is closed by $A(\Sigma)$ for some
$\Sigma\in\mathfrak S$.
\end{lemma}

\begin{proof}
Let $S_1$ be the set of starts that are not covered by $B$. The pairs of
$A(\Sigma)\setminus B$ are the pairs at the vertices of $U$. If $\Sigma'$ arises from
$\Sigma$ by an exchange between $u,w\in U$, then $A(\Sigma')\setminus B$ differs from
$A(\Sigma)\setminus B$ and agrees with it outside the pairs at $u$ and $w$. Hence the
set of matchings $A(\Sigma)\setminus B$, $\Sigma\in\mathfrak S$, satisfies the
hypothesis of \cref{lem:exchange}, and it is flexible. Some member closes $M/B$, and
\cref{finite:suppress}(i) gives the assertion.
\end{proof}

The third fact gives a simple test for matchings of six ports.

\Needspace{5\baselineskip}
\begin{lemma}[Six ports]\label{finite:six}
Let $S$ be a set of six ports.
\begin{enumerate}
\item A perfect matching $A$ of $S$ closes a perfect matching $M$ of $S$ if and only
if $A\cap M=\varnothing$.
\item Let $A_1\neq A_2$ be perfect matchings of $S$ with a common pair $p$. If
neither of them closes $M$, then $p\in M$.
\item Let $A_1\ne A_2$ have a common pair $p$, let $A_3\neq A_4$ have a common pair
$q$, and suppose that $p$ and $q$ have exactly one port in common. Then
$\{A_1,A_2,A_3,A_4\}$ is flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
The components of $\Gamma(A,M)$ are cycles of even length whose lengths have the sum
six. If there are at least two components, then one of them has length two and
consists of a pair in $A\cap M$. Conversely, a pair in $A\cap M$ is a component with
two ports. This proves (i).

For (ii), suppose that $p\notin M$ and that neither matching closes $M$. By (i) there
are pairs $p_1\in A_1\cap M$ and $p_2\in A_2\cap M$, and both differ from $p$. Hence
$p_1$ and $p_2$ belong to the matchings $A_1\setminus\{p\}$ and $A_2\setminus\{p\}$
of the same four ports. These matchings are different, so they have no common pair,
and every pair of one has exactly one port in common with every pair of the other.
Thus $p_1$ and $p_2$ are two different pairs of $M$ with a common port, which is
impossible. For (iii), suppose that no member closes $M$. By (ii) the matching $M$
contains $p$ and $q$, which are different pairs with a common port. This is again
impossible.
\end{proof}

The last fact compares two partitions of the ports that differ by an interchange of
two ports.

\Needspace{5\baselineskip}
\begin{lemma}[Interchanging two ports]\label{finite:cross}
Let a set $S$ of ports be the disjoint union of $S_1$ and $S_2$, let $a\in S_1$ and
$b\in S_2$, and put $S_1'=(S_1\setminus\{a\})\cup\{b\}$ and
$S_2'=(S_2\setminus\{b\})\cup\{a\}$. Let $M$ be a perfect matching of $S$ in which no
pair joins $S_1$ to $S_2$.
\begin{enumerate}
\item Some pair of $M$ joins $S_1'$ to $S_2'$.
\item Let $M_1'$ and $M_2'$ be the matchings of $S_1'$ and $S_2'$ that arise from the
pairs of $M$ in $S_1$ and in $S_2$ when $a$ is replaced by $b$ and $b$ is replaced by
$a$, respectively. If $A_1$ closes $M_1'$ and $A_2$ closes $M_2'$, then
$A_1\cup A_2$ closes $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\{a,s\}$ and $\{b,t\}$ be the pairs of $M$ that contain $a$ and $b$. Then
$s\in S_1\setminus\{a\}\subseteq S_1'$ and $a\in S_2'$, which proves (i). In (ii) the
matching $M_1'$ contains $\{b,s\}$, the matching $M_2'$ contains $\{a,t\}$, and $M$
is obtained from $M_1'\cup M_2'$ by replacing these two pairs by $\{a,s\}$ and
$\{b,t\}$. The multigraph $\Gamma(A_1\cup A_2,M_1'\cup M_2')$ consists of two cycles,
one through $\{b,s\}$ and one through $\{a,t\}$. Deleting these two edges leaves two
paths, one with ends $b,s$ and one with ends $a,t$. The edges $\{a,s\}$ and $\{b,t\}$
join them to a single cycle.
\end{proof}

\subsection{Two triangles joined by a bridge}\label{s:barbell}

Let $G$ consist of two disjoint triangles $acb$ and $edf$ and the edge $cd$. The
vertices $c$ and $d$ are cut vertices, and each of $a,b,e,f$ is eligible. The next
proposition proves \cref{th:root} for this graph.

\Needspace{5\baselineskip}
\begin{proposition}[Two triangles and a bridge]\label{finite:barbell}
The order $a<c<e<d<b<f$ of $G$ is flexible. Consequently, for every eligible vertex
$x$ of $G$ there is a flexible order of $G$ with smallest vertex $x$.
\end{proposition}

The second assertion follows from the first, because an automorphism of $G$ maps $a$
to any prescribed vertex among $a,b,e,f$. The proof of the first assertion combines
local choices in the two triangles, which we now describe.

\subhead{Local choices in a triangle}
Let $T$ be a triangle with the order $\alpha<\gamma<\beta$. We consider arms at the
six starts of $T$ together with one further path, which begins at $\gamma$ and
belongs to an additional port $\zeta$. The port $\zeta$ stands for an arm that enters
$T$ at $\gamma$ from outside. Exactly one of the starts $\alpha^+,\gamma^+,\beta^-$
is the \emph{departing} start. Its word in $T$ ends at $\gamma$, where its arm leaves
$T$. The starts $\alpha^-$ and $\beta^+$ always have the trivial words $\alpha$ and
$\beta$. \cref{finite:tab-triangle} lists eleven choices of the remaining words, and
its last column lists the pairs of ports other than the departing start whose words
end at the same vertex.

\tabletitle{finite:tab-triangle}{Local choices in a triangle.}
\begin{center}\smalltable
\begin{tabular}{@{}cccccccl@{}}
\toprule
Row&Departing&$\alpha^+$&$\gamma^-$&$\gamma^+$&$\beta^-$&$\zeta$&Pairs\\
\midrule
$\mathrm A_0$&$\alpha^+$&$\alpha\beta\gamma$&$\gamma\alpha$&$\gamma\beta$&$\beta\alpha\gamma$&$\gamma$&$\alpha^-\gamma^-,\ \beta^+\gamma^+,\ \beta^-\zeta$\\
$\mathrm A_1$&$\alpha^+$&$\alpha\beta\gamma$&$\gamma$&$\gamma\beta$&$\beta\alpha\gamma$&$\gamma\alpha$&$\alpha^-\zeta,\ \beta^+\gamma^+,\ \gamma^-\beta^-$\\
$\mathrm A_2$&$\alpha^+$&$\alpha\beta\gamma$&$\gamma\alpha$&$\gamma$&$\beta\alpha\gamma$&$\gamma\beta$&$\alpha^-\gamma^-,\ \beta^+\zeta,\ \gamma^+\beta^-$\\
$\mathrm A_3$&$\alpha^+$&$\alpha\beta\gamma$&$\gamma$&$\gamma$&$\beta\gamma\alpha$&$\gamma\alpha\beta$&$\alpha^-\beta^-,\ \beta^+\zeta,\ \gamma^-\gamma^+$\\
\addlinespace[2pt]
$\mathrm B_0$&$\gamma^+$&$\alpha\beta\gamma$&$\gamma\alpha$&$\gamma$&$\beta\alpha\gamma$&$\gamma\beta$&$\alpha^-\gamma^-,\ \beta^+\zeta,\ \alpha^+\beta^-$\\
$\mathrm B_1$&$\gamma^+$&$\alpha\beta\gamma$&$\gamma$&$\gamma$&$\beta\gamma\alpha$&$\gamma\alpha\beta$&$\alpha^-\beta^-,\ \beta^+\zeta,\ \alpha^+\gamma^-$\\
$\mathrm B_2$&$\gamma^+$&$\alpha\gamma\beta$&$\gamma$&$\gamma$&$\beta\alpha\gamma$&$\gamma\beta\alpha$&$\alpha^-\zeta,\ \beta^+\alpha^+,\ \gamma^-\beta^-$\\
\addlinespace[2pt]
$\mathrm V_0$&$\beta^-$&$\alpha\beta\gamma$&$\gamma\alpha$&$\gamma\beta$&$\beta\alpha\gamma$&$\gamma$&$\beta^+\gamma^+,\ \alpha^-\gamma^-,\ \alpha^+\zeta$\\
$\mathrm V_1$&$\beta^-$&$\alpha\beta\gamma$&$\gamma\alpha$&$\gamma$&$\beta\alpha\gamma$&$\gamma\beta$&$\beta^+\zeta,\ \alpha^-\gamma^-,\ \gamma^+\alpha^+$\\
$\mathrm V_2$&$\beta^-$&$\alpha\beta\gamma$&$\gamma$&$\gamma\beta$&$\beta\alpha\gamma$&$\gamma\alpha$&$\beta^+\gamma^+,\ \alpha^-\zeta,\ \gamma^-\alpha^+$\\
$\mathrm V_3$&$\beta^-$&$\alpha\gamma\beta$&$\gamma$&$\gamma$&$\beta\alpha\gamma$&$\gamma\beta\alpha$&$\beta^+\alpha^+,\ \alpha^-\zeta,\ \gamma^+\gamma^-$\\
\bottomrule
\end{tabular}
\end{center}

Each row has the following properties, which are read off from its words. The words
of $\alpha^+,\gamma^-,\gamma^+,\beta^-$ are arms of $T$ at these starts, and the word
of $\zeta$ is a path that starts at $\gamma$. The seven words, including the two
trivial ones, use every edge of $T$ exactly twice. The word of the departing start
ends at $\gamma$, and of the other six words exactly two end at each of
$\alpha,\gamma,\beta$, with the pairs of the last column. The row $\mathrm V_i$ is
obtained from $\mathrm A_i$ by interchanging $\alpha$ and $\beta$ and reversing all
signs.

Let $\mathcal A$, $\mathcal B$ and $\mathcal V$ be the sets of matchings in the last
column of the rows $\mathrm A_i$, $\mathrm B_i$ and $\mathrm V_i$. They are perfect
matchings of the six ports that remain when the departing start $\alpha^+$,
$\gamma^+$ or $\beta^-$, respectively, is omitted. The next lemma states which
matchings of these ports they close.

\Needspace{5\baselineskip}
\begin{lemma}[Triangle rows]\label{finite:triangle}
Let $M$ be a perfect matching of the six ports in question.
\begin{enumerate}
\item The set $\mathcal A$ is flexible. If $\{\beta^+,\gamma^+\}\notin M$, then $M$
is closed by the matching of $\mathrm A_0$ or of $\mathrm A_1$. If
$\{\alpha^-,\gamma^-\}\notin M$, then $M$ is closed by the matching of $\mathrm A_0$
or of $\mathrm A_2$.
\item The set $\mathcal V$ is flexible.
\item Some member of $\mathcal B$ closes $M$ unless
$M=\{\beta^+\zeta,\ \gamma^-\beta^-,\ \alpha^-\alpha^+\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The matchings of $\mathrm A_0$ and $\mathrm A_1$ are different and have the common
pair $\beta^+\gamma^+$, and those of $\mathrm A_0$ and $\mathrm A_2$ are different
and have the common pair $\alpha^-\gamma^-$. This gives the last two assertions of
(i) by \cref{finite:six}(ii). If none of the three matchings closes $M$, then $M$
contains $\beta^+\gamma^+$ and $\alpha^-\gamma^-$, hence also the pair
$\beta^-\zeta$ of the two remaining ports. In this case $M$ has no pair in common
with the matching of $\mathrm A_3$, which closes $M$ by \cref{finite:six}(i). Part
(ii) follows from (i) by the interchange of $\alpha$ and $\beta$ with a reversal of
signs.

For (iii), the matchings of $\mathrm B_0$ and $\mathrm B_1$ are different and have
the common pair $\beta^+\zeta$. If no member of $\mathcal B$ closes $M$, then
$\beta^+\zeta\in M$, and $M$ has a pair in common with
$\{\alpha^-\zeta,\ \beta^+\alpha^+,\ \gamma^-\beta^-\}$. Since $\beta^+$ and $\zeta$
are paired with each other in $M$, this pair is $\gamma^-\beta^-$. The remaining pair
of $M$ is $\alpha^-\alpha^+$.
\end{proof}

\subhead{Combination of two rows}
We apply the local choices on both sides of the bridge $cd$. On the left triangle we
take $(\alpha,\gamma,\beta)=(a,c,b)$ with the given order. On the right triangle we
take $(\alpha,\gamma,\beta)=(f,d,e)$ with the reversed order, in which $f$ is
smallest and $e$ is greatest. Thus on the right the symbols
\[
  \alpha^-,\ \alpha^+,\ \gamma^-,\ \gamma^+,\ \beta^-,\ \beta^+
  \quad\text{stand for}\quad
  f^+,\ f^-,\ d^+,\ d^-,\ e^+,\ e^- .
\]
An arm at one of these starts in the reversed order of $edf$ is an arm at the
corresponding start in the given order.

Choose a row for the left triangle and a row for the right triangle, and let $\delta$
and $\varepsilon$ be their departing starts. Every start other than $\delta$ and
$\varepsilon$ receives its word in the chosen row. The arm at $\delta$ is the
concatenation of its word, which ends at $c$, the edge $cd$, and the word of $\zeta$
in the right row, which starts at $d$. The arm at $\varepsilon$ is the concatenation
of its word, which ends at $d$, the edge $dc$, and the word of $\zeta$ in the left
row. We call the resulting family a \emph{combination} of the two rows. The next
lemma says when it is a system.

\Needspace{5\baselineskip}
\begin{lemma}[Combinations]\label{finite:combine}
Assume both of the following conditions.
\begin{enumerate}
\item $\delta=a^+$ or $\delta=c^+$; or $\delta=b^-$ and the right row is one of
$\mathrm A_0,\mathrm A_2$.
\item $\varepsilon=f^-$; or $\varepsilon=d^-$ and the left row is one of
$\mathrm A_0,\mathrm A_1$.
\end{enumerate}
Then the combination is a system on $G$. Its terminal matching is the union of the
matchings of the two rows, where $\zeta$ stands for $\varepsilon$ in the left row and
for $\delta$ in the right row.
\end{lemma}

\begin{proof}
Each word is a path, because the two triangles are disjoint. The arm at $\delta$
visits only vertices of $\{d,e,f\}$ after it leaves the left triangle. All of these
are greater than $a$ and $c$, which gives the sign condition for $a^+$ and $c^+$. For
$\delta=b^-$ the word of $\zeta$ in the right row is $\gamma$ or $\gamma\beta$, that
is, $d$ or $de$, and $d,e<b$. The arm at $\varepsilon$ visits only vertices of
$\{a,b,c\}$ after it leaves the right triangle. All of these are smaller than $f$.
For $\varepsilon=d^-$ the word of $\zeta$ in the left row is $\gamma$ or
$\gamma\alpha$, that is, $c$ or $ca$, and $a,c<d$. The other arms satisfy their sign
conditions by the choice of the rows.

Every edge of a triangle lies on exactly two arms by the property of the rows, and
$cd$ lies on the arms at $\delta$ and $\varepsilon$ only. The arm at $\varepsilon$
ends at the last vertex of the word of $\zeta$ on the left, and the arm at $\delta$
ends at the last vertex of the word of $\zeta$ on the right. Hence exactly two arms
end at each vertex, and the terminal matching is as stated.
\end{proof}

\begin{proof}[Proof of \cref{finite:barbell}]
Let $M$ be a perfect matching of $\signset(G)$. Consider first the combinations of
two rows of type $\mathrm A$, for which $\delta=a^+$ and $\varepsilon=f^-$. Their
terminal matchings are the unions of a member of $\mathcal A$ on the group
\[
  S_L=\{a^-,c^-,c^+,b^-,b^+,f^-\}\quad\text{and one on}\quad
  S_R=\{f^+,d^+,d^-,e^+,e^-,a^+\},
\]
where $f^-$ is the port $\zeta$ of the left triangle and $a^+$ is the port $\zeta$ of
the right one. The two choices are independent, and both sets are flexible by
\cref{finite:triangle}(i). If a pair of $M$ joins $S_L$ to $S_R$, then
\cref{lem:choices} gives a combination that closes $M$.

Suppose from now on that no pair of $M$ joins $S_L$ to $S_R$, and let $M_L$ and $M_R$
be the sets of pairs of $M$ in $S_L$ and in $S_R$. We write them in the names
$\alpha^-,\gamma^-,\gamma^+,\beta^-,\beta^+,\zeta$ of the respective triangle. We
change one departing start and apply \cref{finite:cross}(ii). There are three cases.

\case{$\alpha^-\gamma^-\notin M_R$} Take $\delta=b^-$ and $\varepsilon=f^-$, with a
row of type $\mathrm V$ on the left and one of the rows $\mathrm A_0,\mathrm A_2$ on
the right. These combinations are systems by \cref{finite:combine}. Compared with the
groups above, $b^-$ and $a^+$ are interchanged. The matching $M_L'$ of
\cref{finite:cross}(ii) arises from $M_L$ when $\beta^-$ is replaced by $\alpha^+$,
and it is closed by a member of $\mathcal V$. In the matching $M_R'$ the start $b^-$
replaces $a^+$ as the port $\zeta$, so $M_R'$ is given by the same pairs of names as
$M_R$. It does not contain $\alpha^-\gamma^-$, so it is closed by the matching of
$\mathrm A_0$ or $\mathrm A_2$. By \cref{finite:cross}(ii) the corresponding
combination closes $M$.

\case{$\alpha^-\gamma^-\in M_R$ and
$M_L\ne\{\beta^+\zeta,\ \gamma^-\beta^-,\ \alpha^-\gamma^+\}$} Take $\delta=c^+$ and
$\varepsilon=f^-$, with a row of type $\mathrm B$ on the left and a row of type
$\mathrm A$ on the right. Now $c^+$ and $a^+$ are interchanged. The matching $M_L'$
arises from $M_L$ when $\gamma^+$ is replaced by $\alpha^+$, so it differs from
$\{\beta^+\zeta,\ \gamma^-\beta^-,\ \alpha^-\alpha^+\}$ and is closed by a member of
$\mathcal B$ by \cref{finite:triangle}(iii). The matching $M_R'$ is closed by a
member of $\mathcal A$. Again \cref{finite:cross}(ii) applies.

\case{$\alpha^-\gamma^-\in M_R$ and
$M_L=\{\beta^+\zeta,\ \gamma^-\beta^-,\ \alpha^-\gamma^+\}$} Take $\delta=a^+$ and
$\varepsilon=d^-$, with one of the rows $\mathrm A_0,\mathrm A_1$ on the left and a
row of type $\mathrm B$ on the right. These combinations are systems by
\cref{finite:combine}. Now $f^-\in S_L$ and $d^-\in S_R$ are interchanged. The start
$d^-$ replaces $f^-$ as the port $\zeta$ on the left, so $M_L'$ is given by the same
pairs of names as $M_L$. It contains $\beta^+\zeta$ and therefore does not contain
$\beta^+\gamma^+$, so it is closed by the matching of $\mathrm A_0$ or $\mathrm A_1$.
The matching $M_R'$ arises from $M_R$ when $\gamma^+$ is replaced by $\alpha^+$. It
still contains the pair $\alpha^-\gamma^-$, so it is different from the exceptional
matching of \cref{finite:triangle}(iii), and a member of $\mathcal B$ closes it. By
\cref{finite:cross}(ii) the corresponding combination closes $M$.
\end{proof}

\subsection{A chain of three triangles}\label{s:chain}

Let $G$ be the graph on seven vertices that consists of the three triangles $avb$,
$xvu$ and $cud$. The triangle $xvu$ meets the other two in the cut vertices $v$ and
$u$, respectively. The next proposition treats this graph with the root $x$; it is
used once, in \cref{s:smallcut}.

\Needspace{5\baselineskip}
\begin{proposition}[Three triangles]\label{finite:chain}
The order $x<a<v<c<u<b<d$ of $G$ is flexible.
\end{proposition}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$.

\case{$\{x^-,v^-\}\notin M$} The graph $G-x$ consists of the triangles $avb$ and
$cud$ and the edge $vu$. In the order $a<v<c<u<b<d$ it is the ordered graph of
\cref{finite:barbell}, where $a,v,c,u,b,d$ play the roles of $a,c,e,d,b,f$. Let
$\Sigma$ be a system on $G-x$ in this order. We define a family $\Sigma'$ on $G$ by
\[
  \Sigma'_{x^-}=x,\qquad \Sigma'_{v^-}=vx,\qquad
  \Sigma'_{x^+}=xu\,\Sigma_{u^-},\qquad \Sigma'_{u^-}=uxv\,\Sigma_{v^-},
\]
and $\Sigma'_s=\Sigma_s$ for all other starts $s$. The arm at $x^+$ is a path because
$\Sigma_{u^-}$ avoids $x$, and all its later vertices are greater than $x$. The
vertices of $\Sigma_{v^-}$ are smaller than or equal to $v$, hence smaller than $u$,
and they are different from $x$. Thus the word at $u^-$ is a path that satisfies the
sign condition. The edge $xu$ lies on the arms at $x^+$ and $u^-$, the edge $xv$ lies
on the arms at $v^-$ and $u^-$, and every edge of $G-x$ is used as often as in
$\Sigma$. The arms at $x^-$ and $v^-$ end at $x$, and the arms at $x^+$ and $u^-$ end
at the terminal vertices of $\Sigma_{u^-}$ and $\Sigma_{v^-}$, respectively. Hence
$\Sigma'$ is a system on $G$.

The pair $\{x^-,v^-\}$ at $x$ does not belong to $M$, and we suppress it. The
matching of the other starts that remains from $A(\Sigma')$ becomes $A(\Sigma)$ when
$x^+$ is renamed $u^-$ and $u^-$ is renamed $v^-$. Under this renaming the current
matching is a perfect matching of $\signset(G-x)$. By \cref{finite:barbell} some
$\Sigma$ closes it, and by \cref{finite:suppress}(i) the corresponding $\Sigma'$
closes $M$.

\case{$\{x^-,v^-\}\in M$} We use the rows of \cref{finite:tab-triangle} on the
triangle $avb$ with $(\alpha,\gamma,\beta)=(a,v,b)$ in the given order, and on the
triangle $duc$ with $(\alpha,\gamma,\beta)=(d,u,c)$ in the reversed order. On the
right the symbols $\alpha^-,\alpha^+,\gamma^-,\beta^-,\beta^+$ stand for
$d^+,d^-,u^+,c^+,c^-$. The word of $\gamma^+$ on the right is used as the last part
of another arm, as described below. Choose a row of type $\mathrm A$ or $\mathrm V$
on the left, with departing start $\delta\in\{a^+,b^-\}$, and a row of type
$\mathrm A$ on the right, with departing start $d^-$. Write $Z_L$ and $Z_R$ for the
words of $\zeta$ in the left and the right row, and $Q_R$ for the word of $\gamma^+$
in the right row. The path $Z_L$ starts at $v$, and the paths $Z_R$ and $Q_R$ start
at $u$. We define the arms as follows.
\begin{enumerate}
\item The arms at $x^-$ and $u^-$ are $x$ and $ux$.
\item The arm at $d^-$ is the word of $d^-$ in the right row, which is $dcu$,
followed by the path $uxv$ and by $Z_L$.
\item The arm at $x^+$ is $xvu$ followed by $Z_R$.
\item The arm at $\delta$ is its word in the left row, which is $abv$ or $bav$,
followed by the edge $vu$ and by $Q_R$.
\item The starts $a^\pm,b^\pm,v^\pm$ other than $\delta$ have their words in the left
row, and $d^+,u^+,c^+,c^-$ have their words in the right row.
\end{enumerate}

We verify that this is a system. The arm at $d^-$ consists of $d,c,u,x,v$ and
possibly further vertices of $\{a,b\}$. It is a path, and $d$ is the greatest vertex.
The arm at $x^+$ visits $x,v,u$ and possibly further vertices of $\{c,d\}$. It is a
path, and $x$ is the smallest vertex. In every row of type $\mathrm A$ the word of
$\gamma^+$ is $\gamma$ or $\gamma\beta$, so $Q_R$ is $u$ or $uc$. Hence the arm at
$\delta$ is a path. All its later vertices are greater than $a$ if $\delta=a^+$, and
they are smaller than $b$ if $\delta=b^-$, since $a,v,c,u<b$. The arm at $u^-$ and
the arms in (v) satisfy their sign conditions. The edges of $avb$ and $cud$ lie on
exactly two arms each by the property of the rows. The edge $xv$ lies on the arms at
$d^-$ and $x^+$, the edge $xu$ lies on those at $u^-$ and $d^-$, and the edge $vu$
lies on those at $x^+$ and $\delta$. The arms at $x^-$ and $u^-$ end at $x$. At the
vertices $a,v,b$ the terminal vertices are those of the left row with $\zeta$
replaced by $d^-$. At $c,u,d$ they are those of the right row with $\zeta$ replaced
by $x^+$ and $\gamma^+$ replaced by $\delta$. So exactly two arms end at every
vertex.

The pair $\{x^-,u^-\}$ at $x$ is not in $M$, because $x^-$ is paired with $v^-$ in
$M$. We suppress it. The remaining twelve starts are divided into two groups. For
$\delta=a^+$ they are
\[
  S_L=\{a^-,v^-,v^+,b^-,b^+,d^-\},\qquad S_R=\{d^+,u^+,c^+,c^-,x^+,a^+\},
\]
and for $\delta=b^-$ the starts $b^-$ and $a^+$ are interchanged. In both cases the
two rows are chosen independently. On the left they give the set $\mathcal A$ for
$\delta=a^+$ and the set $\mathcal V$ for $\delta=b^-$, and on the right they give
the set $\mathcal A$. All these sets are flexible by \cref{finite:triangle}. By
\cref{finite:cross}(i) the current matching has a pair that joins the two groups for
at least one of the two values of $\delta$. For this value \cref{lem:choices} gives
two rows whose terminal matching closes the current matching, and
\cref{finite:suppress}(i) shows that the resulting system closes $M$.
\end{proof}

\subsection{Two-connected graphs of orders five and six}\label{s:tinycore}

Let $G$ be a $2$-connected graph with five or six vertices, and let $x$ be an
eligible vertex of $G$. We put
\[
  H=G-x\qquad\text{and}\qquad X=N(x).
\]
Then $H$ is connected and $2\le|X|<|V(H)|$, since $G$ is $2$-connected and $x$ has a
non-neighbour. We look for a flexible order of $G$ with smallest vertex $x$.

Suppose that $H$ has a cut vertex, and let $B$ be an end block of $H$ with the cut
vertex $c$. Since $G-c$ is connected and $x$ is the only vertex outside $B$ that can
be adjacent to $B-c$ in $G-c$, the set $X$ contains a vertex of $B-c$. In particular,
every leaf of $H$ belongs to $X$. If $H$ is complete, then $X$ is a nonempty proper
subset of the clique $H$, and \cref{prop:dense}(ii), with $x$ in the role of the
vertex $0$ and $m=|V(H)|\in\{4,5\}$, gives a flexible order with smallest vertex $x$.

We settle order five in this subsection. For order six we distinguish the graphs $H$
by their blocks if $H$ has a cut vertex, and by their complements if $H$ is
$2$-connected. In the latter case every vertex of $H$ has degree at least two in $H$,
so the complement of $H$ has maximum degree at most two.

\subhead{Notation for systems}
In the rest of the section the vertices of the ordered graphs are usually the digits
$0,1,\ldots,n-1$ in their natural order. We write $L_i$ and $R_i$ for the starts
$i^-$ and $i^+$, and also for the arms at these starts. Thus $R_1=\txt{132}$ means
that the arm at $1^+$ is the path $132$. The \emph{target} of a start is the terminal
vertex of its arm, that is, the last letter of its word. Sums of edges record
multiplicities: the statement that some arms use $2(01+12)+34$ means that each of the
edges $01$ and $12$ is used twice by them, the edge $34$ is used once, and no other
edge is used. The edges $ij$ and $ji$ are the same.

\subhead{Two induced paths}
The first construction for order five joins two induced paths on three vertices.

\Needspace{5\baselineskip}
\begin{lemma}[Two induced paths]\label{finite:paths}
Let $x,y,z,s,t$ be the vertices of a graph $G$ of order five. If $xyz$ and $zst$ are
induced paths of $G$, then the order $x<y<z<s<t$ is flexible.
\end{lemma}

\begin{proof}
By \cref{lem:trees} the orders $x<y<z$ and $z<s<t$ of the two paths are flexible. The
vertex $z$ is adjacent to $s$, so it is the greatest of $x,y,z$ that has a neighbour
in $\{s,t\}$. \cref{lem:greatest}, with $D$ the path $xyz$ and $R=\{s,t\}$, gives the
assertion. It includes all edges between $\{x,y\}$ and $\{s,t\}$.
\end{proof}

\subhead{The complete bipartite graph $K_{2,3}$}
The next construction treats $K_{2,3}$ and the graph obtained from it by an edge
inside the class of three vertices.

\Needspace{5\baselineskip}
\begin{lemma}\label{finite:kttp}
Let $G$ be the graph on $0,1,2,3,4$ with the edges
\[
  01,\ 02,\ 04,\ 13,\ 23,\ 34
\]
and possibly the further edge $12$. The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. In all systems below $L_0=\txt{0}$
and $R_4=\txt{4}$. The remaining words are given in the text and in
\cref{finite:tab-kttp}, in which every row lists three words and their targets. Each
word there is a path of $G$ and satisfies the sign condition of its start. In every
part of the table the four rows have the same three targets in different positions.
The first and the second row differ by an exchange between two targets, and so do the
third and the fourth, the first and the third, and the second and the fourth. These
exchanges are listed below the respective part. At every row two different pairs of
the three targets can be exchanged in this way, so the exchanges connect the three
targets.

\tabletitle{finite:tab-kttp}{Words for \cref{finite:kttp}. The line below each part
gives the targets exchanged between rows 1 and 2, rows 3 and 4, rows 1 and 3, and
rows 2 and 4.}
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{\hspace{2.4em}}cccc@{}}
\toprule
\multicolumn{4}{c}{(a)}&\multicolumn{4}{c}{(b)}\\
\cmidrule(r){1-4}\cmidrule(l){5-8}
$R_0$&$R_1$&$L_4$&Targets&$R_0$&$R_1$&$L_4$&Targets\\
\midrule
\txt{043}&\txt{1}&\txt{40132}&\txt{312}&\txt{0431}&\txt{12}&\txt{40123}&\txt{123}\\
\txt{0432}&\txt{1}&\txt{4013}&\txt{213}&\txt{0431}&\txt{123}&\txt{4012}&\txt{132}\\
\txt{043}&\txt{132}&\txt{401}&\txt{321}&\txt{04312}&\txt{1}&\txt{40123}&\txt{213}\\
\txt{0432}&\txt{13}&\txt{401}&\txt{231}&\txt{04312}&\txt{123}&\txt{401}&\txt{231}\\
\multicolumn{4}{c}{$23,\ 23,\ 12,\ 13$}&\multicolumn{4}{c}{$23,\ 13,\ 12,\ 12$}\\
\midrule
\multicolumn{4}{c}{(c)}&\multicolumn{4}{c}{(d)}\\
\cmidrule(r){1-4}\cmidrule(l){5-8}
$R_1$&$R_2$&$L_4$&Targets&$R_1$&$R_2$&$R_3$&Targets\\
\midrule
\txt{123}&\txt{234}&\txt{402}&\txt{342}&\txt{12}&\txt{234}&\txt{3}&\txt{243}\\
\txt{1234}&\txt{23}&\txt{402}&\txt{432}&\txt{1234}&\txt{2}&\txt{3}&\txt{423}\\
\txt{12}&\txt{234}&\txt{4023}&\txt{243}&\txt{12}&\txt{23}&\txt{34}&\txt{234}\\
\txt{1234}&\txt{2}&\txt{4023}&\txt{423}&\txt{123}&\txt{2}&\txt{34}&\txt{324}\\
\multicolumn{4}{c}{$34,\ 24,\ 23,\ 23$}&\multicolumn{4}{c}{$24,\ 23,\ 34,\ 34$}\\
\bottomrule
\end{tabular}
\end{center}

\case{$\{L_0,L_2\}\notin M$} Set $L_1=\txt{1}$, $L_2=\txt{20}$ and $L_3=\txt{3102}$,
and choose
\[
  (R_2,R_3)=(\txt{234},\txt{3})\quad\text{or}\quad(\txt{23},\txt{34}).
\]
These arms use $2(02)+01+13+23+34$. Independently of this choice, take the words
$R_0,R_1,L_4$ from a row of part (a) if $12$ is absent, and from a row of part (b) if
$12$ is present. The words of each row of part (a) use $2(04)+01+13+23+34$, and those
of each row of part (b) use $2(04+12)+01+13+23+34$. Hence every edge is used twice.
The arms with target $0$ are $L_0$ and $L_2$. The targets of $L_1,L_3,R_4$ are
$1,2,4$, those of $R_2,R_3$ are $3$ and $4$ in some order, and those of
$R_0,R_1,L_4$ are $1,2,3$ in some order. So every vertex is the target of exactly two
starts.

The pair $\{L_0,L_2\}$ at $0$ is common to all these systems and does not belong to
$M$. The two choices of $(R_2,R_3)$ differ by an exchange between $3$ and $4$, and the
exchanges in the table connect $1,2,3$. By \cref{finite:exchange} with
$U=\{1,2,3,4\}$ one of the systems closes $M$.

\case{$\{L_0,L_2\}\in M$ and $12$ is absent} Set $L_1=\txt{1}$ and $L_2=\txt{201}$,
and make the following three choices independently.
\begin{center}\smalltable
\begin{tabular}{@{}ccccl@{}}
\toprule
Starts&First choice&Second choice&Targets&Edges used\\
\midrule
$(L_3,L_4)$&$(\txt{310},\txt{402})$&$(\txt{3102},\txt{40})$&$0,2$&$01+02+04+13$\\
$(R_0,R_1)$&$(\txt{0432},\txt{13})$&$(\txt{043},\txt{132})$&$2,3$&$04+13+23+34$\\
$(R_2,R_3)$&$(\txt{234},\txt{3})$&$(\txt{23},\txt{34})$&$3,4$&$23+34$\\
\bottomrule
\end{tabular}
\end{center}
Both choices in a row use the edges in the last column. Together with the arm
$\txt{201}$ they use every edge twice. The targets of $L_0,L_1,L_2,R_4$ are
$0,1,1,4$, so every vertex is the target of exactly two starts. The pair at $1$ is
$\{L_1,L_2\}$ in all these systems. It does not belong to $M$, because $M$ pairs
$L_2$ with $L_0$. The two choices in each row differ by an exchange between the two
targets of the row, and these exchanges connect $0,2,3,4$. \cref{finite:exchange}
with $U=\{0,2,3,4\}$ gives a system that closes $M$.

\case{$\{L_0,L_2\}\in M$, $\{L_1,L_3\}\notin M$ and $12$ is present} Set
\[
  L_1=\txt{1},\quad L_2=\txt{201},\quad L_3=\txt{310},\quad
  R_0=\txt{04312},\quad R_3=\txt{3},
\]
and take $R_1,R_2,L_4$ from a row of part (c). The arms just listed use
$2(01+13)+02+04+34+12$, and the words of each row use $02+04+12+2(23)+34$. So every
edge is used twice. The pairs at $0$ and $1$ are $\{L_0,L_3\}$ and $\{L_1,L_2\}$. The
targets of $R_0,R_3,R_4$ are $2,3,4$, and those of $R_1,R_2,L_4$ are $2,3,4$ in some
order. So every vertex is the target of exactly two starts. Let $B$ consist of the
pairs at $0$ and $1$. Since $\{L_0,L_2\}\in M$, a cycle of $(\signset(G),M\sqcup B)$
would contain the path $L_3L_0L_2L_1$ and hence the pair $\{L_1,L_3\}$ of $M$, which
is excluded. Hence there is no cycle. The exchanges in the table connect $2,3,4$, and
\cref{finite:exchange} with $U=\{2,3,4\}$ applies.

\case{$\{L_0,L_2\},\{L_1,L_3\}\in M$ and $12$ is present} Set
\[
  L_1=\txt{10},\quad L_2=\txt{2},\quad L_3=\txt{3201},\quad
  L_4=\txt{40213},\quad R_0=\txt{0431},
\]
and take $R_1,R_2,R_3$ from a row of part (d). The arms just listed use
$2(01+02+04+13)+12+23+34$, and the words of each row use $12+23+34$. So every edge is
used twice. The pairs at $0$ and $1$ are $\{L_0,L_1\}$ and $\{L_3,R_0\}$. The targets
of $L_2,L_4,R_4$ are $2,3,4$, and those of $R_1,R_2,R_3$ are $2,3,4$ in some order.
So every vertex is the target of exactly two starts. Let $B$ consist of the pairs at
$0$ and $1$. In $(\signset(G),M\sqcup B)$ the component of $L_0$ contains the path
$L_2L_0L_1L_3R_0$, which covers all starts in the pairs of $B$, and $L_2$ is not
covered by $B$. So there is no cycle. The exchanges in the table connect $2,3,4$, and
\cref{finite:exchange} with $U=\{2,3,4\}$ applies.
\end{proof}

\subhead{A diamond with both vertices of degree two adjacent to the root}
The last construction for order five concerns a diamond, that is, the graph
obtained from $K_4$ by deleting one edge. Its vertices of degree three are called
\emph{high} and its vertices of degree two are called \emph{low}.

\Needspace{5\baselineskip}
\begin{lemma}\label{finite:diamond}
Let $G$ be the graph on $0,1,2,3,4$ with the edges
\[
  01,\ 02,\ 12,\ 13,\ 23,\ 04,\ 34
\]
and possibly the further edge $24$. The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. In all systems below $L_0=\txt{0}$
and $R_4=\txt{4}$, and
\begin{equation}\label{finite:low}
  (L_1,L_2)=(\txt{10},\txt{21})\quad\text{or}\quad(\txt{1},\txt{210}).
\end{equation}
Both choices use $01+12$ and have the targets $0$ and $1$ in some order.

\case{$24$ is absent} Set $L_3=\txt{3102}$. Choose
$(R_2,R_3)=(\txt{234},\txt{3})$ or $(\txt{23},\txt{34})$, choose one of the two
alternatives in \eqref{finite:low}, and choose a row of the following table. The three
choices are independent.
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{}}
\toprule
$R_0$&$R_1$&$L_4$&Targets\\
\midrule
\txt{0431}&\txt{12}&\txt{4023}&\txt{123}\\
\txt{0432}&\txt{1}&\txt{40213}&\txt{213}\\
\txt{0432}&\txt{13}&\txt{4021}&\txt{231}\\
\txt{0431}&\txt{123}&\txt{402}&\txt{132}\\
\bottomrule
\end{tabular}
\end{center}
The words are paths of $G$ that satisfy the sign conditions. Each row of the table
uses $2(04)+02+12+13+23+34$, the arm $L_3$ uses $01+02+13$, the arms $R_2,R_3$ use
$23+34$, and $L_1,L_2$ use $01+12$. So every edge is used twice. The targets of
$L_0,L_3,R_4$ are $0,2,4$, those of $L_1,L_2$ are $0,1$, those of $R_2,R_3$ are
$3,4$, and those of $R_0,R_1,L_4$ are $1,2,3$, in some order in each of the last
three cases. So every vertex is the target of exactly two starts.

The passages from row 1 to row 2, from row 2 to row 3, from row 3 to row 4 and from
row 4 to row 1 are exchanges between the targets $12$, $13$, $12$ and $23$,
respectively. At every row the passages to the two neighbouring rows exchange two
different pairs of targets, so they connect $1,2,3$. The other two choices give
exchanges between $0$ and $1$ and between $3$ and $4$. Hence the exchanges connect
all five vertices, and the set of these systems is flexible by \cref{cor:exchange}.

\case{$24$ is present} In \eqref{finite:low} the pair at $0$ is $\{L_0,L_1\}$ for the
first alternative and $\{L_0,L_2\}$ for the second. At least one of these pairs is
not in $M$. We fix such an alternative and suppress the pair at $0$. Let
$E\in\{L_1,L_2\}$ be the other start, whose arm ends at $1$. If $\{E,R_0\}$ is not a
pair of the current matching, we take the remaining words from the first half of
\cref{finite:tab-diamond}, and otherwise from the second half.

\tabletitle{finite:tab-diamond}{Words for \cref{finite:diamond} with the edge $24$. The
last column gives the pairs of the six remaining starts.}
\begin{center}\smalltable
\begin{tabular}{@{}ccccccl@{}}
\toprule
$R_0$&$R_1$&$R_2$&$L_3$&$R_3$&$L_4$&Pairs\\
\midrule
\txt{04231}&\txt{12}&\txt{243}&\txt{3102}&\txt{34}&\txt{4023}&
  $L_3R_1,\ R_2L_4,\ R_3R_4$\\
\txt{04321}&\txt{1342}&\txt{24}&\txt{3102}&\txt{3}&\txt{4023}&
  $L_3R_1,\ R_3L_4,\ R_2R_4$\\
\txt{04231}&\txt{123}&\txt{243}&\txt{3102}&\txt{34}&\txt{402}&
  $L_3L_4,\ R_1R_2,\ R_3R_4$\\
\txt{04231}&\txt{1243}&\txt{234}&\txt{3102}&\txt{3}&\txt{402}&
  $L_3L_4,\ R_1R_3,\ R_2R_4$\\
\addlinespace[2pt]
\txt{042}&\txt{123}&\txt{243}&\txt{3102}&\txt{34}&\txt{40231}&
  $L_3L_4,\ R_1R_2,\ R_3R_4$\\
\txt{0432}&\txt{1243}&\txt{24}&\txt{3102}&\txt{3}&\txt{40231}&
  $L_3L_4,\ R_1R_3,\ R_2R_4$\\
\txt{042}&\txt{132}&\txt{243}&\txt{3201}&\txt{34}&\txt{40213}&
  $L_3R_1,\ R_2L_4,\ R_3R_4$\\
\txt{0432}&\txt{1342}&\txt{24}&\txt{3201}&\txt{3}&\txt{40213}&
  $L_3R_1,\ R_3L_4,\ R_2R_4$\\
\bottomrule
\end{tabular}
\end{center}

Every word in the table is a path of $G$ and satisfies the sign condition of its
start. Each row uses $01+12+2(02+04+13+23+24+34)$. Together with $L_1,L_2$ every edge
is used twice. The eight targets of $E$, $R_4$ and the six words of a row are
$1,2,3,4$, each twice, and the pair at $0$ consists of $L_0$ and one of $L_1,L_2$.
Hence every row gives a system.

In the first half $R_0$ has the target $1$, so $\{E,R_0\}$ is the pair at $1$. It is
not a pair of the current matching, and we suppress it. In the second half $R_0$ has
the target $2$, and $\{E,R_0\}$ is a pair of the current matching. We identify the
vertices $1$ and $2$. The remaining start with target $1$ is then paired with the
remaining start with target $2$; these are $L_4$ and $L_3$ in the fifth and sixth
rows of the table, and $L_3$ and $R_1$ in the last two rows. In both halves the six
starts $R_1,R_2,L_3,R_3,L_4,R_4$ remain, with the pairs given in the last column. In
each half two different matchings have the common pair $L_3R_1$, and two different
matchings have the common pair $L_3L_4$. These two pairs have exactly the start $L_3$
in common. By \cref{finite:six}(iii) one of the four rows closes the current
matching, and by \cref{finite:suppress} the corresponding system closes $M$.
\end{proof}

\subhead{All graphs of order five}
The three lemmas and \cref{prop:dense} together settle order five.

\Needspace{5\baselineskip}
\begin{proposition}[Order five]\label{finite:five}
Let $G$ be a $2$-connected graph with five vertices and let $x$ be an eligible vertex
of $G$. Then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

\begin{proof}
The graph $H=G-x$ is a connected graph on four vertices. Hence it is a path, a star, a
paw (a triangle with one further vertex that is adjacent to exactly one vertex
of the triangle), a cycle of length four, a diamond or $K_4$. We have
$2\le|X|\le3$, and $X$ contains every leaf of $H$.

\case{$H$ is a path} Let $H=h_1h_2h_3h_4$. The ends $h_1$ and $h_4$ belong to $X$, and
$|X|\le3$, so one of $h_2,h_3$ is not in $X$. By symmetry let $h_2\notin X$. Then
$xh_1h_2$ and $h_2h_3h_4$ are induced paths, and \cref{finite:paths} gives the order
$x<h_1<h_2<h_3<h_4$.

\case{$H$ is a star} All three leaves belong to $X$, so the centre does not. The graph
$G$ is the graph of \cref{finite:kttp} without the edge $12$, where $x$ is the vertex
$0$ and the centre is the vertex $3$.

\case{$H$ is a paw} Let $abc$ be the triangle and $d$ the leaf, adjacent to $a$. Then
$d\in X$, and $X$ contains $b$ or $c$ by the remark on end blocks above. By symmetry
let $b\in X$. If $c\notin X$, then $xbc$ and $cad$ are induced paths, and
\cref{finite:paths} gives the order $x<b<c<a<d$. If $c\in X$, then $X=\{b,c,d\}$ and
$a\notin X$. In this case $G$ is the graph of \cref{finite:kttp} with the edge $12$,
where $x,b,c,a,d$ are the vertices $0,1,2,3,4$.

\case{$H$ is a cycle of length four} Since $X$ is a nonempty proper subset of $V(H)$
and $H$ is connected, there are adjacent vertices $y\in X$ and $z\notin X$. The path
$xyz$ is induced. The graph $H-y$ is an induced path $zst$ with end $z$, and
\cref{finite:paths} gives the order $x<y<z<s<t$.

\case{$H$ is a diamond} Let $p,q$ be the low and $a,b$ the high vertices. Suppose
first that a low vertex, say $p$, is not in $X$. Since $|X|\ge2$, one of the high
vertices, say $a$, belongs to $X$. Then $xap$ is an induced path, and so is $pbq$,
because $p$ and $q$ are not adjacent. \cref{finite:paths} gives the order
$x<a<p<b<q$. Suppose now that $p,q\in X$. Since $|X|\le3$, one of the high vertices,
say $a$, is not in $X$. In the order $p<a<b<q<x$ the graph $G$ is the ordered graph
of \cref{finite:diamond}, where the edge $24$ is present exactly when $b\in X$. This
order is flexible, and hence so is its reverse, in which $x$ is the smallest vertex.

\case{$H$ is complete} The order is given by \cref{prop:dense}(ii) with $m=4$.
\end{proof}

\cref{finite:tab-five} lists the pairs $(G,x)$ of \cref{finite:five} up to
isomorphism. For each graph $H$ it contains, up to automorphisms of $H$, all sets $X$
such that $2\le|X|\le3$ and $X$ contains a vertex of $B-c$ for every end block $B$ of
$H$ with cut vertex $c$. These conditions are necessary, as we have seen. They are
also sufficient for $G$ to be $2$-connected: the graph $G-x=H$ is connected; if $v$ is
not a cut vertex of $H$, then $H-v$ is connected and contains a neighbour of $x$; and
if $v$ is a cut vertex of $H$, then every component of $H-v$ contains all vertices
other than the cut vertex of some end block of $H$, and hence a neighbour of $x$.

In the table the path and the cycle are $h_1h_2h_3h_4$ and
$h_1h_2h_3h_4h_1$, the paw and the diamond are labelled as in the proof, and
$K_{2,3}+e$ denotes $K_{2,3}$ with an edge added inside the class of three vertices.
The \emph{house} is a cycle of length five with one chord, the \emph{gem} is a path
on four vertices with a further vertex adjacent to all of them, $W_4$ is a cycle of
length four with such a further vertex, and $K_5-P_3$ arises from $K_5$ by deleting
two edges with a common end. These are the nine $2$-connected graphs of order five
other than $K_5$, which has no eligible vertex.

\tabletitle{finite:tab-five}{The $2$-connected graphs $G$ of order five with an eligible
vertex $x$.}
\begin{center}\smalltable
\begin{tabular}{@{}llll@{}}
\toprule
$H=G-x$&$X=N(x)$&$G$&Order given by\\
\midrule
Path&$\{h_1,h_4\}$&$C_5$&\cref{finite:paths}\\
Path&$\{h_1,h_3,h_4\}$&House&\cref{finite:paths}\\
Star&The three leaves&$K_{2,3}$&\cref{finite:kttp}\\
Paw&$\{b,d\}$&House&\cref{finite:paths}\\
Paw&$\{a,b,d\}$&Gem&\cref{finite:paths}\\
Paw&$\{b,c,d\}$&$K_{2,3}+e$&\cref{finite:kttp}\\
Cycle&$\{h_1,h_2\}$&House&\cref{finite:paths}\\
Cycle&$\{h_1,h_3\}$&$K_{2,3}$&\cref{finite:paths}\\
Cycle&$\{h_1,h_2,h_3\}$&$K_{2,3}+e$&\cref{finite:paths}\\
Diamond&$\{a,b\}$&$K_{1,1,3}$&\cref{finite:paths}\\
Diamond&$\{a,q\}$&Gem&\cref{finite:paths}\\
Diamond&$\{a,b,q\}$&$K_5-P_3$&\cref{finite:paths}\\
Diamond&$\{p,q\}$&$K_{2,3}+e$&\cref{finite:diamond}\\
Diamond&$\{b,p,q\}$&$W_4$&\cref{finite:diamond}\\
$K_4$&Two vertices&$K_5-P_3$&\cref{prop:dense}(ii)\\
$K_4$&Three vertices&$K_5-e$&\cref{prop:dense}(ii)\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Order six when deleting the root leaves a cut vertex}\label{fin:cut}

In this subsection $G$ is a $2$-connected graph with six vertices and $x$ is an eligible
vertex of $G$ such that $H=G-x$ has a cut vertex. As before we put $X=N(x)$. We recall
that $2\le|X|\le4$, that $X$ contains a vertex of $B-c$ for every end block $B$ of $H$
with cut vertex $c$, and that in particular every leaf of $H$ belongs to $X$. A vertex
of $H$ is called \emph{missed} if it does not belong to $X$. At least one vertex is
missed.

The aim of the subsection is \cref{fincut:main}, which gives a flexible order of $G$
with smallest vertex $x$. We first prove three lemmas that reduce the problem to smaller
graphs or to the lemma on pairs. They leave six pairs $(G,x)$, for which we then
describe systems explicitly.

\subhead{Removal of a neighbour of the root}
The first reduction places $x$ and one of its neighbours after a tree and applies
\cref{lem:pair}.

\Needspace{5\baselineskip}
\begin{lemma}[Pair test]\label{fincut:pairtest}
Let $y\in X$ be a vertex such that $H-y$ is a tree and $y$ has a missed neighbour in
$H-y$. Let $z$ be a leaf of $H-y$ that is adjacent to exactly one of $x$ and $y$. Then
$G$ has a flexible order with smallest vertex $x$.
\end{lemma}

\begin{proof}
The tree $H-y$ has four vertices and hence a leaf $l\ne z$. By \cref{lem:trees}(ii) it
has a flexible order with smallest vertex $l$ and greatest vertex $z$. We place $y$ and
then $x$ after all vertices of $H-y$. The vertices $y<x$ are adjacent. In the terms of
\cref{pair:contacts}, with $y$ and $x$ in the roles of $a$ and $b$, the missed neighbour
of $y$ is a contact that is exclusive to $y$, and the last contact is $z$, which is
exclusive to $y$ or to $x$. By \cref{lem:pair}(i) this order of $G$ is flexible. In the
reverse order, which is flexible as well, $x$ is the smallest vertex.
\end{proof}

\subhead{Concatenation with a relaxed arm}
The second reduction uses \cref{lem:greatest} in a situation where the order of the
second piece is flexible only if one of its arms may violate the sign condition. Let $K$
be an ordered graph and let $r$ be a vertex of $K$. A \emph{system relaxed at} $r^-$ is
a family $\Theta=(\Theta_s)_{s\in\signset(K)}$ of paths of $K$ that satisfies conditions
(i) and (ii) of \cref{def:system}, in which $\Theta_s$ is an arm at $s$ for every
$s\ne r^-$, and $\Theta_{r^-}$ is an arbitrary path of $K$ with first vertex $r$.
Systems relaxed at $r^+$ are defined in the same way. Every system on $K$ is relaxed at
$r^-$ and at $r^+$. The terminal matching of a relaxed system and the flexibility of a
set of relaxed systems are defined as for systems. The next lemma shows that such a set
can be used in a concatenation if the path that arrives at $r$ from the first piece
accepts all continuations.

\Needspace{5\baselineskip}
\begin{lemma}[Concatenation with a relaxed arm]\label{fincut:concat}
Let $V(G)$ be the disjoint union of two nonempty sets, and let $D$ and $R$ be the
subgraphs induced by them. Let $D$ have a flexible order whose greatest vertex $h$ has a
neighbour in $R$, and let an order of $h+R$ with smallest vertex $h$ be given. Order $G$
by placing the vertices of $R$, in their order in $h+R$, after all vertices of $D$. Let
$F$ be the set of edges between $V(D)\setminus\{h\}$ and $V(R)$, with the $F$-words
$W_s$ and the $F$-permutation $\pi$. Let $r\in V(R)$, let $\mathfrak T$ be a flexible
set of systems on $h+R$ relaxed at $r^-$, and let $s_0$ be the start of $G$ with
$\pi(s_0)=r^-$. If $W_{s_0}\Theta_{r^-}$ is a path and an arm at $s_0$ for every
$\Theta\in\mathfrak T$, then the order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $\Sigma$ be a system on $D$ and let $\Theta\in\mathfrak T$. As in
\cref{lem:greatest} we regard $\signset(D)$ and $\signset(h+R)$ as disjoint, and we
write $p_D$ for the start $h^+$ in $\signset(D)$ and $p_R$ for the start $h^-$ in
$\signset(h+R)$. The arm $\Sigma_{p_D}$ is trivial, because $h$ is the greatest vertex
of $D$, and $\Theta_{p_R}$ is trivial, because $h$ is the smallest vertex of $h+R$ and
$h\ne r$. We define a family $\Lambda$ indexed by $\signset(G)$ by
\[
  \Lambda_s=\Sigma_s\ \text{ for } s\in\signset(D)\setminus\{p_D\},\qquad
  \Lambda_s=\Theta_s\ \text{ for } s\in\signset(h+R)\setminus\{p_R\}.
\]
Let $q$ be the start that is paired with $p_R$ in $A(\Theta)$. Since $\Sigma_{p_D}$ is
trivial, $\Lambda_q=\Theta_q\Sigma_{p_D}$, and $\Lambda$ is the family of
\cref{joining:continue} for $P=\Theta$, $Q=\Sigma$, $p_1=p_R$, $p_2=p_D$ and $q_1=q$.
The vertex $h$ is the only common vertex of $D$ and $h+R$, so the hypotheses of that
lemma hold. Hence every edge of $E(G)\setminus F$ lies on exactly two of the paths
$\Lambda_s$, every vertex of $G$ is the terminal vertex of exactly two of them, and a
perfect matching $M'$ of $\signset(G)$ is closed by $A(\Lambda)$ if and only if
$M'\cup\{\{p_D,p_R\}\}$ is closed by $A(\Sigma)\cup A(\Theta)$.

We claim that $\Pi_s=W_s\Lambda_{\pi(s)}$ is a path and an arm at $s$ for every
$s\in\signset(G)$. For $s=s_0$ this is the hypothesis. Let $s\ne s_0$, so that
$\pi(s)\ne r^-$. If $W_s$ is trivial, then $\pi(s)=s$, and $\Pi_s=\Lambda_s$ is an arm
at $s$. Let $W_s=v_0\cdots v_k$ with $k\ge1$. By \cref{lem:zigzag} it suffices to show
that all vertices of $\Lambda_{\pi(s)}$ other than $v_k$ lie strictly between $v_{k-1}$
and $v_k$. One of $v_{k-1},v_k$ lies in $V(D)\setminus\{h\}$ and the other in $V(R)$. If
$v_k\in V(D)\setminus\{h\}$, then $\pi(s)=v_k^+$ by \cref{lem:spans}(ii), and the
vertices of $\Sigma_{v_k^+}$ other than $v_k$ are vertices of $D$ greater than $v_k$, so
they are smaller than $v_{k-1}\in V(R)$. If $v_k\in V(R)$, then $\pi(s)=v_k^-$, and
$\Theta_{v_k^-}$ is an arm because $v_k^-\ne r^-$. Its vertices other than $v_k$ are
vertices of $h+R$ smaller than $v_k$, and they are greater than
$v_{k-1}\in V(D)\setminus\{h\}$. This proves the claim.

By \cref{joining:transport} the family $\Pi=(\Pi_s)$ is a system on $G$, and $A(\Pi)$
closes a perfect matching $M$ of $\signset(G)$ if and only if $A(\Lambda)$ closes
$\pi(M)$, that is, if and only if $A(\Sigma)\cup A(\Theta)$ closes
$\pi(M)\cup\{\{p_D,p_R\}\}$. The last matching has a pair that joins $\signset(D)$ to
$\signset(h+R)$. For given $M$, \cref{lem:choices} therefore provides a system $\Sigma$
on $D$ and some $\Theta\in\mathfrak T$ with this property.
\end{proof}

\subhead{Two orders of the paw}
We shall apply \cref{fincut:concat} to a paw, in which a leaf $w$ is adjacent to the
vertex $t$ of a triangle $tpq$. The following lemma provides the flexible sets.

\Needspace{5\baselineskip}
\begin{lemma}[Relaxed paws]\label{fincut:paw}
Let $K$ be the paw with the edges $wt,tp,tq,pq$.
\begin{enumerate}
\item In the order $w<t<p<q$, the set of the systems on $K$ relaxed at $t^-$ in which
the path at $t^-$ is an arm or one of the paths $tq$ and $tqp$ is flexible.
\item In the order $q<p<t<w$, the set of the systems on $K$ relaxed at $p^-$ in which
the path at $p^-$ is an arm or the path $pt$ is flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
We work in the order $w<t<p<q$. By reversal, (ii) is equivalent to the statement that in
this order the systems relaxed at $p^+$ in which the path at $p^+$ is an arm or the path
$pt$ form a flexible set.

Consider first the words
\begin{equation}\label{fincut:paw-words}
\begin{aligned}
  w^-&:\ w,&\quad t^-&:\ t,&\quad p^-&:\ pt,&\quad q^-&:\ qpt,\\
  w^+&:\ wtq,&\quad t^+&:\ tq,&\quad p^+&:\ p,&\quad q^+&:\ q.
\end{aligned}
\end{equation}
We append $tw$ to one of the three words at $t^-,p^-,q^-$, all of which end at $t$, and
we append $qp$ to one of the two words at $w^+,t^+$, both of which end at $q$. All
resulting words are arms. The edge $wt$ lies on the word at $w^+$ and on the word
continued by $tw$, the edge $tp$ on the words at $p^-$ and $q^-$, the edge $tq$ on those
at $w^+$ and $t^+$, and the edge $pq$ on the word at $q^-$ and on the word continued by
$qp$. Of the words at negative starts two end at $w$ and two at $t$, and of those at
positive starts two end at $p$ and two at $q$. So we have six systems. Their terminal
matchings are the unions of one of three perfect matchings of the negative starts, in
which $w^-$ is paired with the start whose word is continued by $tw$, and one of two
perfect matchings of the positive starts, in which $p^+$ is paired with the start whose
word is continued by $qp$. Both sets of matchings of four ports are flexible, and the
choices are independent. If an exterior matching $M$ has a pair that joins a negative to
a positive start, then \cref{lem:choices} gives one of these systems that closes $M$.

Suppose that $M$ has no such pair.

For (i) we interchange the words at $t^-$ and $t^+$ in \eqref{fincut:paw-words}, so that
the path at $t^-$ is $tq$ and the arm at $t^+$ is $t$. We append $tw$ to one of the
words at $p^-,q^-$ and $qp$ to one of the words at $w^+,t^-$. The words at the starts
other than $t^-$ are arms, and the path at $t^-$ is $tq$ or $tqp$. The words are the
same as before, up to the interchange of the two starts at $t$, so the counts of edges
and of terminal vertices are unchanged. The terminal matchings are the unions of one of
two perfect matchings of $\{w^-,t^+,p^-,q^-\}$ and one of two perfect matchings of
$\{w^+,t^-,p^+,q^+\}$. These groups arise from the sets of negative and of positive
starts by an interchange of $t^-$ and $t^+$. By \cref{finite:cross}(i) some pair of $M$
joins them, and \cref{lem:choices} gives a relaxed system that closes $M$.

For (ii) we interchange the words at $p^-$ and $p^+$ in \eqref{fincut:paw-words}, so
that the arm at $p^-$ is $p$ and the path at $p^+$ is $pt$. We append $tw$ to one of the
words at $t^-,q^-$ and $qp$ to one of the words at $w^+,t^+$. The words at the starts
other than $p^+$ are arms, and the counts of edges and terminal vertices are again
unchanged. There are two choices on each of the groups $\{w^-,t^-,p^+,q^-\}$ and
$\{w^+,t^+,p^-,q^+\}$, which arise by an interchange of $p^-$ and $p^+$, and we conclude
as in (i).
\end{proof}

A third order of the paw is given by \cref{lem:four}. It is used below together with
\cref{pair:relaxed}.

\subhead{Reduction to six pairs}
\cref{fincut:tab-reserved} defines six pairs $(G,x)$. In each of them exactly one vertex
of $H$ is missed. The fourth column gives the order in which the vertices are named
$0,1,\ldots,5$ in the direct constructions below.

\tabletitle{fincut:tab-reserved}{The six pairs $(G,x)$ that are treated directly.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{}}
\toprule
Name&$H$&$X$&Order&Treated in\\
\midrule
$\st{B}$&Triangles $abc$ and $ade$&$b,c,d,e$&$x,b,c,a,d,e$&\cref{fincut:B}\\
$\st{T}$&Path $abcde$&$a,b,d,e$&$x,b,a,e,d,c$&\cref{fincut:TS}\\
$\st{S}$&Triangle $abc$, edges $ad$, $be$&$a,b,d,e$&$x,a,d,e,b,c$&\cref{fincut:TS}\\
$\st{P}$&Triangle $abc$, edges $ad$, $de$&$a,b,c,e$&$x,b,c,a,d,e$&\cref{fincut:P}\\
$\st{K}$&Clique $abcd$, edge $ae$&$b,c,d,e$&$x,b,c,d,a,e$&\cref{fincut:K}\\
$\st{D}$&Clique $abcd$ without $cd$, edge $ae$&$a,c,d,e$&$x,c,b,d,a,e$&\cref{fincut:D}\\
\bottomrule
\end{tabular}
\end{center}

The next lemma states that the three reductions cover all other pairs.

\Needspace{5\baselineskip}
\begin{lemma}[Reduction]\label{fincut:reduction}
Let $G$ be a $2$-connected graph with six vertices and let $x$ be an eligible vertex of
$G$ such that $H=G-x$ has a cut vertex. If $(G,x)$ is not isomorphic to one of the six
pairs of \cref{fincut:tab-reserved}, then $G$ has a flexible order with smallest vertex
$x$.
\end{lemma}

\begin{proof}
The graph $H$ is connected and has five vertices, and the numbers $|V(B)|-1$, taken over
all blocks $B$ of $H$, have the sum four. Since $H$ has a cut vertex, it has at least
two blocks. A block with two vertices is a bridge, one with three vertices is a
triangle, and one with four vertices is a cycle of length four, a diamond or $K_4$.
Hence the orders of the blocks are $2,2,2,2$ or $3,2,2$ or $4,2$ or $3,3$. We treat
these possibilities in turn, with the names of the vertices used in
\cref{fincut:tab-reserved}. When we apply the pair test, that is,
\cref{fincut:pairtest}, we name $y$ and $z$. In each of these applications $z$ is a leaf
of $H$ that is different from $y$ and not adjacent to $y$. Then $z$ belongs to $X$, it
is also a leaf of $H-y$, and it is adjacent to $x$ and not to $y$, as
\cref{fincut:pairtest} requires.

\case{$H$ is a tree} Suppose first that some leaf $y$ of $H$ has a missed neighbour. Let
$z$ be another leaf of $H$. Both leaves belong to $X$ and they are not adjacent. The
graph $H-y$ is a tree with the leaf $z$, and the pair test with $y,z$ applies.

Suppose now that no leaf has a missed neighbour, and let $m$ be a missed vertex. Then
$m$ is neither a leaf nor adjacent to a leaf. A component of $H-m$ with only one vertex
would be a leaf adjacent to $m$, so each of the at least two components of $H-m$ has at
least two vertices. As $H-m$ has four vertices, there are exactly two components, each
of them is an edge, and $H$ is a path with the middle vertex $m$. This holds for every
missed vertex, so $m$ is the only one, and $(G,x)$ is the pair $\st{T}$.

\case{$H$ has a triangle and two bridges} Let $abc$ be the triangle. The two bridges are
attached at one vertex of the triangle, at two vertices of the triangle, or they form a
path that is attached at one vertex.

First let the leaves $d,e$ be adjacent to $a$. Then $d,e\in X$. The triangle is an end
block with cut vertex $a$, so by symmetry we may assume that $b\in X$. Since $|X|\le4$,
one of the neighbours $a,c$ of $b$ is missed. The graph $H-b$ is a star with the centre
$a$, and the pair test with $b,e$ applies.

Next let the leaf $d$ be adjacent to $a$ and the leaf $e$ to $b$. Then $d,e\in X$. If
$c\in X$, then one of the neighbours $a,b$ of $c$ is missed, the graph $H-c$ is the path
$dabe$, and the pair test with $c,d$ applies. Let $c\notin X$. If $a,b\in X$, then
$(G,x)$ is the pair $\st{S}$. Otherwise we may assume by symmetry that $b\notin X$. Then
$xebc$ is an induced path, and the order $x<e<b<c$ is flexible by \cref{lem:trees}(i).
We append the adjacent vertices $a$ and $d$ in this order. The contacts $b$ and $c$ are
exclusive to $a$, and $c$ is the last contact. By \cref{lem:pair}(i) the order
$x<e<b<c<a<d$ is flexible.

Finally let $a,d,e$ be a path that is attached at $a$. The leaf $e$ belongs to $X$, and
by symmetry we may assume that $b\in X$, because the triangle is an end block with cut
vertex $a$. If one of $a,c$ is missed, then the pair test with $b,e$ applies, since
$H-b$ is the path $cade$. If $a,c\in X$, then $d$ is missed because $|X|\le4$, and
$(G,x)$ is the pair $\st{P}$.

\case{$H$ has a cycle of length four and a bridge} Let $abcd$ be the cycle, without
chords, and let the leaf $e$ be adjacent to $a$. Then $e\in X$, and one of $b,c,d$
belongs to $X$, because the cycle is an end block with cut vertex $a$. We claim that one
of $b,c,d$ belongs to $X$ and has a missed neighbour on the cycle. Suppose that $a$ is
missed. If $b\in X$ or $d\in X$, then this vertex has the missed neighbour $a$.
Otherwise $c\in X$ has the missed neighbour $b$. Suppose that $a\in X$. Then not all of
$b,c,d$ belong to $X$, since $|X|\le4$, and the path $bcd$ has an edge between a vertex
of $X$ and a missed vertex. This proves the claim. Let $y$ be such a vertex. The graph
$H-y$ is a tree in which $e$ is a leaf, and the pair test with $y,e$ applies.

\case{$H$ has two triangles} Let $abc$ and $ade$ be the triangles. Both are end blocks
with cut vertex $a$. If $b,c,d,e\in X$, then $a$ is missed, and $(G,x)$ is the pair
$\st{B}$. Otherwise we may assume by symmetry that $c\notin X$, and then $b\in X$. Thus
$xbc$ is an induced path. We apply \cref{fincut:concat} to the order
\[
  x<b<c<a<d<e
\]
with $D=G[\{x,b,c\}]$, $h=c$ and $R=G[\{a,d,e\}]$. The order of $D$ is flexible by
\cref{lem:trees}(i), and $c$ is adjacent to $a$. The graph $c+R$ is a paw with
$w,t,p,q=c,a,d,e$ in the order of \cref{fincut:paw}(i), which gives a flexible set
$\mathfrak T$ of systems relaxed at $a^-$. The only edge of $F$ at $b$ is $ba$. The only
other edge of $F$ that can be incident with $a$ is $xa$, and its span is greater. So in
the procedure of \cref{lem:spans} the edge $ba$ is the last one that uses the slot
$a^-$, and the slot $b^+$ contains the trivial word when $ba$ is processed. Hence
$W_{b^+}=ba$ and $\pi(b^+)=a^-$. Every path of $c+R$ with first vertex $a$ continues
$ba$ to an arm at $b^+$, because $b$ is smaller than all vertices of $c+R$. So the
hypothesis of \cref{fincut:concat} holds, and the order is flexible.

\case{$H$ has a diamond and a bridge at a low vertex} Let $a,b$ be the high and $c,d$
the low vertices of the diamond, and let the leaf $e$ be adjacent to $c$. Then $e\in X$.
If a high vertex belongs to $X$, let $a$ be this vertex, by symmetry. One of its
neighbours $b,c,d$ is missed, since $|X|\le4$, the graph $H-a$ is the path $ecbd$, and
the pair test with $a,e$ applies.

Suppose that $a,b\notin X$. The diamond is an end block with cut vertex $c$, so
$d\in X$, and $xda$ is an induced path. We apply \cref{fincut:concat} to the order
\[
  x<d<a<b<c<e
\]
with $D=G[\{x,d,a\}]$, $h=a$ and $R=G[\{b,c,e\}]$. The vertex $a$ is adjacent to $b$.
The graph $a+R$ is a paw with the triangle $abc$ and the leaf $e$ at $c$, and with
$q,p,t,w=a,b,c,e$ its order is that of \cref{fincut:paw}(ii). This gives a flexible set
of systems relaxed at $b^-$. The edge $db$ is the only edge of $F$ that is incident with
$d$, since $d$ is adjacent only to $x,a,b$, and it is the only edge of $F$ that is
incident with $b$, since $b\notin X$. Hence $W_{d^+}=db$ and $\pi(d^+)=b^-$. Every path
of $a+R$ with first vertex $b$ continues $db$ to an arm at $d^+$, because $d$ is smaller
than all vertices of $a+R$. So the order is flexible.

\case{$H$ has a diamond and a bridge at a high vertex} Let the leaf $e$ be adjacent to
the high vertex $a$. Then $e\in X$. If $b\in X$, then one of its neighbours $a,c,d$ is
missed, the graph $H-b$ is a star with the centre $a$, and the pair test with $b,e$
applies. Let $b\notin X$. The diamond is an end block with cut vertex $a$, so we may
assume by symmetry that $c\in X$. If $a,d\in X$, then $(G,x)$ is the pair $\st{D}$. In
the remaining cases we use the order
\[
  x<c<b<d<a<e .
\]

Let $d\notin X$. Then $xcbd$ and $dae$ are induced paths, because $c$ and $d$ are not
adjacent. Their orders are flexible by \cref{lem:trees}(i), the vertex $d$ is adjacent
to $a$, and \cref{lem:greatest} with the vertex sets $\{x,c,b,d\}$ and $\{a,e\}$ shows
that the order of $G$ is flexible.

Let $d\in X$ and $a\notin X$. We apply \cref{fincut:concat} with $D=G[\{x,c,b\}]$, $h=b$
and $R=G[\{d,a,e\}]$. The path $xcb$ is induced, and $b$ is adjacent to $d$. The graph
$b+R$ is a paw with the triangle $bda$ and the leaf $e$ at $a$, and with
$q,p,t,w=b,d,a,e$ its order is that of \cref{fincut:paw}(ii). This gives a flexible set
of systems relaxed at $d^-$ in which the path at $d^-$ is $d$, $db$ or $da$. The edges
of $F$ are $xe$, $xd$ and $ca$, with the spans $5,3,3$. When $xe$ is processed, the
slots $x^+$ and $e^-$ contain the trivial words of their starts. Afterwards the slot
$x^+$ contains the word $ex$ of the start $e^-$, which $xd$ then moves to the slot
$d^-$. The edge $ca$ does not use these slots. Hence $W_{e^-}=exd$ and $\pi(e^-)=d^-$.
The continuations $exd$, $exdb$ and $exda$ are paths and arms at $e^-$, because $e$ is
the greatest vertex. So the order is flexible.

\case{$H$ has a clique of order four and a bridge} Let $abcd$ be the clique and let the
leaf $e$ be adjacent to $a$. Then $e\in X$, and one of $b,c,d$ belongs to $X$, because
the clique is an end block with cut vertex $a$. If $b,c,d\in X$, then $a$ is missed, and
$(G,x)$ is the pair $\st{K}$. Otherwise we may assume by symmetry that $b\in X$ and
$d\notin X$. We show that the order
\[
  e<c<a<d<b<x
\]
is flexible; in its reverse $x$ is the smallest vertex. Let $D=G[\{e,c,a,d\}]$. This is
a paw with the edges $ea,ca,cd,ad$, and with $0,1,2,3=e,c,a,d$ it has the order of the
paw in \cref{lem:four}. By that lemma the systems on $D$ relaxed at $c^+$ form a
flexible set $\mathfrak S$.

The two greatest vertices $b<x$ are adjacent. The contact $e$ is exclusive to $x$, the
contact $d$ is exclusive to $b$ and is the last contact, and each of $c$ and $a$ is
adjacent to $b$ and possibly to $x$. So the hypotheses of \cref{lem:pair}(i) hold, with
$b,x$ in the roles of $a,b$, except that the order of $D$ need not be flexible. By
\cref{pair:relaxed} it suffices that all schemes used in the proof of \cref{lem:pair}
accept the members of $\mathfrak S$. For the contacts other than $c$ this holds because
the paths at their positive starts are arms, by the argument in the proof of
\cref{pair:combine}(i). For $c$ we determine the word that feeds $c^+$. Since the last
contact $d$ is exclusive to $b$, it is the only final contact, and by
\cref{pair:relaxed}(ii) the word is produced by the sweep. The sweep first processes the
contact $e$ by an exclusive step at $x$, which leaves the trivial word at $b^-$ waiting
at $b$. The next contact is $c$. If $c$ is exclusive to $b$, it is processed by an
exclusive step at $b$. If $c$ is common, it is processed by a common step toward $b$,
since no contact smaller than $c$ is exclusive to $b$. In both cases the word waiting at
$b$ is continued by $bc$. Hence $c^+$ is fed by $b^-$ with the word $bc$. Every path of
$D$ with first vertex $c$ continues it to an arm at $b^-$, because all vertices of $D$
are smaller than $b$. So the members of $\mathfrak S$ are accepted, and the order of $G$
is flexible.
\end{proof}

\subhead{The initial choice in the direct constructions}
It remains to treat the six pairs of \cref{fincut:tab-reserved}. From now on the
vertices are $0,1,\ldots,5$ in their natural order, $0$ is the vertex $x$, and $L_i,R_i$
denote the starts $i^-,i^+$ and their arms. We write $M$ for a given exterior matching.
In the constructions for $\st{B}$, $\st{T}$, $\st{S}$, $\st{P}$ and $\st{K}$, where $01$
and $02$ are edges, we always take
\[
  L_0=\txt{0},\qquad L_1=\txt{1},
\]
and we distinguish two situations.
\begin{enumerate}
\item[(I)] If $\{L_0,L_2\}\notin M$, we take $L_2=\txt{20}$. Then $\{L_0,L_2\}$ is the
pair at $0$, and we suppress it. The remaining trivial arm $L_1$ has the target $1$.
\item[(II)] If $\{L_0,L_2\}\in M$, we take $L_2=\txt{201}$. Then $\{L_1,L_2\}$ is the
pair at $1$. It does not belong to $M$, because $M$ pairs $L_2$ with $L_0$, and we
suppress it. The remaining trivial arm $L_0$ has the target $0$.
\end{enumerate}
In both situations we denote by $N$ the current matching of the ten remaining starts. By
\cref{finite:suppress}(i), a system with these arms closes $M$ if its pairs of the ten
remaining starts close $N$. In all constructions of this subsection $R_5=\txt{5}$ has
the target $5$.

In the following proofs some words are given in two steps. A word is first listed as a
prefix, and then a further path that begins at its last vertex is appended to it. The
appended path is written with this vertex, so that appending \txt{43} to \txt{154} gives
\txt{1543}.

\subhead{Two triangles}
The first lemma treats the pair $\st{B}$.

\Needspace{5\baselineskip}
\begin{lemma}\label{fincut:B}
Let $G$ be the graph on $0,1,\ldots,5$ with the edges
\[
  01,\ 02,\ 04,\ 05,\ 12,\ 13,\ 23,\ 34,\ 35,\ 45 .
\]
The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
We make the initial choice and set $R_4=\txt{4}$ and $R_5=\txt{5}$. The words
$R_1,R_2,R_3$ have the prefixes $\txt{123},\txt{23},\txt{3}$, which end at $3$. One of
them is left unchanged, \txt{345} is appended to another one, and \txt{354} is appended
to the third one, where all six assignments are allowed. The resulting words are arms,
since $1,2,3$ are smaller than $4$ and $5$ and the prefixes avoid $4$ and $5$. They use
$12+2(23)+34+35+2(45)$. Their targets are $3,5,4$ in any prescribed order, and
interchanging two of the three continuations is an exchange between the corresponding
targets.

\case{Situation \textup{(I)}} Set $L_3=\txt{3102}$. The words $R_0,L_5,L_4$ have the
prefixes $\txt{053},\txt{5043},\txt{401}$. We append \txt{31} to one of the two prefixes
that end at $3$. Then two of the three words end at $1$, and we append \txt{12} to one
of them. This gives the following four choices.
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{}}
\toprule
$R_0$&$L_5$&$L_4$&Targets\\
\midrule
\txt{053}&\txt{50431}&\txt{4012}&\txt{312}\\
\txt{053}&\txt{504312}&\txt{401}&\txt{321}\\
\txt{0531}&\txt{5043}&\txt{4012}&\txt{132}\\
\txt{05312}&\txt{5043}&\txt{401}&\txt{231}\\
\bottomrule
\end{tabular}
\end{center}
All words are paths and satisfy the sign conditions. The words $L_2,L_3$ and those of
each row use together $2(01+02+04+05+13)+12+34+35$. With $R_1,R_2,R_3$ every edge is
used twice. The targets of $L_0,L_2$ are $0$, those of $L_1,L_3,R_4,R_5$ are $1,2,4,5$,
those of $R_0,L_5,L_4$ are $1,2,3$ in some order, and those of $R_1,R_2,R_3$ are $3,4,5$
in some order. So every choice gives a system. At every row, interchanging the two ways
to continue the words at $1$ is an exchange between $1$ and $2$, which passes between
rows $1$ and $2$ or between rows $3$ and $4$. Rows $1$ and $3$ differ by an exchange
between $1$ and $3$, and rows $2$ and $4$ by an exchange between $2$ and $3$. So the
exchanges connect $1,2,3$ at every row, and they connect $3,4,5$ by the choice of
$R_1,R_2,R_3$. The only pair outside $U=\{1,2,3,4,5\}$ is $\{L_0,L_2\}\notin M$, and
\cref{finite:exchange} gives a system that closes $M$.

\case{Situation \textup{(II)}} We make the following two choices independently.
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{}}
\toprule
Starts&First choice&Second choice&Targets\\
\midrule
$(L_3,L_4)$&$(\txt{310},\txt{402})$&$(\txt{3102},\txt{40})$&$0,2$\\
$(R_0,L_5)$&$(\txt{053},\txt{504312})$&$(\txt{05312},\txt{5043})$&$2,3$\\
\bottomrule
\end{tabular}
\end{center}
All words are paths and satisfy the sign conditions. Both choices in the first row use
$01+02+04+13$, and both choices in the second row use $04+2(05)+12+13+34+35$. Together
with $L_2=\txt{201}$ this is $2(01+02+04+05+13)+12+34+35$, so with $R_1,R_2,R_3$ every
edge is used twice. The targets of $L_1,L_2$ are $1$, those of $L_0,R_4,R_5$ are
$0,4,5$, and the other targets are $0,2$ and $2,3$ and $3,4,5$ in some order. So every
choice gives a system. The two choices in each row differ by an exchange between the two
targets in the last column. Together with the choice of $R_1,R_2,R_3$ the exchanges
connect $0,2,3,4,5$. The only pair outside this set is $\{L_1,L_2\}\notin M$, and
\cref{finite:exchange} applies.
\end{proof}

\subhead{A path, and a triangle with two leaves}
The next lemma treats the pairs $\st{T}$ and $\st{S}$. In both graphs $H$ contains the
path \txt{21543}, and in $\st{S}$ it has the additional edge $14$.

\Needspace{5\baselineskip}
\begin{lemma}\label{fincut:TS}
Let $G$ be the graph on $0,1,\ldots,5$ with the edges
\[
  01,\ 02,\ 03,\ 04,\ 12,\ 15,\ 34,\ 45
\]
and possibly the further edge $14$. The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
We make the initial choice and set $R_2=\txt{2}$ and $R_5=\txt{5}$. The words
$L_3,L_4,L_5,R_0,R_1$ are taken from a row of \cref{fincut:tab-TS}, in the part $\st{T}$
if $14$ is absent and in the part $\st{S}$ if $14$ is present. The rows $a,a',b,b'$ are
used in situation (I) and the rows $c,c',d,e$ in situation (II). After a row has been
chosen, we make two further independent choices.
\begin{enumerate}
\item[($\alpha$)] Each row has two words marked by a star. We append \txt{43} to one of
them.
\item[($\beta$)] If $R_0$ is not marked by a dagger, we append \txt{45} to one of
$R_3=\txt{34}$ and $R_4=\txt{4}$. If $R_0$ is marked by a dagger, we set $R_3=\txt{3}$
and append \txt{45} to one of $R_0=\txt{034}$ and $R_4=\txt{4}$.
\end{enumerate}

\tabletitle{fincut:tab-TS}{Words for \cref{fincut:TS}. The last column gives the lower starts, that is, the four of
the ten remaining starts whose targets are $1,2$ in situation (I) and $0,2$ in situation
(II).}
\begin{center}\smalltable
\begin{tabular}{@{}cclllllll@{}}
\toprule
&Row&$L_3$&$L_4$&$L_5$&$R_0$&$R_1$&Lower starts\\
\midrule
$\st{T}$&$a$&\txt{3012}&\txt{4021}&\txt{5104}$^*$&\txt{034}$^\dagger$&\txt{154}$^*$&$L_1,R_2,L_3,L_4$\\
&$a'$&\txt{3021}&\txt{4012}&\txt{5104}$^*$&\txt{034}$^\dagger$&\txt{154}$^*$&$L_1,R_2,L_3,L_4$\\
&$b$&\txt{301}&\txt{403}&\txt{51204}$^*$&\txt{0154}$^*$&\txt{12}&$L_1,R_2,L_3,R_1$\\
&$b'$&\txt{3012}&\txt{403}&\txt{51204}$^*$&\txt{0154}$^*$&\txt{1}&$L_1,R_2,L_3,R_1$\\
\addlinespace[2pt]
&$c$&\txt{30}&\txt{4012}&\txt{51204}$^*$&\txt{034}$^\dagger$&\txt{154}$^*$&$L_0,R_2,L_3,L_4$\\
&$c'$&\txt{3012}&\txt{40}&\txt{51204}$^*$&\txt{034}$^\dagger$&\txt{154}$^*$&$L_0,R_2,L_3,L_4$\\
&$d$&\txt{30}&\txt{403}&\txt{51204}$^*$&\txt{0154}$^*$&\txt{12}&$L_0,R_2,L_3,R_1$\\
&$e$&\txt{3012}&\txt{403}&\txt{51204}$^*$&\txt{0}&\txt{154}$^*$&$L_0,R_2,L_3,R_0$\\
\midrule
$\st{S}$&$a$&\txt{301}&\txt{4012}&\txt{51403}&\txt{02154}$^*$&\txt{14}$^*$&$L_1,R_2,L_3,L_4$\\
&$a'$&\txt{3012}&\txt{4021}&\txt{51403}&\txt{0154}$^*$&\txt{14}$^*$&$L_1,R_2,L_3,L_4$\\
&$b$&\txt{301}&\txt{4103}&\txt{51204}$^*$&\txt{04512}&\txt{14}$^*$&$L_1,R_2,L_3,R_0$\\
&$b'$&\txt{3012}&\txt{41203}&\txt{5104}$^*$&\txt{0451}&\txt{14}$^*$&$L_1,R_2,L_3,R_0$\\
\addlinespace[2pt]
&$c$&\txt{30}&\txt{4012}&\txt{51403}&\txt{02154}$^*$&\txt{14}$^*$&$L_0,R_2,L_3,L_4$\\
&$c'$&\txt{3012}&\txt{40}&\txt{51403}&\txt{02154}$^*$&\txt{14}$^*$&$L_0,R_2,L_3,L_4$\\
&$d$&\txt{30}&\txt{4103}&\txt{51204}$^*$&\txt{04512}&\txt{14}$^*$&$L_0,R_2,L_3,R_0$\\
&$e$&\txt{3012}&\txt{403}&\txt{5140}&\txt{02154}$^*$&\txt{14}$^*$&$L_0,R_2,L_3,L_5$\\
\bottomrule
\end{tabular}
\end{center}

\subhead{The systems}
Every word of the table is a path of the respective graph and satisfies the sign
condition of its start. The starred words end at $4$, avoid $3$, and belong to the
starts $L_5,R_0,R_1$, for which $3$ is on the correct side. The words in $(\beta)$ to
which \txt{45} may be appended end at $4$, avoid $5$ and belong to the starts
$R_0,R_3,R_4$. So all words are arms. Before the choices $(\alpha)$ and $(\beta)$, the
arms $L_0,L_1,L_2$ of the respective situation, the five words of a row and
$R_2,R_3,R_4,R_5$ use
\[
  2(01+02+03+04+12+15)+34+45
  \quad\text{and}\quad
  2(01+02+03+04+12+14+15)+34+45
\]
in the parts $\st{T}$ and $\st{S}$, respectively. The choices $(\alpha)$ and $(\beta)$
add $34+45$. So every edge is used twice.

Consider the ten starts that remain after the initial choice. The \emph{upper starts}
are the six of them that are not lower. In every row the lower starts have the targets
listed in the caption, each twice. Of the upper starts, $R_5$ has the target $5$, and
exactly one further start $u$ has the fixed target $3$: it is $R_3$ if $R_0$ is marked
by a dagger, and otherwise it is the start of the unstarred word of the row that ends at
$3$. The two starred words have the targets $4,3$ in either order, and the two words in
$(\beta)$ have the targets $4,5$ in either order. These are the six upper starts, and
their targets are $3,3,4,4,5,5$. Hence every vertex is the target of exactly two starts,
and all choices give systems.

For every row the two choices $(\alpha)$ and $(\beta)$ give four perfect matchings of
the upper starts. Changing $(\alpha)$ is an exchange between $3$ and $4$, and changing
$(\beta)$ is an exchange between $4$ and $5$. By \cref{lem:exchange} these four
matchings form a flexible set.

\subhead{The choice of the row in situation \textup{(I)}}
The rows $a$ and $a'$ have the same lower starts, and their matchings of these four
starts are different, because the targets of $L_3$ and $L_4$ are interchanged. The same
holds for $b$ and $b'$ with $L_3$ and $R_1$ in the part $\st{T}$ and with $L_3$ and
$R_0$ in the part $\st{S}$. Hence each of the pairs of rows $a,a'$ and $b,b'$ gives a
flexible set of matchings of its lower starts. The set of matchings of the upper starts
is the same for both rows of such a pair, since the roles of the upper starts agree. So
the choices on the lower and on the upper starts are independent.

The partitions into lower and upper starts for $a,a'$ and for $b,b'$ differ by an
interchange of $L_4$ with $R_1$ in the part $\st{T}$ and of $L_4$ with $R_0$ in the part
$\st{S}$. By \cref{finite:cross}(i) some pair of $N$ joins the lower to the upper starts
for at least one of the two partitions. For this partition \cref{lem:choices} gives a
system whose pairs of the ten starts close $N$.

\subhead{The choice of the row in situation \textup{(II)}}
The rows $c$ and $c'$ have the same lower starts $Z=\{L_0,R_2,L_3,L_4\}$ and interchange
the targets of $L_3$ and $L_4$, and the roles of the upper starts agree. If some pair of
$N$ joins $Z$ to its complement, then \cref{lem:choices} applies as before.

Suppose that no pair of $N$ joins $Z$ to its complement. If $\{L_3,R_2\}\in N$, we take
row $d$. Then $\{L_0,L_4\}\in N$. The pair at $0$ is $\{L_0,L_3\}$, and the pair at $2$
is $\{R_2,v\}$, where $v=R_1$ in the part $\st{T}$ and $v=R_0$ in the part $\st{S}$. The
union of $N$ and these two pairs contains the path
\[
  L_4\,L_0\,L_3\,R_2\,v ,
\]
which contains both pairs, and its end $L_4$ belongs to neither of them. So this union
has no cycle.

If $\{L_3,R_2\}\notin N$, we take row $e$. The pair at $2$ is $\{L_3,R_2\}$, and the
pair at $0$ is $\{L_0,v\}$, where $v=R_0$ in the part $\st{T}$ and $v=L_5$ in the part
$\st{S}$. The matching $N$ contains either $\{L_0,L_3\}$ and $\{R_2,L_4\}$, or
$\{L_0,R_2\}$ and $\{L_3,L_4\}$. The union of $N$ and the two pairs contains the path
\[
  L_4\,R_2\,L_3\,L_0\,v\qquad\text{or}\qquad L_4\,L_3\,R_2\,L_0\,v ,
\]
respectively, and again it has no cycle, because the path contains both pairs and its
end $L_4$ belongs to neither of them.

In both cases we suppress the two pairs by \cref{finite:suppress}(i). The six upper
starts of the row remain, and one of the four matchings of these starts closes the
current matching. The corresponding system closes $M$.
\end{proof}

\subhead{A triangle with a path attached}
The next lemma treats the pair $\st{P}$. The graph consists of a clique on $0,1,2,3$ and
the path \txt{3450}.

\Needspace{5\baselineskip}
\begin{lemma}\label{fincut:P}
Let $G$ be the graph on $0,1,\ldots,5$ with the edges
\[
  01,\ 02,\ 03,\ 12,\ 13,\ 23,\ 34,\ 45,\ 05 .
\]
The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
We make the initial choice and set $R_0=\txt{054}$, $R_4=\txt{4}$ and $R_5=\txt{5}$. The
words $R_2$ and $R_3$ have the prefixes \txt{23} and \txt{3}. The words
$L_3,L_4,L_5,R_1$ are taken from a row of \cref{fincut:tab-P}, where the rows
$a,a',b,b'$ are used in situation (I) and the rows $c,c',d,d'$ in situation (II).

\tabletitle{fincut:tab-P}{Words for \cref{fincut:P}. The lower starts have the targets $1,2$ in situation (I) and $0,2$ in
situation (II).}
\begin{center}\smalltable
\begin{tabular}{@{}clllll@{}}
\toprule
Row&$L_3$&$L_4$&$L_5$&$R_1$&Lower starts\\
\midrule
$a$&\txt{3012}&\txt{43102}&\txt{5031}&\txt{123}&$L_1,L_3,L_4,L_5$\\
$a'$&\txt{301}&\txt{43102}&\txt{50312}&\txt{123}&$L_1,L_3,L_4,L_5$\\
$b$&\txt{3012}&\txt{43021}&\txt{5013}&\txt{132}&$L_1,L_3,L_4,R_1$\\
$b'$&\txt{3021}&\txt{43012}&\txt{5013}&\txt{132}&$L_1,L_3,L_4,R_1$\\
\addlinespace[2pt]
$c$&\txt{30}&\txt{43102}&\txt{50312}&\txt{123}&$L_0,L_3,L_4,L_5$\\
$c'$&\txt{302}&\txt{4310}&\txt{50312}&\txt{123}&$L_0,L_3,L_4,L_5$\\
$d$&\txt{30}&\txt{43012}&\txt{50213}&\txt{132}&$L_0,L_3,L_4,R_1$\\
$d'$&\txt{3012}&\txt{430}&\txt{50213}&\txt{132}&$L_0,L_3,L_4,R_1$\\
\bottomrule
\end{tabular}
\end{center}

After a row has been chosen, we append \txt{34} to one of $R_2,R_3$, and then we append
\txt{45} either to this word or to $R_4$. All words of the table are paths and satisfy
the sign conditions, and so do the possible words $\txt{23},\txt{234},\txt{2345}$ of
$R_2$, the words $\txt{3},\txt{34},\txt{345}$ of $R_3$ and the words $\txt{4},\txt{45}$
of $R_4$. Before the continuations the arms use $2(01+02+03+12+13+23+05)+34+45$ in every
row, where the arms $L_0,L_1,L_2$ of the respective situation are included. The
continuations add $34+45$, so every edge is used twice.

The lower starts have the targets listed in the caption, each twice. The six other remaining starts are again called the upper starts. They are
$R_0,R_2,R_3,R_4,R_5$ and one start $u$, which is $R_1$ in the rows $a,a',c,c'$ and
$L_5$ in the rows $b,b',d,d'$. The targets of $u,R_0,R_5$ are $3,4,5$, and those of
$R_2,R_3,R_4$ are $3,4,5$ in some order. So every choice gives a system. Changing the
word to which \txt{34} is appended, while the other choice is kept, is an exchange
between $3$ and the target $4$ or $5$ of the longer one of the words $R_2,R_3$. Changing
the word to which \txt{45} is appended is an exchange between $4$ and $5$. Hence at
every choice the exchanges connect $3,4,5$, and by \cref{lem:exchange} the four
matchings of the upper starts form a flexible set. It does not depend on which of the
two rows $a,a'$ is taken, and the same holds for $b,b'$, for $c,c'$ and for $d,d'$.

The rows $a$ and $a'$ interchange the targets of $L_3$ and $L_5$, and in each of the
other three pairs of rows the targets of $L_3$ and $L_4$ are interchanged. So each of
these pairs of rows gives a flexible set of matchings of the four lower starts. In
situation (I) the partitions into lower and upper starts for $a,a'$ and for $b,b'$
differ by an interchange of $L_5$ and $R_1$, and in situation (II) the same holds for
$c,c'$ and $d,d'$. By \cref{finite:cross}(i) some pair of $N$ joins the lower to the
upper starts for at least one of the two partitions. \cref{lem:choices} then gives a
system that closes $M$.
\end{proof}

\subhead{A clique with a leaf}
The next lemma treats the pair $\st{K}$.

\Needspace{5\baselineskip}
\begin{lemma}\label{fincut:K}
Let $G$ be the graph on $0,1,\ldots,5$ with the edges
\[
  01,\ 02,\ 03,\ 05,\ 12,\ 13,\ 14,\ 23,\ 24,\ 34,\ 45 .
\]
The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
We make the initial choice and set $R_3=\txt{3}$ and $R_5=\txt{5}$. We append \txt{45}
to one of $R_2=\txt{234}$ and $R_4=\txt{4}$. The two possibilities use $23+34+45$ and
differ by an exchange between $4$ and $5$. The other words are taken from
\cref{fincut:tab-K} and the text below.

\tabletitle{fincut:tab-K}{Words for \cref{fincut:K}. The targets are those of $R_1,L_4,L_5$ in the left part and of
$R_0,R_1,L_5$ in the right part.}
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{\hspace{1.7em}}ccccc@{}}
\toprule
$R_1$&$L_4$&$L_5$&Targets&$R_0$&$R_1$&$L_4$&$L_5$&Targets\\
\midrule
\txt{1234}&\txt{42013}&\txt{503142}&\txt{432}&\txt{054123}&\txt{134}&\txt{420}&\txt{503142}&\txt{342}\\
\txt{1324}&\txt{41302}&\txt{501243}&\txt{423}&\txt{05412}&\txt{1324}&\txt{4130}&\txt{50243}&\txt{243}\\
\txt{1243}&\txt{41302}&\txt{501324}&\txt{324}&\txt{054}&\txt{1342}&\txt{41230}&\txt{502413}&\txt{423}\\
\txt{1342}&\txt{41023}&\txt{503124}&\txt{234}&\txt{054}&\txt{1243}&\txt{41320}&\txt{503142}&\txt{432}\\
\bottomrule
\end{tabular}
\end{center}

All words of the table are paths and satisfy the sign conditions. The words of each row
in the left part use
\[
  01+02+03+05+12+14+23+34+2(13+24),
\]
and those of each row in the right part use
\[
  2(05+13+14+24)+02+03+12+23+34+45 .
\]
In both parts the three targets are $2,3,4$ in some order. On the left the passages from
row $1$ to row $2$, from row $2$ to row $3$, from row $3$ to row $4$ and from row $4$ to
row $1$ are exchanges between the targets $23$, $34$, $23$ and $24$, respectively. On
the right they are exchanges between $23$, $24$, $23$ and $34$. At every row the
passages to the preceding and to the following row exchange two different pairs of
targets, so in both parts the exchanges connect $2,3,4$ at every row.

\case{Situation \textup{(I)}} Take
\[
  (L_3,R_0)=(\txt{301},\txt{05412})\quad\text{or}\quad(\txt{3012},\txt{0541})
\]
and, independently, a row of the left part. The arms $L_2,L_3,R_0$ use
$01+02+03+05+12+14+45$ in both cases. With the row and with $R_2,R_4$ every edge is used
twice. The targets of $L_0,L_2$ are $0$, those of $L_1,R_3,R_5$ are $1,3,5$, those of
$L_3,R_0$ are $1,2$, those of $R_2,R_4$ are $4,5$, and those of $R_1,L_4,L_5$ are
$2,3,4$, in some order in each of the last three cases. So every choice gives a system.
The two choices of $(L_3,R_0)$ differ by an exchange between $1$ and $2$. Hence the
exchanges connect $1,2,3,4,5$. The only pair outside this set is $\{L_0,L_2\}\notin M$,
and \cref{finite:exchange} gives a system that closes $M$.

\case{Situation \textup{(II)} with $\{L_0,L_3\}\notin N$} Take $L_3=\txt{30}$ and
$R_0=\txt{05412}$ and a row of the left part. The arms $L_2,L_3,R_0$ use
$01+02+03+05+12+14+45$ as before, so every edge is used twice. The targets of $L_0,L_3$
are $0$, those of $L_1,L_2$ are $1$, those of $R_0,R_3,R_5$ are $2,3,5$, those of
$R_2,R_4$ are $4,5$ and those of $R_1,L_4,L_5$ are $2,3,4$, in some order in each of the
last two cases. So every choice gives a system. The pairs outside $U=\{2,3,4,5\}$ are
$\{L_1,L_2\}\notin M$ and $\{L_0,L_3\}\notin N$. By the definition of $N$, the union of
$M$ and these two pairs has no cycle. The exchanges connect $2,3,4,5$, and
\cref{finite:exchange} applies.

\case{Situation \textup{(II)} with $\{L_0,L_3\}\in N$} Take $L_3=\txt{3012}$ and a row
of the right part. The arms $L_2,L_3$ use $2(01)+02+03+12$. With the row and with
$R_2,R_4$ every edge is used twice. The targets of $L_0,L_4$ are $0$, those of $L_1,L_2$
are $1$, those of $L_3,R_3,R_5$ are $2,3,5$, those of $R_2,R_4$ are $4,5$ and those of
$R_0,R_1,L_5$ are $2,3,4$, in some order in each of the last two cases. So every choice
gives a system. The pairs outside $U=\{2,3,4,5\}$ are $\{L_1,L_2\}\notin M$ and
$\{L_0,L_4\}$, which does not belong to $N$, because $N$ pairs $L_0$ with $L_3$. As
before, the union of $M$ and these pairs has no cycle, the exchanges connect $2,3,4,5$,
and \cref{finite:exchange} applies.
\end{proof}

\subhead{A diamond with a leaf at a high vertex}
The last of the direct constructions treats the pair $\st{D}$. Here $02$ is not an edge,
and the initial choice is different.

\Needspace{5\baselineskip}
\begin{lemma}\label{fincut:D}
Let $G$ be the graph on $0,1,\ldots,5$ with the edges
\[
  01,\ 03,\ 04,\ 05,\ 12,\ 14,\ 23,\ 24,\ 34,\ 45 .
\]
The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
We set $L_0=\txt{0}$, $R_3=\txt{34}$, $R_4=\txt{4}$ and $R_5=\txt{5}$. In each of the
systems below one of the starts $R_1,R_2$, which we call $u$, has a prefix that ends at
$4$ and avoids $5$, and we append \txt{45} to this prefix or to $R_4$. The \emph{upper
starts} are $u,R_3,R_4,R_5$. The targets of $R_3,R_5$ are $4,5$, and those of $u,R_4$
are $4,5$ in some order, so the two possibilities give two different perfect matchings
of the upper starts, which form a flexible set.

\case{$\{L_0,L_2\}\notin M$} Set $L_1=\txt{1}$ and $L_2=\txt{210}$. The pair at $0$ is
$\{L_0,L_2\}$, and we suppress it. We make one of the choices
\[
\begin{aligned}
  \text{(A)}&\quad R_1=\txt{142},\ L_4=\txt{403},\ u=R_2\text{ with the prefix }\txt{234},\\
  \text{(B)}&\quad R_2=\txt{243},\ L_4=\txt{4032},\ u=R_1\text{ with the prefix }\txt{14},
\end{aligned}
\]
and, independently, we take a row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{}}
\toprule
$R_0$&$L_3$&$L_5$&Targets\\
\midrule
\txt{05412}&\txt{301}&\txt{50423}&\txt{213}\\
\txt{054123}&\txt{301}&\txt{5042}&\txt{312}\\
\txt{05423}&\txt{3012}&\txt{5041}&\txt{321}\\
\txt{0541}&\txt{3012}&\txt{50423}&\txt{123}\\
\bottomrule
\end{tabular}
\end{center}
All words are paths and satisfy the sign conditions. The words $R_1,R_2,L_4$ use
$03+04+14+23+24+34$ in (A) and in (B), the words of each row of the table use
$2(05)+01+03+04+12+14+23+24+45$, and $L_2$, $R_3$ and the appended edge use $01+12$,
$34$ and $45$. So every edge is used twice. The \emph{lower starts} are the six starts
$L_1,L_3,L_4,L_5,R_0$ and $R_1$ in (A), and $L_1,L_3,L_4,L_5,R_0$ and $R_2$ in (B). The
targets of $L_1,R_1,L_4$ are $1,2,3$ in (A), and those of $L_1,L_4,R_2$ are $1,2,3$ in
(B). The targets of $R_0,L_3,L_5$ are $1,2,3$ in some order. So every choice gives a
system.

The passages between consecutive rows of the table, in cyclic order from row $1$, are
exchanges between $23$, $12$, $13$ and $12$. At every row the two adjacent passages
exchange different pairs of targets, so the exchanges connect $1,2,3$, and by
\cref{lem:exchange} the matchings of the lower starts form a flexible set both in (A)
and in (B). The partitions into lower and upper starts in (A) and in (B) differ by an
interchange of $R_1$ and $R_2$. By \cref{finite:cross}(i) some pair of the current
matching joins the lower to the upper starts in (A) or in (B). \cref{lem:choices} gives
a system that closes the current matching, and this system closes $M$ by
\cref{finite:suppress}(i).

\case{$\{L_0,L_2\}\in M$} Set $L_1=\txt{10}$, $L_2=\txt{2}$ and $L_3=\txt{301}$. The
pair at $0$ is $\{L_0,L_1\}$. It does not belong to $M$, because $M$ pairs $L_0$ with
$L_2$, and we suppress it. We make one of the choices
\[
\begin{aligned}  \text{(A)}&\quad L_4=\txt{403},\ u=R_2\text{ with the prefix }\txt{234},\\
  \text{(B)}&\quad R_2=\txt{243},\ u=R_1\text{ with the prefix in the last column}
\end{aligned}
\]
and take a row of the left part of the following table in (A) and a row of the right part
in (B).
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{\hspace{1.7em}}ccccc@{}}
\toprule
$R_0$&$R_1$&$L_5$&Targets&$R_0$&$L_4$&$L_5$&Targets&Prefix of $R_1$\\
\midrule
\txt{054123}&\txt{142}&\txt{50421}&\txt{321}&\txt{0541}&\txt{4032}&\txt{504123}&\txt{123}&\txt{124}\\
\txt{05421}&\txt{142}&\txt{504123}&\txt{123}&\txt{054123}&\txt{4032}&\txt{5041}&\txt{321}&\txt{124}\\
\txt{05421}&\txt{1423}&\txt{50412}&\txt{132}&\txt{054123}&\txt{40321}&\txt{5042}&\txt{312}&\txt{14}\\
\txt{05412}&\txt{1423}&\txt{50421}&\txt{231}&\txt{05412}&\txt{40321}&\txt{50423}&\txt{213}&\txt{14}\\
\bottomrule
\end{tabular}
\end{center}
All words are paths and satisfy the sign conditions. In (A) and in (B) the five words
$R_0,R_1,R_2,L_4,L_5$, before the continuation, use
\[
  2(04+05+12+14+23+24)+03+34+45 .
\]
The arms $L_1,L_3$ use $2(01)+03$, and $R_3$ and the appended edge use $34+45$. So every
edge is used twice. The lower starts are $L_2,L_3,L_4,L_5,R_0$ and $R_1$ in (A), and
$L_2,L_3,L_4,L_5,R_0$ and $R_2$ in (B). The targets of $L_2,L_3$ are $2,1$, the target
of $L_4$ in (A) and of $R_2$ in (B) is $3$, and the three targets listed in the table
are $1,2,3$ in some order. So every choice gives a system. The prefix of $R_1$ in the
right part always ends at $4$, so the choice of the row in (B) is independent of the
matching of the upper starts.

The passages between consecutive rows, in cyclic order from row $1$, are exchanges
between $13$, $23$, $12$ and $23$ in the left part and between $13$, $12$, $23$ and $12$
in the right part. At every row the two adjacent passages exchange different pairs of
targets, so the exchanges connect $1,2,3$, and by \cref{lem:exchange} the matchings of
the lower starts form a flexible set in (A) and in (B). The partitions into lower and
upper starts again differ by an interchange of $R_1$ and $R_2$, and we conclude as in
the first case by \cref{finite:cross}(i), \cref{lem:choices} and
\cref{finite:suppress}(i).
\end{proof}

\subhead{Conclusion}
The reduction and the direct constructions together give the result of this subsection.

\Needspace{5\baselineskip}
\begin{proposition}[Order six, first part]\label{fincut:main}
Let $G$ be a $2$-connected graph with six vertices and let $x$ be an eligible vertex of
$G$ such that $G-x$ has a cut vertex. Then $G$ has a flexible order with smallest vertex
$x$.
\end{proposition}

\begin{proof}
If $(G,x)$ is not one of the six pairs of \cref{fincut:tab-reserved}, the assertion is
\cref{fincut:reduction}. For each of the six pairs the order in the table names the
vertices $0,1,\ldots,5$, beginning with $x$, and turns $G$ into the ordered graph of the
lemma cited in the last column. In detail, the edges of $H$ become
\begin{center}\smalltable
\begin{tabular}{@{}ll@{\hspace{2em}}ll@{}}
\toprule
Pair&Edges of $H$&Pair&Edges of $H$\\
\midrule
$\st{B}$&$12,13,23,34,35,45$&$\st{P}$&$12,13,23,34,45$\\
$\st{T}$&$12,15,45,34$&$\st{K}$&$12,13,14,23,24,34,45$\\
$\st{S}$&$14,15,45,12,34$&$\st{D}$&$24,14,34,12,23,45$\\
\bottomrule
\end{tabular}
\end{center}
and the vertex $0$ is adjacent to all other vertices except the missed one, which is
$3,5,5,4,4,2$ for $\st{B},\st{T},\st{S},\st{P},\st{K},\st{D}$, respectively. By
\cref{fincut:B,fincut:TS,fincut:P,fincut:K,fincut:D} these orders are flexible.
\end{proof}

\cref{fincut:tab-pairs} lists all pairs $(G,x)$ of \cref{fincut:main} up to isomorphism,
with the construction that treats them. As for order five, the pairs correspond to the
pairs $(H,X)$, where $H$ is a connected graph with five vertices and a cut vertex and
$X$ is a set of at most four vertices that contains a vertex of $B-c$ for every end
block $B$ of $H$ with cut vertex $c$, up to isomorphism. A set $X$ is written as the
word of its elements. The path is $abcde$. In the star and in the graphs with a triangle, a
cycle of length four, a diamond or a clique the names are those in the proof of
\cref{fincut:reduction}, and $a$ is the centre of the star. There are $61$ pairs. The pair test
treats $40$ of them, \cref{fincut:concat,lem:greatest,lem:pair,pair:relaxed} treat $15$,
and the direct constructions treat the remaining six.

\tabletitle{fincut:tab-pairs}{The pairs $(G,x)$ of \cref{fincut:main}.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
$H$&Sets $X$&Construction\\
\midrule
Path&$ae,\ abe,\ ace,\ abce$&\cref{fincut:pairtest}\\
&$abde$&\cref{fincut:TS}\\
Tree with edges $ab,bc,cd,ce$&$ade,\ abde,\ acde$&\cref{fincut:pairtest}\\
Star&$bcde$&\cref{fincut:pairtest}\\
Triangle, two leaves at $a$&$bde,\ abde,\ bcde$&\cref{fincut:pairtest}\\
Triangle, leaves at $a$ and $b$&$cde,\ acde$&\cref{fincut:pairtest}\\
&$de,\ ade$&\cref{lem:pair}\\
&$abde$&\cref{fincut:TS}\\
Triangle, path at $a$&$be,\ abe,\ bce,\ bde,\ abde,\ bcde$&\cref{fincut:pairtest}\\
&$abce$&\cref{fincut:P}\\
Cycle of length four, leaf at $a$&$be,\ ce,\ abe,\ ace,\ bce,\ bde$&\cref{fincut:pairtest}\\
&$abce,\ abde,\ bcde$&\cref{fincut:pairtest}\\
Two triangles&$bd,\ abd,\ bcd,\ abcd$&\cref{fincut:concat}\\
&$bcde$&\cref{fincut:B}\\
Diamond, leaf at $c$&$ae,\ abe,\ ace,\ ade,\ abce,\ abde,\ acde$&\cref{fincut:pairtest}\\
&$de,\ cde$&\cref{fincut:concat}\\
Diamond, leaf at $a$&$be,\ abe,\ bce,\ abce,\ bcde$&\cref{fincut:pairtest}\\
&$ce,\ ace$&\cref{lem:greatest}\\
&$cde$&\cref{fincut:concat}\\
&$acde$&\cref{fincut:D}\\
Clique, leaf at $a$&$be,\ abe,\ bce,\ abce$&\cref{pair:relaxed}\\
&$bcde$&\cref{fincut:K}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A neighbour of degree two after deleting the root}\label{fin:degree}

We keep the notation of \cref{s:tinycore}: the graph $G$ is $2$-connected and has six
vertices, $x$ is an eligible vertex of $G$, $H=G-x$ and $X=N(x)$. The graphs $H$ with
a cut vertex were treated in \cref{fin:cut}, so from now on $H$ is a $2$-connected
graph with five vertices. In this subsection we show that $G$ has a flexible order
with smallest vertex $x$ unless
\begin{equation}\label{fin:condition}
  N_H(y)\subseteq X\quad\text{for every } y\in X \text{ with } d_H(y)=2 .
\end{equation}
Consequently we may assume \eqref{fin:condition} in the remaining subsections. The
following proposition states this reduction.

\Needspace{5\baselineskip}
\begin{proposition}[A neighbour of degree two]\label{degree:main}
Let $G$ be a $2$-connected graph with six vertices and let $x$ be an eligible vertex
of $G$ such that $H=G-x$ is $2$-connected. Suppose that some $y\in X$ has exactly two
neighbours $z$ and $t$ in $H$, and that $z\notin X$. Then $G$ has a flexible order
with smallest vertex $x$.
\end{proposition}

The proof uses the graph $Q=H-y$ on the remaining four vertices. In most cases we
place $x$ and $y$ before an order of $Q$ that begins with $z,t$. The arm at $t^-$ may
then be chosen with more freedom than the sign condition allows. We first make this
precise, then we give the orders of $Q$, and finally we treat the case in which $z$
and $t$ are the two vertices of degree three of a diamond $Q$.

\subhead{A free start at the second vertex}

The next definition names the families of \cref{fin:cut} that are relaxed at the second
smallest vertex.

\Needspace{5\baselineskip}
\begin{definition}[Free start]\label{degree:def-free}
Let $Q$ be an ordered graph with at least two vertices, and let $t$ be its second
smallest vertex. A \emph{system with a free start} on $Q$ is a system on $Q$ relaxed at
$t^-$. Thus it is a family $\Theta=(\Theta_s)_{s\in\signset(Q)}$ of paths of $Q$ that
satisfies conditions (i) and (ii) of \cref{def:system}, in which $\Theta_s$ is an arm at
$s$ for every $s\ne t^-$, and $\Theta_{t^-}$ is an arbitrary path of $Q$ with first
vertex $t$.
\end{definition}

The terminal matching of such a family and the flexibility of a set of such families are
defined as for systems. The next lemma places two vertices before an order with a free
start.

\Needspace{5\baselineskip}
\begin{lemma}[Two vertices before a free start]\label{degree:free}
Let $G$ be an ordered graph with at least five vertices, let $x<y<z<t$ be its four
smallest vertices, and let $Q=G-\{x,y\}$. Suppose that $xyz$ is an induced path of $G$
and that $z$ has a neighbour in $V(Q)\setminus\{z\}$. Let $F$ be the set of edges between
$\{x,y\}$ and $V(Q)\setminus\{z\}$, let $(W_s)$ and $\pi$ be the $F$-words and the
$F$-permutation, and let $s_0$ be the start with $\pi(s_0)=t^-$. Let $\mathfrak T$ be a
flexible set of systems with a free start on $Q$.
\begin{enumerate}
\item If $W_{s_0}\Theta_{t^-}$ is a path and an arm at $s_0$ for every
$\Theta\in\mathfrak T$, then the order of $G$ is flexible.
\item If $t$ is the only vertex of $V(Q)\setminus\{z\}$ that is adjacent to $y$, then
$s_0=y^+$ and $W_{s_0}=yt$, the hypothesis of \textup{(i)} holds for every set
$\mathfrak T$, and the order of $G$ is flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let $D$ be the path $xyz$ and let $R=G-\{x,y,z\}$, so that $z+R=Q$. The order
$x<y<z$ of $D$ is flexible by \cref{lem:trees}(i), its greatest vertex $z$ has a
neighbour in $R$, and $z$ is the smallest vertex of $Q$. The assertion is
\cref{fincut:concat} with $h=z$ and $r=t$.

(ii) The edge $yt$ is the only edge of $F$ at $y$. In the procedure in the proof of
\cref{lem:spans} the slot $y^+$ is used only by $yt$. When $yt$ is processed, this slot
holds the trivial word $y$, which becomes the word $yt$ in the slot $t^-$. The only
other edge of $F$ that can use the slot $t^-$ is $xt$. It has a greater span and has
been processed before. Hence $W_{y^+}=yt$ and $\pi(y^+)=t^-$, that is, $s_0=y^+$. If
$P$ is any path of $Q$ with first vertex $t$, then $ytP$ is a path, because
$y\notin V(Q)$, and all its vertices other than $y$ are greater than $y$. So the
hypothesis of (i) holds.
\end{proof}

\subhead{Orders of four vertices with a free start}

The following lemma provides the sets $\mathfrak T$ that we need. As in
\cref{s:tinycore} the vertices are digits, and $L_i$ and $R_i$ denote the starts
$i^-$ and $i^+$ and the paths at these starts. The free start is $L_1$.

\Needspace{5\baselineskip}
\begin{lemma}[Orders with a free start]\label{degree:local}
Each of the following graphs on $\{0,1,2,3\}$, in the natural order, has a flexible
set of systems with a free start.
\begin{enumerate}
\item The paw with the edges $02,12,13,23$.
\item The paw with the edges $02,03,12,23$.
\item The diamond without the edge $03$. The set can be chosen such that the path at
$L_1$ never contains the vertex $3$.
\item The square with the edges $01,12,23,03$.
\item The complete graph $K_4$.
\item The diamond without the edge $13$.
\item The diamond without the edge $01$.
\item The square with the edges $02,03,12,13$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the cases (iii)--(viii) we have $L_0=\txt{0}$ and $R_3=\txt{3}$ in all families.
In each of these cases every word that we list is a path of the graph in question, and
it satisfies the sign condition of its start, except that the word at $L_1$ is only
required to be a path with first vertex $1$. Both properties are read off from the
words.

\case{Paws, (i) and (ii)}
By \cref{lem:four} the relaxed systems on the paw with the edges $02,12,13,23$, in
which the path at $R_1$ is an arbitrary path with first vertex $1$, form a flexible
set. The vertex $1$ has no smaller neighbour in this order, so in all of them the arm
at $L_1$ is the trivial path $\txt{1}$. We interchange the paths at $L_1$ and $R_1$.
The trivial path is an arm at $R_1$, and the path at $L_1$ is arbitrary, so we obtain
systems with a free start. The terminal matchings are changed by the transposition of
$L_1$ and $R_1$, which preserves flexibility. This proves (i).

For (ii) we rename the vertices $0$ and $1$ of the paw in (i) as $1$ and $0$. This
gives the paw with the edges $02,03,12,23$. Take a system $\Theta$ on the first
paw relaxed at $R_1$ as in \cref{lem:four}, before the interchange in (i).
Give each renamed path of $\Theta$ to the start with the renamed origin and the
same sign. For the origins $2$ and $3$ the sets of smaller and
of greater vertices have not changed, so these paths are arms. The former paths at
$L_1$ and $R_1$ are now at $L_0$ and $R_0$. The first is trivial, and the second is an
arm at $R_0$, because $0$ is the smallest vertex. The former paths at $L_0$ and $R_0$
are now at $L_1$ and $R_1$. The first is trivial, and the second is a path with first
vertex $1$. We interchange these two paths. Then the path at $R_1$ is trivial and the
path at $L_1$ is allowed at a free start. The terminal matchings have only been
changed by a bijection of the starts, and the resulting set is flexible.

\case{Diamond without $03$, (iii)}
We choose
\begin{equation}\label{degree:upper}
  (R_1,R_2)=(\txt{12},\txt{23})\quad\text{or}\quad(\txt{123},\txt{2})
\end{equation}
and independently a row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}ccccc@{}}
\toprule
$R_0$&$L_1$&$L_2$&$L_3$&Targets\\
\midrule
\txt{0231}&\txt{10}&\txt{21}&\txt{3102}&\txt{1012}\\
\txt{0132}&\txt{120}&\txt{201}&\txt{31}&\txt{2011}\\
\txt{0132}&\txt{1}&\txt{201}&\txt{3120}&\txt{2110}\\
\txt{0231}&\txt{12}&\txt{201}&\txt{310}&\txt{1210}\\
\bottomrule
\end{tabular}
\end{center}
Each alternative in \eqref{degree:upper} uses $12+23$, and each row of the table uses
$2(01+02+13)+12+23$. So every edge is used twice. The targets of $L_0,R_3$ are $0,3$,
those of $R_1,R_2$ are $2,3$ in some order, and those of a row are $0,1,1,2$ in some
order. So every vertex is the target of exactly two starts. The passages from row 1 to
row 2, from row 2 to row 3, from row 3 to row 4 and from row 4 to row 1 exchange the
targets $12$, $01$, $12$ and $02$, respectively. At every row the passages to the two
neighbouring rows exchange two different pairs of targets and connect $0,1,2$. The two
alternatives in \eqref{degree:upper} differ by an exchange between $2$ and $3$. Hence
the exchanges connect all four vertices at every member of the set. As in
\cref{cor:exchange}, whose proof uses only the terminal matchings, \cref{lem:exchange}
shows that the set is flexible. No word at $L_1$ contains the vertex $3$.

\case{Square in cyclic order, (iv)}
We choose again one of the alternatives \eqref{degree:upper} and independently a row
of the following table. We write $U$ for the start among $R_1,R_2$ whose target is
$2$.
\begin{center}\smalltable
\begin{tabular}{@{}ccccl@{}}
\toprule
$R_0$&$L_1$&$L_2$&$L_3$&Pairs at $2$, $1$ and $0$\\
\midrule
\txt{032}&\txt{1}&\txt{210}&\txt{301}&$UR_0,\ L_1L_3,\ L_0L_2$\\
\txt{032}&\txt{10}&\txt{21}&\txt{301}&$UR_0,\ L_2L_3,\ L_0L_1$\\
\txt{01}&\txt{1230}&\txt{2}&\txt{301}&$UL_2,\ R_0L_3,\ L_0L_1$\\
\txt{01}&\txt{1032}&\txt{21}&\txt{30}&$UL_1,\ R_0L_2,\ L_0L_3$\\
\bottomrule
\end{tabular}
\end{center}
Each row uses $2(01+03)+12+23$, so every edge is used twice. The targets of $L_0,R_3$
are $0,3$, those of $R_1,R_2$ are $2,3$ in some order, and the last column shows that
every vertex is the target of exactly two starts.

Let $M$ be a perfect matching of the eight starts. The pair at $3$ is $\{R_3,R_2\}$
for the first alternative in \eqref{degree:upper} and $\{R_3,R_1\}$ for the second. At
least one of these pairs is not in $M$. We fix such an alternative and suppress the
pair at $3$. The starts $U,R_0,L_0,L_1,L_2,L_3$ remain, with the pairs in the last
column. Suppose that no row closes the current matching. The first two rows give
different matchings with the common pair $UR_0$, so $UR_0$ is a pair of the current
matching by \cref{finite:six}(ii). By \cref{finite:six}(i) the current matching has a
pair in common with each of the last two rows. The pairs $UL_2,R_0L_3$ and
$UL_1,R_0L_2$ are excluded, because $U$ and $R_0$ are paired with each other. So
$L_0L_1$ and $L_0L_3$ both belong to the current matching, which is impossible.
Hence some row closes it, and by \cref{finite:suppress}(i) the corresponding family
closes $M$.

\case{Complete graph and two diamonds, (v)--(vii)}
We choose one of the alternatives \eqref{degree:upper} and independently a row of the
part of \cref{degree:tab-link} that belongs to the graph.

\tabletitle{degree:tab-link}{Words for \cref{degree:local}(v)--(vii). The last column
gives the pairs of $L_0,R_0,L_1,L_2,L_3$ and the artificial port $j$.}
\begin{center}\smalltable
\begin{tabular}{@{}lccccl@{}}
\toprule
Graph&$R_0$&$L_1$&$L_2$&$L_3$&Pairs\\
\midrule
$K_4$&\txt{031}&\txt{1302}&\txt{210}&\txt{3201}&$L_0L_2,\ R_0L_3,\ L_1j$\\
&\txt{031}&\txt{1320}&\txt{201}&\txt{3012}&$L_0L_1,\ R_0L_2,\ L_3j$\\
&\txt{0312}&\txt{1320}&\txt{201}&\txt{301}&$L_0L_1,\ L_2L_3,\ R_0j$\\
&\txt{0321}&\txt{1302}&\txt{201}&\txt{310}&$L_0L_3,\ R_0L_2,\ L_1j$\\
\addlinespace[2pt]
Without $13$&\txt{0321}&\txt{102}&\txt{20}&\txt{301}&$L_0L_2,\ R_0L_3,\ L_1j$\\
&\txt{01}&\txt{1230}&\txt{201}&\txt{302}&$L_0L_1,\ R_0L_2,\ L_3j$\\
&\txt{02}&\txt{1230}&\txt{201}&\txt{301}&$L_0L_1,\ L_2L_3,\ R_0j$\\
&\txt{0321}&\txt{102}&\txt{201}&\txt{30}&$L_0L_3,\ R_0L_2,\ L_1j$\\
\addlinespace[2pt]
Without $01$&\txt{031}&\txt{1302}&\txt{20}&\txt{321}&$L_0L_2,\ R_0L_3,\ L_1j$\\
&\txt{031}&\txt{1320}&\txt{21}&\txt{302}&$L_0L_1,\ R_0L_2,\ L_3j$\\
&\txt{031}&\txt{1320}&\txt{2}&\txt{3021}&$L_0L_1,\ R_0L_3,\ L_2j$\\
&\txt{031}&\txt{1302}&\txt{21}&\txt{320}&$L_0L_3,\ R_0L_2,\ L_1j$\\
\bottomrule
\end{tabular}
\end{center}
The words of each row use each of the edges $12$ and $23$ once and every other edge of
the graph twice, and the words in \eqref{degree:upper} use $12+23$. So every edge is
used twice. The starts $L_0,R_0,L_1,L_2,L_3$ have the targets $0,0,1,1,2$ in some
order, and the start with target $2$ is the one paired with $j$ in the last column.
The starts $R_1,R_2,R_3$ have the targets $2,3,3$ in some order. So every vertex is
the target of exactly two starts.

At the vertex $2$ the start with target $2$ in the first group is paired with the one
in the second group. We describe this pair by an artificial link. Let $j$ and $j'$ be
artificial ports, let
\[
  S_1=\{L_0,R_0,L_1,L_2,L_3,j\},\qquad S_2=\{R_1,R_2,R_3,j'\},
\]
and pair $j$ and $j'$ with the starts of $S_1$ and of $S_2$, respectively, whose
target is $2$. On $S_1$ this gives the matchings in the last column of the table. In
each part the first and the fourth row give different matchings with the common pair
$L_1j$, and the second and the third row give different matchings with the common pair
$L_0L_1$. These two pairs have exactly the start $L_1$ in common, so the four matchings
form a flexible set by \cref{finite:six}(iii). On $S_2$ the alternatives
\eqref{degree:upper} give the matchings $\{R_1j',R_2R_3\}$ and $\{R_2j',R_1R_3\}$. They
are different, and two different matchings of four ports form a flexible set. For a
perfect matching $M$ of the eight starts, the matching $M\cup\{\{j,j'\}\}$ joins $S_1$
to $S_2$. By \cref{lem:choices} there are a row and an alternative whose matchings
close it together, and by \cref{lem:link} the terminal matching of the corresponding
family closes $M$.

\case{Square with non-adjacent first vertices, (viii)}
We set $R_2=\txt{2}$, and we take the other words from a row of
\cref{degree:tab-square}.

\tabletitle{degree:tab-square}{Words for \cref{degree:local}(viii). The last column gives
the pairs of the starts other than $L_0$ and $L_2$.}
\begin{center}\smalltable
\begin{tabular}{@{}cccccl@{}}
\toprule
$R_0$&$L_1$&$R_1$&$L_2$&$L_3$&Pairs\\
\midrule
\txt{0312}&\txt{1}&\txt{13}&\txt{20}&\txt{3021}&$R_0R_2,\ L_1L_3,\ R_1R_3$\\
\txt{0312}&\txt{13}&\txt{1}&\txt{20}&\txt{3021}&$R_0R_2,\ R_1L_3,\ L_1R_3$\\
\txt{031}&\txt{12}&\txt{13}&\txt{20}&\txt{3021}&$R_0L_3,\ L_1R_2,\ R_1R_3$\\
\txt{031}&\txt{13}&\txt{12}&\txt{20}&\txt{3021}&$R_0L_3,\ R_1R_2,\ L_1R_3$\\
\addlinespace[2pt]
\txt{0213}&\txt{1302}&\txt{1}&\txt{21}&\txt{30}&$R_1L_3,\ R_0R_3,\ L_1R_2$\\
\txt{0213}&\txt{130}&\txt{1}&\txt{21}&\txt{302}&$L_1R_1,\ R_0R_3,\ R_2L_3$\\
\txt{031}&\txt{1203}&\txt{1}&\txt{2}&\txt{3120}&$R_2L_3,\ R_0R_1,\ L_1R_3$\\
\txt{031}&\txt{120}&\txt{13}&\txt{2}&\txt{3021}&$L_1R_2,\ R_0L_3,\ R_1R_3$\\
\bottomrule
\end{tabular}
\end{center}
Each row uses every edge of the square twice, and together with $L_0,R_2,R_3$ every
vertex is the target of exactly two starts. Let $M$ be a perfect matching of the eight
starts.

Suppose first that $\{L_0,L_2\}\notin M$. We use the first four rows, in which
$\{L_0,L_2\}$ is the pair at $0$, and suppress this pair. The other six starts have the
pairs in the last column. The first and the third row give different matchings with the
common pair $R_1R_3$, and the second and the fourth row give different matchings with
the common pair $L_1R_3$. These pairs have exactly $R_3$ in common. By
\cref{finite:six}(iii) one of the four rows closes the current matching.

Suppose now that $\{L_0,L_2\}\in M$. We use the last four rows. There $L_0$ has the
target $0$, and $L_2$ has the target $1$ in the fifth and the sixth row and $2$ in the
last two rows. We identify these two targets, so that the other start with target $0$
is paired with the other start with the target of $L_2$. This is the first pair in the
last column, and the other two pairs are the pairs at the remaining two vertices.
Suppose that none of the four rows closes the current matching. The fifth and the sixth
row have the common pair $R_0R_3$, the sixth and the seventh have the common pair
$R_2L_3$, and the fifth and the eighth have the common pair $L_1R_2$, and in each case
the two matchings are different. By \cref{finite:six}(ii) all three pairs belong to the
current matching. This is impossible, because $R_2L_3$ and $L_1R_2$ have the start
$R_2$ in common.

In both cases \cref{finite:suppress} shows that the corresponding family closes $M$.
\end{proof}

\subhead{Two vertices of degree three in a diamond}

It remains to consider the case in which $Q$ is a diamond with the high vertices $z$
and $t$. Then $H$ consists of the edge $zt$ and three pairwise non-adjacent vertices,
each of which is adjacent to $z$ and $t$; one of these three vertices is $y$. If $x$ is
adjacent to neither $z$ nor $t$, then $G$ is the graph of the next lemma, where
$z=2$ and $t=4$.

\Needspace{5\baselineskip}
\begin{lemma}\label{degree:bipartite}
Let $G$ be the graph on $\{0,\ldots,5\}$ with the edges
\[
  01,\ 03,\ 12,\ 14,\ 23,\ 24,\ 25,\ 34,\ 45
\]
and possibly the further edge $05$. The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
Suppose first that $05$ is absent. We set $L_0=\txt{0}$ and $R_5=\txt{5}$ and make the
following three choices.
\begin{center}\smalltable
\begin{tabular}{@{}ccccl@{}}
\toprule
Starts&First choice&Second choice&Targets&Edges used\\
\midrule
$(L_1,L_2)$&$(\txt{10},\txt{21})$&$(\txt{1},\txt{210})$&$0,1$&$01+12$\\
$(L_3,L_4)$&$(\txt{301},\txt{412})$&$(\txt{3012},\txt{41})$&$1,2$&$01+03+12+14$\\
$(R_3,R_4)$&$(\txt{345},\txt{4})$&$(\txt{34},\txt{45})$&$4,5$&$34+45$\\
\bottomrule
\end{tabular}
\end{center}
For the starts $R_0,R_1,R_2,L_5$ we take a row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}ccccl@{}}
\toprule
$R_0$&$R_1$&$R_2$&$L_5$&Pairs\\
\midrule
\txt{032}&\txt{1423}&\txt{2543}&\txt{524}&$R_0i,\ R_1R_2,\ L_5j$\\
\txt{032}&\txt{1423}&\txt{254}&\txt{5243}&$R_0i,\ R_1L_5,\ R_2j$\\
\txt{0324}&\txt{142}&\txt{2543}&\txt{523}&$R_0j,\ R_1i,\ R_2L_5$\\
\txt{0324}&\txt{1423}&\txt{2543}&\txt{52}&$R_0j,\ L_5i,\ R_1R_2$\\
\bottomrule
\end{tabular}
\end{center}
The four choices are independent; the ports $i$ and $j$ are explained below. All words
are paths of $G$ that satisfy the sign conditions of their starts. Each row of the last
table uses $03+14+34+45+2(23+24+25)$. Together with the edges used in the first table
every edge is used twice. The starts $L_0,\ldots,L_4$ have the targets $0,0,1,1,2$ in
some order, the starts $R_3,R_4,R_5$ have the targets $4,5,5$ in some order, and
$R_0,R_1,R_2,L_5$ have the targets $2,3,3,4$ in some order. So every vertex is the
target of exactly two starts.

At each of the vertices $2$ and $4$ exactly one of the two starts belongs to
$R_0,R_1,R_2,L_5$. We introduce artificial ports $i,i'$ for the vertex $2$ and $j,j'$
for the vertex $4$, and we consider the three groups
\[
  S_1=\{L_0,L_1,L_2,L_3,L_4,i'\},\quad
  S_2=\{R_3,R_4,R_5,j'\},\quad
  S_3=\{R_0,R_1,R_2,L_5,i,j\}.
\]
In each group the artificial port at $2$ or $4$ is paired with the start of the group
whose target is this vertex. By two applications of \cref{lem:link} the terminal
matching of a system closes a perfect matching $M$ of $\signset(G)$ if and only if the
union of the three matchings of the groups closes
\[
  M\cup\{\{i,i'\},\{j,j'\}\}.
\]
This matching joins $S_1$ to $S_3$ and $S_2$ to $S_3$. By \cref{lem:choices} it suffices
that the set of matchings on each group is flexible.

On $S_1$ the pairs belong to the vertices $0,1,2$. The two choices of $(L_1,L_2)$
exchange $0$ and $1$, and the two choices of $(L_3,L_4)$ exchange $1$ and $2$. So
\cref{lem:exchange} applies. On $S_2$ the two choices of $(R_3,R_4)$ give the two
different matchings $\{R_4j',R_3R_5\}$ and $\{R_3j',R_4R_5\}$ of four ports. On $S_3$
the matchings are those in the last column of the table. The first two rows give
different matchings with the common pair $R_0i$, and the last two rows give different
matchings with the common pair $R_0j$. These pairs have exactly $R_0$ in common, and
\cref{finite:six}(iii) shows that the four matchings form a flexible set. This settles
the case without $05$.

Suppose now that $05$ is present, and let $\mathfrak S$ be the flexible set of systems
that we have constructed on $G-05$. For $\Sigma\in\mathfrak S$ we replace the arms at
$R_0$ and $L_5$ by
\[
  05\,\Sigma_{5^-}\qquad\text{and}\qquad 50\,\Sigma_{0^+},
\]
respectively, and keep all other arms. By the last table $\Sigma_{5^-}$ does not
contain $0$ and $\Sigma_{0^+}$ does not contain $5$. So the new words are paths, and
they satisfy the sign conditions, because $0$ is the smallest and $5$ is the greatest
vertex. The edge $05$ lies on exactly these two arms, and all other edges are used as
in $\Sigma$. The targets of $R_0$ and $L_5$ have been interchanged, and all other
targets are the same. So we obtain systems on $G$, and their terminal matchings arise
from those of $\mathfrak S$ by the transposition of $R_0$ and $L_5$. They form a
flexible set.
\end{proof}

We also need a direct construction when $x$ is adjacent to all vertices of $H$
except $z$. In this case $G$ is the graph of the following lemma, again with
$z=2$ and $t=4$.

\Needspace{5\baselineskip}
\begin{lemma}\label{degree:full}
Let $G$ be the graph on $\{0,\ldots,5\}$ with the edges
\[
  01,\ 03,\ 04,\ 05,\ 12,\ 14,\ 23,\ 24,\ 25,\ 34,\ 45 .
\]
The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. In all systems below $L_0=\txt{0}$ and
$R_5=\txt{5}$, and we choose
\begin{equation}\label{degree:top}
  (R_3,R_4)=(\txt{345},\txt{4})\quad\text{or}\quad(\txt{34},\txt{45}).
\end{equation}
The arms at $L_1,\ldots,L_4$ and one of the three parts $\st{N},\st{S},\st{T}$ of
\cref{degree:tab-full} are determined by $M$ in the following way.
\begin{itemize}
\item Suppose that $\{L_0,L_2\}\notin M$. We set $L_1=\txt{1}$ and $L_2=\txt{210}$ and
suppress the pair $\{L_0,L_2\}$ at $0$.
\begin{itemize}
\item If $\{L_1,L_3\}$ is not a pair of the current matching, we set
$L_3=\txt{301}$ and $L_4=\txt{4032}$, suppress the pair $\{L_1,L_3\}$ at $1$ and use
part $\st{N}$.
\item If $\{L_1,L_3\}$ is a pair of the current matching, we set $L_3=\txt{3012}$ and
use part $\st{S}$, where $L_4=\txt{403}$ in the first two rows and $L_4=\txt{4032}$ in
the last two rows. The targets of $L_1$ and $L_3$ are $1$ and $2$, and we identify
these two vertices.
\end{itemize}
In both cases we put $K=L_4$.
\item Suppose that $\{L_0,L_2\}\in M$. We set $L_1=\txt{10}$, $L_2=\txt{2}$ and
$L_3=\txt{301}$ and suppress the pair $\{L_0,L_1\}$ at $0$, which is not in $M$.
\begin{itemize}
\item If $\{L_3,L_4\}$ is not a pair of the current matching, we set
$L_4=\txt{40321}$, suppress the pair $\{L_3,L_4\}$ at $1$ and use part $\st{N}$.
\item If $\{L_3,L_4\}$ is a pair of the current matching, we set $L_4=\txt{4032}$ and
use part $\st{T}$. The targets of $L_3$ and $L_4$ are $1$ and $2$, and we identify these
two vertices.
\end{itemize}
In both cases we put $K=L_2$.
\end{itemize}
After these steps $K$ is the only one of the starts $L_0,\ldots,L_4$ that remains. The
pair at $5$ is $\{R_3,R_5\}$ for the first choice in \eqref{degree:top} and
$\{R_4,R_5\}$ for the second. At least one of these pairs does not belong to the
current matching. We fix such a choice, suppress the pair at $5$ and write $V$ for the
other start among $R_3,R_4$, whose target is $4$. The six starts
$K,V,R_0,R_1,R_2,L_5$ remain.

\tabletitle{degree:tab-full}{Words for \cref{degree:full}. The last column gives the
pairs of the six remaining starts.}
\begin{center}\smalltable
\begin{tabular}{@{}cccccl@{}}
\toprule
Part&$R_0$&$R_1$&$R_2$&$L_5$&Pairs\\
\midrule
$\st{N}$&\txt{052143}&\txt{1452}&\txt{24}&\txt{50423}&$KR_1,\ VR_2,\ R_0L_5$\\
&\txt{052143}&\txt{14523}&\txt{24}&\txt{5042}&$KL_5,\ VR_2,\ R_0R_1$\\
&\txt{05214}&\txt{1452}&\txt{243}&\txt{50423}&$KR_1,\ VR_0,\ R_2L_5$\\
&\txt{05214}&\txt{14523}&\txt{243}&\txt{5042}&$KL_5,\ VR_0,\ R_1R_2$\\
\addlinespace[2pt]
$\st{S}$&\txt{052341}&\txt{1452}&\txt{24}&\txt{50423}&$KL_5,\ VR_2,\ R_0R_1$\\
&\txt{052341}&\txt{14523}&\txt{24}&\txt{5042}&$KR_1,\ VR_2,\ R_0L_5$\\
&\txt{05241}&\txt{14}&\txt{2543}&\txt{50423}&$KR_0,\ VR_1,\ R_2L_5$\\
&\txt{0524}&\txt{1423}&\txt{2543}&\txt{5041}&$KL_5,\ VR_0,\ R_1R_2$\\
\addlinespace[2pt]
$\st{T}$&\txt{05241}&\txt{124}&\txt{2543}&\txt{504123}&$KR_0,\ VR_1,\ R_2L_5$\\
&\txt{05241}&\txt{1243}&\txt{254}&\txt{504123}&$KR_0,\ VR_2,\ R_1L_5$\\
&\txt{05214}&\txt{1423}&\txt{2543}&\txt{50421}&$KL_5,\ VR_0,\ R_1R_2$\\
&\txt{052143}&\txt{1423}&\txt{254}&\txt{50421}&$KL_5,\ VR_2,\ R_0R_1$\\
\bottomrule
\end{tabular}
\end{center}

We verify that every choice described above gives a system. All words are paths of $G$
that satisfy the sign conditions of their starts. The arms $R_3,R_4$ use $34+45$. The
following table lists the edges used by $L_1,L_2,L_3,L_4$ and by the four words of a row
of \cref{degree:tab-full}.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Part&$L_1,L_2,L_3,L_4$&$R_0,R_1,R_2,L_5$\\
\midrule
$\st{N}$&$2(01+03)+04+12+23$&$2(05+14+24+25)+04+12+23+34+45$\\
$\st{S}$, rows 1 and 2&$2(01+03+12)+04$&$2(05+14+23+24+25)+04+34+45$\\
$\st{S}$, rows 3 and 4&$2(01+03+12)+04+23$&$2(05+14+24+25)+04+23+34+45$\\
$\st{T}$&$2(01+03)+04+23$&$2(05+12+14+24+25)+04+23+34+45$\\
\bottomrule
\end{tabular}
\end{center}
The line for $\st{N}$ holds for both choices of $L_1,L_2,L_3,L_4$ that lead to this part.
Hence every edge is used twice. The two starts with target $5$ are $R_5$ and one of
$R_3,R_4$. In part $\st{N}$ the pairs at $0$ and $1$ are the suppressed pairs, $K$ has
the target $2$, the start $V$ has the target $4$, and the targets of a row are
$2,3,3,4$ in some order. In part $\st{S}$ the pair at $0$ is $\{L_0,L_2\}$,
and $L_1,L_3,V$ have the targets $1,2,4$. The target of $K$ is $3$ in the first two
rows and $2$ in the last two rows, and the targets of the row are $1,2,3,4$ and
$1,3,3,4$, respectively, in some order. In part $\st{T}$ the pair at $0$ is
$\{L_0,L_1\}$, the starts $L_3,L_4,K,V$ have the targets $1,2,2,4$, and those of a row are
$1,3,3,4$ in some order. So in all cases every vertex is the target of exactly two starts.

The pairs of the six remaining starts are those in the last column. In part $\st{N}$
they are the pairs at $2,4,3$. In parts $\st{S}$ and $\st{T}$ they are the pairs at $4$
and at $3$ and the pair formed by the remaining start with target $1$ and the remaining
start with target $2$. We show that one of the four rows of the part closes the current
matching.
\begin{itemize}
\item In part $\st{N}$ the first two rows give different matchings with the common pair
$VR_2$, and the last two rows give different matchings with the common pair $VR_0$.
These pairs have exactly $V$ in common, and \cref{finite:six}(iii) applies.
\item In part $\st{T}$ the first two rows give different matchings with the common pair
$KR_0$, and the last two rows give different matchings with the common pair $KL_5$.
These pairs have exactly $K$ in common, and \cref{finite:six}(iii) applies.
\item In part $\st{S}$ suppose that no row closes the current matching. The first two
rows give different matchings with the common pair $VR_2$, which therefore belongs to
the current matching by \cref{finite:six}(ii). By \cref{finite:six}(i) the current
matching also has a pair in common with each of the last two rows. The pairs
$VR_1,R_2L_5$ and $VR_0,R_1R_2$ are excluded, because $V$ and $R_2$ are paired with
each other. So $KR_0$ and $KL_5$ both belong to the current matching, which is
impossible.
\end{itemize}
By \cref{finite:suppress} the system that corresponds to this row closes $M$.
\end{proof}

\subhead{Completion of the reduction}

We now combine the lemmas. The names \emph{high} and \emph{low} for the vertices of
degree three and two of a diamond are those of \cref{s:tinycore}.

\begin{proof}[Proof of \cref{degree:main}]
The graph $Q=H-y$ has four vertices and is connected, because $H$ is $2$-connected.
Every vertex of $H$ has degree at least two in $H$, so every leaf of $Q$ is adjacent to
$y$ and hence is one of $z,t$. Moreover $xyz$ is an induced path of $G$, since
$y\in X$, $y$ is adjacent to $z$ and $z\notin X$. The connected graphs on four vertices
are the path, the star, the paw, the square, the diamond and $K_4$. The star has three
leaves, so $Q$ is not a star.

\case{Path}
The two leaves of $Q$ are $z$ and $t$. Let $Q$ be the path $zuvt$, and take the order
$x<y<z<u<v<t$. The orders $x<y<z$ of the path $xyz$ and $z<u<v<t$ of the path $Q$ are
flexible by \cref{lem:trees}(i). By \cref{lem:greatest}, with $D$ the path $xyz$, with
$h=z$ and $R=\{u,v,t\}$, the order of $G$ is flexible.

\case{All other graphs in which $z,t$ are not the two high vertices of a diamond}
We give an order $z<t<u<v$ of $Q$ in which $Q$, with $z,t,u,v$ renamed as $0,1,2,3$, is
one of the graphs of \cref{degree:local}.
\begin{itemize}
\item \emph{$Q$ is a paw.} The leaf $w$ of $Q$ is $z$ or $t$. Let $r$ be the neighbour
of $w$ in $Q$. If the other vertex of $\{z,t\}$ were $r$, then $r$ would separate
$\{w,y\}$ from the other two vertices of $Q$ in $H$, which is impossible. So the
other vertex of $\{z,t\}$ is a vertex of degree two in $Q$. We put $u=r$, and $v$ is the
fourth vertex. If $z=w$, the missing edges are $zt=01$ and $zv=03$, and $Q$ is the
graph in (i). If $t=w$, the missing edges are $zt=01$ and $tv=13$, and $Q$ is the
graph in (ii).
\item \emph{$Q$ is a square.} If $z$ and $t$ are adjacent, let $u$ be the other
neighbour of $t$ and $v$ the other neighbour of $z$. This is the graph in (iv). If they
are not adjacent, let $u,v$ be the other two vertices in any order. This is the graph in
(viii).
\item \emph{$Q$ is a diamond.} If $z$ is low and $t$ is high, let $v$ be the other low
vertex. The missing edge is $zv=03$, as in (iii). If $z$ is high and $t$ is low, let $v$
be the other low vertex. The missing edge is $tv=13$, as in (vi). If $z$ and $t$ are
low, let $u,v$ be the two high vertices in any order. The missing edge is $zt=01$, as in
(vii).
\item \emph{$Q$ is complete.} Let $u,v$ be the other two vertices in any order. This is
the graph in (v).
\end{itemize}
By \cref{degree:local} there is a flexible set of systems with a free start on $Q$. The
vertex $t$ is the only neighbour of $y$ in $\{t,u,v\}$, and $z$ has a neighbour in $Q$
because $Q$ is connected. By \cref{degree:free}(ii) the
order $x<y<z<t<u<v$ of $G$ is flexible.

\case{$Q$ is a diamond with the high vertices $z,t$}
Let $I=\{y,u,v\}$, where $u$ and $v$ are the low vertices of $Q$. The vertices of $I$
are pairwise non-adjacent and are adjacent to both $z$ and $t$. Recall that
$z\notin X$ and $y\in X$.

Suppose first that $t\in X$ and that some $w\in I$ is not in $X$. Let $w_1,w_2$ be the
other two vertices of $I$. Then $xtw$ is an induced path. The graph $H-t$ is a star with
the centre $z$ and the leaves $w,w_1,w_2$, and by \cref{lem:trees}(ii) it has a flexible
order with smallest vertex $w$. Placing $x<t$ before this order gives a flexible order
of $G$ by \cref{lem:greatest}, applied with $D$ the path $xtw$, with $h=w$ and with $R$
the set of the other three vertices.

Suppose next that $t\in X$ and $I\subseteq X$. Then $X=V(H)\setminus\{z\}$. With
$x=0$, $z=2$, $t=4$ and the vertices of $I$ as $1,3,5$, the graph $G$ is the graph of
\cref{degree:full}, whose natural order is flexible.

Suppose finally that $t\notin X$. Then $X\subseteq I$ and $|X|\ge2$. We take $x=0$,
$z=2$, $t=4$ and the vertices of $I$ as $1,3,5$, such that $1,3\in X$. The graph $G$ is
the graph of \cref{degree:bipartite}, where the edge $05$ is present exactly when
$X=I$. Its natural order is flexible.
\end{proof}

\cref{degree:tab-pairs} lists the pairs $(G,x)$ of \cref{degree:main} up to
isomorphism. A $2$-connected graph $H$ on five vertices that has a vertex of degree two
is one of the following seven graphs, as we show below the list.
\begin{itemize}
\item The cycle $C_5=h_1h_2h_3h_4h_5h_1$.
\item The house, which consists of a triangle $wuv$ and a square $uvba$ with the common
edge $uv$.
\item The graph $K_{2,3}$ with the classes $\{p,q\}$ and $\{1,2,3\}$.
\item The graph $K_{2,3}+12$, obtained from it by adding the edge $12$, and the graph
$K_{1,1,3}$, obtained from $K_{2,3}$ by adding the edge $pq$.
\item The gem, which consists of a path $abcd$ and a vertex $u$ adjacent to all of
$a,b,c,d$.
\item The graph $K_5-P_3$, obtained from $K_5$ by deleting two edges $yr$ and $ys$; we
write $p,q$ for the two neighbours of $y$ in it.
\end{itemize}
Indeed, every vertex of $H$ has degree at least two and some vertex has degree exactly
two, so the maximum degree of the complement of $H$ is two. Hence the complement is,
up to isolated vertices, one of $C_5$, $P_5$, $C_3+K_2$, $C_3$, $P_4$, $P_3+K_2$,
$P_3$ and $C_4$, where $P_k$ is the path with $k$ vertices. The first seven belong, in
this order, to $C_5$, the house, $K_{2,3}$, $K_{1,1,3}$, the gem, $K_{2,3}+12$ and
$K_5-P_3$. The complement of $C_4$ together with an isolated vertex consists of two
triangles with a common vertex, which is not $2$-connected.

In each line of the table the first vertex of the triple in the column $(y,z,t)$ belongs
to $X$ and the second does not. The table contains each set $X$ that satisfies the
hypothesis of \cref{degree:main} exactly once up to automorphisms of $H$. Every set $X$
with at least two elements gives a $2$-connected graph $G$, since $H$ is $2$-connected.

\tabletitle{degree:tab-pairs}{The $47$ pairs $(G,x)$ of \cref{degree:main}. Sets are
written without braces and commas.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{}}
\toprule
$H$&$(y,z,t)$&$Q$&Sets $X$&Order given by\\
\midrule
$C_5$&$(h_1,h_5,h_2)$&Path&$h_1h_2,\ h_1h_3,\ h_1h_2h_3,\ h_1h_2h_4,\ h_1h_2h_3h_4$&
  \cref{lem:greatest}\\
House&$(a,b,u)$&Paw&$au,\ av,\ aw,\ auv,\ auw,\ avw,\ auvw$&\cref{degree:local}(i)\\
House&$(a,u,b)$&Paw&$ab,\ abv,\ abw,\ abvw$&\cref{degree:local}(ii)\\
House&$(w,u,v)$&Square&$vw$&\cref{degree:local}(iv)\\
$K_{2,3}$&$(1,p,q)$&Square&$q1,\ q12,\ q123,\ 12,\ 123$&\cref{degree:local}(viii)\\
$K_{2,3}+12$&$(3,p,q)$&Diamond&$q3,\ 13,\ q13,\ 123,\ q123$&\cref{degree:local}(vii)\\
Gem&$(a,b,u)$&Diamond&$ac,\ ad,\ au,\ acd,\ acu,\ adu,\ acdu$&\cref{degree:local}(iii)\\
Gem&$(a,u,b)$&Diamond&$ab,\ abc,\ abcd$&\cref{degree:local}(vi)\\
$K_5-P_3$&$(y,p,q)$&$K_4$&$yq,\ yr,\ yqr,\ yrs,\ yqrs$&\cref{degree:local}(v)\\
$K_{1,1,3}$&$(1,p,q)$&Diamond&$q1,\ q12$&\cref{lem:greatest}\\
$K_{1,1,3}$&$(1,p,q)$&Diamond&$q123$&\cref{degree:full}\\
$K_{1,1,3}$&$(1,p,q)$&Diamond&$12,\ 123$&\cref{degree:bipartite}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Classifying the remaining graphs by the complement}\label{fin:complement}

We keep the notation of \cref{s:tinycore}: the graph $G$ is $2$-connected and has six
vertices, $x$ is an eligible vertex of $G$, $H=G-x$ and $X=N(x)$. By
\cref{fin:cut,fin:degree} and by \cref{prop:dense}(ii) we may assume that
\begin{equation}\label{compl:hyp}
  \text{$H$ is $2$-connected and not complete, and \eqref{fin:condition} holds.}
\end{equation}
Thus a vertex $y\in X$ with $d_H(y)=2$ has both its neighbours in $H$ in $X$. Recall
that $2\le|X|\le4$. We write $F$ for the complement of $H$, a graph on the five
vertices of $H$. The next lemma lists the possibilities for $F$. We write $P_k$ for
the path with $k$ vertices, and $+$ for a disjoint union.

\Needspace{5\baselineskip}
\begin{lemma}[The complement of $H$]\label{compl:types}
Let $H$ be a $2$-connected graph with five vertices that is not complete. Up to
isolated vertices, the complement $F$ of $H$ is one of the graphs
\[
  C_5,\quad P_5,\quad P_4,\quad C_3,\quad C_3+K_2,\quad P_3,\quad P_3+K_2,\quad
  K_2+K_2,\quad K_2 .
\]
\end{lemma}

\begin{proof}
Every vertex of $H$ has degree at least two in $H$, so every vertex of $F$ has degree at
most two. Hence every component of $F$ is a path or a cycle, where isolated vertices are
trivial paths, and $F$ has an edge. If every component has at most two vertices, then
$F$ consists of one or two disjoint edges and isolated vertices. Otherwise there is
a component $C$ with at least three vertices. The at most two vertices outside $C$ span
at most one edge. If $C$ has five vertices, it is $C_5$ or $P_5$. If $C$ has three
vertices, it is $C_3$ or $P_3$, and the other two vertices are adjacent in $F$ or not.
If $C$ has four vertices, it is $P_4$ or $C_4$. For $C=C_4$ the graph $H$ consists of
two disjoint edges and a vertex adjacent to all their ends. This vertex is a cut vertex
of $H$, so this case does not occur.
\end{proof}

The following proposition is the result of this subsection. It leaves twelve pairs
$(G,x)$ for \cref{fin:tables}. If $F=P_3$ up to isolated vertices, we denote the
vertices of $H$ by $a,b,c,u,v$ such that $ab$ and $bc$ are the two missing edges.

\Needspace{5\baselineskip}
\begin{proposition}[Reduction by the complement]\label{compl:main}
Let $G$ be a $2$-connected graph with six vertices and let $x$ be an eligible vertex of
$G$ such that \eqref{compl:hyp} holds. Then $G$ has a flexible order with smallest
vertex $x$, except possibly in the following two cases.
\begin{enumerate}
\item The graph $H$ is $K_5$ without one edge.
\item The graph $H$ is $K_5$ without the two edges $ab$ and $bc$, and, up to the
interchange of $a$ and $c$, the set $X$ is one of the sets
\begin{equation}\label{compl:J}
\begin{array}{c|cccc}
 \text{Case}&J_1&J_2&J_3&J_4\\
 \hline
 X&\{u,v\}&\{a,c,u,v\}&\{b,u,v\}&\{a,b,u,v\}.
\end{array}
\end{equation}
\end{enumerate}
\end{proposition}

Both cases are treated in \cref{fin:tables}, where the pairs in (i) are divided into
eight cases according to $|X|$ and the number of ends of the missing edge in $X$. We
first prove three lemmas that provide orders, and then we go through the graphs $F$.

\subhead{Two trees with a common leaf}
The first lemma is the form of \cref{lem:greatest} that we use most often.

\Needspace{5\baselineskip}
\begin{lemma}[Two induced trees]\label{compl:trees}
Let $G$ be a graph and let $A$ and $B$ be induced subgraphs of $G$ with
$V(A)\cup V(B)=V(G)$ and $V(A)\cap V(B)=\{z\}$. Suppose that $A$ and $B$ are trees with
three or four vertices, that $x\ne z$ and $z$ are leaves of $A$, and that $z$ is a leaf of
$B$. Then $G$ has a flexible order with smallest vertex $x$.
\end{lemma}

\begin{proof}
By \cref{lem:trees} the tree $A$ has a flexible order with smallest vertex $x$ and
greatest vertex $z$, and $B$ has a flexible order with smallest vertex $z$. The vertex
$z$ has a neighbour in $R=V(B)\setminus\{z\}$, and it is the greatest vertex of $A$. So
\cref{lem:greatest}, applied with $D=A$ and $h=z$, shows that the order of $A$ followed
by the order of $B-z$ is a flexible order of $G$. All edges between $A-z$ and $B-z$ are
included in this lemma.
\end{proof}

If $A$ and $B$ are paths, then the order lists the vertices of $A$ from $x$ to $z$ and
then the vertices of $B$ from $z$ on. We describe an application of \cref{compl:trees}
by naming $A$ and $B$.

\subhead{Two orders with five exchanges}
As in \cref{s:tinycore}, the vertices in the next lemma are digits, and $L_i$ and $R_i$
denote the starts $i^-$ and $i^+$ and the arms at these starts.

\Needspace{5\baselineskip}
\begin{lemma}\label{compl:five}
Let $G$ be the graph on $\{0,\ldots,5\}$ with the edges
\[
  01,\ 04,\ 12,\ 13,\ 14,\ 23,\ 34,\ 35,\ 45,
\]
or the graph obtained from it by adding the two edges $03$ and $15$. The natural order
of $G$ is flexible.
\end{lemma}

\begin{proof}
In all systems $L_0=\txt{0}$ and $R_5=\txt{5}$. The other ten starts form five pairs. For
each pair we make one of two choices, independently of the other pairs. The choices
for $(L_1,L_2)$ and $(R_3,R_4)$ are the same for both graphs. For the other three pairs
the second part of the table refers to the graph without $03,15$ and the third part to
the graph with these edges.
\begin{center}\smalltable
\begin{tabular}{@{}ccccl@{}}
\toprule
Starts&First choice&Second choice&Targets&Edges used\\
\midrule
$(L_1,L_2)$&$(\txt{10},\txt{21})$&$(\txt{1},\txt{210})$&$0,1$&$01+12$\\
$(R_3,R_4)$&$(\txt{345},\txt{4})$&$(\txt{34},\txt{45})$&$4,5$&$34+45$\\
\midrule
$(L_3,L_4)$&$(\txt{312},\txt{401})$&$(\txt{31},\txt{4012})$&$1,2$&$01+04+12+13$\\
$(R_0,R_1)$&$(\txt{04132},\txt{1453})$&$(\txt{0413},\txt{14532})$&$2,3$&
  $04+13+2(14)+23+35+45$\\
$(R_2,L_5)$&$(\txt{234},\txt{53})$&$(\txt{23},\txt{534})$&$3,4$&$23+34+35$\\
\midrule
$(L_3,L_4)$&$(\txt{3012},\txt{4031})$&$(\txt{301},\txt{40312})$&$1,2$&
  $01+2(03)+04+12+13$\\
$(R_0,R_1)$&$(\txt{041532},\txt{1453})$&$(\txt{04153},\txt{14532})$&$2,3$&
  $04+2(14+35)+15+23+45$\\
$(R_2,L_5)$&$(\txt{234},\txt{513})$&$(\txt{23},\txt{5134})$&$3,4$&$13+15+23+34$\\
\bottomrule
\end{tabular}
\end{center}
Every word is a path of the graph in question and satisfies the sign condition of its
start. Both choices for a pair use the edges in the last column. The sum of the first
two lines and the second part is twice the sum of the nine edges of the first graph, and
the sum of the first two lines and the third part is twice the sum of the eleven edges
of the second graph. So every edge is used twice. The two arms of a pair end at the two
targets listed for it, in one or the other order. Together with the targets $0$ and $5$
of $L_0$ and $R_5$, every vertex is the target of exactly two starts. Hence all these
families are systems.

Changing the choice for one pair is an exchange between its two targets. At every system
these exchanges join $0$ to $1$, $1$ to $2$, $2$ to $3$, $3$ to $4$ and $4$ to $5$. By
\cref{cor:exchange} the set of these systems is flexible.
\end{proof}

\subhead{The octahedron}
The last lemma concerns the complement of three pairwise disjoint edges in $K_6$.

\Needspace{5\baselineskip}
\begin{lemma}\label{compl:octahedron}
Let $G$ be the graph obtained from the complete graph on $\{0,\ldots,5\}$ by deleting
the edges $05,13,24$. The natural order of $G$ is flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. In all systems
\[
  L_0=\txt{0},\qquad L_1=\txt{1},\qquad R_4=\txt{4},\qquad R_5=\txt{5}.
\]
We choose
\begin{equation}\label{compl:middle}
  (R_0,L_5)=(\txt{025143},\txt{514032})\quad\text{or}\quad(\txt{034152},\txt{514023}),
\end{equation}
and independently a row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}cccc@{}}
\toprule
$R_1$&$R_2$&$R_3$&Targets\\
\midrule
\txt{1253}&\txt{2354}&\txt{345}&\txt{345}\\
\txt{12354}&\txt{253}&\txt{345}&\txt{435}\\
\txt{12345}&\txt{253}&\txt{354}&\txt{534}\\
\txt{1253}&\txt{2345}&\txt{354}&\txt{354}\\
\bottomrule
\end{tabular}
\end{center}
The arms $L_2,L_3,L_4$ depend on $M$. They are chosen independently of the preceding
choices.
\begin{itemize}
\item If $\{L_0,L_2\}\notin M$, we set $L_2=\txt{20}$ and
$(L_3,L_4)=(\txt{301},\txt{4012})$ or $(\txt{3012},\txt{401})$.
\item If $\{L_0,L_2\}\in M$, we set $L_2=\txt{201}$ and
$(L_3,L_4)=(\txt{30},\txt{4012})$ or $(\txt{3012},\txt{40})$.
\end{itemize}
All words are paths of $G$ and satisfy the sign conditions of their starts. In each of
the four cases the arms $L_2,L_3,L_4$ use
\[
  2(01)+02+03+04+12 .
\]
Both choices in \eqref{compl:middle} use $02+03+04+2(14+15)+23+25+34$, and every row of the
table uses $12+23+25+34+2(35+45)$. The sum of these three expressions contains each of the
twelve edges of $G$ exactly twice.

The two arms in \eqref{compl:middle} have the targets $2,3$ in some order, those of a row
of the table have the targets $3,4,5$ in some order, and $R_4,R_5$ have the targets
$4,5$. The starts $L_0,L_1,L_2,L_3,L_4$ have the targets $0,1,0$ and $1,2$ in some order
if $\{L_0,L_2\}\notin M$, and $0,1,1$ and $0,2$ in some order if $\{L_0,L_2\}\in M$. So
every vertex is the target of exactly two starts, and all these families are systems.

We determine the exchanges. The two choices in \eqref{compl:middle} differ by an exchange
between $2$ and $3$. In the table, the passages from row 1 to row 2, from row 2 to row 3,
from row 3 to row 4 and from row 4 to row 1 are exchanges between the targets $34$, $45$,
$35$ and $45$, respectively. At every row the passages to the two neighbouring rows
exchange two different pairs of targets, so they connect $3,4,5$.

If $\{L_0,L_2\}\notin M$, then $\{L_0,L_2\}$ is the pair at $0$ in all systems under
consideration. The two choices of $(L_3,L_4)$ differ by an exchange between $1$ and $2$.
Hence the exchanges connect $1,2,3,4,5$, and \cref{finite:exchange} with
$U=\{1,2,3,4,5\}$ gives a system that closes $M$. If $\{L_0,L_2\}\in M$, then
$\{L_1,L_2\}$ is the pair at $1$ in all systems under consideration, and it does not
belong to $M$. The two choices of $(L_3,L_4)$ differ by an exchange between $0$ and $2$.
Hence the exchanges connect $0,2,3,4,5$, and \cref{finite:exchange} with
$U=\{0,2,3,4,5\}$ applies.
\end{proof}

\subhead{Proof of the reduction}
We now go through the graphs of \cref{compl:types}.

\begin{proof}[Proof of \cref{compl:main}]
By \cref{compl:types} we have to consider the following cases. Isolated vertices of $F$
are not mentioned in the headings. The remaining graph $F=K_2$ is case (i) of the
proposition.

\case{$F=C_5$}
The complement $H$ of $F$ is again a cycle of length five. All its vertices have degree
two, and $X\neq\varnothing$. By \eqref{fin:condition} the set $X$ contains with a vertex
also its two neighbours on the cycle, so $X=V(H)$. This contradicts $|X|\le4$, and the
case does not occur.

\case{$F=P_5$}
We name the vertices such that $F$ is the path $uatbv$. Then $H$ consists of the triangle
$uvt$ and the edges $va,ab,bu$. The vertices $a,b,t$ have degree two in $H$, with the
neighbours $v,b$ and $a,u$ and $u,v$, respectively.

Suppose that $a\in X$ or $b\in X$. By \eqref{fin:condition} both $a$ and $b$ belong to $X$,
and so do $u$ and $v$. Since $X\ne V(H)$, we have $t\notin X$. The paths $xut$ and $tvab$ are
induced paths of $G$, because $t$ is adjacent to neither $x$ nor $a$ nor $b$, and $v$ is
not adjacent to $b$. \cref{compl:trees} gives the order $x<u<t<v<a<b$.

Suppose that $a,b\notin X$. If $t\in X$, then $u,v\in X$ by \eqref{fin:condition}, and if
$t\notin X$, then $X=\{u,v\}$ because $|X|\ge2$. So $u\in X$. The paths $xub$ and $bavt$ are
induced, because $b$ is adjacent to neither $x$ nor $v$ nor $t$, and $a$ is not adjacent
to $t$. \cref{compl:trees} gives the order $x<u<b<a<v<t$.

\case{$F=P_4$}
The complement of a path on four vertices is again a path on four vertices. So $H$ consists
of an induced path $abcd$ and a vertex $t$ that is adjacent to $a,b,c,d$. The vertices
$a$ and $d$ have degree two in $H$, with the neighbours $b,t$ and $c,t$.

Suppose that $t\in X$. If $a$ and $d$ both belonged to $X$, then $b,c\in X$ by
\eqref{fin:condition}, and $X=V(H)$. So one of them, by symmetry $a$, is not in $X$. The
paths $xta$ and $abcd$ are induced, and \cref{compl:trees} gives the order
$x<t<a<b<c<d$.

Suppose that $t\notin X$. By \eqref{fin:condition} neither $a$ nor $d$ belongs to $X$, and
$|X|\ge2$ gives $X=\{b,c\}$. We take the order $x<b<a<t<c<d$ and rename these
vertices $0,1,2,3,4,5$. The edges $xb,xc$ become $01,04$, the edges $ba,bc,cd$ of the path
become $12,14,45$, and the edges $at,bt,ct,dt$ become $23,13,34,35$. This is the first graph
of \cref{compl:five}, whose natural order is flexible.

\case{$F=C_3$ or $F=C_3+K_2$}
The three vertices $a,b,c$ of the triangle of $F$ are pairwise non-adjacent in $H$, and
each of them is adjacent to the other two vertices $u$ and $v$. The edge $uv$ belongs to
$H$ exactly when $F=C_3$. Each of $a,b,c$ has degree two in $H$. If one of them belongs to
$X$, then $u,v\in X$ by \eqref{fin:condition}. If none of them does, then $X=\{u,v\}$. So
$u,v\in X$ in all cases. Since $X\neq V(H)$, one of $a,b,c$, by symmetry $a$, is not in
$X$. The path $xua$ is induced. The graph $H-u$ is a star with the centre $v$ and the
leaves $a,b,c$. \cref{compl:trees}, with $z=a$, with $A$ the path $xua$ and with $B=H-u$,
gives a flexible order with smallest vertex $x$; one such order is $x<u<a<v<b<c$.

\case{$F=P_3$ or $F=P_3+K_2$, first part}
Let $abc$ be the path of length two in $F$, and let $u,v$ be the other two vertices. In
$H$ each of $a,b,c$ is adjacent to $u$ and $v$, the edge $ac$ is present, $ab$ and $bc$ are
missing, and $uv$ is present exactly when $F=P_3$. The interchange of $a$ and $c$ and the
interchange of $u$ and $v$ are automorphisms of $H$. The vertex $b$ has degree two, with
the neighbours $u$ and $v$. If $F=P_3$, the names agree with those before
\cref{compl:main}.

Suppose that $u$ and $v$ do not both belong to $X$. Let $v\notin X$ by symmetry. Then
$b\notin X$ by \eqref{fin:condition}, so $X\subseteq\{a,c,u\}$, and since $|X|\ge2$ we may
assume by symmetry that $a\in X$. The path $xavb$ is induced, because $x$ is adjacent to
neither $v$ nor $b$, and $a$ is not adjacent to $b$. The path $buc$ is induced.
\cref{compl:trees} gives the order $x<a<v<b<u<c$. In the next two
cases we assume that $u,v\in X$.

\case{$F=P_3+K_2$ and $u,v\in X$}
The vertices $u$ and $v$ are not adjacent. The graph $D=H-u$ is a paw with the triangle
$avc$ and the leaf $b$, whose neighbour is $v$. The remaining two vertices $u$ and $x$ are
adjacent. We append them to an order of $D$ in the order $u<x$ by \cref{lem:pair}, so $u$
and $x$ take the places of $a$ and $b$ in that lemma, and we use the relaxation of
\cref{pair:relaxed}. The contacts are $a,b,c,v$. The contact $v$ is exclusive to $x$. Each
of $a,b,c$ is adjacent to $u$; it is common if it belongs to $X$, and otherwise it is
exclusive to $u$. Since $X\neq V(H)$, at least one of $a,b,c$ is exclusive to $u$. In
both orders of $D$ below, the only arm that may violate its sign condition is the one at
$a^+$. The arms at the other contacts are accepted by all schemes, as shown in the proof
of \cref{pair:combine}(i), and so are the paths at $a^+$ that satisfy the sign condition.

Suppose first that $a$ and $c$ do not both belong to $X$, and let $c\notin X$ by symmetry.
We order $D$ by $b<v<a<c$. The reverse of this order is the order $q<p<t<w$ of
\cref{fincut:paw}(ii), where $w,t,p,q$ are the vertices $b,v,a,c$. By reversal, this lemma
provides a flexible set of relaxed systems on $D$ in the order $b<v<a<c$ whose path at
$a^+$ is an arm or the word $av$. The last contact $c$ is exclusive to $u$, so the hypotheses of
\cref{lem:pair}(i) hold, apart from the flexibility of the order of $D$. By
\cref{pair:relaxed}(ii) the word that feeds $a^+$ in the schemes is the one produced by
the sweep, because $c$ is the only final contact. We determine this word.
\begin{itemize}
\item If $b\in X$, then $b$ is the first contact and it is common. It is processed by a
common step toward $u$, after which the word $xbu$ with the start $x^-$ is waiting at $u$.
\item If $b\notin X$, the exclusive step at $b$ puts the word $bu$ with the start $b^+$
at $u$.
\end{itemize}
The contact $v$ is exclusive to $x$, and its step does not change the word at $u$. If $a$
is exclusive to $u$, then the next step is an exclusive step at $u$. If $a$ is common, it
is a common step toward $u$: this holds if no smaller contact is exclusive to $u$, and
otherwise it holds because $c$ is the smallest exclusive contact greater than $a$. In all
cases the word waiting at $u$ is continued to $a$ and feeds $a^+$. So $a^+$ is fed by
$x^-$ with the word $xbua$ or by $b^+$ with the word $bua$. The continuations $xbuav$ and
$buav$ are paths. The first is an arm at $x^-$, because $x$ is the greatest vertex, and the
second is an arm at $b^+$, because $b$ is the smallest. Hence all schemes accept the word
$av$ at $a^+$. By \cref{pair:relaxed} the order $b<v<a<c<u<x$ is flexible, and hence so is
its reverse
\[
  x<u<c<a<v<b .
\]

Suppose now that $a,c\in X$. Then $b\notin X$ and $X=\{a,c,u,v\}$. We order $D$ by
$b<a<v<c$. With $0,1,2,3$ in place of $b,a,v,c$ this is the paw with the edges
$02,12,13,23$ of \cref{lem:four}. By that lemma there is a flexible set of relaxed systems
on $D$ in which the path at $a^+$ is any path of $D$ with first vertex $a$. The contacts
$b,a,v,c$ are exclusive to $u$, common, exclusive to $x$ and common, respectively. So the
hypotheses of \cref{lem:pair}(ii) hold, apart from the flexibility of the order of $D$. The
words that feed $a^+$ in the proof of \cref{lem:pair}(ii) are the following.
\begin{itemize}
\item In the rows $\mathrm C_1,\mathrm C_2,\mathrm C_3$ of \cref{pair:tab-two} the
contact $a$ has been processed by the sweep. After the exclusive step at $b$ the trivial
word $x$ is waiting at $x$. The next exclusive contact is $v$, which is exclusive to
$x$, so $a$ is processed by a common step toward $x$. It feeds $a^+$ from $x^-$ with the word
$xa$.
\item In the row $\mathrm C_4$ the common contacts between the exclusive contacts $b$ and
$v$ are processed in a different way. There is one such contact, namely $a$. So the
word waiting at $x$ after the step at $b$ is first continued to $u$, and then the resulting
full word $xu$ is continued to $a$. So $a^+$ is fed from $x^-$ with the word $xua$.
\end{itemize}
Every path of $D$ with first vertex $a$ avoids $x$ and $u$, and $x$ is the greatest vertex.
So $xa$ and $xua$, continued by such a path, are arms at $x^-$, and all schemes accept
these paths at $a^+$. By \cref{pair:relaxed} the order $b<a<v<c<u<x$ is flexible, and hence
so is its reverse
\[
  x<u<c<v<a<b .
\]

\case{$F=P_3$ and $u,v\in X$}
Now $uv$ is an edge. Since $X\ne V(H)$, the set $X\setminus\{u,v\}$ is a proper subset of
$\{a,b,c\}$. Up to the interchange of $a$ and $c$ it is one of
\[
  \varnothing,\quad\{a\},\quad\{b\},\quad\{a,b\},\quad\{a,c\}.
\]
All of them except $\{a\}$ belong to case (ii) of the proposition: they are the cases
$J_1,J_3,J_4,J_2$ of \eqref{compl:J}, in this order. Let $X=\{a,u,v\}$. We take the order
$x<u<b<v<a<c$ and rename these vertices $0,1,2,3,4,5$. The edges $xu,xv,xa$ become
$01,03,04$, the edges $ub,uv,ua,uc$ become $12,13,14,15$, and the edges $bv,va,vc,ac$ become
$23,34,35,45$. This is the second graph of \cref{compl:five}, whose natural order is
flexible.

\case{$F=K_2+K_2$}
Let $t$ be the vertex of $H$ that is not covered by the two edges of $F$. It is adjacent
to the other four vertices of $H$, which we call the paired vertices. Two paired
vertices are adjacent in $H$ unless they form an edge of $F$.

Suppose first that some paired vertex is not in $X$. We claim that the two edges of $F$ can
be named $yu$ and $zv$ such that $y\in X$ and $z\notin X$. Since $|X|\ge2$, some paired
vertex $p$ belongs to $X$, and by assumption some paired vertex $q$ does not. If $p$ and
$q$ belong to different edges of $F$, we take $y=p$ and $z=q$. Otherwise $pq$ is an edge
of $F$. Let $r$ be an end of the other edge. If $r\in X$, we take $y=r$ and $z=q$, and if
$r\notin X$, we take $y=p$ and $z=r$. This proves the claim.

The path $xyz$ is induced. The graph $Q=G-\{x,y\}$ on $z,t,u,v$ is a diamond in which only
the edge $zv$ is missing. We take the order $x<y<z<t<u<v$ and apply
\cref{degree:free}(i). The edges between $\{x,y\}$ and $\{t,u,v\}$ are $yt$, $yv$ and
those edges among $xt,xu,xv$ that are present. We determine the word that ends in the slot
$t^-$ in the procedure in the proof of \cref{lem:spans}. The slot $y^+$ is used only by $yv$
and afterwards by $yt$, whose spans are $4$ and $2$. The slot $v^-$ is used by $xv$, if
this edge is present, and afterwards by $yv$. So when $yv$ is processed, the slot $v^-$
holds the word $v$ of $v^-$ or the word $xv$ of $x^+$, according as $xv$ is absent or
present, and this word is continued to $y$ and moves to the slot $y^+$. The slot $t^-$ is
used by $xt$, if this edge is present, and afterwards by $yt$, because $xt$ has span $3$.
So the word that remains in the slot $t^-$ is
\[
  vyt\ \text{ with the start } v^-\quad\text{if } v\notin X,\qquad
  xvyt\ \text{ with the start } x^+\quad\text{if } v\in X .
\]
With $0,1,2,3$ in place of $z,t,u,v$ the graph $Q$ is the diamond of
\cref{degree:local}(iii). By this lemma there is a flexible set of systems with a free
start on $Q$ in which the path at $t^-$ never contains $v$. The vertices of such a path
belong to $\{t,u,z\}$. Hence the word $vyt$ or $xvyt$, continued by such a path, is a
path. In the first case it is an arm at $v^-$, because $v$ is the greatest vertex of $G$,
and in the second case it is an arm at $x^+$, because $x$ is the smallest. By
\cref{degree:free}(i) the order $x<y<z<t<u<v$ is flexible.

Suppose now that all four paired vertices belong to $X$. Then $t\notin X$, and $G$ is
obtained from the complete graph on its six vertices by deleting $xt$ and the two edges
of $F$. We take the order $x<p_1<p_2<q_1<q_2<t$, where $p_1q_1$ and $p_2q_2$ are the edges
of $F$. With the vertices renamed $0,\ldots,5$ the missing edges are $05,13,24$, and the
order is flexible by \cref{compl:octahedron}.
\end{proof}

\cref{compl:tab-pairs} lists the pairs $(G,x)$ for which this proof gives an order. For
each graph $H$ the sets $X$ with $2\le|X|\le4$ that satisfy \eqref{fin:condition} were
determined in the proof, and the table contains one representative of each class under the
automorphisms of $H$. Every such set gives a $2$-connected graph $G$, because $H$ is
$2$-connected and $|X|\ge2$. The names of the vertices are those of the proof, and sets
are written without braces and commas. In the last two rows $F$ has the edges $yu$ and
$zv$. In the rows that cite \cref{lem:pair} the order of
the last four vertices is relaxed as in \cref{pair:relaxed}.
The graphs $H$ are named as in \cref{fin:degree}, and $W_4$ is a cycle of length four
with a further vertex adjacent to all its vertices.

\tabletitle{compl:tab-pairs}{The $34$ pairs $(G,x)$ that are settled by the proof of
\cref{compl:main}.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{}}
\toprule
$F$&$H$&Sets $X$&Order&Given by\\
\midrule
$P_5$&House&$abuv$&$x,u,t,v,a,b$&\cref{compl:trees}\\
$P_5$&House&$uv,\ uvt$&$x,u,b,a,v,t$&\cref{compl:trees}\\
$P_4$&Gem&$bt,\ bct,\ cdt,\ bcdt$&$x,t,a,b,c,d$&\cref{compl:trees}\\
$P_4$&Gem&$bc$&$x,b,a,t,c,d$&\cref{compl:five}\\
\addlinespace[2pt]
$C_3$&$K_{1,1,3}$&$uv,\ buv,\ bcuv$&$x,u,a,v,b,c$&\cref{compl:trees}\\
$C_3+K_2$&$K_{2,3}$&$uv,\ buv,\ bcuv$&$x,u,a,v,b,c$&\cref{compl:trees}\\
\addlinespace[2pt]
$P_3$&$K_5-P_3$&$ac,\ au,\ acu$&$x,a,v,b,u,c$&\cref{compl:trees}\\
$P_3$&$K_5-P_3$&$auv$&$x,u,b,v,a,c$&\cref{compl:five}\\
$P_3+K_2$&$K_{2,3}+ac$&$ac,\ au,\ acu$&$x,a,v,b,u,c$&\cref{compl:trees}\\
$P_3+K_2$&$K_{2,3}+ac$&$uv,\ auv,\ buv,\ abuv$&$x,u,c,a,v,b$&\cref{lem:pair}(i)\\
$P_3+K_2$&$K_{2,3}+ac$&$acuv$&$x,u,c,v,a,b$&\cref{lem:pair}(ii)\\
\addlinespace[2pt]
$K_2+K_2$&$W_4$&$yt,\ yu,\ yv,\ ytu,\ ytv,\ yuv,\ ytuv$&$x,y,z,t,u,v$&\cref{degree:free}\\
$K_2+K_2$&$W_4$&$yuzv$&$x,y,z,u,v,t$&\cref{compl:octahedron}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{A clique missing an edge or two incident edges}\label{fin:tables}

We keep the notation of \cref{s:tinycore}: $G$ is a $2$-connected graph with six
vertices, $x$ is an eligible vertex of $G$, $H=G-x$ and $X=N(x)$. In this subsection we
treat two families of pairs $(G,x)$. In the first one $H$ arises from $K_5$ by deleting
one edge $e$. We write $M_{ij}$ for such a pair if $|X|=i$ and $X$ contains exactly $j$
ends of $e$. In the second one $H$ arises from $K_5$ by deleting two edges $ab$ and $bc$
with the common end $b$, and $u,v$ are the other two vertices of $H$. We write $J_1$,
$J_2$, $J_3$ and $J_4$ for the pairs with
\[
  X=\{u,v\},\qquad X=\{a,c,u,v\},\qquad X=\{b,u,v\},\qquad X=\{a,b,u,v\},
\]
respectively. These are the pairs that \cref{compl:main} leaves open. The following
proposition settles them.

\Needspace{5\baselineskip}
\begin{proposition}[One or two incident missing edges]\label{fintab:main}
Let $G$ be a graph with six vertices, let $x$ be a vertex of $G$, and put $H=G-x$ and
$X=N(x)$. Suppose that one of the following conditions holds.
\begin{enumerate}
\item The graph $H$ arises from $K_5$ by deleting one edge, and $2\le|X|\le4$.
\item The pair $(G,x)$ is one of $J_1,J_2,J_3,J_4$.
\end{enumerate}
Then $G$ has a flexible order with smallest vertex $x$.
\end{proposition}

For the proof we name the orders. The next lemma shows that twelve ordered graphs
suffice.

\Needspace{5\baselineskip}
\begin{lemma}[The twelve orders]\label{fintab:orders}
Every pair $(G,x)$ that satisfies the hypothesis of \cref{fintab:main} is isomorphic to
$(G',0)$ for one of the twelve graphs $G'$ on $0,1,\ldots,5$ that are described in
\cref{fintab:tab-orders}.
\end{lemma}

\tabletitle{fintab:tab-orders}{The twelve ordered graphs. Each graph has the vertices
$0,1,\ldots,5$ in the natural order and all edges except those listed.}
\begin{center}\smalltable
\begin{tabular}{@{}llll@{\hspace{2.4em}}llll@{}}
\toprule
&\multicolumn{2}{l}{Missing edges}&&&\multicolumn{2}{l}{Missing edges}&\\
\cmidrule(lr){2-3}\cmidrule(lr){6-7}
Case&at $0$&in $H$&$N(0)$&Case&at $0$&in $H$&$N(0)$\\
\midrule
$M_{20}$&\txt{02 03 05}&\txt{35}&$\{1,4\}$
&$M_{41}$&\txt{05}&\txt{35}&$\{1,2,3,4\}$\\
$M_{21}$&\txt{02 04 05}&\txt{35}&$\{1,3\}$
&$M_{42}$&\txt{05}&\txt{24}&$\{1,2,3,4\}$\\
$M_{22}$&\txt{02 04 05}&\txt{13}&$\{1,3\}$
&$J_{1}$&\txt{02 04 05}&\txt{24 25}&$\{1,3\}$\\
$M_{30}$&\txt{03 05}&\txt{35}&$\{1,2,4\}$
&$J_{2}$&\txt{05}&\txt{25 35}&$\{1,2,3,4\}$\\
$M_{31}$&\txt{02 05}&\txt{35}&$\{1,3,4\}$
&$J_{3}$&\txt{03 05}&\txt{13 15}&$\{1,2,4\}$\\
$M_{32}$&\txt{02 05}&\txt{13}&$\{1,3,4\}$
&$J_{4}$&\txt{05}&\txt{13 35}&$\{1,2,3,4\}$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
In case (i) every permutation of $V(H)$ that maps the set of the two ends of $e$ to
itself is an automorphism of $H$. Hence $(G,x)$ is determined up to isomorphism by
$i=|X|$ and by the number $j$ of ends of $e$ in $X$. Only three vertices of $H$ are not
ends of $e$, so $\max(0,i-3)\le j\le2$. For $i=2$ and $i=3$ this gives $j\in\{0,1,2\}$,
and for $i=4$ it gives $j\in\{1,2\}$. For each of these eight pairs $(i,j)$ the table
contains a graph $M_{ij}$: one edge is missing in $H$, the set $N(0)$ has $i$ elements,
and $j$ of them are ends of the missing edge.

In case (ii) the permutations of $V(H)$ that fix $b$ and map each of the sets $\{a,c\}$
and $\{u,v\}$ to itself are automorphisms of $H$. So the pair is determined by the
numbers of elements of $X$ in $\{b\}$, $\{a,c\}$ and $\{u,v\}$. In the table the
vertices $b$, $\{a,c\}$ and $\{u,v\}$ are
\[
\begin{array}{ll}
  2,\ \{4,5\},\ \{1,3\}\quad\text{for }J_1,\qquad&
  5,\ \{2,3\},\ \{1,4\}\quad\text{for }J_2,\\
  1,\ \{3,5\},\ \{2,4\}\quad\text{for }J_3,&
  3,\ \{1,5\},\ \{2,4\}\quad\text{for }J_4,
\end{array}
\]
and the sets $N(0)$ have the numbers of elements required by the definition.
\end{proof}

It remains to show that the natural order of each of the twelve graphs is flexible. The
pair $M_{22}$ is an application of \cref{lem:pair}. For the other eleven we give tables.

\subhead{The case $M_{22}$}
In this case the root is adjacent to the two ends of the missing edge of $H$ only. The
following lemma obtains the order by appending the root and one of these two vertices to
a complete graph.

\Needspace{5\baselineskip}
\begin{lemma}\label{fintab:M22}
The natural order of the graph $M_{22}$ in \cref{fintab:tab-orders} is flexible.
\end{lemma}

\begin{proof}
The reverse of a flexible order is flexible, so we show that the order
$5<4<3<2<1<0$ of $G=M_{22}$ is flexible. Its two greatest vertices $1$ and $0$ are
adjacent, and we apply the construction of \cref{lem:pair} with $a=1$ and $b=0$. The
graph $D$ on $5,4,3,2$ is complete. The vertices $5$, $4$ and $2$ are contacts exclusive
to $1$, and $3$ is a contact exclusive to $0$. Hence there is a contact exclusive to $a$,
and the last contact $2$ is exclusive to $a$. All hypotheses of \cref{lem:pair}(i) hold
except that the order of $D$ is not flexible. We use \cref{pair:relaxed} to replace the
missing condition.

By \cref{degree:local}(v), applied to the complete graph on $2<3<4<5$, there is a
flexible set of families of paths that satisfy all conditions for a system except that
the path at $3^-$ is an arbitrary path with first vertex $3$. We reverse the order and
interchange the two signs at every vertex. This gives a flexible set $\mathfrak S$ of
relaxed systems on $D$ in the order $5<4<3<2$ in which every path is an arm, with the
exception of the path at $3^+$, which is an arbitrary path of $D$ with first vertex $3$.

The contact $3$ is not a final contact, because the last contact is exclusive to $a$.
It is exclusive to $b$, and the smaller contacts $5$ and $4$ are exclusive to $a$. By
\cref{pair:relaxed}(iii) the start $3^+$ is fed in all schemes by the start $0^-$ with
the word \txt{03}. If $Q$ is a path of $D$ with first vertex $3$, then the word $0Q$ is a
path of $G$, and it is an arm at $0^-$ because $0$ is the greatest vertex. Hence all schemes
accept $Q$ at $3^+$. At the other contacts the members of $\mathfrak S$ have arms, which
every scheme accepts by the proof of \cref{pair:combine}(i). So $\mathfrak S$ is accepted
by all schemes, and the order of $G$ is flexible by \cref{pair:relaxed}.
\end{proof}

\subhead{Panels of four rows}
In the remaining eleven cases we remove ports from the given exterior matching by
suppressing or identifying as in \cref{finite:suppress} until six ports are left, and
then we choose one of four systems. The words of these systems are listed in tables. We
now describe how the tables are read.

A \emph{panel} is a part of a table with three heading lines and four rows. Every row
lists the words of the starts named at the top of the table. The words of all other
starts are given in the text and are called \emph{fixed words}. Except for one
starred row of \cref{fintab:tab-M41}, the fixed words and the edge counts in the
third heading line apply to all four rows. The first heading line names the panel.
The second describes the pairs of the six ports that are left. The entry
\[
  p\,(p_1p_2\mid p_3p_4)\quad q\,(q_1q_2\mid q_3q_4)
\]
means that these pairs are $p,p_1,p_2$ in the first row, $p,p_3,p_4$ in the second,
$q,q_1,q_2$ in the third and $q,q_3,q_4$ in the fourth row. The third line lists edges
of $G$. The words displayed in any one of the four rows use each edge listed after
\emph{once} exactly once, they do not use the edges listed after \emph{never}, and they
use every other edge of $G$ exactly twice. The next lemma is the reason for this format.

\Needspace{5\baselineskip}
\begin{lemma}[Panels]\label{fintab:block}
Let $p\,(p_1p_2\mid p_3p_4)\quad q\,(q_1q_2\mid q_3q_4)$ be the second line of a panel in
one of the tables below. Then every perfect matching of the six ports is closed by the
pairs of one of the four rows.
\end{lemma}

\begin{proof}
In every panel $p$ and $q$ have exactly one port in common, the pairs $p_1,p_2$ differ
from $p_3,p_4$, and the pairs $q_1,q_2$ differ from $q_3,q_4$. This is read off from the
second line. The assertion follows from \cref{finite:six}(iii).
\end{proof}

For every table we state the fixed words, and the following three properties are verified
for each row by inspection of its words.
\begin{itemize}
\item[(B1)] Every word is a path of $G$ that begins at the origin of its start, and its
other letters are all smaller than the first one for a start $L_i$ and all greater for a
start $R_i$.
\item[(B2)] The displayed words use the edges as stated in the third line of the panel.
The fixed words use every edge listed after \emph{once} exactly once, every edge listed
after \emph{never} exactly twice, and no other edge.
\item[(B3)] The last letters of all words are the targets stated in the text, and the
pairs of the six ports are those in the second line of the panel.
\end{itemize}
By (B1) and (B2) all words are arms and every edge of $G$ lies on exactly two of them.
Together with (B3) this shows that every row gives a system.

\subhead{The nine cases with two lower choices and two upper choices}
We treat $M_{20}$, $M_{30}$, $M_{31}$, $M_{32}$, $M_{41}$, $M_{42}$, $J_2$, $J_3$ and
$J_4$ by one procedure. The words $L_0=\txt{0}$, $L_1=\txt{1}$ and $R_5=\txt{5}$ are
fixed. One further start $\sigma\in\{L_2,L_3\}$, the \emph{lower start}, has two possible
words, which we call I and II. They are given in \cref{fintab:tab-nine} together with the
\emph{partner} of $\sigma$, which is the start other than $\sigma$ whose word ends at the
target of $\sigma$. The start $R_2$ has one word for the panels of type $\st X$ and
one for the panels of type $\st Y$. In the case $J_3$ its word varies with the row and is
displayed in the panel; it ends at $4$ in the panels of type $\st X$ and at $3$ in those
of type $\st Y$. The table also contains the other fixed words of a start $L_2$ or $L_3$.

\tabletitle{fintab:tab-nine}{The lower start $\sigma$, its two words with their partners,
and the words of $R_2$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllllllll@{}}
\toprule
&&\multicolumn{2}{l}{Word I}&\multicolumn{2}{l}{Word II}&Other&
  \multicolumn{2}{l}{$R_2$}\\
\cmidrule(lr){3-4}\cmidrule(lr){5-6}\cmidrule(l){8-9}
Case&$\sigma$&word&partner&word&partner&fixed word&$\st X$&$\st Y$\\
\midrule
$M_{20}$&$L_2$&\txt{21}&$L_1$&\txt{210}&$L_0$&&\txt{234}&\txt{243}\\
$M_{30}$&$L_2$&\txt{201}&$L_1$&\txt{210}&$L_0$&&\txt{234}&\txt{243}\\
$M_{31}$&$L_2$&\txt{21}&$L_1$&\txt{210}&$L_0$&&\txt{234}&\txt{243}\\
$M_{32}$&$L_3$&\txt{301}&$L_1$&\txt{3012}&$L_2$&$L_2=\txt{2}$&\txt{2354}&\txt{2453}\\
$M_{41}$&$L_2$&\txt{201}&$L_1$&\txt{210}&$L_0$&&\txt{234}$^{*}$&\txt{243}\\
$M_{42}$&$L_2$&\txt{201}&$L_1$&\txt{210}&$L_0$&&\txt{2354}&\txt{253}\\
$J_{2}$&$L_2$&\txt{201}&$L_1$&\txt{210}&$L_0$&&\txt{234}&\txt{243}\\
$J_{3}$&$L_3$&\txt{320}&$L_0$&\txt{3201}&$L_1$&$L_2=\txt{2}$&\multicolumn{2}{l}{in the rows}\\
$J_{4}$&$L_2$&\txt{20}&$L_0$&\txt{201}&$L_1$&$L_3=\txt{3012}$&\txt{234}&\txt{243}\\
\bottomrule
\end{tabular}
\end{center}

The pair $(R_3,R_4)$ has two possible values, which can be combined with every row:
\begin{equation}\label{fintab:upper}
  (R_3,R_4)=(\txt{345},\txt{4})\quad\text{or}\quad(\txt{34},\txt{45}).
\end{equation}
Both use $34+45$ and have the targets $5$ and $4$ in some order. We write $T$ for the
start among $R_3,R_4$ whose target is $4$. The other one has the target $5$, which is
also the target of $R_5$.

The six ports that are left at the end are called $a,b,c,d,e,f$. We put
\[
  c=R_0,\qquad d=R_1,\qquad e=L_4,\qquad f=L_5 .
\]
In the case $M_{32}$ the partner of $\sigma$ is one of $L_1$ and $L_2$; we put $a=L_0$
and let $b$ be the start among $L_1,L_2$ that is not the partner. In all other cases the
partner is one of $L_0$ and $L_1$; we let $a$ be the start among $L_0,L_1$ that is not
the partner, and we put $b=L_2$ in the case $J_3$ and $b=L_3$ in the other cases. The
words of $a$, and those of $b$ in the cases $M_{32}$, $J_3$ and $J_4$, are fixed and not
displayed.

The next lemma contains the result of the procedure.

\Needspace{5\baselineskip}
\begin{lemma}[Nine orders]\label{fintab:nine}
The natural order of each of the graphs $M_{20}$, $M_{30}$, $M_{31}$, $M_{32}$, $M_{41}$,
$M_{42}$, $J_2$, $J_3$ and $J_4$ in \cref{fintab:tab-orders} is flexible.
\end{lemma}

\begin{proof}
The words are given in \cref{fintab:tab-M20,fintab:tab-M30,fintab:tab-M31,fintab:tab-M32,%
fintab:tab-M41,fintab:tab-M42,fintab:tab-J2,fintab:tab-J3,fintab:tab-J4}, one table for
each case and four panels for each table. The panel is named by the word I or II of
$\sigma$ and the type $\st X$ or $\st Y$. There is one exception to the constancy of the
fixed words. In the row of $M_{41}$ that is marked by an asterisk the word of $R_2$ is
\txt{24} in place of \txt{234}, and the displayed words of this row use
\txt{01 12 24 34 45} once and every other edge of $G$ twice.

\case{The rows give systems}
The properties (B1) and (B2) are verified by inspection, where the words in
\eqref{fintab:upper} contribute $34+45$ to the fixed words. For (B3) let $w$ be the
target of $\sigma$. We verify that the following holds in every row.
\begin{itemize}
\item The target of $\sigma$ and of its partner is $w$, and the target of $R_5$ and of
one of $R_3,R_4$ is $5$.
\item In a panel of type $\st X$ the target of $T$ and $R_2$ is $4$. The targets of
$a,\ldots,f$ are the three vertices of $\{0,1,2,3\}\setminus\{w\}$, each twice, and the
ports with equal targets form the pairs in the second line of the panel.
\item In a panel of type $\st Y$ the target of $T$ is $4$ and the target of $R_2$ is $3$.
Among $a,\ldots,f$ exactly one port has the target $4$ and exactly one has the target
$3$, and these two form one of the pairs in the second line. The other four have the two
vertices of $\{0,1,2\}\setminus\{w\}$ as targets, each twice, and form the other two
pairs.
\end{itemize}
So every vertex is the target of exactly two starts, and every row gives a system for
both values in \eqref{fintab:upper}.

\case{The choice of a panel}
Let $M$ be a perfect matching of $\signset(G)$. The partners of $\sigma$ for the words I
and II are different, so $M$ contains at most one of the two pairs that they form with
$\sigma$. We choose the word of $\sigma$ such that $\sigma$ and its partner are not
paired in $M$, and we suppress their pair at $w$.

The pair at $5$ is $\{R_5,R_3\}$ for the first value in \eqref{fintab:upper} and
$\{R_5,R_4\}$ for the second. The current matching contains at most one of these pairs. We
choose a value for which it does not contain the pair at $5$, and we suppress this pair.

If $\{T,R_2\}$ is not a pair of the current matching, we take the panel of type $\st X$
for the chosen word of $\sigma$. In all its rows $\{T,R_2\}$ is the pair at $4$, and we
suppress it. If $\{T,R_2\}$ is a pair of the current matching, we take the panel of type
$\st Y$. In all its rows $T$ and $R_2$ have the different targets $4$ and $3$, and we
identify the vertices $3$ and $4$.

In both cases exactly the six ports $a,\ldots,f$ are left. In a panel of type $\st X$
their pairs are the pairs at the three vertices of $\{0,1,2,3\}\setminus\{w\}$. In a
panel of type $\st Y$ they are the pairs at the two vertices of $\{0,1,2\}\setminus\{w\}$
and the pair of the remaining start with target $3$ and the remaining start with target
$4$. These are the pairs in the second line of the panel. By \cref{fintab:block} one of
the four rows closes the current matching. By \cref{finite:suppress}, applied to the three
steps in reverse order, the system given by this row closes $M$.
\end{proof}

As an example we verify the first row of the panel $\mathrm{I}\,\st Y$ in
\cref{fintab:tab-M32}. The displayed words $\txt{04152}$, $\txt{12534}$, $\txt{40123}$ and
$\txt{514230}$ use
\[
\begin{gathered}
  (04+14+15+25)+(12+25+35+34)\\
  {}+(04+01+12+23)+(15+14+24+23+03)\\
  {}=01+03+24+34+35+2(04+12+14+15+23+25).
\end{gathered}
\]
The word $\txt{301}$ of $\sigma=L_3$, the word $\txt{2453}$ of $R_2$ and the words in
\eqref{fintab:upper} use $(03+01)+(24+45+35)+(34+45)$, so every edge is used twice. The
targets of $a,\ldots,f$ are $0,2,2,4,3,0$. The starts $\sigma$ and $L_1$ have the target
$1$. After the identification of $3$ and $4$ the pairs are $af$, $bc$ and $de$.

\tabletitle{fintab:tab-M20}{Rows for $M_{20}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ab\,(cd\,ef\mid ce\,df)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$cd\,(ab\,ef\mid af\,be)\quad df\,(ab\,ce\mid ae\,bc)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{310}&\txt{04152}&\txt{1452}&\txt{4213}&\txt{510423}
&\txt{310}&\txt{041523}&\txt{1254}&\txt{40132}&\txt{5142}\\
\txt{310}&\txt{041523}&\txt{1452}&\txt{4213}&\txt{51042}
&\txt{312}&\txt{014523}&\txt{1524}&\txt{40132}&\txt{5140}\\
\txt{312}&\txt{042513}&\txt{1452}&\txt{410}&\txt{510423}
&\txt{310}&\txt{04152}&\txt{1254}&\txt{40132}&\txt{51423}\\
\txt{312}&\txt{042513}&\txt{14523}&\txt{410}&\txt{51042}
&\txt{312}&\txt{04152}&\txt{13254}&\txt{410}&\txt{510423}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ab\,(cd\,ef\mid ce\,df)\quad bd\,(ac\,ef\mid ae\,cf)$}
&\multicolumn{5}{@{}l@{}}{$ab\,(ce\,df\mid cd\,ef)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{31}&\txt{04152}&\txt{1452}&\txt{4213}&\txt{510423}
&\txt{31}&\txt{04152}&\txt{1254}&\txt{40132}&\txt{51423}\\
\txt{31}&\txt{041523}&\txt{1452}&\txt{4213}&\txt{51042}
&\txt{31}&\txt{041523}&\txt{1254}&\txt{40132}&\txt{5142}\\
\txt{312}&\txt{04251}&\txt{1452}&\txt{413}&\txt{510423}
&\txt{312}&\txt{04152}&\txt{13254}&\txt{401}&\txt{51423}\\
\txt{312}&\txt{042513}&\txt{1452}&\txt{41}&\txt{510423}
&\txt{312}&\txt{041523}&\txt{13254}&\txt{401}&\txt{5142}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-M30}{Rows for $M_{30}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$af\,(bd\,ce\mid bc\,de)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 02 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3102}&\txt{041523}&\txt{1452}&\txt{4213}&\txt{51240}
&\txt{3102}&\txt{041523}&\txt{1254}&\txt{412}&\txt{513240}\\
\txt{3102}&\txt{04152}&\txt{14523}&\txt{4213}&\txt{51240}
&\txt{3102}&\txt{04152}&\txt{1254}&\txt{4123}&\txt{513240}\\
\txt{312}&\txt{042513}&\txt{1452}&\txt{4120}&\txt{510423}
&\txt{312}&\txt{04152}&\txt{1254}&\txt{41320}&\txt{510423}\\
\txt{312}&\txt{042513}&\txt{14523}&\txt{4120}&\txt{51042}
&\txt{312}&\txt{041523}&\txt{1254}&\txt{41320}&\txt{51042}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ac\,(bd\,ef\mid bf\,de)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$ae\,(bc\,df\mid bf\,cd)\quad ac\,(be\,df\mid bf\,de)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3102}&\txt{04251}&\txt{1452}&\txt{4213}&\txt{514023}
&\txt{3102}&\txt{04152}&\txt{1254}&\txt{40231}&\txt{51423}\\
\txt{3102}&\txt{04251}&\txt{14523}&\txt{4213}&\txt{51402}
&\txt{3102}&\txt{041523}&\txt{1254}&\txt{40231}&\txt{5142}\\
\txt{3102}&\txt{042513}&\txt{1452}&\txt{421}&\txt{514023}
&\txt{3102}&\txt{04251}&\txt{1254}&\txt{4132}&\txt{514023}\\
\txt{3102}&\txt{042513}&\txt{14523}&\txt{421}&\txt{51402}
&\txt{3102}&\txt{04251}&\txt{13254}&\txt{4123}&\txt{51402}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-M31}{Rows for $M_{31}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$af\,(bd\,ce\mid bc\,de)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$af\,(bc\,de\mid be\,cd)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{042513}&\txt{1452}&\txt{4013}&\txt{514230}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{4013}&\txt{514230}\\
\txt{3012}&\txt{04152}&\txt{15423}&\txt{4013}&\txt{524130}
&\txt{3012}&\txt{042513}&\txt{13254}&\txt{41032}&\txt{5140}\\
\txt{3012}&\txt{042513}&\txt{1452}&\txt{4130}&\txt{510423}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{4130}&\txt{510423}\\
\txt{3012}&\txt{042513}&\txt{14523}&\txt{410}&\txt{513042}
&\txt{3012}&\txt{041523}&\txt{13254}&\txt{410}&\txt{513042}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ab\,(ce\,df\mid cf\,de)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$ab\,(ce\,df\mid cd\,ef)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{31}&\txt{041523}&\txt{1452}&\txt{42103}&\txt{513042}
&\txt{301}&\txt{04152}&\txt{13254}&\txt{40312}&\txt{51423}\\
\txt{301}&\txt{042513}&\txt{1452}&\txt{40312}&\txt{51423}
&\txt{301}&\txt{041523}&\txt{13254}&\txt{40312}&\txt{5142}\\
\txt{3012}&\txt{042513}&\txt{1452}&\txt{4031}&\txt{51423}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{4031}&\txt{51423}\\
\txt{3012}&\txt{042513}&\txt{14523}&\txt{41}&\txt{513042}
&\txt{3012}&\txt{041523}&\txt{13254}&\txt{4031}&\txt{5142}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-M32}{Rows for $M_{32}$.}
\begin{center}\smalltable
\begin{tabular}{@{}llll@{\hspace{1.2em}}llll@{}}
\toprule
$R_0$&$R_1$&$L_4$&$L_5$
&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{4}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$af\,(bc\,de\mid be\,cd)\quad ae\,(bc\,df\mid bd\,cf)$}
&\multicolumn{4}{@{}l@{}}{$af\,(bc\,de\mid be\,cd)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{once \txt{01 03 23 34 35}; never \txt{45}}
&\multicolumn{4}{@{}l@{}}{once \txt{01 03 24 34 35}; never \txt{45}}\\
\cmidrule(r{1em}){1-4}\cmidrule{5-8}
\txt{034152}&\txt{14253}&\txt{40123}&\txt{51240}
&\txt{04152}&\txt{12534}&\txt{40123}&\txt{514230}\\
\txt{041523}&\txt{14253}&\txt{43012}&\txt{51240}
&\txt{041523}&\txt{12534}&\txt{4012}&\txt{514230}\\
\txt{04152}&\txt{14253}&\txt{43210}&\txt{512403}
&\txt{04152}&\txt{12534}&\txt{41230}&\txt{510423}\\
\txt{041523}&\txt{14352}&\txt{4210}&\txt{512403}
&\txt{041523}&\txt{12534}&\txt{41230}&\txt{51042}\\
\midrule
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{4}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bc\,df\mid bf\,cd)$}
&\multicolumn{4}{@{}l@{}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{once \txt{01 03 12 23 34 35}; never \txt{45}}
&\multicolumn{4}{@{}l@{}}{once \txt{01 03 12 24 34 35}; never \txt{45}}\\
\cmidrule(r{1em}){1-4}\cmidrule{5-8}
\txt{015243}&\txt{14253}&\txt{40321}&\txt{5140}
&\txt{041523}&\txt{12534}&\txt{401}&\txt{514230}\\
\txt{034251}&\txt{14253}&\txt{40123}&\txt{5140}
&\txt{035241}&\txt{15234}&\txt{40123}&\txt{5140}\\
\txt{04251}&\txt{14253}&\txt{41230}&\txt{51043}
&\txt{043251}&\txt{14253}&\txt{410}&\txt{512304}\\
\txt{041523}&\txt{15243}&\txt{410}&\txt{530421}
&\txt{041523}&\txt{15234}&\txt{410}&\txt{530421}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-M41}{Rows for $M_{41}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$af\,(bd\,ce\mid be\,cd)\quad ae\,(bd\,cf\mid bf\,cd)$}
&\multicolumn{5}{@{}l@{}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bf\,cd\mid bc\,df)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 02 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{042513}&\txt{1452}&\txt{40213}&\txt{514230}
&\txt{3012}&\txt{041523}&\txt{1254}&\txt{41302}&\txt{513240}\\
\txt{3012}&\txt{042513}&\txt{14523}&\txt{40312}&\txt{51420}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{40213}&\txt{514230}\\
\txt{3012}&\txt{042513}&\txt{1452}&\txt{41320}&\txt{512403}
&\txt{3012}&\txt{041523}&\txt{1254}&\txt{41320}&\txt{513042}\\
\txt{3012}&\txt{042513}&\txt{14523}&\txt{4120}&\txt{513042}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{41320}&\txt{512403}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ae\,(bd\,cf\mid bf\,cd)\quad be\,(ac\,df\mid af\,cd)$}
&\multicolumn{5}{@{}l@{}}{$ae\,(bc\,df\mid bd\,cf)\quad be\,(af\,cd\mid ac\,df)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{042513}&\txt{1452}&\txt{40231}&\txt{514203}
&\txt{3012}&\txt{04152}&\txt{13254}&\txt{40231}&\txt{514203}\\
$^{*}$\txt{3012}&\txt{025143}&\txt{14523}&\txt{40231}&\txt{513042}
&\txt{3012}&\txt{031524}&\txt{1452}&\txt{40231}&\txt{514023}\\
\txt{3012}&\txt{04251}&\txt{15423}&\txt{41302}&\txt{520413}
&\txt{3012}&\txt{041523}&\txt{1524}&\txt{41302}&\txt{540231}\\
\txt{3012}&\txt{042513}&\txt{15423}&\txt{41302}&\txt{52041}
&\txt{3012}&\txt{04251}&\txt{13254}&\txt{41302}&\txt{514023}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-M42}{Rows for $M_{42}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ae\,(bf\,cd\mid bc\,df)\quad af\,(be\,cd\mid bd\,ce)$}
&\multicolumn{5}{@{}l@{}}{$af\,(bd\,ce\mid bc\,de)\quad ae\,(bc\,df\mid bd\,cf)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 23 34 35}; never \txt{45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 02 25 34 35 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{041523}&\txt{1253}&\txt{4130}&\txt{513402}
&\txt{3012}&\txt{032514}&\txt{14532}&\txt{40213}&\txt{51340}\\
\txt{3012}&\txt{043152}&\txt{1253}&\txt{4130}&\txt{514023}
&\txt{3012}&\txt{041532}&\txt{13254}&\txt{40213}&\txt{51430}\\
\txt{3012}&\txt{041523}&\txt{1253}&\txt{41302}&\txt{51340}
&\txt{3012}&\txt{041352}&\txt{1543}&\txt{41230}&\txt{513204}\\
\txt{3012}&\txt{041523}&\txt{1352}&\txt{40213}&\txt{51430}
&\txt{3012}&\txt{04153}&\txt{13452}&\txt{41230}&\txt{513204}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ab\,(ce\,df\mid cd\,ef)\quad ae\,(bd\,cf\mid bc\,df)$}
&\multicolumn{5}{@{}l@{}}{$ab\,(cf\,de\mid ce\,df)\quad ae\,(bf\,cd\mid bd\,cf)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 34 35}; never \txt{45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 25 34 35 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{301}&\txt{025143}&\txt{1352}&\txt{40213}&\txt{514032}
&\txt{301}&\txt{041532}&\txt{13254}&\txt{40213}&\txt{514302}\\
\txt{301}&\txt{034152}&\txt{1352}&\txt{40213}&\txt{514023}
&\txt{301}&\txt{023514}&\txt{13452}&\txt{40213}&\txt{514032}\\
\txt{3012}&\txt{025143}&\txt{1352}&\txt{40231}&\txt{51403}
&\txt{3012}&\txt{04153}&\txt{13254}&\txt{40231}&\txt{514302}\\
\txt{3012}&\txt{034152}&\txt{153}&\txt{40231}&\txt{520413}
&\txt{3012}&\txt{023514}&\txt{13452}&\txt{40231}&\txt{51403}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-J2}{Rows for $J_{2}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$bd\,(af\,ce\mid ae\,cf)\quad ab\,(cf\,de\mid ce\,df)$}
&\multicolumn{5}{@{}l@{}}{$ae\,(bf\,cd\mid bc\,df)\quad af\,(be\,cd\mid bc\,de)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 02 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{04513}&\txt{142}&\txt{40213}&\txt{514230}
&\txt{3012}&\txt{04513}&\txt{124}&\txt{41320}&\txt{514032}\\
\txt{3012}&\txt{04513}&\txt{142}&\txt{41320}&\txt{512403}
&\txt{3012}&\txt{045132}&\txt{124}&\txt{4130}&\txt{514023}\\
\txt{310}&\txt{045123}&\txt{142}&\txt{40312}&\txt{514203}
&\txt{3012}&\txt{045123}&\txt{1324}&\txt{41302}&\txt{5140}\\
\txt{310}&\txt{045123}&\txt{142}&\txt{41203}&\txt{513042}
&\txt{3012}&\txt{045132}&\txt{1324}&\txt{41203}&\txt{5140}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ab\,(ce\,df\mid cf\,de)\quad bd\,(ae\,cf\mid ac\,ef)$}
&\multicolumn{5}{@{}l@{}}{$ab\,(ce\,df\mid cd\,ef)\quad ae\,(bf\,cd\mid bc\,df)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 45}; never \txt{34}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{301}&\txt{024513}&\txt{142}&\txt{40213}&\txt{514032}
&\txt{301}&\txt{023154}&\txt{142}&\txt{40213}&\txt{514032}\\
\txt{301}&\txt{024513}&\txt{142}&\txt{40312}&\txt{514023}
&\txt{301}&\txt{02314}&\txt{15423}&\txt{40312}&\txt{51402}\\
\txt{3012}&\txt{024513}&\txt{142}&\txt{40231}&\txt{51403}
&\txt{3012}&\txt{024513}&\txt{14}&\txt{40231}&\txt{514032}\\
\txt{3102}&\txt{032451}&\txt{142}&\txt{40213}&\txt{51403}
&\txt{3012}&\txt{031542}&\txt{14}&\txt{40231}&\txt{514023}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-J3}{Rows for $J_{3}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$R_2$&$R_0$&$R_1$&$L_4$&$L_5$
&$R_2$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$af\,(be\,cd\mid bc\,de)\quad ac\,(be\,df\mid bf\,de)$}
&\multicolumn{5}{@{}l@{}}{$af\,(be\,cd\mid bc\,de)\quad ac\,(be\,df\mid bd\,ef)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{02 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{02 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{234}&\txt{014253}&\txt{12453}&\txt{4012}&\txt{52041}
&\txt{243}&\txt{014253}&\txt{12354}&\txt{4012}&\txt{52041}\\
\txt{24}&\txt{014352}&\txt{12453}&\txt{40123}&\txt{52041}
&\txt{2453}&\txt{014352}&\txt{124}&\txt{40123}&\txt{52041}\\
\txt{2354}&\txt{0241}&\txt{14253}&\txt{4012}&\txt{521043}
&\txt{243}&\txt{023541}&\txt{14253}&\txt{4012}&\txt{52104}\\
\txt{24}&\txt{025341}&\txt{14253}&\txt{40123}&\txt{54012}
&\txt{2453}&\txt{025341}&\txt{142}&\txt{40123}&\txt{52104}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bf\,cd\mid bd\,cf)$}
&\multicolumn{5}{@{}l@{}}{$af\,(be\,cd\mid bc\,de)\quad ae\,(bc\,df\mid bd\,cf)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 02 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{234}&\txt{014253}&\txt{12453}&\txt{402}&\txt{52140}
&\txt{243}&\txt{014253}&\txt{12354}&\txt{402}&\txt{52140}\\
\txt{24}&\txt{014352}&\txt{12453}&\txt{4023}&\txt{52140}
&\txt{2453}&\txt{014352}&\txt{124}&\txt{4023}&\txt{52140}\\
\txt{234}&\txt{041253}&\txt{14253}&\txt{420}&\txt{54012}
&\txt{243}&\txt{0452}&\txt{14253}&\txt{4120}&\txt{532104}\\
\txt{2354}&\txt{041253}&\txt{142}&\txt{420}&\txt{521043}
&\txt{243}&\txt{041253}&\txt{1452}&\txt{420}&\txt{532104}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-J4}{Rows for $J_{4}$.}
\begin{center}\smalltable
\begin{tabular}{@{}llll@{\hspace{1.2em}}llll@{}}
\toprule
$R_0$&$R_1$&$L_4$&$L_5$
&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$}
&\multicolumn{4}{@{}l@{}}{$\mathrm{I}\,\st Y$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$ae\,(bd\,cf\mid bc\,df)\quad ac\,(bd\,ef\mid be\,df)$}
&\multicolumn{4}{@{}l@{}}{$ae\,(bc\,df\mid bf\,cd)\quad ac\,(bf\,de\mid be\,df)$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{once \txt{01 02 03 12 23 45}; never \txt{34}}
&\multicolumn{4}{@{}l@{}}{once \txt{01 02 03 12 24 45}; never \txt{34}}\\
\cmidrule(r{1em}){1-4}\cmidrule{5-8}
\txt{041523}&\txt{1452}&\txt{4201}&\txt{512403}
&\txt{04152}&\txt{1254}&\txt{42301}&\txt{514023}\\
\txt{04152}&\txt{14523}&\txt{4201}&\txt{512403}
&\txt{041523}&\txt{1254}&\txt{4201}&\txt{514032}\\
\txt{04251}&\txt{1452}&\txt{40123}&\txt{514203}
&\txt{04251}&\txt{1254}&\txt{41023}&\txt{514032}\\
\txt{04251}&\txt{14523}&\txt{4012}&\txt{514203}
&\txt{04251}&\txt{1254}&\txt{41032}&\txt{514023}\\
\midrule
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$}
&\multicolumn{4}{@{}l@{}}{$\mathrm{II}\,\st Y$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{$ae\,(bd\,cf\mid bc\,df)\quad af\,(bd\,ce\mid bc\,de)$}
&\multicolumn{4}{@{}l@{}}{$af\,(bc\,de\mid be\,cd)\quad ae\,(bc\,df\mid bf\,cd)$}\\
\multicolumn{4}{@{}l@{\hspace{1.2em}}}{once \txt{02 03 12 23 45}; never \txt{01 34}}
&\multicolumn{4}{@{}l@{}}{once \txt{02 03 12 24 45}; never \txt{01 34}}\\
\cmidrule(r{1em}){1-4}\cmidrule{5-8}
\txt{041523}&\txt{1452}&\txt{420}&\txt{512403}
&\txt{04152}&\txt{1254}&\txt{4023}&\txt{514230}\\
\txt{04152}&\txt{14523}&\txt{420}&\txt{512403}
&\txt{041523}&\txt{1254}&\txt{402}&\txt{514230}\\
\txt{041523}&\txt{1452}&\txt{4203}&\txt{51240}
&\txt{04152}&\txt{1254}&\txt{4230}&\txt{514023}\\
\txt{04152}&\txt{14523}&\txt{4203}&\txt{51240}
&\txt{041523}&\txt{1254}&\txt{420}&\txt{514032}\\
\bottomrule
\end{tabular}
\end{center}

\subhead{The cases $M_{21}$ and $J_1$}
In the last two cases we stop the first part of the procedure at eight ports and use one
further choice. In both cases the edges $02$ and $04$ are missing, and we take
$L_0=\txt{0}$, $L_1=\txt{1}$, $R_5=\txt{5}$ and one of the words
\begin{equation}\label{fintab:lower}
  \mathrm{I}\colon\ L_2=\txt{21}\qquad\text{or}\qquad\mathrm{II}\colon\ L_2=\txt{210} .
\end{equation}
The partner of $L_2$ is $L_1$ for the word I and $L_0$ for the word II. We let $a$ be the
other one of these two starts, that is, $a=L_0$ for I and $a=L_1$ for II, and we put
\[
  b=L_3,\qquad c=R_0,\qquad d=R_1,\qquad e=L_4,\qquad f=L_5 .
\]
The first heading line of a panel now also states how the number of ports is reduced from
eight to six. The entry \emph{suppress $ae$} means that $a$ and $e$ have the same target
in all four rows and that this pair is suppressed. The entry \emph{identify $1$ and $2$}
means that the targets of $a$ and $b$ are $1$ and $2$ in all four rows and that these
vertices are identified. In both situations the second line contains the pairs of the
six ports that are left. The next lemma settles the two cases.

\Needspace{5\baselineskip}
\begin{lemma}[Two further orders]\label{fintab:eight}
The natural order of each of the graphs $M_{21}$ and $J_1$ in \cref{fintab:tab-orders} is
flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $\signset(G)$. The two partners of $L_2$ are different,
so we can choose a word in \eqref{fintab:lower} for which $L_2$ is not paired with its
partner in $M$. We suppress the pair of $L_2$ and its partner.

\case{$M_{21}$}
We take the fixed words $R_3=\txt{3}$ and $R_4=\txt{4}$ and one of the words
\[
  \st X\colon\ R_2=\txt{2345}\qquad\text{or}\qquad\st Y\colon\ R_2=\txt{254} .
\]
The pair $\{R_2,R_5\}$ has the common target $5$ for $\st X$, and the pair $\{R_2,R_4\}$
has the common target $4$ for $\st Y$. The current matching contains at most one of these
pairs. We choose a word for which the pair is not contained in it and suppress the pair.
We put $g=R_3$, and we let $h$ be $R_4$ for $\st X$ and $R_5$ for $\st Y$. The eight ports
$a,\ldots,h$ are left, and the targets of $g$ and $h$ are $3,4$ for $\st X$ and $3,5$ for
$\st Y$. The panels are given in \cref{fintab:tab-M21}. We choose one of them according to
the current matching, as follows.
\begin{itemize}
\item In the case $\mathrm{I}\,\st X$ we suppress $ae$ if $a$ and $e$ are not paired, and
$af$ otherwise.
\item In the case $\mathrm{II}\,\st X$ we suppress $ab$ if $a$ and $b$ are not paired, and
$ae$ otherwise.
\item In the case $\mathrm{I}\,\st Y$ we suppress $af$ if $a$ and $f$ are not paired, and
$ae$ otherwise.
\item In the case $\mathrm{II}\,\st Y$ we suppress $ab$ if $a$ and $b$ are not paired.
Otherwise we identify $1$ and $2$, which are the targets of the paired ports $a$ and $b$.
\end{itemize}
Since $a$ is paired with only one port, a pair is suppressed only if it does not belong
to the current matching.

\case{$J_1$}
We take the fixed word $R_2=\txt{23}$ and one of the two values of $(R_3,R_4)$ in
\eqref{fintab:upper}. As in the proof of \cref{fintab:nine} we choose a value for which
the pair at $5$, which consists of $R_5$ and one of $R_3,R_4$, does not belong to the
current matching, and we suppress it. We put $g=R_2$, and we let $h$ be the start among
$R_3,R_4$ with the target $4$. The eight ports $a,\ldots,h$ are left, and the targets of
$g$ and $h$ are $3$ and $4$. The panels are given in \cref{fintab:tab-J1}. We choose one
of them according to the current matching, as follows.
\begin{itemize}
\item In the case $\mathrm{I}$ we suppress $af$ if $a$ and $f$ are not paired, and $ae$
otherwise.
\item In the case $\mathrm{II}$ we suppress $ab$ if $a$ and $b$ are not paired. Otherwise
we identify $1$ and $2$, which are the targets of the paired ports $a$ and $b$.
\end{itemize}

\case{Conclusion for both cases}
We verify (B1) and (B2) for all rows by inspection. Among the fixed words, only those at
$L_2,R_2$ for $M_{21}$ and at $L_2,R_2,R_3,R_4$ for $J_1$ can contain edges.
For (B3) we verify that every
vertex is the target of exactly two starts in every row, where the targets of the fixed
words are those stated above, that the ports named in the first line of the panel have
the targets described there, and that the remaining six ports have the pairs in the
second line. Hence every row gives a system. By \cref{fintab:block} one of the rows of the
chosen panel closes the current matching on the six ports that are left. By
\cref{finite:suppress} the corresponding system closes $M$.
\end{proof}

In the panels II of \cref{fintab:tab-J1} the rows combine two independent choices, one for
the words of $R_1,L_4$ and one for the words of $R_0,L_5$. The second of these panels
arises from the first one when the last letter $2$ is moved from the word of $c$ or $f$
that ends with $12$ to the word of $b$.

\tabletitle{fintab:tab-M21}{Rows for $M_{21}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st X$, suppress $ae$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st X$, suppress $af$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$bc\,(dg\,fh\mid dh\,fg)\quad ch\,(bd\,fg\mid bf\,dg)$}
&\multicolumn{5}{@{}l@{}}{$eg\,(bc\,dh\mid bd\,ch)\quad be\,(cg\,dh\mid ch\,dg)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{12 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{12 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{031452}&\txt{15243}&\txt{410}&\txt{51324}
&\txt{3012}&\txt{013452}&\txt{1524}&\txt{413}&\txt{514230}\\
\txt{3012}&\txt{031542}&\txt{15234}&\txt{410}&\txt{52413}
&\txt{3012}&\txt{01524}&\txt{13452}&\txt{413}&\txt{514230}\\
\txt{3012}&\txt{031524}&\txt{13452}&\txt{410}&\txt{51423}
&\txt{3012}&\txt{015243}&\txt{1524}&\txt{4132}&\txt{54130}\\
\txt{3012}&\txt{031524}&\txt{14523}&\txt{410}&\txt{51342}
&\txt{3012}&\txt{01524}&\txt{15243}&\txt{4132}&\txt{54130}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st X$, suppress $ab$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st X$, suppress $ae$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ce\,(dg\,fh\mid dh\,fg)\quad ch\,(de\,fg\mid dg\,ef)$}
&\multicolumn{5}{@{}l@{}}{$bc\,(dg\,fh\mid dh\,fg)\quad ch\,(bd\,fg\mid bf\,dg)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{301}&\txt{031452}&\txt{15243}&\txt{412}&\txt{51324}
&\txt{3012}&\txt{031452}&\txt{15243}&\txt{41}&\txt{51324}\\
\txt{301}&\txt{031542}&\txt{15234}&\txt{412}&\txt{52413}
&\txt{3012}&\txt{031542}&\txt{15234}&\txt{41}&\txt{52413}\\
\txt{301}&\txt{031524}&\txt{13452}&\txt{412}&\txt{51423}
&\txt{3012}&\txt{031524}&\txt{13452}&\txt{41}&\txt{51423}\\
\txt{301}&\txt{031524}&\txt{14523}&\txt{412}&\txt{51342}
&\txt{3012}&\txt{031524}&\txt{14523}&\txt{41}&\txt{51342}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}\,\st Y$, suppress $af$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}\,\st Y$, suppress $ae$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$eg\,(bc\,dh\mid bd\,ch)\quad be\,(cg\,dh\mid ch\,dg)$}
&\multicolumn{5}{@{}l@{}}{$bf\,(ch\,dg\mid cg\,dh)\quad fg\,(bd\,ch\mid bc\,dh)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{12 25 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{12 25 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{015432}&\txt{13425}&\txt{413}&\txt{514230}
&\txt{3012}&\txt{014325}&\txt{15423}&\txt{4130}&\txt{51342}\\
\txt{3012}&\txt{013425}&\txt{15432}&\txt{413}&\txt{514230}
&\txt{3012}&\txt{015423}&\txt{14325}&\txt{4130}&\txt{51342}\\
\txt{3012}&\txt{015243}&\txt{13245}&\txt{4132}&\txt{51430}
&\txt{3012}&\txt{013425}&\txt{15432}&\txt{4130}&\txt{51423}\\
\txt{3012}&\txt{013245}&\txt{15243}&\txt{4132}&\txt{51430}
&\txt{3012}&\txt{015432}&\txt{13425}&\txt{4130}&\txt{51423}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}\,\st Y$, suppress $ab$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}\,\st Y$, identify $1$ and $2$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ch\,(df\,eg\mid dg\,ef)\quad dh\,(cf\,eg\mid ce\,fg)$}
&\multicolumn{5}{@{}l@{}}{$dh\,(cf\,eg\mid ce\,fg)\quad ch\,(df\,eg\mid dg\,ef)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 25 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 25 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{301}&\txt{031425}&\txt{15432}&\txt{4123}&\txt{51342}
&\txt{3012}&\txt{034251}&\txt{13245}&\txt{413}&\txt{51432}\\
\txt{301}&\txt{031245}&\txt{15243}&\txt{4132}&\txt{51432}
&\txt{3012}&\txt{032451}&\txt{13425}&\txt{4132}&\txt{5143}\\
\txt{301}&\txt{031542}&\txt{14325}&\txt{4123}&\txt{51342}
&\txt{3012}&\txt{032415}&\txt{15432}&\txt{413}&\txt{52431}\\
\txt{301}&\txt{031542}&\txt{14325}&\txt{4132}&\txt{51243}
&\txt{3012}&\txt{032415}&\txt{15243}&\txt{4132}&\txt{5431}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{fintab:tab-J1}{Rows for $J_{1}$.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{\hspace{1.2em}}lllll@{}}
\toprule
$L_3$&$R_0$&$R_1$&$L_4$&$L_5$
&$L_3$&$R_0$&$R_1$&$L_4$&$L_5$\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{I}$, suppress $af$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{I}$, suppress $ae$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$eg\,(bc\,dh\mid bd\,ch)\quad be\,(cg\,dh\mid ch\,dg)$}
&\multicolumn{5}{@{}l@{}}{$ch\,(bf\,dg\mid bd\,fg)\quad cg\,(bd\,fh\mid bf\,dh)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{12 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{12 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{3012}&\txt{01532}&\txt{1354}&\txt{413}&\txt{51430}
&\txt{3012}&\txt{01354}&\txt{153}&\txt{4130}&\txt{51432}\\
\txt{3012}&\txt{01534}&\txt{14532}&\txt{413}&\txt{5130}
&\txt{3012}&\txt{01354}&\txt{1532}&\txt{4130}&\txt{5143}\\
\txt{3012}&\txt{0153}&\txt{1354}&\txt{4132}&\txt{51430}
&\txt{3012}&\txt{01453}&\txt{1532}&\txt{4130}&\txt{5134}\\
\txt{3012}&\txt{01534}&\txt{1453}&\txt{4132}&\txt{5130}
&\txt{3012}&\txt{01453}&\txt{1534}&\txt{4130}&\txt{5132}\\
\midrule
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$\mathrm{II}$, suppress $ab$}
&\multicolumn{5}{@{}l@{}}{$\mathrm{II}$, identify $1$ and $2$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{$ch\,(df\,eg\mid dg\,ef)\quad fh\,(cd\,eg\mid ce\,dg)$}
&\multicolumn{5}{@{}l@{}}{$ch\,(df\,eg\mid dg\,ef)\quad fh\,(cd\,eg\mid ce\,dg)$}\\
\multicolumn{5}{@{}l@{\hspace{1.2em}}}{once \txt{01 12 23 34 45}}
&\multicolumn{5}{@{}l@{}}{once \txt{01 12 23 34 45}}\\
\cmidrule(r{1em}){1-5}\cmidrule{6-10}
\txt{301}&\txt{03154}&\txt{1532}&\txt{413}&\txt{53412}
&\txt{3012}&\txt{03154}&\txt{1532}&\txt{413}&\txt{5341}\\
\txt{301}&\txt{03154}&\txt{153}&\txt{4132}&\txt{53412}
&\txt{3012}&\txt{03154}&\txt{153}&\txt{4132}&\txt{5341}\\
\txt{301}&\txt{034512}&\txt{1532}&\txt{413}&\txt{5314}
&\txt{3012}&\txt{03451}&\txt{1532}&\txt{413}&\txt{5314}\\
\txt{301}&\txt{034512}&\txt{153}&\txt{4132}&\txt{5314}
&\txt{3012}&\txt{03451}&\txt{153}&\txt{4132}&\txt{5314}\\
\bottomrule
\end{tabular}
\end{center}

\subhead{Conclusion}
We combine the lemmas of this subsection.

\begin{proof}[Proof of \cref{fintab:main}]
By \cref{fintab:orders} there is an isomorphism from $(G,x)$ to $(G',0)$, where $G'$ is
one of the graphs in \cref{fintab:tab-orders}. The natural order of $G'$ is flexible by
\cref{fintab:M22}, \cref{fintab:nine} or \cref{fintab:eight}, and its smallest vertex is
$0$. The isomorphism carries it to a flexible order of $G$ with smallest vertex $x$.
\end{proof}

With \cref{fintab:main} all pairs $(G,x)$ that were left open in \cref{compl:main} are
settled. This completes the proof of \cref{th:root} for $2$-connected graphs with five or
six vertices: order five is \cref{finite:five}, and for order six the graph $H$ is
complete, or has a cut vertex, or is $2$-connected and not complete, and these cases are
covered by \cref{prop:dense}(ii), by \cref{fincut:main}, and by
\cref{degree:main,compl:main,fintab:main}, respectively.

The proof of \cref{th:root} is now complete, and we collect its steps.

\begin{proof}[Proof of \cref{th:root}]
We use induction on $n$ as in \cref{ind:setup}, so that \eqref{ind:IH} holds. By
\cref{ind:cases} exactly one of the cases (a) to (e) occurs. In case (a) the graph $G$ has
a flexible order with smallest vertex $x$ by \cref{ind:bridge}, in case (b) by
\cref{ind:leaf}, in case (c) by \cref{ind:twoconn} and in case (d) by
\cref{cutsb:summary}. Case (e) has just been settled.
\end{proof}

\section{The complexity of the construction}\label{s:complexity}

The proof of \cref{th:main} is constructive. In this section we estimate the time that it
needs. A graph with $n$ vertices is given by its adjacency matrix, and we count the
operations of a random access machine on integers with $O(\log n)$ bits. The cover of
\cref{th:circle} is computed in time $O(n+m)$ from the list of the edges, as shown in
\cref{s:circle}. For Eulerian covers we prove the following bound.

\Needspace{5\baselineskip}
\begin{theorem}\label{th:complexity}
An Eulerian perfect path double cover of a connected graph with $n$ vertices can be computed
in time $O(n^3)$.
\end{theorem}

The members of a perfect path double cover have $2m$ edges altogether, so the output alone
may have size of order $n^2$. The rest of this section proves \cref{th:complexity}.

\subsection{Two tasks and their subproblems}\label{cx:s-tasks}

For complete graphs and for graphs with at most four vertices, \cref{s:starts} gives the
members of an Eulerian cover explicitly, and they are written in time $O(n^2)$. Let $G$ be a
connected graph with $n\ge5$ vertices that is not complete. An eligible vertex $x$ is found
in time $O(n^2)$ by the proof of \cref{lem:eligible}. By the deduction of \cref{th:main}
from \cref{th:root} it remains to carry out the following two tasks for the pair $(G,x)$
and, in the second task, for the matching $M_0$ that pairs the two starts of every vertex;
by \cref{lem:cover} the arms of the resulting system are then joined in time $O(n^2)$.
\begin{enumerate}[label=\textnormal{(T\arabic*)},ref=\textnormal{(T\arabic*)}]
\item\label{cx:T1} Compute a flexible order of $G$ with smallest vertex $x$.
\item\label{cx:T2} Given a perfect matching $M$ of the set of starts of $G$, compute a
system on this order that closes $M$.
\end{enumerate}

The proof of \cref{th:root} in \crefrange{s:induction}{s:finite} obtains the order of $G$
from orders of smaller graphs of three kinds: graphs to which the induction hypothesis
\eqref{ind:IH} is applied, graphs of bounded order that are treated by the explicit lists of
\crefrange{s:joining}{s:finite}, and graphs that consist of a clique and one further vertex,
to which \cref{prop:dense} is applied. We call a pair $(G',x')$ to which the proof for
$(G,x)$ applies \eqref{ind:IH} a \emph{child} of $(G,x)$. A flexible order with greatest
vertex $x'$ is the reverse of one with smallest vertex $x'$, so both uses of \eqref{ind:IH}
give children. Which case of the proof occurs and which children it has depends on $G$ and
$x$ only. The pairs that arise from $(G,x)$ by passing to children repeatedly therefore form
a rooted tree, whose nodes we call the \emph{subproblems} of $(G,x)$. The \emph{weight} of a
pair $(G',x')$ is $|V(G')|-2$.

Two proofs contain an alternative that ends the whole argument. In the proof of
\cref{ind:leaf} for disconnected $J$ and in the proof of \cref{cutsb:edge}, a component with
four vertices may satisfy \cref{ind:four}(iii), and then the order of $G$ is obtained from
the single child $G-\{a_1,a_2\}$. Which alternative of \cref{ind:four} holds for a component
depends on the graph only. We decide this for all components with four vertices before any
child is formed, so that in this situation $(G,x)$ has only one child.

The next lemma bounds the number of subproblems.

\Needspace{5\baselineskip}
\begin{lemma}\label{cx:count}
Let $G$ be a connected graph with $n\ge5$ vertices and let $x$ be eligible in $G$.
Every child of $(G,x)$ has at least five and
fewer than $n$ vertices, and the weights of the children of $(G,x)$ have sum at most $n-2$.
Consequently $(G,x)$ has at most $2n-5$ subproblems.
\end{lemma}

\begin{proof}
The first assertion is part of \eqref{ind:IH}. In case (e) of \cref{ind:cases} the proof in
\cref{s:finite} does not use \eqref{ind:IH}, so the pair has no children. A single child has
weight at most $n-3$. \Cref{cx:tab-children} lists the cases of the proof in which
\eqref{ind:IH} is applied to two or more graphs, in the notation of the respective
statements, together with the sum of the weights. In the second row the
components $C$ are at least two disjoint sets of vertices different from $v$ and $x$. In
the last row they are disjoint sets that contain neither $v$ nor one of the two vertices
of $Y$. In the fifth row the $r\ge1$ pieces are disjoint subsets of $J$, and
$|J|+|B|=n-1$. This proves the second assertion.

\tabletitle{cx:tab-children}{The cases with two or more children.}
\begin{center}\smalltable
\begin{tabular}{@{}lp{68mm}l@{}}
\toprule
Statement & Graphs to which \eqref{ind:IH} is applied & Sum of weights\\
\midrule
\cref{ind:bridge} & $B^w$ and $D^z$, where $|B|+|D|=n$ & $n-2$\\
\cref{ind:leaf} & for disconnected $J$: the components $C$ of $J$ with $|C|\ge5$ that
are not complete, and $v+C$ for some components $C$ with $|C|=4$ &
$\le\sum_C(|C|-1)\le n-4$\\
\cref{ind:Hcut} & $x+D_y$ and $h+K_y$, where $|D_y|+|K_y|=n-1$ & $n-3$\\
\cref{cuts:disconnected} & for a piece $D$ with $|D|\ge4$: $x+D$ and $h+K$ with $K=H-D$,
or $v+D$ and $G-D$ & $n-3$\\
\cref{cuts:disconnected} & if $vx$ is an edge: $r$ pieces with at least five vertices,
and $B$ with a new leaf at $v$ & $\le n-2-2r$\\
\cref{cutsb:long} & $Y$ and $B$ with a new leaf at $v$; or $v+J$ and $x+B$; or $x+D_y$
and $h+K_y$ & $n-3$\\
\cref{cutsb:long} & $J$ and $B$ with a new leaf at $v$; or $v+(J-y)$ and $B$ with a new
leaf at $v$ & $n-4$\\
\cref{cutsb:edge} & the components $C$ of $G-v$ other than $Y$ with $|C|\ge5$ that are
not complete, and $v+C$ for some components $C$ with $|C|=4$ &
$\le\sum_C(|C|-1)\le n-4$\\
\bottomrule
\end{tabular}
\end{center}

For the last assertion we show by induction on $w$ that a pair of weight $w\ge3$ has at most
$2w-1$ subproblems. Let its children have the weights $w_1,\ldots,w_j$. If $j=0$, there is
one subproblem. If $j=1$, then $w_1\le w-1$ and there are at most $1+(2w_1-1)\le 2w-2$
subproblems. If $j\ge2$, there are at most $1+\sum_i(2w_i-1)\le 1+2w-j\le 2w-1$ of them.
For $w=n-2$ this is the bound $2n-5$.
\end{proof}

\subsection{One system for every piece}\label{cx:s-one}

The orders constructed in \crefrange{s:joining}{s:finite} and in the appendices do not
depend on an exterior matching. Hence \ref{cx:T1} is carried out for all subproblems before
any matching is considered: the order of $G$ is assembled from the orders of the children,
from the listed orders of the graphs of bounded order, and from the natural orders of
\cref{prop:dense}.

For \ref{cx:T2} we use that every proof of flexibility in this paper has the same form. Let
$M$ be the given exterior matching of $G$. The proof forms an exterior matching of one piece
from $M$, takes one system of this piece that closes it, forms an exterior matching of the
next piece from $M$ and from the systems already taken, and continues in this way; finally
it joins the arms of the systems taken. The pieces are used through
\cref{lem:choices,lem:conditional,joining:reopen,lem:split,pair:combine,cuts:linked} and
through statements derived from them, and in each of these proofs every flexible set
supplies one member, for one matching. In the proof of \cref{lem:choices}, for instance, an
arbitrary perfect matching $B$ is put on the ports of the last group, the other groups are
treated for $M/B$, and only then the last group supplies a member that closes the
contraction of $M$ by the matchings chosen on the other groups; no system of the last group
is needed for $B$. An inspection of the proofs shows that no statement asks for members of
the same flexible set for two different matchings. Hence one execution of \ref{cx:T2} for
$(G,x)$ causes at most one execution of \ref{cx:T2} for every child, and by induction
at most one for every subproblem.

By \cref{cx:count} the two tasks are executed at most $2n-5$ times each. It remains to show
that at a subproblem with $k$ vertices the work outside its children takes time $O(k^2)$,
for then the total time is at most $(2n-5)\cdot O(n^2)$. This work consists of tests on the
graph, of operations on perfect matchings of ports, and of operations on arms. We treat
them in turn.

\subsection{Tests on the graph}\label{cx:s-graph}

Let $(G,x)$ be a subproblem with $k$ vertices. The case distinctions of \cref{ind:cases} and
of \crefrange{s:induction}{s:finite} ask for bridges, cut vertices and components of $G$,
of $H=G-x$ and of a bounded number of further subgraphs, for adjacent or non-adjacent
pairs with prescribed properties, for universal vertices, and for the isomorphism type of
subgraphs with at most four vertices. Each of these is answered by a bounded number of
searches or by scanning the adjacency matrix, in time $O(k^2)$; the smallest subtree of a
spanning tree that contains a given set, used in the proof of \cref{cutsb:long}, is found by
deleting leaves outside the set. At two places a proof selects a vertex or an edge by a
property of the graphs obtained by deleting it: the proof of \cref{ind:Hcut} compares the
components of $H-y$ for all vertices $y$ of a set, and \cref{ind:nonsep} asks for an edge
$yz$ with $H-\{y,z\}$ connected. For these we use the following sparse subgraph.

\Needspace{5\baselineskip}
\begin{lemma}\label{cx:sparse}
Let $H$ be a connected graph with $k$ vertices and let $T$ be a depth-first search tree of
$H$. Let $S$ consist of $T$ and, for every vertex $w$ that is joined to one of its ancestors
by an edge outside $T$, of the edge from $w$ to that ancestor of this kind which is nearest
to the root. Then $S$ has fewer than $2k$ edges, and for every vertex $u$ the graphs $S-u$
and $H-u$ have the same components.
\end{lemma}

\begin{proof}
The tree has $k-1$ edges and every vertex other than the root adds at most one edge. Every
edge of $H$ outside $T$ joins a vertex to one of its ancestors. Let $wa$ be an edge of $H$
that is not in $S$, where $a$ is an ancestor of $w$, and let $wb$ be the edge of $S$ outside
$T$ at $w$, so that $b$ is an ancestor of $a$ different from $a$. The path of $T$ from $w$ to
$a$ and the path that consists of the edge $wb$ and of the path of $T$ from $b$ to $a$ join
$w$ to $a$ in $S$. The inner vertices of the first path are descendants of $a$, and those of
the second one are ancestors of $a$, so the two paths have no inner vertex in common. If
$u\notin\{w,a\}$, one of them avoids $u$. Thus the ends of every edge of $H-u$ lie in the
same component of $S-u$.
\end{proof}

The graph $S$ is found in time $O(k^2)$, and the components of $S-u$ are found in time
$O(k)$ for each vertex $u$. This gives all cut vertices of $H$ and, for all vertices $y$
together, the components of $H-y$ in time $O(k^2)$, as needed in the proof of
\cref{ind:Hcut}. If $H$ is $2$-connected, then so is $S$. We apply \cref{ind:nonsep} to $S$
with the same sets $Y$ and $Z$. It provides an edge $yz$ of $S$ with $y\in Y$ and $z\in Z$
such that $S-\{y,z\}$ is connected, and then $H-\{y,z\}$ is connected as well. Such an edge
is found by testing the fewer than $2k$ edges of $S$, each in time $O(k)$.

\subsection{Matchings and arms}\label{cx:s-words}

At a subproblem with $k$ vertices the ports are the $2k$ starts and a bounded number of
artificial ports for every piece, so there are $O(k)$ ports. A perfect matching of ports is
stored as the array of partners. Then the cycles of $\Gamma(A,M)$ and a contraction $M/B$
are found in time linear in the number of ports. In \cref{lem:choices} with $q$ groups the
contractions take time $O(qk)$, which is $O(k^2)$. The other statements on matchings in
\cref{joining:s-matchings} and their uses in \crefrange{s:pair}{s:finite} involve a bounded
number of such steps for every piece.

Flexibility is derived from \cref{lem:exchange} and its consequences
\cref{cor:exchange,lem:rows} for sets of assignments of rows and for the sets of systems of
\cref{prop:dense}. The proof of \cref{lem:exchange} turns into the following procedure. We
start with an arbitrary member $A$. As long as $\Gamma(A,M)$ has more than one cycle, we
take two pairs of $A$ that are adjacent in $X(A)$ and lie on different cycles and pass to
the corresponding member $A'$, which lowers the number of cycles by one. For $s$ pairs this
ends after at most $s-1$ steps. In every application the proof that $X(A)$ is connected
names at most $O(s)$ adjacent pairs that connect all pairs of $A$: in \cref{lem:lists} one
source $x_j$ for every $i<s$, for a row in which all bijections are allowed the pairs of
consecutive sources, and for the systems of the appendices a bounded number of exchanges at
the two boundaries and one for every centre. Since these adjacencies connect all pairs,
one of them joins two different cycles. In \cref{lem:lists}, keep the inverse
assignment and scan the targets in order. For each $i<s$, the largest preimage
index among the first $i+1$ targets is the unique $j>i$ needed at that step
of the scan. This takes $O(s)$ time for all $i$ together. For a clique we
keep the choices of the groups and their end letters, and defer writing the
arms until the final choices have been made. A step therefore costs $O(s)$
time to label the cycles, scan the adjacencies and update the choices and
matching. The procedure takes time $O(s^2)$. The
numbers of pairs of the different rows and cliques at one subproblem have sum $O(k)$, so
all exchanges at the subproblem take time $O(k^2)$. The graphs of \cref{s:shortclique} and
the explicit lists have bounded order.

A system on an ordered graph with $k$ vertices and $e$ edges consists of $2k$ arms with
$2e+2k\le k^2+k$ vertices altogether, counted with repetitions. The system of
\cref{lem:spans} is computed in time $O(k+e)$. The arms of the system for $G$ arise from the
arms of the systems of the pieces by concatenation and by the changes described in
\cref{joining:continue,joining:transport}, in the sweeps of \cref{s:pair,s:cuts} and in the
constructions at a cut vertex. Arms are kept as linked lists, so that a concatenation takes
constant time. Each of these operations changes a bounded number of arms, or it passes once
through the arms of one piece. The operations that are repeated at one subproblem, namely
the insertion of a further piece in \cref{cuts:compose,cuts:twomarks} and the steps of a
sweep, change a bounded number of arms each and are carried out on these arms only. There
are $O(k)$ of them. The arms of an exchange procedure are written when the procedure has
ended. Hence all operations on arms at the subproblem take time $O(k^2)$, which is also the
time for writing the resulting system.

This completes the proof of \cref{th:complexity}.

\section{Checks by computer}\label{s:programs}

The proofs in the text can be checked without running a program. We also
tested the tables and the case distinctions of \crefrange{s:induction}{s:finite}
by computer. This section describes these tests.

\subhead{The tables}
Programs read the words of the tables of \cref{s:pair,s:finite} and of the three appendices
from the corresponding section files. Other words are entered directly in the
programs. A system is checked by testing each arm at its start, counting two
occurrences of every edge, and counting two arms ending at every vertex.
To test flexibility one can compare the terminal matchings with every exterior
matching or verify the exchange criterion. There are $10\,395$ exterior matchings
for six vertices and $2\,027\,025$ for eight. For example, both families on eight
vertices in \cref{ind:eight} passed the exhaustive matching test.

\subhead{The case distinctions}
The case distinctions of \cref{s:induction,s:twoconnected} were carried out for all
connected graphs with five to eight vertices and all eligible vertices, and those of
\cref{s:cuts,s:connectedcut,s:smallcut} for graphs with five to seven vertices.
The programs check the graph properties used by the reductions. Further tests
assemble orders and check that the terminal matchings of the systems found
close every exterior matching. These include the small cases and selected
graphs with seven vertices. The lists of the pairs $(G,x)$ with six vertices in
\cref{s:finite} were compared with an enumeration up to isomorphism.

\subhead{The cliques}
For \cref{s:dense} the programs check the basic families through clique size
$60$. They test that the words are arms, compute their edge inventories and
record their ends. They also test variations of the groups. For the three
smallest sets they generate all members and test the hypothesis of
\cref{cor:exchange} at each of them. The constructions of
\cref{s:shortclique} were tested for all graphs that occur there, against all exterior
matchings for cliques with at most eight vertices and against random ones for larger
cliques. The double systems of \cref{s:doubleclique} were tested for all cliques with at
most $39$ vertices and all numbers of neighbours of the additional vertex: the words of all
groups as before, and the closing of all exterior matchings for cliques with at most seven
vertices and of random ones for larger cliques. For a clique of order seven
($m=8$), the six values $2\le d\le7$ give $6\cdot 2\,027\,025=12\,162\,150$
tests of exterior matchings.

\subhead{A second verification for small orders}
\Cref{th:root} was also verified for all eligible rooted pairs $(G,x)$ with $5\le n\le8$ by two programs
that do not use \crefrange{s:induction}{s:finite}. For $n=5$ and $n=6$ every such pair is
given, up to isomorphism, an order with smallest vertex $x$ and a list of systems on it.
The programs test the systems and test that their terminal matchings close every exterior
matching. For the second test they fix a start $u$ and treat every exterior pair $\{u,v\}$
separately: the terminal matchings that contain this pair are discarded, in the others $u$
and $v$ are removed and their partners are paired, and the resulting list is tested in the
same way on the remaining starts. For $n=7$ and $n=8$ the programs first try three
sufficient conditions, which obtain a flexible order from \cref{th:root} for fewer
vertices by \cref{lem:pair} or by \cref{lem:greatest}, and the pairs that satisfy none of
them are again given an order and a list of systems. \Cref{prog:tab-small} gives the
numbers of pairs up to isomorphism, of pairs settled by the three conditions, and of
lists and systems. The first program enumerates the pairs up to isomorphism. The second
one generates the connected graphs with $n-1$ vertices and adds the vertex $x$ with every
nonempty proper set of neighbours; for $n=8$ these are $107\,478$ sets over $853$
graphs, of which $792$ are settled by lists and $106\,686$ by the three conditions.

\tabletitle{prog:tab-small}{The second verification of \cref{th:root} for
$5\le n\le8$.}
\begin{center}\smalltable
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$n$ & Pairs & First condition & Second & Third & Lists & Systems\\
\midrule
5 & 38 & --- & --- & --- & 38 & 608\\
6 & 312 & --- & --- & --- & 312 & 9970\\
7 & 3659 & 3207 & 286 & 38 & 128 & 8192\\
8 & 66288 & 62875 & 2563 & 397 & 453 & 61120\\
\bottomrule
\end{tabular}
\end{center}

\subhead{Availability}
The \href{https://github.com/gexahedron/eppdc-lean/tree/35f491b4e9bf8dc2c12d6d506adb3a3e9baf39a9/programs}{programs and their inputs}
are available on GitHub. A separate
\href{https://github.com/gexahedron/eppdc-lean/blob/35f491b4e9bf8dc2c12d6d506adb3a3e9baf39a9/Eppdc/Claims.lean}{Lean~4 formalization}
proves \cref{th:main,cor:compatible,th:circle,th:root} and Li's existence
theorem. For orders five and six, Lean checks explicit families of systems
and the coverage of all eligible rooted graphs in place of the case analysis
in \cref{s:finite}. The formalization also uses direct checks for some other
small graphs. It omits the independent proof for triangle-free graphs and
the running-time analysis.

\appendix

\section{Clique constructions}\label{s:dense}

This section and the two sections after it prove \cref{prop:dense}. They do not use
\cref{th:root} or any part of the induction. In \cref{s:largeclique} we construct flexible
orders for all large complete graphs that miss one edge, and we modify the arms so
that the smallest vertex keeps a prescribed number of neighbours and a prescribed
number of disjoint edges between these neighbours is missing. \Cref{s:shortclique}
contains the constructions for the small values of $m$, and \cref{s:doubleclique} treats
the double systems of part (iii). The following table shows where the cases of
parts (i) and (ii) are proved; $d$ denotes the number of neighbours of the smallest
vertex.
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Part of \cref{prop:dense} & Proved in \cref{s:largeclique} & Proved in
  \cref{s:shortclique}\\
\midrule
(i) & $m\ge10$ & $4\le m\le9$\\
(ii) & $m\ge12$ with $1\le d\le m-1$ & $4\le m\le9$ with $1\le d\le m-1$\\
 & $m=11$ with $5\le d\le10$ & $m=11$ with $1\le d\le4$\\
 & $m=10$ with $4\le d\le9$ & $m=10$ with $1\le d\le3$\\
\bottomrule
\end{tabular}
\end{center}

We use the following conventions in these sections. The arms at the starts $i^-$ and
$i^+$ are denoted by $L_i$ and $R_i$. A \emph{word} is a sequence of distinct vertices;
it is written with or without commas and brackets, and it is a path of a graph if all
pairs of consecutive letters are edges. If $\mathsf p$ and $\mathsf q$ are words without
a common letter, then $\mathsf p,\mathsf q$ is the word in which $\mathsf q$ follows
$\mathsf p$. The unordered pair of two vertices $i,j$ is denoted by
$\langle i,j\rangle$, or by $ij$ if both names are single symbols. We calculate with
formal integer combinations of such pairs. The \emph{inventory} $[\mathsf w]$ of a word
$\mathsf w$ is the sum of the pairs of consecutive letters of $\mathsf w$, and the
inventory of a family of words is the sum of the inventories of its members. A family of
arms of a graph $D$ thus covers every edge exactly twice if and only if its inventory is
$2\sum_{e\in E(D)}e$. In tables of words the letters $\mathtt A$ and $\mathtt B$ stand
for the vertices $10$ and $11$, unless they are given another meaning.

Most of our modifications change only the beginning of an arm. The next lemma records why
the result is an arm again.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:prefix}
Let $D$ be an ordered graph, and let $\mathsf p,z,\mathsf q$ be an arm of $D$ at a start
$s$, where $z$ is a letter. Let $\mathsf p',z$ be a word that begins with the origin of
$s$, whose consecutive letters are adjacent in $D$, and all of whose further letters lie
on the side of the origin that the sign of $s$ prescribes. If no letter of $\mathsf p'$
occurs in $\mathsf q$, then $\mathsf p',z,\mathsf q$ is an arm at $s$ with the same
terminal vertex, and its inventory arises from that of $\mathsf p,z,\mathsf q$ by adding
$[\mathsf p',z]-[\mathsf p,z]$.
\end{lemma}

\begin{proof}
The letters of $\mathsf p',z$ are distinct, those of $z,\mathsf q$ are distinct, and
$\mathsf p'$ and $\mathsf q$ have no common letter. Hence $\mathsf p',z,\mathsf q$ is a
path of $D$, and it satisfies the sign condition of $s$ because its letters are letters
of $\mathsf p',z$ or of the given arm. The assertions about the terminal vertex and the
inventory follow since $z,\mathsf q$ is unchanged.
\end{proof}

In the situation of \cref{A1:prefix} we call $\mathsf p,z$ the \emph{old prefix},
$\mathsf p',z$ the \emph{new prefix} and $z$ the \emph{junction}. The hypothesis on
$\mathsf p'$ and $\mathsf q$ holds if every letter of the new prefix is a letter of the
old prefix or does not occur on the old arm.

\subsection{Two constructions for large cliques}\label{s:largeclique}

This subsection proves the following two propositions. The first one is
\cref{prop:dense}(i) for $m\ge10$.

\Needspace{5\baselineskip}
\begin{proposition}\label{A1:near}
Let $m\ge10$. The natural order of the graph obtained from the complete graph on
$\{0,1,\ldots,m\}$ by deleting the edge $0m$ is flexible.
\end{proposition}

The second one contains \cref{prop:dense}(ii) for $m\ge12$ and some cases of it for $m=10$
and $m=11$.

\Needspace{5\baselineskip}
\begin{proposition}\label{A1:partial}
Let $K$ be a complete graph with $m$ vertices, add a new vertex $u$ with a set
$N\subsetneq V(K)$ of $d\ge1$ neighbours, and delete a set $E_0$ of pairwise disjoint
edges of $K$ that have all their ends in $N$. If
\[
  m\ge12,\qquad\text{or}\qquad m=11\ \text{and}\ d\ge5,\qquad\text{or}\qquad
  m=10\ \text{and}\ d\ge4,
\]
then the resulting graph has a flexible order whose smallest vertex is $u$.
\end{proposition}

We work on the vertex set $\{0,1,\ldots,m\}$ with its natural order. Two sets of systems
are constructed. The systems of the first set belong to the complete graph without the
edge $0m$. Those of the second set belong to the graph $\Lambda_m$ in which
$1,\ldots,m$ form a complete graph and $0$ is a leaf at $1$. The remaining graphs arise
from the first graph by deleting edges at $0$ or from the second one by adding edges at
$0$, and in both cases disjoint edges between the neighbours of $0$ can be deleted. For
each graph the names of the vertices are fixed before the exterior matching is given.

The \emph{reflection} is the map $i\mapsto\bar i=m-i$. It is applied to the letters of a
word, and it maps arms at $i^-$ to arms at $\bar i^+$ and arms at $i^+$ to arms at
$\bar i^-$.

\subhead{Boundaries, heads and tails}
All systems of this subsection are composed of three parts: two boundaries, which provide
the arms with the smallest negative and the greatest positive starts, and pairs of arms
between them whose last two letters can be interchanged. We first define the boundaries.

\Needspace{5\baselineskip}
\begin{definition}\label{A1:boundary}
Let $\ell\in\{5,6\}$. An \emph{$\ell$-boundary} is a nonempty finite set $\mathcal B$ of
families $(L_0,\ldots,L_{2\ell-1})$ of words with the following properties.
\begin{enumerate}
\item The first letter of $L_i$ is $i$, and all other letters of $L_i$ belong to
$\{0,\ldots,i-1\}$.
\item All members of $\mathcal B$ have the same inventory, which is denoted by
$[\mathcal B]$.
\item In every member each of $0,1,\ldots,\ell-2$ is the last letter of exactly two
words, and each of $\ell-1$ and $\ell$ is the last letter of exactly one word.
\item For every member $\beta$ the graph on $\{0,\ldots,\ell\}$ is connected in which $u$
and $w$ are adjacent if some member $\beta'$ of $\mathcal B$ arises from $\beta$ by an
exchange between $u$ and $w$. As for systems, this means that one word ends at $u$ in
$\beta$ and at $w$ in $\beta'$, another word ends at $w$ in $\beta$ and at $u$ in
$\beta'$, and every other word has the same last letter in $\beta$ and in $\beta'$.
\end{enumerate}
\end{definition}

Let $k$ be a vertex with $1\le k\le m-1$. A \emph{head} at a start $s$ with
\emph{centre} $k$ is a word that begins with the origin of $s$, ends with $k$, does not
contain $k-1$ and $k+1$, and is such that $k-1$, $k+1$ and all its letters after the first
one lie on the side of the origin prescribed by the sign of $s$. A head can be completed by
one of the two \emph{tails}
\[
  (k,k-1,k+1),\qquad(k,k+1,k-1),
\]
whose first letter $k$ is identified with the last letter of the head. The
\emph{short tails} $(k,k-1)$ and $(k,k+1)$ arise from them by omitting the last letter.
The following lemma describes the systems obtained from these parts.

\Needspace{5\baselineskip}
\begin{lemma}[Assembly]\label{A1:assemble}
Let $\ell\in\{5,6\}$, let $m\ge\ell+5$, and let $D$ be a graph on $\{0,1,\ldots,m\}$ with
the natural order. Let $\mathcal B$ be an $\ell$-boundary and $\mathcal B'$ a $5$-boundary.
For every integer $k$ with $\ell\le k\le m-5$ let two starts and a head with centre $k$ at
each of them be given, so that these $2(m-\ell-4)$ starts and
\[
  0^-,1^-,\ldots,(2\ell-1)^-,\qquad m^+,(m-1)^+,\ldots,(m-9)^+
\]
are all the starts of $D$, each occurring once. Let $Q$ be a subset of
$\{\ell,\ldots,m-5\}$. Consider all families that arise by the following independent
choices.
\begin{itemize}
\item A member of $\mathcal B$ provides $L_0,\ldots,L_{2\ell-1}$, and the reflection of a
member of $\mathcal B'$ provides $R_m,\ldots,R_{m-9}$.
\item For every $k$ the two heads with centre $k$ are completed by the two different
tails, or by the two different short tails if $k\in Q$, in one of the two possible
assignments.
\end{itemize}
All these families have the same inventory. If this inventory is $2\sum_{e\in E(D)}e$,
then they form a flexible set of systems on $D$.
\end{lemma}

\begin{proof}
The number of starts is correct, since $2\ell+10+2(m-\ell-4)=2(m+1)$. The inventories of
the members of a boundary agree. The two tails with centre $k$ contribute together
$\langle k-1,k\rangle+\langle k,k+1\rangle+2\langle k-1,k+1\rangle$, and the two short
tails contribute $\langle k-1,k\rangle+\langle k,k+1\rangle$, in either assignment.
Hence all the families have the same inventory. Assume that it is
$2\sum_{e\in E(D)}e$.

Every pair of consecutive letters of a word then is an edge of $D$, because all
coefficients of the inventory are non-negative and those of the pairs outside $E(D)$
vanish. The letters of every word are distinct: this is part of the definition of a
word for the boundaries, and a head contains neither $k-1$ nor $k+1$. The sign
condition holds for the boundaries by \cref{A1:boundary}(i) and reflection, and for the
other words by the definition of a head. So all words are arms at their starts, and
every edge lies on exactly two of them.

We count the arms that end at a vertex $v$. By \cref{A1:boundary}(iii) and reflection,
the boundary $\mathcal B$ contributes two arms for $v\le\ell-2$ and one arm for
$v\in\{\ell-1,\ell\}$, and $\mathcal B'$ contributes two arms for $v\ge m-3$ and one arm
for $v\in\{m-5,m-4\}$. For $\ell\le k\le m-5$ one of the arms with centre $k$ ends at
$k-1$ and the other one at $k+1$, also if $k\in Q$. Thus the centres contribute one arm
for every $v$ with $\ell-1\le v\le m-6$, from the centre $v+1$, and one arm for every $v$
with $\ell+1\le v\le m-4$, from the centre $v-1$. Since $\ell\le m-5$, the two arms that
end at $v$ are the following ones.
\begin{itemize}
\item If $v\le\ell-2$, both arms belong to $\mathcal B$, and if $v\ge m-3$, both belong to
$\mathcal B'$.
\item If $v=\ell-1$, one arm belongs to $\mathcal B$ and one to the centre $\ell$. If
$v=m-4$, one belongs to $\mathcal B'$ and one to the centre $m-5$.
\item If $v=\ell<m-5$, one arm belongs to $\mathcal B$ and one to the centre $\ell+1$. If
$v=m-5>\ell$, one belongs to $\mathcal B'$ and one to the centre $m-6$. If $v=\ell=m-5$,
one belongs to $\mathcal B$ and one to $\mathcal B'$.
\item If $\ell<v<m-5$, the arms belong to the centres $v-1$ and $v+1$.
\end{itemize}
Hence every family is a system on $D$.

It remains to verify the hypothesis of \cref{cor:exchange}. Fix one of the systems. By
\cref{A1:boundary}(iv) the exchanges that change only the member of $\mathcal B$ connect
the vertices $0,\ldots,\ell$ with each other, and those that change only the member of
$\mathcal B'$ connect $m-5,\ldots,m$. If the assignment of the two tails with centre $k$ is
changed, the result is an exchange between $k-1$ and $k+1$. For $\ell<v\le m-4$ the centre
$v-1$ therefore makes $v$ adjacent to $v-2\ge\ell-1$. By induction on $v$ all vertices up
to $m-4$ are connected with $\{0,\ldots,\ell\}$. Since $m-5$ and $m-4$ are among them, so
are the vertices $m-5,\ldots,m$. By \cref{cor:exchange} the set of these systems is
flexible.
\end{proof}

\subhead{The boundaries}
We now describe the boundaries that occur in our constructions. In all of them we take
\begin{equation}\label{A1:common}
  L_0=0,\qquad (L_1,L_2)=(1,210)\ \text{or}\ (10,21).
\end{equation}
The other arms are divided into groups of two or three consecutive starts, and in every
group one of the listed alternatives is chosen independently of the other groups. The words
of an alternative are listed in increasing order of their starts. \Cref{lcl:base} gives the
two basic boundaries $\mathcal B_{10}$ and $\mathcal B_{12}$.

\tabletitle{lcl:base}{The boundaries $\mathcal B_{10}$ and $\mathcal B_{12}$, in addition
to \eqref{A1:common}.}
\begin{center}\smalltable
\begin{tabular}{@{}ccl@{}}
\toprule
Boundary & Starts & Alternatives\\
\midrule
$\mathcal B_{10}$ & $3,4$ & \txt{3201 40312} or \txt{3102 40321}\\
 & $5,6$ & \txt{503142 6024153} or \txt{514203 6053142}\\
 & $7,8,9$ & \txt{71604325 807162543 9081536274}\\
 &  & \txt{71526043 807162345 9081635274}\\
 &  & \txt{71523604 807162543 9081627435}\\
 &  & \txt{71604523 807152634 9081627435}\\
\midrule
$\mathcal B_{12}$ & $3,4$ & \txt{31 412} or \txt{312 41}\\
 & $5,6$ & \txt{5132 61423} or \txt{51423 6132}\\
 & $7,8$ & \txt{7162543 8153624} or \txt{7152634 8162453}\\
 & $9,10,11$ & \txt{918273564 A1729345 B1A2583746}\\
 &  & \txt{918273465 A17293854 B1A253746}\\
 &  & \txt{917283564 A185293746 B1A27345}\\
 &  & \txt{918253746 A172938564 B1A27345}\\
\bottomrule
\end{tabular}
\end{center}

For $0\le s\le5$ let $D_s$ be the set of the first $s$ entries of the list $2,3,4,6,8$. For
the pairs $(s,J)$ in \cref{lcl:ten} we define the boundary $\mathcal B_{10}(s,J)$ by
\eqref{A1:common} and the alternatives of the corresponding block of the table. It serves
to delete the edges from $0$ to $D_s$ and the edges in $J$. For the pairs $(Z,J)$ in
\cref{lcl:twelve}, where a set $Z$ of digits is written as a word, we define the boundary
$\mathcal B_{12}(Z,J)$ by \eqref{A1:common}, the alternatives of $\mathcal B_{12}$ at the
starts $3,4$, and the alternatives of the corresponding block. It serves to add the edges
from $0$ to $Z$ and to delete the edges in $J$. A dash in the column $J$ means
$J=\varnothing$. In every block an entry is chosen independently in each of the three
columns of words; there are two entries in the first two columns and four entries in the
last one. We also put $\mathcal B_{10}(0,\varnothing)=\mathcal B_{10}$ and
$\mathcal B_{12}(\varnothing,\varnothing)=\mathcal B_{12}$.

\tabletitle{lcl:ten}{The boundaries $\mathcal B_{10}(s,J)$, in addition to
\eqref{A1:common}.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$s$ & $J$ & $L_3,L_4$ & $L_5,L_6$ & $L_7,L_8,L_9$\\
\midrule
0 & $13$ & \txt{3021 402}
  & \txt{530142 6051423}
  & \txt{71604523 807152634 9081627435}\\
 &  & \txt{302 4021}
  & \txt{501423 6035142}
  & \txt{71523604 807162543 9081627435}\\
 & &
  &
  & \txt{71526043 807162345 9081635274}\\
 & &
  &
  & \txt{71604325 807162543 9081536274}\\
\addlinespace
0 & $24$ & \txt{3201 40312}
  & \txt{531402 61503}
  & \txt{70625143 806172354 9081743625}\\
 &  & \txt{3012 40231}
  & \txt{50413 615302}
  & \txt{70623514 806172543 9081743625}\\
 & &
  &
  & \txt{70625143 806174325 9081726354}\\
 & &
  &
  & \txt{70614325 806251743 9081726354}\\
\addlinespace
0 & $35$ & \txt{3201 40312}
  & \txt{514302 6052413}
  & \txt{7160423 807152634 908162745}\\
 &  & \txt{3012 40231}
  & \txt{502413 6034152}
  & \txt{71523604 80716243 908162745}\\
 & &
  &
  & \txt{71524063 807162345 90816274}\\
 & &
  &
  & \txt{71604325 807154263 90816274}\\
\addlinespace
0 & $13,24$ & \txt{301 402}
  & \txt{514032 6052143}
  & \txt{7152063 807162354 9081627435}\\
 &  & \txt{302 401}
  & \txt{504123 6034152}
  & \txt{71602354 80715263 9081627435}\\
 & &
  &
  & \txt{7160253 807162345 9081536274}\\
 & &
  &
  & \txt{71602345 80716253 9081536274}\\
\addlinespace
0 & $13,25$ & \txt{301 402}
  & \txt{503412 6024153}
  & \txt{71540623 80716324 9081627435}\\
 &  & \txt{302 401}
  & \txt{502143 6035142}
  & \txt{71532604 80716243 9081632745}\\
 & &
  &
  & \txt{7160423 807162345 9081536274}\\
 & &
  &
  & \txt{71604235 807451623 908172634}\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$s$ & $J$ & $L_3,L_4$ & $L_5,L_6$ & $L_7,L_8,L_9$\\
\midrule
1 & --- & \txt{301 40312}
  & \txt{51432 6042513}
  & \txt{71605243 807162354 9081472635}\\
 &  & \txt{3012 4031}
  & \txt{51423 6043152}
  & \txt{71605234 807162453 9081472635}\\
 & &
  &
  & \txt{71426053 807162345 9081635274}\\
 & &
  &
  & \txt{71432605 807162453 9081635274}\\
\addlinespace
1 & $13$ & \txt{301 412}
  & \txt{514032 605243}
  & \txt{71604523 807153624 9081627435}\\
 &  & \txt{3012 41}
  & \txt{50423 6034152}
  & \txt{71523604 807162453 9081627435}\\
 & &
  &
  & \txt{71604253 807162345 9081536274}\\
 & &
  &
  & \txt{71604325 807162453 9081536274}\\
\addlinespace
2 & --- & \txt{31 4012}
  & \txt{51432 6042513}
  & \txt{71605243 807162354 9081472635}\\
 &  & \txt{312 401}
  & \txt{51423 6043152}
  & \txt{71605234 807162453 9081472635}\\
 & &
  &
  & \txt{71426053 807162345 9081635274}\\
 & &
  &
  & \txt{71432605 807162453 9081635274}\\
\addlinespace
2 & $15$ & \txt{31 4012}
  & \txt{5342 6140523}
  & \txt{70614253 80623174 9081726345}\\
 &  & \txt{312 401}
  & \txt{50423 614352}
  & \txt{70625314 80617423 9081726345}\\
 & &
  &
  & \txt{70625413 806174235 908172634}\\
 & &
  &
  & \txt{70623145 806174253 908172634}\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$s$ & $J$ & $L_3,L_4$ & $L_5,L_6$ & $L_7,L_8,L_9$\\
\midrule
3 & --- & \txt{31 412}
  & \txt{5132 6051423}
  & \txt{71062543 807163524 9081627435}\\
 &  & \txt{312 41}
  & \txt{51423 605132}
  & \txt{71063524 807162543 9081627435}\\
 & &
  &
  & \txt{71062543 807162435 9081635274}\\
 & &
  &
  & \txt{71062435 807162543 9081635274}\\
\addlinespace
3 & $15$ & \txt{31 412}
  & \txt{54132 6105243}
  & \txt{706253 80617234 9081742635}\\
 &  & \txt{312 41}
  & \txt{501423 613452}
  & \txt{7062534 80617423 908172635}\\
 & &
  &
  & \txt{706253 806174235 908172634}\\
 & &
  &
  & \txt{706235 806174253 908172634}\\
\addlinespace
4 & --- & \txt{31 412}
  & \txt{54132 6105243}
  & \txt{715263 80715324 9081627435}\\
 &  & \txt{312 41}
  & \txt{501423 613452}
  & \txt{7153624 8071523 9081627435}\\
 & &
  &
  & \txt{715263 807162435 908153274}\\
 & &
  &
  & \txt{7162435 80715263 908153274}\\
\addlinespace
4 & $15$ & \txt{31 412}
  & \txt{50132 61423}
  & \txt{745263 807162534 908172435}\\
 &  & \txt{312 41}
  & \txt{501423 6132}
  & \txt{7162534 80745263 908172435}\\
 & &
  &
  & \txt{745263 807162435 908172534}\\
 & &
  &
  & \txt{743625 807162453 908172534}\\
\addlinespace
5 & --- & \txt{31 412}
  & \txt{54132 6105243}
  & \txt{715243 81536274 90716235}\\
 &  & \txt{312 41}
  & \txt{501423 613452}
  & \txt{7153624 8152743 90716235}\\
 & &
  &
  & \txt{7426153 8172635 90715234}\\
 & &
  &
  & \txt{716235 8152743 907153624}\\
\addlinespace
5 & $15$ & \txt{31 412}
  & \txt{50132 61423}
  & \txt{745263 8172534 907162435}\\
 &  & \txt{312 41}
  & \txt{501423 6132}
  & \txt{72534 81745263 907162435}\\
 & &
  &
  & \txt{745263 8172435 907162534}\\
 & &
  &
  & \txt{743625 8172453 907162534}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{lcl:twelve}{The boundaries $\mathcal B_{12}(Z,J)$, in addition to
\eqref{A1:common} and the alternatives \txt{31 412} and \txt{312 41} at the starts $3,4$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$Z$ & $J$ & $L_5,L_6$ & $L_7,L_8$ & $L_9,L_{10},L_{11}$\\
\midrule
67 & --- & \txt{5132 61423}
  & \txt{7261543 817063524}
  & \txt{918372654 A1706439285 B1A253746}\\
 &  & \txt{51423 6132}
  & \txt{7152634 816072453}
  & \txt{918372645 A173928564 B1A2534706}\\
 & &
  &
  & \txt{917283564 A185293746 B1A2607345}\\
 & &
  &
  & \txt{918253746 A172938564 B1A2607345}\\
\addlinespace
678 & --- & \txt{5132 61423}
  & \txt{7162543 806351724}
  & \txt{918562734 A1829370645 B1A25380746}\\
 &  & \txt{51423 6132}
  & \txt{7152634 806172453}
  & \txt{918372645 A1829356074 B1A25807346}\\
 & &
  &
  & \txt{918273564 A1807392546 B1A26074385}\\
 & &
  &
  & \txt{918273546 A1807392564 B1A26074385}\\
\addlinespace
678 & $17$ & \txt{5132 61423}
  & \txt{70615243 8062534}
  & \txt{918265374 A1807293645 B1A2738546}\\
 &  & \txt{51423 6132}
  & \txt{7062534 80615243}
  & \txt{918273645 A185629374 B1A27083546}\\
 & &
  &
  & \txt{918273654 A1807293546 B1A2647385}\\
 & &
  &
  & \txt{918273546 A1807293654 B1A2647385}\\
\addlinespace
6789 & --- & \txt{5132 61423}
  & \txt{7162543 806351724}
  & \txt{9182706534 A1837092645 B1A258093746}\\
 &  & \txt{51423 6132}
  & \txt{7152634 806172453}
  & \txt{9182706435 A1837092654 B1A258093746}\\
 & &
  &
  & \txt{9182537064 A1809273456 B1A264709385}\\
 & &
  &
  & \txt{9182543706 A1809273564 B1A264709385}\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$Z$ & $J$ & $L_5,L_6$ & $L_7,L_8$ & $L_9,L_{10},L_{11}$\\
\midrule
56789 & --- & \txt{5132 6051423}
  & \txt{7162543 805371624}
  & \txt{9182706354 A1809273465 B1A258390746}\\
 &  & \txt{51423 605132}
  & \txt{7162534 805426173}
  & \txt{9182706345 A1809273564 B1A258390746}\\
 & &
  &
  & \txt{9180725364 A1829073456 B1A274609385}\\
 & &
  &
  & \txt{9180725436 A1829073564 B1A274609385}\\
\addlinespace
56789 & $15$ & \txt{532 6052413}
  & \txt{71605243 80716234}
  & \txt{918273564 A1809263745 B1A270938546}\\
 &  & \txt{523 6053142}
  & \txt{71605234 80716243}
  & \txt{918273645 A1809265374 B1A270938546}\\
 & &
  &
  & \txt{918273654 A1809273546 B1A264709385}\\
 & &
  &
  & \txt{918273546 A1809273654 B1A264709385}\\
\addlinespace
456789 & --- & \txt{51432 6042513}
  & \txt{71605423 805261734}
  & \txt{9182653704 A1809274635 B1A270938546}\\
 &  & \txt{51423 6043152}
  & \txt{71605234 805426173}
  & \txt{9182704635 A1809265374 B1A270938546}\\
 & &
  &
  & \txt{9183562704 A1829073546 B1A274639085}\\
 & &
  &
  & \txt{9182704536 A1809273564 B1A264709385}\\
\addlinespace
456789 & $15$ & \txt{504132 60423}
  & \txt{7162543 805371624}
  & \txt{9182706354 A1809273465 B1A258390746}\\
 &  & \txt{50423 604132}
  & \txt{7162534 805426173}
  & \txt{9182706345 A1809273564 B1A258390746}\\
 & &
  &
  & \txt{9180725364 A1829073456 B1A274609385}\\
 & &
  &
  & \txt{9180725436 A1829073564 B1A274609385}\\
\bottomrule
\end{tabular}
\end{center}

The next lemma states that these sets are boundaries and compares their inventories.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:bound}
\begin{enumerate}
\item The set $\mathcal B_{10}$ and the sets $\mathcal B_{10}(s,J)$ of \cref{lcl:ten} are
$5$-boundaries, and
\[
  [\mathcal B_{10}(s,J)]=[\mathcal B_{10}]-2\sum_{x\in D_s}\langle0,x\rangle
    -2\sum_{e\in J}e .
\]
\item The set $\mathcal B_{12}$ and the sets $\mathcal B_{12}(Z,J)$ of \cref{lcl:twelve}
are $6$-boundaries, and
\[
  [\mathcal B_{12}(Z,J)]=[\mathcal B_{12}]+2\sum_{z\in Z}\langle0,z\rangle
    -2\sum_{e\in J}e .
\]
\item The inventories of $\mathcal B_{10}$ and $\mathcal B_{12}$ are those of
\cref{A1:inventories}, in which the row $i$ lists the greater letters $j$ of the pairs
$ij$ with $i<j$, each as often as the pair occurs.
\end{enumerate}
\end{lemma}

\tabletitle{A1:inventories}{The inventories of $\mathcal B_{10}$ and $\mathcal B_{12}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$i$ & $[\mathcal B_{10}]$ & $[\mathcal B_{12}]$\\
\midrule
0 & \txt{112233445667889} & \txt{1}\\
1 & \txt{2233445566778} & \txt{223344556677889AAB}\\
2 & \txt{334455667} & \txt{334455667789A}\\
3 & \txt{44556} & \txt{445567789}\\
4 & \txt{57} & \txt{55667}\\
5 &  & \txt{68}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
In every word of the three tables the first letter is the greatest one and no letter
occurs twice, which is property (i) of \cref{A1:boundary}. For property (iii), the words
of \eqref{A1:common} end at $0,1,0$ or at $0,0,1$. In every group of two starts
$2j+1,2j+2$ the words of the two alternatives end at $j,j+1$ and at $j+1,j$. In the last
group, with the starts $2j+1,2j+2,2j+3$, the last letters of the four alternatives are
\begin{equation}\label{A1:lastgroup}
  (j,j+1,j+2),\qquad(j+1,j,j+2),\qquad(j,j+2,j+1),\qquad(j+2,j,j+1),
\end{equation}
in some order. Here $j=3$ for the boundaries with ten words and $j=4$ for those with
twelve words. Thus each of $0,\ldots,j$ is the last letter of two words, and each of
$j+1$ and $j+2$ is the last letter of one word. With $\ell=j+2$ this is property (iii).

For property (iv), the two choices in \eqref{A1:common} differ by an exchange between
$0$ and $1$, and the two alternatives of a group of two starts differ by an exchange
between $j$ and $j+1$. These exchanges connect $0,1,2,3$ for $\ell=5$ and $0,1,2,3,4$ for
$\ell=6$. In \eqref{A1:lastgroup} the first and the third triple differ by an exchange
between $j+1$ and $j+2$, and so do the second and the fourth triple. The first and the
second triple differ by an exchange between $j$ and $j+1$, and the third and the fourth
one by an exchange between $j$ and $j+2$. So the exchanges at every choice connect
$j,j+1,j+2$ with each other, and $j=\ell-2$ is one of the vertices connected before.

For property (ii) and the assertions about the inventories, we count the pairs of
consecutive letters in every group. The two choices in \eqref{A1:common} have the
inventory $01+12$. All alternatives of a group have the same inventory, which is given in
\cref{A1:inv-ten,A1:inv-twelve}. In these tables the entry
$\mathsf w_0/\mathsf w_1/\mathsf w_2/\cdots$ means that $\mathsf w_i$ lists the greater
letters of the pairs with smaller letter $i$, with their multiplicities, and a dash stands
for the empty list. The first row of each table belongs to $\mathcal B_{10}$ and
$\mathcal B_{12}$. The two alternatives of $\mathcal B_{12}$ at the starts $3,4$ have the
inventory $13+12+14$. Adding $01+12$ to the first row of \cref{A1:inv-ten}, and
$01+2(12)+13+14$ to the first row of \cref{A1:inv-twelve}, gives
\cref{A1:inventories}. The sum of every other row differs from the sum of the first row
by exactly the multiples of pairs stated in (i) and (ii).
\end{proof}

\tabletitle{A1:inv-ten}{Inventories of the groups of $\mathcal B_{10}(s,J)$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$s$ & $J$ & $L_3,L_4$ & $L_5,L_6$ & $L_7,L_8,L_9$\\
\midrule
0 & --- & \txt{1234/23/3}
  & \txt{2356/3445/44/5}
  & \txt{467889/566778/355667/4456/57}\\
0 & $13$ & \txt{2234/2}
  & \txt{1356/445/344/5}
  & \txt{467889/566778/355667/4456/57}\\
0 & $24$ & \txt{1234/23/3}
  & \txt{2345/3456/-/5}
  & \txt{667889/456778/355667/4456/57}\\
0 & $35$ & \txt{1234/23/3}
  & \txt{2356/3445/45/4}
  & \txt{467889/566778/345667/46/57}\\
0 & $13,24$ & \txt{1234}
  & \txt{3456/2445/35/4}
  & \txt{267889/566778/35667/4556/57}\\
0 & $13,25$ & \txt{1234}
  & \txt{2356/2445/4/45}
  & \txt{467889/566778/334667/456/57}\\
1 & --- & \txt{1334/23}
  & \txt{46/3455/345/4}
  & \txt{567889/466778/345667/4556/57}\\
1 & $13$ & \txt{13/24}
  & \txt{3456/45/345/4}
  & \txt{467889/566778/345667/4556/57}\\
2 & --- & \txt{14/23}
  & \txt{46/3455/345/4}
  & \txt{567889/466778/345667/4556/57}\\
2 & $15$ & \txt{14/23}
  & \txt{45/46/345/45}
  & \txt{667889/346778/345667/456/57}\\
3 & --- & \txt{-/234}
  & \txt{56/3455/334}
  & \txt{167889/66778/455667/44556/57}\\
3 & $15$ & \txt{-/234}
  & \txt{15/346/345/4/5}
  & \txt{667889/6778/345667/4556/7}\\
4 & --- & \txt{-/234}
  & \txt{15/346/345/4/5}
  & \txt{7889/556778/345667/4556/7}\\
4 & $15$ & \txt{-/234}
  & \txt{15/346/334}
  & \txt{7889/6778/455667/44556/57}\\
5 & --- & \txt{-/234}
  & \txt{15/346/345/4/5}
  & \txt{79/556778/345667/4556/7}\\
5 & $15$ & \txt{-/234}
  & \txt{15/346/334}
  & \txt{79/6778/455667/44556/57}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{A1:inv-twelve}{Inventories of the groups of $\mathcal B_{12}(Z,J)$ after the
starts $3,4$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$Z$ & $J$ & $L_5,L_6$ & $L_7,L_8$ & $L_9,L_{10},L_{11}$\\
\midrule
--- & --- & \txt{-/3456/334}
  & \txt{-/5678/4566/456/5}
  & \txt{-/789AAB/57789A/457789/5667/68}\\
67 & --- & \txt{-/3456/334}
  & \txt{67/5678/4567/456/5}
  & \txt{67/789AAB/56789A/457789/5667/68}\\
678 & --- & \txt{-/3456/334}
  & \txt{68/5677/4567/456/5}
  & \txt{6778/889AAB/56789A/457789/5667/68}\\
678 & $17$ & \txt{-/3456/334}
  & \txt{6678/56/4556/445}
  & \txt{78/889AAB/67789A/567789/55667/68}\\
6789 & --- & \txt{-/3456/334}
  & \txt{68/5677/4567/456/5}
  & \txt{677899/889AAB/56789A/457789/5667/68}\\
56789 & --- & \txt{56/3455/334}
  & \txt{58/6677/4566/457/5}
  & \txt{677899/889AAB/57789A/456789/5667/68}\\
56789 & $15$ & \txt{56/34/345/5}
  & \txt{5678/6677/3456/44}
  & \txt{7899/889AAB/67789A/567789/55667/68}\\
456789 & --- & \txt{46/3455/345/4}
  & \txt{5568/6677/3456/47/5}
  & \txt{477899/889AAB/67789A/556789/5667/68}\\
456789 & $15$ & \txt{4456/34/334}
  & \txt{58/6677/4566/457/5}
  & \txt{677899/889AAB/57789A/456789/5667/68}\\
\bottomrule
\end{tabular}
\end{center}

For example, the row $s=2$, $J=\{15\}$ of \cref{A1:inv-ten} and the pairs $01+12$ have the
sum
\[
  \txt{11445667889/22334466778/334455667/44556/57},
\]
which is $[\mathcal B_{10}]-2(02)-2(03)-2(15)$.

\subhead{Rays on the integers}
We next construct the heads. They are obtained from a family of infinite words on the set
of all integers. For $k\in\mathbb Z$ and $h\ge1$ let $\mathsf a_k^h$ be the finite word
whose letters are $k$ increased by the successive entries of
\begin{equation}\label{A1:ray}
  0,-3,2,-2,\ \ldots,\ 2j,-2j-1,2j-1,-2j,\ \ldots,\ 2h,-2h-1,2h-1,-2h,
\end{equation}
where a block of four entries occurs for every $j$ with $2\le j\le h$; for $h=1$ the list
is $0,-3,2,-2$. Let $\mathsf a_k$ be the infinite word that begins with $\mathsf a_k^h$ for
every $h$. Let $\mathsf b_k^h$ and $\mathsf b_k$ be defined in the same way with all entries
of \eqref{A1:ray} multiplied by $-1$. We call $\mathsf a_k$ and $\mathsf b_k$ the
\emph{rays} with centre $k$, and we call the entries of the list the \emph{displacements}
of the letters. The displacements in $\mathsf a_k^h$ are distinct and form the set
\begin{equation}\label{A1:rayset}
  \{0\}\cup\{2,3,\ldots,2h\}\cup\{-2,-3,\ldots,-2h-1\}.
\end{equation}
Consecutive displacements never have the same sign.

The next lemma shows that the rays and the tails together contain every pair of integers
exactly twice. For a formal sum $F$ of pairs of integers, in which every pair has a finite
coefficient, let $F|_m$ be the sum of its terms $\langle i,j\rangle$ with
$0\le i,j\le m$. Let $\mathsf t_k=\langle k-1,k\rangle+\langle k,k+1\rangle
+2\langle k-1,k+1\rangle$ be the inventory of the two tails with centre $k$.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:reference}
For every $m\ge1$,
\[
  \sum_{k=0}^m\bigl([\mathsf a_k]+[\mathsf b_k]+\mathsf t_k\bigr)\big|_m
  =2\sum_{0\le i<j\le m}\langle i,j\rangle .
\]
\end{lemma}

\begin{proof}
We call $|i-j|$ the length of a pair $\langle i,j\rangle$. By \eqref{A1:ray} the first
three pairs of a ray have the lengths $3,5,4$. For $j\ge2$ the pair that enters the
$j$th block has the length $2j+(2j-2)=4j-2$, and the pairs inside the block have the
lengths $4j+1,4j,4j-1$. So every length $\lambda\ge3$ occurs on every ray exactly once, and
no smaller length occurs. The pair of length $\lambda$ on $\mathsf a_k$ is
$\langle k+c,k+c+\lambda\rangle$ with a number $c$ that depends only on $\lambda$. If $k$
runs through $\mathbb Z$, every pair of length $\lambda$ is obtained exactly once. The
same holds for the rays $\mathsf b_k$. The pairs of length one and two occur exactly twice
in the sums $\mathsf t_k$: the pair $\langle i,i+1\rangle$ occurs once in $\mathsf t_i$ and
once in $\mathsf t_{i+1}$, and $\langle i,i+2\rangle$ occurs twice in $\mathsf t_{i+1}$.
Hence every pair of integers occurs exactly twice in the sum over all $k\in\mathbb Z$.

In every pair on a ray with centre $k$ the displacements of the two letters do not have the
same sign, and one of them may be $0$, so $k$ lies in the closed interval between the two
letters. This is also true for the pairs in $\mathsf t_k$. A pair with both letters in
$\{0,\ldots,m\}$ therefore occurs only for centres $k$ in $\{0,\ldots,m\}$.
\end{proof}

\subhead{The heads}
For $i\ge10$ we define a word $\lambda_i$ that will be used as a head at $i^-$ with the
centre $k=\lfloor i/2\rfloor$. It is the reverse of a finite part of a ray, extended by a
few letters. We put
\begin{equation}\label{A1:tenlast}
  \lambda_{10}=(10,1,8,2,9,3,7,0,5),\qquad
  \lambda_{11}=(11,1,9,0,10,2,7,3,8,5).
\end{equation}
For $i\ge12$ let $H$ be the greatest multiple of $4$ that is at most $i$. We use the
letters
\begin{equation}\label{A1:letters}
  X=H-5,\qquad (P,Q,R,S,T,U,V,W)=(H-4,H-3,\ldots,H+3)
\end{equation}
as names of vertices, so that $i$ is one of $T,U,V,W$, and we put
\begin{equation}\label{A1:heads}
\begin{aligned}
  \lambda_T&=T,0,S,1,Q,2,R,(\mathsf a_k^{h})^{-1}
    &&\text{with }k=\tfrac H2,\ h=\tfrac{k-4}2,\\
  \lambda_U&=U,0,T,1,R,3,S,2,(\mathsf b_k^{h})^{-1}
    &&\text{with }k=\tfrac H2,\ h=\tfrac{k-4}2,\\
  \lambda_V&=V,1,T,2,U,3,R,0,S,(\mathsf a_k^{h})^{-1}
    &&\text{with }k=\tfrac H2+1,\ h=\tfrac{k-5}2,\\
  \lambda_W&=W,1,U,0,V,2,(\mathsf b_k^{h})^{-1}
    &&\text{with }k=\tfrac H2+1,\ h=\tfrac{k-3}2.
\end{aligned}
\end{equation}
Since $H/2$ is even and at least $6$, the numbers $h$ are integers and at least $1$. The
letters $X,P,\ldots,W$ depend on $H$; the group of four starts $T^-,U^-,V^-,W^-$ is called
the \emph{group} of $H$. The following lemma shows that these words are heads.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:headlemma}
Let $i\ge10$ and $k=\lfloor i/2\rfloor$. The word $\lambda_i$ begins with $i$, ends with
$k$, and its letters are the elements of $\{0,1,\ldots,i\}\setminus\{k-1,k+1\}$, each
once. For $i\ge12$ it begins with the word of \cref{lcl:prefixes}.
\end{lemma}

\tabletitle{lcl:prefixes}{Initial segments of the heads $\lambda_i$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$i$ & $H=12$ & $H\ge16$\\
\midrule
$T$ & \txt{T0S1Q2R4P} & \txt{T0S1Q2R4X3P}\\
$U$ & \txt{U0T1R3S2P4Q} & \txt{U0T1R3S2P5Q4}\\
$V$ & \txt{V1T2U3R0S5Q4} & \txt{V1T2U3R0S5P4Q}\\
$W$ & \txt{W1U0V2S4T3Q} & \txt{W1U0V2S4T3Q}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
For $i\in\{10,11\}$ the assertion is read off from \eqref{A1:tenlast}, with $k=5$. Let
$i\ge12$. By \eqref{A1:rayset} the letters of the ray part in \eqref{A1:heads} are $k$ and
the elements of the following two intervals.
\begin{center}\smalltable
\begin{tabular}{@{}cccccl@{}}
\toprule
$i$ & $k$ & $2h$ & Below $k$ & Above $k$ & Remaining letters\\
\midrule
$T$ & $H/2$ & $k-4$ & $[3,k-2]$ & $[k+2,2k-4]$ & $0,1,2,2k-3,\ldots,2k$\\
$U$ & $H/2$ & $k-4$ & $[4,k-2]$ & $[k+2,2k-3]$ & $0,1,2,3,2k-2,\ldots,2k+1$\\
$V$ & $H/2+1$ & $k-5$ & $[4,k-2]$ & $[k+2,2k-5]$ & $0,1,2,3,2k-4,\ldots,2k$\\
$W$ & $H/2+1$ & $k-3$ & $[3,k-2]$ & $[k+2,2k-2]$ & $0,1,2,2k-1,2k,2k+1$\\
\bottomrule
\end{tabular}
\end{center}
In the first two rows $H=2k$, so that $Q,R,S,T,U$ are the numbers $2k-3,\ldots,2k+1$. In the
last two rows $H=2k-2$, so that $R,S,T,U,V,W$ are the numbers $2k-4,\ldots,2k+1$. Hence the
last column consists of exactly the letters that precede the ray part in \eqref{A1:heads},
each of which occurs once there. Together with $k$ and the two intervals these are all
elements of $\{0,\ldots,i\}$ except $k-1$ and $k+1$. The word ends with $k$, the first
letter of the ray.

The initial segments follow from \eqref{A1:ray}. For $h\ge2$ the word
$(\mathsf a_k^h)^{-1}$ begins with the letters of displacement $-2h,2h-1,-2h-1,2h$, and
$(\mathsf b_k^h)^{-1}$ begins with those of displacement $2h,-2h+1,2h+1,-2h,2h-2$. For
$h=1$ the words are $k-2,k+2,k-3,k$ and $k+2,k-2,k+3,k$. The values of $k$ and $h$ in
\eqref{A1:heads} give the table; $h=1$ occurs exactly for $H=12$ and $i\in\{T,U,V\}$.
\end{proof}

We now compare the inventory of $\lambda_i$ with the ray from which it is taken. Let
$\mathsf r_i=\mathsf a_k$ if $i$ is even and $\mathsf r_i=\mathsf b_k$ if $i$ is odd, where
$k=\lfloor i/2\rfloor$. For a formal sum $F$ as above, let $F|_\infty$ be the sum of its
terms whose two letters are non-negative. The difference
\[
  \Delta_i=[\lambda_i]-[\mathsf r_i]|_\infty
\]
is given by the next lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:delta}
For $H\ge12$ and the letters \eqref{A1:letters} the differences are
\begin{align*}
  \Delta_T&=0T+1S+2R-1R-2T-0V,\\
  \Delta_U&=0T+1R-0R-1U,\\
  \Delta_V&=1V+2T+2U+0R+0S-2S-2R-0U-0T-1W,\\
  \Delta_W&=1W+1U+0U+0V+2S-1S-1V-2U-0W-\langle0,H+4\rangle,
\end{align*}
and their sum is
\begin{equation}\label{A1:telescope}
  \Delta_T+\Delta_U+\Delta_V+\Delta_W
  =\langle0,H-1\rangle+\langle0,H\rangle-\langle0,H+3\rangle-\langle0,H+4\rangle .
\end{equation}
Moreover, with
\begin{equation}\label{A1:smalldelta}
  \delta=05+07+19+28+\langle0,10\rangle-08-17-25 ,
\end{equation}
we have
\begin{equation}\label{A1:deltaten}
\begin{aligned}
  \Delta_{10}&=\delta+\langle1,10\rangle+17+29-09-19-27-\langle0,10\rangle
    -\langle1,11\rangle,\\
  \Delta_{10}+\Delta_{11}&=\delta-\langle0,11\rangle-\langle0,12\rangle .
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $i\ge12$. The ray part of $\lambda_i$ is the reverse of an initial
segment of $\mathsf r_i$, and reversal preserves its inventory. We list the pairs
with non-negative letters in the rest of $\mathsf r_i$, including the pair that
leaves this segment. By \eqref{A1:ray}, in the forward direction of the ray the
segment ends at the letter in the second column of the following table and the
ray continues with the letters in the third column.
\begin{center}\smalltable
\begin{tabular}{@{}ccll@{}}
\toprule
$i$ & Last & Next letters & Next displacements\\
\midrule
$T$ & $4$ & $R,1,Q,2,T,-1,S,0,V,-3$
  & $k-2,1-k,k-3,2-k,k,-k-1,k-1,-k,k+2,-k-3$\\
$U$ & $P$ & $2,S,3,R,0,U,1,T,-2$
  & $2-k,k-1,3-k,k-2,-k,k+1,1-k,k,-k-2$\\
$V$ & $5$ & $S,2,R,3,U,0,T,1,W,-2$
  & $k-3,2-k,k-4,3-k,k-1,-k,k-2,1-k,k+1,-k-2$\\
$W$ & $S$ & $1,V,2,U,-1,H+4,0,W,-3$
  & $1-k,k,2-k,k-1,-k-1,k+2,-k,k+1,-k-3$\\
\bottomrule
\end{tabular}
\end{center}
After the last letter in the third column every pair of $\mathsf r_i$ contains a negative
letter: every pair contains a letter of negative displacement, and every negative
displacement after this point is smaller than $-k$. Hence $\Delta_i$ is the
difference of the two sums in the next table, where the first one consists of the pairs of
$\lambda_i$ before its ray part, including the pair that enters this part.
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$i$ & Pairs of $\lambda_i$ & Pairs of $\mathsf r_i$\\
\midrule
$T$ & $0T+0S+1S+1Q+2Q+2R+4R$ & $4R+1R+1Q+2Q+2T+0S+0V$\\
$U$ & $0U+0T+1T+1R+3R+3S+2S+2P$ & $2P+2S+3S+3R+0R+0U+1U+1T$\\
$V$ & $1V+1T+2T+2U+3U+3R+0R+0S+5S$ & $5S+2S+2R+3R+3U+0U+0T+1T+1W$\\
$W$ & $1W+1U+0U+0V+2V+2S$ & $1S+1V+2V+2U+\langle0,H+4\rangle+0W$\\
\bottomrule
\end{tabular}
\end{center}
This gives the four formulas. In their sum all pairs that contain $1$ or $2$ cancel, and of
the pairs that contain $0$ there remain $0S+0T-0W-\langle0,H+4\rangle$, which is
\eqref{A1:telescope}.

For $i=10,11$ the rays with centre $5$ begin with
\[
  \mathsf a_5=5,2,7,3,9,0,8,1,11,-2,\ldots,\qquad
  \mathsf b_5=5,8,3,7,1,10,2,9,-1,12,0,11,-3,\ldots,
\]
and all later pairs contain a negative letter for the same reason. With \eqref{A1:tenlast}
this gives
\begin{align*}
  \Delta_{10}&=\bigl(\langle1,10\rangle+18+28+29+39+37+07+05\bigr)\\
  &\quad-\bigl(25+27+37+39+09+08+18+\langle1,11\rangle\bigr),\\
  \Delta_{11}&=\bigl(\langle1,11\rangle+19+09+\langle0,10\rangle+\langle2,10\rangle
    +27+37+38+58\bigr)\\
  &\quad-\bigl(58+38+37+17+\langle1,10\rangle+\langle2,10\rangle+29
    +\langle0,12\rangle+\langle0,11\rangle\bigr),
\end{align*}
and \eqref{A1:deltaten} follows.
\end{proof}

The heads replace the rays whose centres are at least $5$. The rays with the centres
$0,\ldots,4$ are replaced by the boundary $\mathcal B_{10}$, whose inventory is compared
with them in the next lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:lowcentres}
We have
\[
  [\mathcal B_{10}]=\sum_{k=0}^4\bigl([\mathsf a_k]+[\mathsf b_k]+\mathsf t_k\bigr)
    \big|_\infty-\delta .
\]
\end{lemma}

\begin{proof}
The following table lists all pairs with non-negative letters on the rays with centre
$k\le4$. After these pairs, every further pair of the ray contains a letter whose
displacement is smaller than $-k$.
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$k$ & Pairs of $\mathsf a_k$ & Pairs of $\mathsf b_k$\\
\midrule
0 & --- & $03$\\
1 & --- & $14$\\
2 & $04,06$ & $25,05,04$\\
3 & $03,05,15,17$ & $36,16,15,08,07$\\
4 & $14,16,26,28,07,\langle0,10\rangle$ & $47,27,26,06,09,19,18$\\
\bottomrule
\end{tabular}
\end{center}
The sum of the inventories $\mathsf t_k$ for $0\le k\le4$ contains the pairs
$01,12,23,34,02,13,24,35$ twice each, the pair $45$ once, and otherwise only pairs with a
negative letter. In the notation of \cref{A1:inv-ten} the sum of all these pairs is
\[
  \txt{1122334455667789A/2233445566789/334456678/44556/57}.
\]
Subtracting $\delta$ removes $05,07,19,28,\langle0,10\rangle$ and
adds $08,17,25$, which gives the first column of \cref{A1:inventories}.
\end{proof}

\subhead{The complete graph without one edge}
Let $m\ge10$. For $10\le i\le m$ we use $\lambda_i$ as a head at $i^-$, and its reflection
as a head at $\bar i^+$. By \cref{A1:headlemma} the former has the centre
$\lfloor i/2\rfloor$ and the latter has the centre $m-\lfloor i/2\rfloor$. Every integer $k$
with $5\le k\le m-5$ is the centre of exactly two of these heads:
\begin{equation}\label{A1:centres}
\begin{array}{ll}
  \lambda_{2k}\text{ and }\lambda_{2k+1}\text{ at }(2k)^-,(2k+1)^-&\text{if }2k<m,\\
  \text{the reflections of }\lambda_{2\bar k}\text{ and }\lambda_{2\bar k+1}
    &\text{if }2k>m,\\
  \lambda_m\text{ and its reflection at }m^-,0^+&\text{if }2k=m.
\end{array}
\end{equation}
Consider the families of \cref{A1:assemble} with $\ell=5$, these heads,
$\mathcal B=\mathcal B'=\mathcal B_{10}$ and $Q=\varnothing$. Their inventory is almost the
required one. To describe the difference we write
\[
  e_{ij}=\langle i,\bar j\rangle=\langle i,m-j\rangle ,
\]
and we let $F^{\mathsf T}$ be the sum obtained from a sum $F$ by replacing every term
$e_{ij}$ by $e_{ji}$. Since the reflection of $e_{ij}$ is $\langle m-i,j\rangle=e_{ji}$,
the reflection of a formal sum $F$ of pairs in $\{0,\ldots,m\}$ is $F^{\mathsf T}$. The
next lemma computes the inventory of these families.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:gamma}
Let $m\ge10$. The families of \cref{A1:assemble} with $\ell=5$, the boundaries
$\mathcal B=\mathcal B'=\mathcal B_{10}$, the set $Q=\varnothing$ and the heads
\eqref{A1:centres} have the inventory
\[
  2\sum_{0\le i<j\le m}\langle i,j\rangle+\Gamma+\Gamma^{\mathsf T},
\]
where $\Gamma$ depends on $m$ modulo $4$ as follows.
\begin{center}\smalltable
\begin{tabular}{@{}cl@{}}
\toprule
$m\bmod4$ & $\Gamma$\\
\midrule
0 & $e_{11}+e_{22}-e_{01}-e_{12}-e_{20}$\\
1 & $e_{01}+e_{12}+e_{23}-e_{02}-e_{03}-e_{10}-e_{21}$\\
2 & $e_{10}+e_{13}+e_{21}-e_{00}-e_{01}-e_{11}-e_{23}$\\
3 & $-e_{00}$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
Put $\Gamma=\sum_{i=10}^m\Delta_i|_m-\delta$. We first show that this sum has the required
property and then compute it.

Consider the reference sum of \cref{A1:reference}. By \cref{A1:lowcentres} the part of it
that belongs to the centres $0,\ldots,4$ is $[\mathcal B_{10}]+\delta$, since all letters
that occur there are at most $10\le m$. Reflection maps the displacement $x$ to $-x$,
hence it
maps $\mathsf a_k,\mathsf b_k,\mathsf t_k$ to
$\mathsf b_{\bar k},\mathsf a_{\bar k},\mathsf t_{\bar k}$. So the centres
$m-4,\ldots,m$ contribute the reflection of $[\mathcal B_{10}]+\delta$. The contribution of
the tails with the centres $5,\ldots,m-5$ is the same in the reference sum and in our
families. For $2k<m$ the rays $\mathsf a_k$ and $\mathsf b_k$ are $\mathsf r_{2k}$ and
$\mathsf r_{2k+1}$, for $2k>m$ they are the reflections of $\mathsf r_{2\bar k+1}$ and
$\mathsf r_{2\bar k}$, and for $2k=m$ they are $\mathsf r_m$ and its reflection. All
letters of $\lambda_i$ lie in $\{0,\ldots,m\}$, so
$[\lambda_i]=[\mathsf r_i]|_m+\Delta_i|_m$ for $10\le i\le m$. Therefore the inventory of
our families exceeds the reference sum by $\Gamma$ and its reflection.

It remains to compute $\Gamma$. Let first $m\ge12$ and let $H$ be the greatest multiple of
$4$ with $H\le m$. By \eqref{A1:deltaten} and \eqref{A1:telescope}, applied to
$12,16,\ldots,H-4$, we have
\[
  \sum_{i=10}^{H-1}\Delta_i-\delta=-\langle0,H-1\rangle-\langle0,H\rangle=-0S-0T .
\]
We add $\Delta_i$ for $H\le i\le m$ and omit the pairs that contain a letter greater than
$m$. By \cref{A1:delta} the result is
\[
\begin{array}{ll}
  1S+2R-0S-1R-2T&\text{if }m=T,\\
  0T+1S+2R-0S-0R-1U-2T&\text{if }m=U,\\
  1S+1V+2U-0U-0V-1U-2S&\text{if }m=V,\\
  -0W&\text{if }m=W.
\end{array}
\]
The letters $T,S,R$ are $\bar0,\bar1,\bar2$ in the first line, $U,T,S,R$ are
$\bar0,\bar1,\bar2,\bar3$ in the second line, $V,U,T,S$ are
$\bar0,\bar1,\bar2,\bar3$ in the third line, and $W=\bar0$ in the fourth line. For
example, $1V=e_{10}$ and $2U=e_{21}$ in the third line. This gives the table.

For $m=11$ the second line of \eqref{A1:deltaten} gives
$\Gamma=-\langle0,11\rangle=-e_{00}$. For $m=10$ its first line gives
\[
  \Gamma=\langle1,10\rangle+17+29-09-19-27-\langle0,10\rangle
  =e_{10}+e_{13}+e_{21}-e_{01}-e_{11}-e_{23}-e_{00},
\]
as stated for the residue $2$.
\end{proof}

We now remove the pairs of $\Gamma+\Gamma^{\mathsf T}$ by changing the prefixes of the arms
at $m^-$ and $0^+$. For the prefixes in the following tables we use the names
\begin{equation}\label{A1:central-letters}
  (M,A,B,C,D,E,F)=(m,m-1,\ldots,m-6)=(\bar0,\bar1,\ldots,\bar6) .
\end{equation}
Let $\lambda_m^*$ be the word obtained from $\lambda_m$ by the replacement in
\cref{A1:phi}, and let $\Phi=[\lambda_m^*]-[\lambda_m]$.

\tabletitle{A1:phi}{The replacement at $m^-$ for the complete graph without the edge
$0m$.}
\begin{center}\smalltable
\begin{tabular}{@{}clll@{}}
\toprule
$m\bmod4$ & Old prefix & New prefix & $\Phi$\\
\midrule
0 & \txt{M0A1C2B} & \txt{M1C2A0B} & $e_{02}+e_{10}+e_{21}-e_{00}-e_{11}-e_{22}$\\
1 & \txt{M0A1C3B} & \txt{M3C1A0B} & $e_{02}+e_{30}-e_{00}-e_{32}$\\
2 & \txt{M1B2A3} & \txt{M1A2B3} & $e_{11}+e_{32}-e_{12}-e_{31}$\\
3 & --- & --- & $0$\\
\bottomrule
\end{tabular}
\end{center}

The next lemma proves \cref{A1:near} and records two properties of the arms for later use.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:Nsystems}
Let $m\ge10$. Consider the families of \cref{A1:assemble} with $\ell=5$, the boundaries
$\mathcal B=\mathcal B'=\mathcal B_{10}$, the set $Q=\varnothing$ and the heads of
\eqref{A1:centres}, where $\lambda_m$ and its reflection are replaced by $\lambda_m^*$ and
the reflection of $\lambda_m^*$. They form a flexible set $\mathfrak N_m$ of systems on the
natural order of the complete graph on $\{0,\ldots,m\}$ without the edge $0m$. In every
member of $\mathfrak N_m$ the arm $R_0$ contains all vertices, and the terminal matching
pairs $0^-$ with $1^-$ or $2^-$.
\end{lemma}

\begin{proof}
The old prefix in \cref{A1:phi} is an initial segment of $\lambda_m$, by
\cref{lcl:prefixes} with $m=T,U,V$ for the residues $0,1,2$ and by \eqref{A1:tenlast} for
$m=10$. The new prefix has the same first and last letter and the same set of letters.
Hence $\lambda_m^*$ is a head with the same centre and the same letters as $\lambda_m$.
The same holds for the two reflected heads. The values of $\Phi$ are obtained by counting the pairs in the two
prefixes. For example, for the residue $1$ the old prefix has the pairs
$e_{00},e_{01},e_{11},e_{13},e_{33},e_{32}$ and the new one has the pairs
$e_{30},e_{33},e_{13},e_{11},e_{01},e_{02}$.
By \cref{A1:gamma} the inventory of the new families is
$2\sum_{i<j}\langle i,j\rangle+(\Gamma+\Phi)+(\Gamma+\Phi)^{\mathsf T}$. The tables for
$\Gamma$ and $\Phi$ give
\[
  \Gamma+\Phi+e_{00}=
  \begin{cases}
  (e_{10}-e_{01})+(e_{21}-e_{12})+(e_{02}-e_{20})&\text{if }m\equiv0,\\
  (e_{01}-e_{10})+(e_{12}-e_{21})+(e_{23}-e_{32})+(e_{30}-e_{03})&\text{if }m\equiv1,\\
  (e_{10}-e_{01})+(e_{21}-e_{12})+(e_{13}-e_{31})+(e_{32}-e_{23})&\text{if }m\equiv2,\\
  0&\text{if }m\equiv3
  \end{cases}
\]
modulo $4$. The right-hand side changes its sign under the map $F\mapsto F^{\mathsf T}$,
and therefore
\begin{equation}\label{lcl:central}
  \Gamma+\Gamma^{\mathsf T}+\Phi+\Phi^{\mathsf T}=-2e_{00}=-2\langle0,m\rangle .
\end{equation}
The inventory thus contains every pair except $0m$ exactly twice, and it does not contain
$0m$. By \cref{A1:assemble} the families form a flexible set of systems.

The arm $R_0$ consists of the reflection of $\lambda_m^*$ and a tail. By
\cref{A1:headlemma} the head contains all vertices except the two neighbours of its centre
in the order, and these are the two further letters of the tail. By \eqref{A1:common} the
arm at $0^-$ and one of the arms at $1^-$ and $2^-$ end at $0$.
\end{proof}

\begin{proof}[Proof of \cref{A1:near}]
This is contained in \cref{A1:Nsystems}.
\end{proof}

\subhead{The complete graph with a leaf}
Let $m\ge12$. We construct systems on the graph $\Lambda_m$, in which $1,\ldots,m$ form a
complete graph and $0$ has the only neighbour $1$. We start from the families of
\cref{A1:gamma}, that is, from the heads before the replacement of $\lambda_m$ by
$\lambda_m^*$. The first twelve negative arms are replaced by $\mathcal B_{12}$, and the
heads at the starts $i^-$ with $i\ge12$ are changed as follows. For
$12\le i\le m$ let $\mu_i$ be the word obtained from $\lambda_i$ by replacing its prefix
according to \cref{lcl:leaf}. Here the letters \eqref{A1:letters} belong to the group of
$H=4\lfloor i/4\rfloor$, and the group of $4\lfloor m/4\rfloor$ may be incomplete.

\tabletitle{lcl:leaf}{Prefixes of the heads $\mu_i$. The last column lists the letters of
$\lambda_i$ that are omitted.}
\begin{center}\smalltable
\begin{tabular}{@{}cllllc@{}}
\toprule
 & \multicolumn{2}{c}{$H=12$} & \multicolumn{2}{c}{$H\ge16$} & \\
$i$ & Old & New & Old & New & Omitted\\
\midrule
$T$ & \txt{T0S1Q2R4P} & \txt{T1S2Q4P} & \txt{T0S1Q2R4X3P} & \txt{T1Q2S3X4P} & $0,R$\\
$U$ & \txt{U0T1R3S2P4Q} & \txt{U2P4R3T1Q} & \txt{U0T1R3S2P} & \txt{U1T2R3P} & $0,S$\\
$V$ & \txt{V1T2U3R0S} & \txt{V1U3R2S} & \txt{V1T2U3R0S5P4Q} & \txt{V1S5P2U3R4Q} & $0,T$\\
$W$ & \txt{W1U0V2S4T3Q} & \txt{W1V2T4S3Q} & \txt{W1U0V2S4T3Q} & \txt{W1V2S4T3Q} & $0,U$\\
\bottomrule
\end{tabular}
\end{center}

At the positive starts $j^+$ with $0\le j\le m-10$ we use the word $\rho_j$, which is the
reflection of $\lambda_{m-j}$, except for the replacements in \cref{A1:positive}. In that
table and in the next one $r$ denotes the residue of $m$ modulo $4$ if $m\ge15$, and
$r=m$ if $12\le m\le14$. The letters are those of \eqref{A1:central-letters}.

\tabletitle{A1:positive}{Replacements at the first positive starts for $\Lambda_m$.}
\begin{center}\smalltable
\begin{tabular}{@{}ccll@{}}
\toprule
$r$ & Start & Old prefix & New prefix\\
\midrule
0 & $0^+$ & \txt{0M1A3B2D} & \txt{01M2B3D}\\
 & $1^+$ & \txt{1A3M2B5D4} & \txt{1A3M2D5B4}\\
1 & $0^+$ & \txt{0M1A3C2B5E4D7} & \txt{01B5E2M3C4D7}\\
 & $1^+$ & \txt{1M2A4B3D6} & \txt{1M4A2B3D6}\\
 & $2^+$ & \txt{2A4M3B6} & \txt{2M3A4B6}\\
2 & $0^+$ & \txt{0A2B1C4M3} & \txt{01M2B4C3}\\
 & $1^+$ & \txt{1M2A4C3B6} & \txt{1A2C4M3B6}\\
 & $2^+$ & \txt{2M3A5B4} & \txt{2M3B5A4}\\
3 & $0^+$ & \txt{0A2M1B4} & \txt{01M2B4}\\
 & $1^+$ & \txt{1A3B2} & \txt{1B3A2}\\
\midrule
12 & $0^+$ & \txt{0M1A3B2D4C6} & \txt{01M2D4B3C6}\\
 & $1^+$ & \txt{1A3M2B5C47} & \txt{1C5M2A3B47}\\
 & $2^+$ & \txt{2A4B3C5M7} & \txt{2B5C4A3M7}\\
13 & $0^+$ & \txt{0M1A3} & \txt{01M3}\\
14 & $0^+$ & \txt{0A2B1C4M3} & \txt{01M2B4C3}\\
 & $1^+$ & \txt{1M2A4C3B6} & \txt{1A4C3M2B6}\\
 & $2^+$ & \txt{2M3A5B4} & \txt{2A5B3M4}\\
\bottomrule
\end{tabular}
\end{center}

The following lemma gives the second basic set of systems.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:Lsystems}
Let $m\ge12$. Consider the families of \cref{A1:assemble} with $\ell=6$, the boundaries
$\mathcal B=\mathcal B_{12}$ and $\mathcal B'=\mathcal B_{10}$, the set $Q=\varnothing$,
the heads $\mu_i$ at $i^-$ for $12\le i\le m$ and the heads $\rho_j$ at $j^+$ for
$0\le j\le m-10$. They form a flexible set $\mathfrak L_m$ of systems on the natural order
of $\Lambda_m$. In every member of $\mathfrak L_m$ the arm $R_0$ begins with $0,1$, contains
$m$ and does not contain $m-1$, the arm $R_1$ is non-trivial, and $L_m$ does not contain
$0$.
\end{lemma}

\begin{proof}
\case{Heads}
The old prefixes in \cref{lcl:leaf} are initial segments of the words in
\cref{lcl:prefixes}. Those in \cref{A1:positive} are the reflections of initial segments of
$\lambda_m,\lambda_{m-1},\lambda_{m-2}$, by \cref{lcl:prefixes} and, for $m=12$ and the
starts $1^+,2^+$, by \eqref{A1:tenlast}. For $m=12$ and $0^+$, and for $r=1$ and $0^+$, the
prefix is longer than the segment in \cref{lcl:prefixes}. In the first case we use
$\lambda_{12}=(12,0,11,1,9,2,10,4,8,3,6)$. In the second case $m=U$ and $H\ge16$, and the
segment \txt{U0T1R3S2P5Q4} of $\lambda_U$ is followed by the letter of displacement
$2h-2=k-6$, which is $2k-6=m-7$; its reflection is $7$.

In every row of the two tables the new prefix has the same first and last letter as the old
one, and its letters are letters of the old prefix. The letters omitted by $\mu_i$ are
listed in \cref{lcl:leaf}. The new prefixes at $0^+$ omit exactly $A=m-1$, and the other
prefixes in \cref{A1:positive} omit no letter. The words after the
junctions are unchanged, so $\mu_i$ and $\rho_j$ are heads with the same centres as
$\lambda_i$ and the
reflection of $\lambda_{m-j}$. For every $k$ with $6\le k\le m-5$ the two heads with
centre $k$ are at the starts given in \eqref{A1:centres}; the two heads at $10^-$ and
$11^-$ with centre $5$ are no longer used. Thus the hypotheses of \cref{A1:assemble} on
the starts are satisfied, and it remains to compute the inventory. By \cref{A1:gamma} the
families from which we started have the inventory
$2\sum_{i<j}\langle i,j\rangle+\Gamma+\Gamma^{\mathsf T}$. We determine the change at the
negative starts and the change at the positive starts.

\case{The first twelve negative starts}
The boundary $\mathcal B_{12}$ replaces $\mathcal B_{10}$, the heads
$\lambda_{10},\lambda_{11}$ and the two tails with centre $5$. In the notation of
\cref{A1:inv-ten} we have
\begin{align*}
  &[\mathcal B_{10}]+[\lambda_{10}]+[\lambda_{11}]+\mathsf t_5\\
  &\qquad=\txt{112233445566778899A/223344556677889AB/}\\
  &\qquad\phantom{{}={}}\txt{334455667789A/445567789/55667/68},\\
  &[\mathcal B_{12}]=\txt{1/223344556677889AAB/334455667789A/445567789/55667/68}.
\end{align*}
Hence the change is
\begin{equation}\label{A1:changetwelve}
  -01-2\sum_{j=2}^9\langle0,j\rangle-\langle0,10\rangle+\langle1,10\rangle .
\end{equation}

\case{A complete group}
Let $H\ge12$ be a multiple of $4$ with $H+3\le m$. Every pair of consecutive letters in
the prefixes of \cref{lcl:leaf} consists of one letter in $\{0,\ldots,5\}$ and one letter
in $\{X,P,\ldots,W\}$. The following table lists, for each letter in $\{0,\ldots,5\}$, its
neighbours in the four old prefixes and in the four new prefixes, with multiplicities.
\begin{center}\smalltable
\begin{tabular}{@{}cllll@{}}
\toprule
 & \multicolumn{2}{c}{$H=12$} & \multicolumn{2}{c}{$H\ge16$}\\
Letter & Old & New & Old & New\\
\midrule
0 & \txt{RSSTTUUV} & --- & \txt{RSSTTUUV} & ---\\
1 & \txt{QRSTTUVW} & \txt{QSTTUVVW} & \txt{QRSTTUVW} & \txt{QSTTUVVW}\\
2 & \txt{PQRSSTUV} & \txt{PQRSSTUV} & \txt{PQRSSTUV} & \txt{PQRSSTUV}\\
3 & \txt{QRRSTU} & \txt{QRRSTU} & \txt{XPQRRSTU} & \txt{XPQRRSTU}\\
4 & \txt{PPQRST} & \txt{PPQRST} & \txt{XPQRST} & \txt{XPQRST}\\
5 & --- & --- & \txt{PS} & \txt{PS}\\
\bottomrule
\end{tabular}
\end{center}
So the group changes the inventory by
\begin{equation}\label{A1:groupchange}
  -0R-1R-2(0S+0T+0U)-0V+1V .
\end{equation}
Here $R=H-2$ and $V=H+2$, and $V$ is the letter $R$ of the next group. By
\eqref{A1:changetwelve} and induction on $H$ the total change at the negative starts up to
and including the group of $H$ is
\begin{equation}\label{A1:leftchange}
  -01-2\sum_{j=2}^{H+1}\langle0,j\rangle-\langle0,H+2\rangle+\langle1,H+2\rangle .
\end{equation}

\case{The last group}
Let $H=4\lfloor m/4\rfloor$. Define $K_L$ by the condition that the total change at the
negative starts is
\[
  -01-2\sum_{j=2}^{m-1}\langle0,j\rangle+K_L .
\]
By \eqref{A1:leftchange} for the preceding group, or by \eqref{A1:changetwelve} if $H=12$,
\begin{equation}\label{A1:KLformula}
  K_L=0R+1R+2\sum_{j=H-1}^{m-1}\langle0,j\rangle
    +\sum_{i=H}^m\bigl([\mu_i]-[\lambda_i]\bigr),
\end{equation}
where $R=H-2$. Let $01+K_R$ be the total change at the positive starts, that is, the sum of
the inventories of the new prefixes in \cref{A1:positive} minus that of the old ones. The
values of $K_L$ and $K_R$ are given in \cref{A1:K}, where an entry $ij$ stands for $e_{ij}$.

\tabletitle{A1:K}{The sums $K_L$ and $K_R$. Each of them is the sum of the added terms minus
the sum of the removed terms.}
\begin{center}\smalltable
\begin{tabular}{@{}cllll@{}}
\toprule
 & \multicolumn{2}{c}{$K_L$} & \multicolumn{2}{c}{$K_R$}\\
$r$ & Added & Removed & Added & Removed\\
\midrule
0 & \txt{01 02 10 12 21 31 44} & \txt{00 11 22 34 42} & \txt{20 34 42}
  & \txt{00 11 22 31 44}\\
1 & \txt{02 03 10 11 21 45} & \txt{00 12 25 43} & \txt{12 20 25 30 43}
  & \txt{00 10 11 21 23 32 45}\\
2 & \txt{01 11} & --- & \txt{11 23 32} & \txt{01 12 13 21 31}\\
3 & \txt{01 11} & --- & --- & \txt{01 11}\\
\midrule
12 & \txt{01 02 10 12 21 43} & \txt{00 13 22 42} & \txt{13 20 42}
  & \txt{00 11 11 22 43}\\
13 & \txt{02 03 11 20 31} & \txt{00 23 32} & \txt{30} & \txt{00 11 31}\\
14 & \txt{01 11 23 32} & \txt{22 33} & \txt{11 22 33} & \txt{01 12 13 21 31}\\
\bottomrule
\end{tabular}
\end{center}

These values are obtained by counting the pairs in the prefixes of the starts $i^-$ with
$H\le i\le m$ and of the starts $0^+,1^+,2^+$. In $K_L$ the letters
$T,U,V,W$ up to $m$ and the letters $S,R,Q,P,X$ are replaced by their names $\bar j$. For
$r=3$ the last group is complete, and \eqref{A1:leftchange} gives $K_L$ directly. We carry
out the case $r=0$ with $m\ge16$ as an example. Here $T,S,R,Q,P,X=\bar0,\ldots,\bar5$, and
\begin{align*}
  [\mu_m]-[\lambda_m]&=(1T+1Q+2Q+2S+3S+3X+4X+4P)\\
  &\quad-(0T+0S+1S+1Q+2Q+2R+4R+4X+3X+3P)\\
  &=1T+2S+3S+4P-0T-0S-1S-2R-4R-3P .
\end{align*}
With $0R+1R+2(0S)$ this gives
\[
  K_L=e_{01}+e_{02}+e_{10}+e_{12}+e_{21}+e_{31}+e_{44}
    -e_{00}-e_{11}-e_{22}-e_{34}-e_{42} .
\]
The replacements for $r=0$ at $0^+$ and $1^+$ change the inventory by
\[
  01+e_{20}+e_{34}-e_{00}-e_{11}-e_{24}-e_{31}
  \qquad\text{and}\qquad
  e_{24}+e_{42}-e_{22}-e_{44},
\]
respectively, which gives the value of $K_R$.

\case{Conclusion}
Adding the two columns of \cref{A1:K} and comparing with \cref{A1:phi} we find in every row
\begin{equation}\label{A1:Ksum}
  K_L+K_R=\Phi+\Phi^{\mathsf T},
\end{equation}
where $\Phi$ belongs to the residue of $m$ modulo $4$. The sum of all changes is therefore
$-2\sum_{j=2}^{m-1}\langle0,j\rangle+\Phi+\Phi^{\mathsf T}$. By \eqref{lcl:central} the
inventory of the new families is
\[
  2\sum_{0\le i<j\le m}\langle i,j\rangle-2\langle0,m\rangle
  -2\sum_{j=2}^{m-1}\langle0,j\rangle=2\sum_{e\in E(\Lambda_m)}e ,
\]
and \cref{A1:assemble} applies. The assertion about $R_0$ follows from \cref{A1:positive}:
in every row the prefix at $0^+$ begins with $0,1$ and contains $M=m$, and $A=m-1$ is
omitted. The head $\rho_1$ has more than one letter, so $R_1$ is non-trivial. The prefixes
in \cref{lcl:leaf} omit $0$, and $0$ is not a letter of a tail, so $L_m$ does not
contain $0$.
\end{proof}

\subhead{Two neighbours and three neighbours}
Let $m\ge12$. For $d=2$ and $E_0=\varnothing$ we add the edge between $0$ and $m-1$ to
$\Lambda_m$, as the next lemma describes.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:extra}
For $m\ge12$ the natural order of the graph obtained from $\Lambda_m$ by adding the edge
$\langle0,m-1\rangle$ is flexible.
\end{lemma}

\begin{proof}
Put $A=m-1$. We first modify the systems of $\mathfrak L_m$ so that $1$ and $A$ are
consecutive on $L_m$. By \cref{lcl:leaf} this is already the case for $12\le m\le15$, where
$L_m$ has a prefix that contains \txt{1S}, \txt{T1}, \txt{1U} or \txt{1V} with $m=T,U,V,W$,
respectively, and for odd $m\ge17$, where the prefixes of $U$ and $W$ contain \txt{1T} and
\txt{1V}. For even $m\ge16$ we make the replacements in the following table, with the
letters \eqref{A1:central-letters}.
\tabletitle{A1:one}{Replacements that make $1$ and $A$ consecutive on $L_m$ for even
$m\ge16$.}
\begin{center}\smalltable
\begin{tabular}{@{}ccll@{}}
\toprule
$m\bmod4$ & Start & Old prefix & New prefix\\
\midrule
0 & $m^-$ & \txt{M1C2A3E4D} & \txt{M2C1A3E4D}\\
 & $1^+$ & \txt{1A3M2D5B4C} & \txt{1M3A2D5B4C}\\
2 & $m^-$ & \txt{M1C5F2A3D4E} & \txt{M2F5C1A3D4E}\\
 & $0^+$ & \txt{01M2B4C3} & \txt{01M2C4B3}\\
 & $1^+$ & \txt{1A2C4M3B6} & \txt{1M3C4A2B6}\\
 & $2^+$ & \txt{2M3B5A4} & \txt{2A5B3M4}\\
\bottomrule
\end{tabular}
\end{center}
The old prefixes are initial segments of $\mu_m$ and $\rho_0,\rho_1,\rho_2$ by
\cref{lcl:leaf,A1:positive}. For $m\equiv0$ modulo $4$ the word $\lambda_{m-1}$ begins with
\txt{W1U0V2S4T3}, where $W=m-1$, so $\rho_1$ has the letter $C=\bar3$ after the prefix
\txt{1A3M2D5B4}.
Every new prefix has the same letters and the same first and last letter as the old one.
The replacement at $m^-$ changes the inventory by $1A+2M-1M-2A$ in both cases. The
replacement at $1^+$ for $m\equiv0$ changes it by $1M+2A-1A-2M$. For $m\equiv2$ the
replacements at $0^+,1^+,2^+$ change it by
\begin{gather*}
  2C+3B-2B-3C,\qquad 1M+2B+3C+4A-1A-2C-3B-4M,\\
  2A+4M-2M-4A,
\end{gather*}
and the sum of these three terms is $1M+2A-1A-2M$. Hence the total inventory is unchanged,
and by \cref{A1:assemble} the modified families again form a flexible set of systems on
$\Lambda_m$.

In every such system $L_m$ contains $1$ and $A$ as consecutive letters of its prefix and
does not contain $0$, and $R_0$ begins with $0,1$ and does not contain $A$. We insert $0$
between $1$ and $A$ on $L_m$, and we insert $A$ between $0$ and $1$ on $R_0$. The new words
have distinct letters and satisfy the sign conditions, and their last letters are the old
ones. The inventory changes by $(01+0A-1A)+(0A+1A-01)=2(0A)$. So the result is a set of
systems on the graph in question, with the same terminal matchings, and it is flexible.
\end{proof}

For $d\in\{2,3\}$ and one deleted edge it suffices to change the arms $L_1,\ldots,L_6$. The
next lemma is stated in a form that also applies to smaller values of $m$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lcl:small}
Let $m\ge6$, and let $\mathcal R$ be a nonempty set of families of arms at the starts
$i^-$ with $7\le i\le m$ and $i^+$ with $0\le i\le m$. Suppose that every member of
$\mathcal R$ together with $L_0=0$ and any independent choice of
\begin{gather*}
  (L_1,L_2)=(1,210)\text{ or }(10,21),\qquad (L_3,L_4)=(31,412)\text{ or }(312,41),\\
  (L_5,L_6)=(5132,61423)\text{ or }(51423,6132)
\end{gather*}
is a system on $\Lambda_m$. Suppose also that for every member $\beta$ of $\mathcal R$ the
exchanges that lead from $\beta$ to other members of $\mathcal R$ connect the vertices
$3,4,\ldots,m$ with each other. Then the natural order is flexible for the following two
graphs:
\begin{enumerate}
\item the graph obtained from $\Lambda_m$ by adding $03$ and deleting $13$;
\item the graph obtained from $\Lambda_m$ by adding $02$ and $03$ and deleting $13$.
\end{enumerate}
\end{lemma}

\begin{proof}
The given arms $L_1,\ldots,L_6$ have the inventory
\[
  01+2(12+13+14+23)+15+16+24,
\]
and their last letters are $0,1,1,2,2,3$ in some order. We replace them by the following
arms and keep $L_0=0$ and the members of $\mathcal R$. Let $L_1=1$ in both cases, and let
\[
  (L_2,L_3)=(2,321)\text{ or }(21,32)\text{ in (i)},\qquad
  (L_2,L_3)=(2,3201)\text{ or }(201,32)\text{ in (ii)} .
\]
For every bijection from the starts $4^-,5^-,6^-$ to the letters $0,2,3$ we define arms that
end at the assigned letters. The arm $L_i$ that is assigned to $3$ is $i103$ in (i) and
$i1203$ in (ii). The two arms assigned to $2$ and $0$ are
\[
  i12\ \text{and}\ j14230,\qquad\text{or}\qquad i142\ \text{and}\ j1230,
\]
where the letter $4$ is inserted into an arm whose start is not $4^-$; this is possible
because the two starts are different. The bijection and the choice for $(L_2,L_3)$ are
independent.

All these words have distinct letters, and all letters after the first one are smaller than
it. Their pairs are edges of the graphs in question. In (i) the inventory of the three arms
$L_4,L_5,L_6$ is
\[
  (14+15+16)+(01+03)+(12+14+24+23+03),
\]
and that of $L_2,L_3$ is $12+23$. The sum is the old inventory plus $2(03)-2(13)$. In (ii)
the pair $01$ in the arm that ends at $3$ is replaced by $12+02$, and in $L_2,L_3$ the pair
$12$ is replaced by $02+01$. This adds $2(02)$. So every edge of the respective graph is
covered twice. The last letters of $L_1,\ldots,L_6$ are $1$, then $2$ and $1$ in some
order, and then $0,2,3$ in some order. Every vertex is therefore the last letter of as many
arms as before, namely two.

Consider one of the new systems. The two choices for $(L_2,L_3)$ give an exchange between
$1$ and $2$. The bijections give an exchange between any two of $0,2,3$. The vertices
$3,\ldots,m$ are connected by exchanges within $\mathcal R$. Hence all vertices are
connected, and the assertion follows from \cref{cor:exchange}.
\end{proof}

\subhead{Changes in complete groups}
Let $m\ge12$. A \emph{complete group} is a group of four starts $T^-,U^-,V^-,W^-$ with
$H\in\{12,16,\ldots\}$ and $W=H+3\le m$. There are
\[
  g=\Bigl\lfloor\frac{m-11}4\Bigr\rfloor
\]
complete groups, and they belong to $H=12,16,\ldots,4g+8$. We describe changes of the heads
in one complete group that delete or add edges at $0$. In \cref{A1:Ngroup,A1:Lgroup} the
prefixes in the first row are those of $\lambda_i$ and $\mu_i$, respectively.

\tabletitle{A1:Ngroup}{Prefixes in a complete group that omit edges at $0$. The first
column lists the vertices $x$ for which $0x$ is omitted.}
\begin{center}\smalltable
\begin{tabular}{@{}cllll@{}}
\toprule
Omitted & $T^-$ & $U^-$ & $V^-$ & $W^-$\\
\midrule
--- & \txt{T0S1Q2R} & \txt{U0T1R3S2P} & \txt{V1T2U3R0S} & \txt{W1U0V2S}\\
$S$ & \txt{T1Q2R} & \txt{U3R0T1S2P} & \txt{V2T0U1R3S} & \txt{W1V0U2S}\\
$S,U$ & \txt{T1Q2R} & \txt{U1T0R3S2P} & \txt{V0T2U3R1S} & \txt{W1V2S}\\
$S,T,U$ & \txt{T1Q2R} & \txt{U1R3S2P} & \txt{V0R3U2T1S} & \txt{W1V2S}\\
\bottomrule
\end{tabular}
\end{center}

\tabletitle{A1:Lgroup}{Prefixes in a complete group that add the edges $0S$ and $0U$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclllll@{}}
\toprule
$H$ & Added & $T^-$ & $U^-$ & $V^-$ & $W^-$\\
\midrule
$12$ & --- & \txt{T1S2Q4P} & \txt{U2P4R3T1Q} & \txt{V1U3R2S} & \txt{W1V2T4S3Q}\\
 & $S,U$ & \txt{T1S2Q4P} & \txt{U0S2P4R3T1Q} & \txt{V1U2R3S} & \txt{W1V2T4S0U3Q}\\
$\ge16$ & --- & \txt{T1Q2S3X4P} & \txt{U1T2R3P} & \txt{V1S5P2U3R4Q} & \txt{W1V2S4T3Q}\\
 & $S,U$ & \txt{T1Q2S3X4P} & \txt{U0S1T3R2P} & \txt{V1U2S5P3R4Q} & \txt{W1V2T4S0U3Q}\\
\bottomrule
\end{tabular}
\end{center}

The effect of these replacements is stated in the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:groups}
\begin{enumerate}
\item If the prefixes of $\lambda_T,\lambda_U,\lambda_V,\lambda_W$ in a complete group are
replaced by those in a row of \cref{A1:Ngroup}, then the resulting words are heads with the
same centres, and the inventory decreases by $2\sum\langle0,x\rangle$, where $x$ runs
through the letters in the first column.
\item If the prefixes of $\mu_T,\mu_U,\mu_V,\mu_W$ in a complete group are replaced by those
in a row with $S,U$ of \cref{A1:Lgroup}, then the resulting words are heads with the same
centres, and the inventory increases by $2(0S+0U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In \cref{A1:Ngroup} the prefixes in the first row are initial segments of the words
\eqref{A1:heads}, by \cref{lcl:prefixes}. In every column all prefixes have the same first
and last letter, and the letters of each prefix occur in the first row. So the new words
are heads by \cref{A1:prefix}, applied in the complete graph on $\{0,\ldots,m\}$. All
pairs of consecutive letters contain exactly one of
$0,1,2,3$. In every row the neighbours of $1$, $2$ and $3$ in the four prefixes are
\[
  \txt{QRSTTUVW},\qquad\txt{PQRSSTUV},\qquad\txt{RRSU},
\]
respectively, with multiplicities. The neighbours of $0$ are \txt{RSSTTUUV}, \txt{RTTUUV},
\txt{RTTV} and \txt{RV} in the four rows. This proves (i).

In \cref{A1:Lgroup} the first and last letters in every column are the same for equal $H$.
The new prefix at $U^-$ contains the additional letters $0,S$, and the one at $W^-$ contains
the additional letters $0,U$. By \cref{lcl:leaf} these are exactly the letters omitted
from $\lambda_U$ and $\lambda_W$, respectively, so they do not occur in the unchanged suffixes.
They are smaller than $U$ and $W$, respectively, and they differ from the two neighbours
$k\pm1$ of the centre, since $\lambda_U$ and $\lambda_W$ contain them. The prefix at $V^-$
has the same letters as before. So the new words are heads. The neighbours of
$1,2,3,4,5$ in the four new prefixes are those in the table of the proof of
\cref{A1:Lsystems}, namely
\[
\begin{array}{ll}
  \txt{QSTTUVVW},\ \txt{PQRSSTUV},\ \txt{QRRSTU},\ \txt{PPQRST},\ \text{none}
    &\text{for }H=12,\\
  \txt{QSTTUVVW},\ \txt{PQRSSTUV},\ \txt{XPQRRSTU},\ \txt{XPQRST},\ \txt{PS}
    &\text{for }H\ge16,
\end{array}
\]
and the neighbours of $0$ are $S,S,U,U$. This proves (ii).
\end{proof}

\subhead{The available graphs}
We combine the changes of the boundaries, of the complete groups and of the tails. The
following lemma lists the graphs for which this gives a flexible order.

\Needspace{5\baselineskip}
\begin{lemma}\label{A1:available}
Let $J'$ be the empty set or a set $J$ from a row with $s=0$ of \cref{lcl:ten}, and let
$\overline{J'}$ be its reflection.
\begin{enumerate}
\item Let $m\ge10$, let $(s,J)$ be $(0,\varnothing)$ or a pair of \cref{lcl:ten}, and let
$Q\subseteq\{5,\ldots,m-5\}$. For every complete group let one of the sets
$\varnothing,\{S\},\{S,U\},\{S,T,U\}$ be chosen, and let $C$ be the union of the chosen
sets. Let $G$ be the graph obtained from the complete graph on $\{0,\ldots,m\}$ by deleting
$0m$, the edges $0x$ with $x\in D_s\cup C$, and the edges in $J$, in $\overline{J'}$ and in
$\{\langle k-1,k+1\rangle:k\in Q\}$. If the last three sets are pairwise disjoint, then
the natural order of $G$ is flexible.
\item Let $m\ge12$, let $(Z,J)$ be $(\varnothing,\varnothing)$ or a pair of
\cref{lcl:twelve}, and let $Q\subseteq\{6,\ldots,m-5\}$. Let some of the complete groups be
selected, and let $C$ be the set of the letters $S$ and $U$ of the selected groups. Let $G$
be the graph obtained from $\Lambda_m$ by adding the edges $0x$ with $x\in Z\cup C$ and
deleting the edges in $J$, in $\overline{J'}$ and in
$\{\langle k-1,k+1\rangle:k\in Q\}$. If the last three sets are pairwise disjoint, then
the natural order of $G$ is flexible.
\end{enumerate}
\end{lemma}

\begin{proof}
We apply \cref{A1:assemble}. For (i) we take $\mathcal B=\mathcal B_{10}(s,J)$,
$\mathcal B'=\mathcal B_{10}(0,J')$, the heads of $\mathfrak N_m$ with the replacements of
\cref{A1:groups}(i) in the complete groups, and the set $Q$. The replacement of $\lambda_m$
by $\lambda_m^*$ does not interfere with these changes: $m$ belongs to a complete group only
if $m\equiv3$ modulo $4$, and then $\lambda_m^*=\lambda_m$. For (ii) we take
$\mathcal B=\mathcal B_{12}(Z,J)$, $\mathcal B'=\mathcal B_{10}(0,J')$, the heads of
$\mathfrak L_m$ with the replacements of \cref{A1:groups}(ii) in the selected groups, and
the set $Q$.

The use of short tails with the centre $k$ decreases the inventory by
$2\langle k-1,k+1\rangle$. The effect of the other changes is given by
\cref{A1:bound,A1:groups}, and the sets $D_s$ and $C$, respectively $Z$ and $C$, are
disjoint, because $C$ consists of vertices greater than $10$. Starting from the
inventories of $\mathfrak N_m$ and $\mathfrak L_m$ in \cref{A1:Nsystems,A1:Lsystems}, we
obtain the inventory $2\sum_{e\in E(G)}e$ in both cases. By \cref{A1:assemble} the order is
flexible.
\end{proof}

\subhead{Choice of the neighbours and of the deleted edges}
We can now prove \cref{A1:partial}. The graph in this proposition is determined up to an
isomorphism that fixes $u$ by the numbers $m$, $d$ and $|E_0|\le\lfloor d/2\rfloor$. It
therefore suffices to find, for each triple of numbers, one graph of this kind on
$\{0,\ldots,m\}$ with $u=0$ whose natural order is flexible.

\begin{proof}[Proof of \cref{A1:partial}]
\case{At most three neighbours}
Let $d\le3$. Then $m\ge12$. For $d=1$ the graph is $\Lambda_m$, and we use
\cref{A1:Lsystems}. For $d=2$ and $E_0=\varnothing$ we use \cref{A1:extra}. For $d=3$ and
$E_0=\varnothing$ we use \cref{A1:available}(ii) with $Z=67$ and all other sets empty; the
neighbours of $0$ are $1,6,7$. For $d\in\{2,3\}$ and $|E_0|=1$ we apply \cref{lcl:small},
where $\mathcal R$ consists of the arms of the members of $\mathfrak L_m$ at the starts
$7^-,\ldots,m^-$ and $0^+,\ldots,m^+$. By the definition of $\mathcal B_{12}$ and
\cref{A1:Lsystems} the first hypothesis holds. The second one holds because the group at
$7^-,8^-$ gives an exchange between $3$ and $4$, the exchanges in the group at
$9^-,10^-,11^-$ connect $4,5,6$, the tails with the centres $6,\ldots,m-5$ connect every $v$
with $7\le v\le m-4$ with $v-2$, and the reflection of $\mathcal B_{10}$ connects
$m-5,\ldots,m$. The two graphs of \cref{lcl:small} have the neighbours $1,3$ and $1,2,3$
of $0$ and the deleted edge $13$.

\case{Independent deletions}
Let $d\ge4$. For given $m$ and $d$ we shall describe a graph $G_0$ with $d$ neighbours of
$0$ by \cref{A1:available} with $J=J'=Q=\varnothing$, together with a collection of sets
$E_1,\ldots,E_c$ of one or two edges between neighbours of $0$ such that
\begin{itemize}
\item the edges in $E_1\cup\cdots\cup E_c$ are pairwise disjoint and their number is
$\lfloor d/2\rfloor$,
\item at least one of the sets $E_i$ has only one element, and
\item for every subset $I$ of $\{1,\ldots,c\}$ the graph obtained from $G_0$ by deleting
$\bigcup_{i\in I}E_i$ has a flexible natural order by \cref{A1:available}.
\end{itemize}
This suffices. Let $a\ge1$ be the number of the sets with one element and $b$ the number of
those with two elements, and let $0\le e\le\lfloor d/2\rfloor=a+2b$. We choose
$\min(b,\lfloor e/2\rfloor)$ sets with two elements. The number of edges that remain to be
chosen is at most $1$ if $\lfloor e/2\rfloor\le b$, and it is $e-2b\le a$ otherwise. In both
cases it is at most $a$, and we choose as many sets with one element. So $e$ disjoint edges
are deleted.

The sets $E_i$ will be of three kinds. The first one is a set $J$ from \cref{lcl:ten} or
\cref{lcl:twelve} at the left boundary, called a \emph{left set}; the tables also contain
the same $s$ or $Z$ with $J=\varnothing$. The second one is the reflection
$\overline{J'}$ of a set $J'$ from the rows with $s=0$ of \cref{lcl:ten}, called a
\emph{right set}. The third one is $\{\langle k-1,k+1\rangle\}$ with an admissible centre
$k$, called a \emph{tail pair}. At most one left set and at most one right set are used.
\Cref{A1:available} permits any combination of them, since the edges are pairwise disjoint
and hence different. A tail pair $\langle k-1,k+1\rangle$ is admissible for
$5\le k\le m-5$ in (i) and for $6\le k\le m-5$ in (ii). We write $A=10$ in the names of
pairs.

\case{$4\le d\le7+2g$ and $m\ge12$}
We use \cref{A1:available}(ii). \Cref{A1:lowdegree} gives a set of $4,5,6$ or $7$ neighbours
of $0$, which is $\{1\}\cup Z$ with the set $Z$ of a row of \cref{lcl:twelve}, and the
deleted sets.
\tabletitle{A1:lowdegree}{The first neighbours for $4\le d\le7+2g$.}
\begin{center}\smalltable
\begin{tabular}{@{}ccll@{}}
\toprule
Number & Neighbours & Left set & Other pairs\\
\midrule
4 & $1678$ & $17$ & $68$\\
5 & $16789$ & --- & $68,79$\\
6 & $156789$ & $15$ & $68,79$\\
7 & $1456789$ & $15$ & $68,79$\\
\bottomrule
\end{tabular}
\end{center}
The pair $68$ is a tail pair with centre $7\le m-5$. The pair $79$ is a tail pair with
centre $8$ if $m\ge13$. For $m=12$ it is the right set $\overline{J'}$ with $J'=\{35\}$. In
every row the pairs are disjoint, and their number is half the number of neighbours, rounded
down.

We select any number $t$ of complete groups with $0\le t\le g$, add the edges $0S,0U$ in
each of them, and add the set $\{SU\}$ to the collection. The new neighbours are at least
$11$ and pairwise different. The number of neighbours increases by $2t$ and the number of
pairs by $t$. We have $\langle S,U\rangle=\langle H-1,H+1\rangle$, which is a tail pair with
centre $H$ if $H\le m-5$. Since $H+3\le m$, the only other cases are $m-H=3$, where $SU$ is
the reflection of $24$, and $m-H=4$, where it is the reflection of $35$. Then we use the
right set with $J'=\{24\}$ or $J'=\{35\}$. This concerns at most the last complete group,
and it does not occur for $m=12$, where $g=0$. The set $\{68\}$ has one element. As
the first number is $4$, $5$, $6$ or $7$ and $t$ runs from $0$ to $g$, all values $d$ with
$4\le d\le7+2g$ are obtained.

\case{$2g+8\le d\le m-1$ and $m\ge15$}
Here $g\ge1$. We use \cref{A1:available}(i). \Cref{A1:firstten} describes the neighbours of
$0$ among $1,\ldots,10$, which are the elements of $\{1,\ldots,10\}\setminus D_s$, and the
sets of pairs between them.
\tabletitle{A1:firstten}{The neighbours among $1,\ldots,10$ for $d\ge2g+8$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
Number & $s$ & Neighbours & Left set & Tail pairs\\
\midrule
6 & 4 & \txt{15789A} & $15$ & $79,8A$\\
7 & 3 & \txt{156789A} & $15$ & $79,8A$\\
8 & 2 & \txt{1456789A} & $15$ & $46,79,8A$\\
9 & 1 & \txt{13456789A} & $13$ & $46,79,8A$\\
10 & 0 & \txt{123456789A} & $13,25$ & $46,79,8A$\\
\bottomrule
\end{tabular}
\end{center}
The centres $5,8,9$ of the tail pairs are at most $m-5$. The letters $S,T,U,V$ of the $g$
complete groups are the numbers $11,12,\ldots,4g+10$, each once. In every complete group
except the last one we either keep all four edges from $0$ to these letters and take the
tail pairs $SU$ and $TV$, or we omit $0S$ and $0U$ and take the tail pair $TV$. The centres
$H$ and $H+1$ are at most $4g+5<m-5$ in these groups.

For the last complete group, with $H=4g+8$, we have $S=4g+7$. Put $q=m-4g-7$. By the
definition of $g$ we have $4\le q\le7$, and the vertices from $S$ to $m-1$ are
$\bar q,\ldots,\bar2,\bar1$, where
\[
  S=\bar q,\qquad T=\overline{q-1},\qquad U=\overline{q-2},\qquad V=\overline{q-3} .
\]
\Cref{A1:lastten} shows the possible choices, in which all entries of the last three columns
denote reflected vertices; for example, $13$ means $\langle\bar1,\bar3\rangle$.
\tabletitle{A1:lastten}{The neighbours $\bar1,\ldots,\bar q$ for $d\ge2g+8$, up to
reflection.}
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$q$ & Omitted & Neighbours & Right set & Tail pairs\\
\midrule
4 & --- & $1234$ & $13,24$ & ---\\
5 & $S$ & $1234$ & $13,24$ & ---\\
5 & --- & $12345$ & $13,24$ & ---\\
6 & $S,U$ & $1235$ & $13,25$ & ---\\
6 & --- & $123456$ & $13,25$ & $46$\\
7 & $S,T,U$ & $1234$ & $13,24$ & ---\\
7 & $S$ & $123456$ & $13,25$ & $46$\\
7 & --- & $1234567$ & $13,25$ & $46$\\
\bottomrule
\end{tabular}
\end{center}
The pair $\langle\bar4,\bar6\rangle$ is a tail pair with centre $m-5$. In every row the
pairs are disjoint and they cover all listed neighbours, except for one neighbour if the
number of neighbours is odd.

First let the number of neighbours in \cref{A1:lastten} be even. It is $4$ for
$q\in\{4,5\}$, and $4$ or $6$ for $q\in\{6,7\}$. In the complete groups before the last one
all neighbours are covered by pairs. So at most one neighbour of $0$, among $1,\ldots,10$,
is not covered, and the number of pairs is $\lfloor d/2\rfloor$. The tail pair $79$ is a
set with one element. The number of neighbours among $1,\ldots,10$ takes all values from
$6$ to $10$, and each of the other $g$ contributions can be increased from its minimum to
its maximum in steps of two. Hence $d$ takes all values from
\[
  6+2(g-1)+4=2g+8\qquad\text{to}\qquad
  10+4(g-1)+2\Bigl\lfloor\frac q2\Bigr\rfloor .
\]
Since $m-1=4g+6+q$, the last number is $m-1$ if $q$ is even and $m-2$ if $q$ is odd. In the
latter case $d=m-1$ is obtained with $s=0$, all edges kept in all complete groups, and the
row of \cref{A1:lastten} for $q$ with an odd number of neighbours. Then exactly one
neighbour of $0$ is not covered by the pairs.

\case{The remaining values of $d$ for $10\le m\le14$}
For $12\le m\le14$ we have $g=0$, so that the values $d\ge8$ remain. For $m=10$ and $m=11$
the values $d\ge4$ and $d\ge5$ are to be considered. We use \cref{A1:available}(i) without
omissions in complete groups. Let $s=m-1-d$, so that $0$ has the $d$ neighbours
$\{1,\ldots,m-1\}\setminus D_s$. The left set is $\{13,25\}$ for $s=0$, $\{13\}$ for $s=1$
and $\{15\}$ for $2\le s\le5$. \Cref{A1:middle} gives the tail pairs and the right set,
which is denoted by the symbols
\[
  \st p=\{13\},\qquad\st q=\{24\},\qquad\st b=\{13,24\},\qquad\st c=\{13,25\}
\]
for the set $J'$ before reflection.
\tabletitle{A1:middle}{Tail pairs and right sets for $10\le m\le14$ and $s=m-1-d$.}
\begin{center}\smalltable
\begin{tabular}{@{}ccccccc@{}}
\toprule
$m$ & $s=0$ & $s=1$ & $s=2$ & $s=3$ & $s=4$ & $s=5$\\
\midrule
10 & $46;\st p$ & $46;\st c$ & $\st b$ & $\st b$ & $\st p$ & $\st p$\\
11 & $46;\st b$ & $46;\st b$ & $46;\st b$ & $\st b$ & $\st b$ & $\st q$\\
12 & $46;\st b$ & $46,57;\st b$ & $46;\st b$ & $68;\st c$ & --- & ---\\
13 & $46,79;\st c$ & $46,79;\st c$ & $46,79;\st c$ & $79;\st c$ & $79;\st c$ & ---\\
14 & $46,79,8A;\st p$ & $46,57,8A;\st c$ & $46,79;\st b$ & $68,79;\st b$ & $79;\st b$
  & $79;\st b$\\
\bottomrule
\end{tabular}
\end{center}
The following table lists all pairs for each entry, with the right sets reflected, and the
neighbour of $0$ that is not covered if $d$ is odd.
\begin{center}\smalltable
\begin{tabular}{@{}cclllc@{}}
\toprule
$m$ & $s$ & Left set & Tail pairs & Right set & Not covered\\
\midrule
10 & 0 & $13,25$ & $46$ & $79$ & $8$\\
 & 1 & $13$ & $46$ & $79,58$ & ---\\
 & 2 & $15$ & --- & $79,68$ & $4$\\
 & 3 & $15$ & --- & $79,68$ & ---\\
 & 4 & $15$ & --- & $79$ & $8$\\
 & 5 & $15$ & --- & $79$ & ---\\
\addlinespace
11 & 0 & $13,25$ & $46$ & $\langle8,10\rangle,79$ & ---\\
 & 1 & $13$ & $46$ & $\langle8,10\rangle,79$ & $5$\\
 & 2 & $15$ & $46$ & $\langle8,10\rangle,79$ & ---\\
 & 3 & $15$ & --- & $\langle8,10\rangle,79$ & $6$\\
 & 4 & $15$ & --- & $\langle8,10\rangle,79$ & ---\\
 & 5 & $15$ & --- & $79$ & $10$\\
\addlinespace
12 & 0 & $13,25$ & $46$ & $\langle9,11\rangle,\langle8,10\rangle$ & $7$\\
 & 1 & $13$ & $46,57$ & $\langle9,11\rangle,\langle8,10\rangle$ & ---\\
 & 2 & $15$ & $46$ & $\langle9,11\rangle,\langle8,10\rangle$ & $7$\\
 & 3 & $15$ & $68$ & $\langle9,11\rangle,\langle7,10\rangle$ & ---\\
\addlinespace
13 & 0 & $13,25$ & $46,79$ & $\langle10,12\rangle,\langle8,11\rangle$ & ---\\
 & 1 & $13$ & $46,79$ & $\langle10,12\rangle,\langle8,11\rangle$ & $5$\\
 & 2 & $15$ & $46,79$ & $\langle10,12\rangle,\langle8,11\rangle$ & ---\\
 & 3 & $15$ & $79$ & $\langle10,12\rangle,\langle8,11\rangle$ & $6$\\
 & 4 & $15$ & $79$ & $\langle10,12\rangle,\langle8,11\rangle$ & ---\\
\addlinespace
14 & 0 & $13,25$ & $46,79,\langle8,10\rangle$ & $\langle11,13\rangle$ & $12$\\
 & 1 & $13$ & $46,57,\langle8,10\rangle$ & $\langle11,13\rangle,\langle9,12\rangle$ & ---\\
 & 2 & $15$ & $46,79$ & $\langle11,13\rangle,\langle10,12\rangle$ & $8$\\
 & 3 & $15$ & $68,79$ & $\langle11,13\rangle,\langle10,12\rangle$ & ---\\
 & 4 & $15$ & $79$ & $\langle11,13\rangle,\langle10,12\rangle$ & $8$\\
 & 5 & $15$ & $79$ & $\langle11,13\rangle,\langle10,12\rangle$ & ---\\
\bottomrule
\end{tabular}
\end{center}
In every row the pairs are disjoint, their ends are elements of
$\{1,\ldots,m-1\}\setminus D_s$, and at most one of these elements is not covered. The
centres of the tail pairs lie between $5$ and $m-5$. A set with one element occurs in every
row: the left set for $s\ge1$, and the tail pair $46$ for $s=0$. So the three conditions
on the sets $E_i$ are satisfied.

The cases treated here cover all $d$ with $4\le d\le m-1$ for $m\ge12$, all $d$ with
$5\le d\le10$ for $m=11$ and all $d$ with $4\le d\le9$ for $m=10$. Together with
the first case this proves \cref{A1:partial}.
\end{proof}

\section{Short clique orders}\label{s:shortclique}

This section contains the constructions for the cases of parts (i) and (ii) of
\cref{prop:dense} that are left open by \cref{A1:near,A1:partial}. We prove the following
two propositions. The first one completes part (i).

\Needspace{5\baselineskip}
\begin{proposition}\label{A2:near}
Let $4\le m\le9$. The natural order of the graph obtained from the complete graph on
$\{0,1,\ldots,m\}$ by deleting the edge $0m$ is flexible.
\end{proposition}

The second one contains the remaining cases of part (ii).

\Needspace{5\baselineskip}
\begin{proposition}\label{A2:partial}
Let $K$ be a complete graph with $m$ vertices, and add a new vertex $u$ with a set
$N\subsetneq V(K)$ of $d\ge1$ neighbours, where
\[
  4\le m\le9,\qquad\text{or}\qquad m=10\ \text{and}\ d\le3,\qquad\text{or}\qquad
  m=11\ \text{and}\ d\le4 .
\]
\begin{enumerate}
\item The resulting graph has a flexible order whose smallest vertex is $u$. If
$m\in\{4,5\}$, then any vertex of $V(K)\setminus N$ can be prescribed as the greatest
vertex of such an order.
\item If $m\ge6$ and $E_0$ is a set of pairwise disjoint edges of $K$ with all ends in
$N$, then the graph obtained by deleting $E_0$ also has a flexible order whose smallest
vertex is $u$.
\end{enumerate}
\end{proposition}

\Cref{A2:coverage} shows which statement treats which case. There $e$ denotes the number
of edges in $E_0$, which is at most $\lfloor d/2\rfloor$. Up to an isomorphism that fixes
$u$, the graph is determined by $m$, $d$ and $e$.

\tabletitle{A2:coverage}{The cases of \cref{A2:near,A2:partial}.}
\begin{center}\smalltable
\begin{tabular}{@{}lllll@{}}
\toprule
$m$ & $d$ & $e=0$ & $e=1$ & $e\ge2$\\
\midrule
$4,5$ & $m-1$ & \cref{A2:nearfour} & --- & ---\\
$4,5$ & $1,\ldots,m-2$ & \cref{A2:fourfive} & --- & ---\\
$6$ & $1$ & \cref{A2:leafshort} & --- & ---\\
$6$ & $2,3$ & \cref{A2:contacts} & \cref{A2:sixlow} & ---\\
$6$ & $4$ & \cref{A2:contacts} & \cref{A2:delete} & \cref{A2:sixtwo}\\
$6$ & $5$ & \cref{A2:nearsix} & \cref{A2:delete} & \cref{A2:sixtwo}\\
$7$ & $1$ & \cref{A2:leafshort} & --- & ---\\
$7$ & $2,3$ & \cref{A2:contacts} & \cref{A2:sevenlow} & ---\\
$7$ & $4,5$ & \cref{A2:contacts} & \cref{A2:delete} & \cref{A2:delete}\\
$7$ & $6$ & \cref{A2:nearsix} & \cref{A2:delete} & \cref{A2:delete} for $e=2$,\\
 & & & & \cref{A2:seventhree} for $e=3$\\
$8,9$ & $1$ & \cref{A2:leafshort} & --- & ---\\
$8,9$ & $2,3$ & \cref{A2:contacts} & \cref{A2:smalldelete} & ---\\
$8,9$ & $4,\ldots,m-2$ & \cref{A2:contacts} & \cref{A2:delete} & \cref{A2:delete}\\
$8,9$ & $m-1$ & \cref{A2:nearsix} & \cref{A2:delete} & \cref{A2:delete}\\
$10,11$ & $1$ & \cref{A2:leafshort} & --- & ---\\
$10,11$ & $2,3$ & \cref{A2:contacts} & \cref{A2:smalldelete} & ---\\
$11$ & $4$ & \cref{A2:contacts} & \cref{A2:eleven} & \cref{A2:eleven}\\
\bottomrule
\end{tabular}
\end{center}

We keep the conventions of \cref{s:dense}. In particular $L_i$ and $R_i$ are the arms at
$i^-$ and $i^+$, the inventory $[\mathsf w]$ of a word is the sum of its pairs of
consecutive letters, the letters $\mathtt A$ and $\mathtt B$ stand for $10$ and $11$, and
the reflection is the map $i\mapsto\bar i=m-i$. All graphs in this section have the vertex
set $\{0,1,\ldots,m\}$ with its natural order, and $u=0$. In inventories a string $\mathsf
w_0/\mathsf w_1/\mathsf w_2/\cdots$ means that $\mathsf w_i$ lists the greater letters of
the pairs with smaller letter $i$, each as often as the pair occurs, and a dash stands for
the empty list. For example, \txt{14/23} denotes $01+04+12+13$.

\subsection{Independent bundles}\label{A2:s-blocks}

All our systems are assembled from partial families of words that are chosen independently
of each other. Let $T$ be a set of starts. A \emph{partial family} on $T$ is a family
$\beta=(\beta_s)_{s\in T}$ of words such that the first letter of $\beta_s$ is the origin
of $s$ and all other letters of $\beta_s$ are vertices on the side of the origin that the
sign of $s$ prescribes. Its \emph{target sequence} is the sequence of the last letters of
the words, in the order in which the starts are listed. As for systems, we say that a
partial family $\beta'$ on $T$ arises from $\beta$ by an \emph{exchange between} $u$ and
$w$, where $u\ne w$, if one word ends at $u$ in $\beta$ and at $w$ in $\beta'$, another
word ends at $w$ in $\beta$ and at $u$ in $\beta'$, and every other word has the same last
letter in $\beta$ and in $\beta'$. The words themselves may differ. The following
definition describes the sets from which the partial families are chosen.

\Needspace{5\baselineskip}
\begin{definition}[Bundles]\label{A2:block}
A \emph{bundle} on a set $T$ of starts is a nonempty finite set $\mathfrak B$ of partial
families on $T$, called its \emph{options}, such that all options have the same inventory,
denoted by $[\mathfrak B]$, and for every vertex $v$ the number of words that end at $v$
is the same in all options. The bundle \emph{connects} a set $U$ of vertices if for every
$\beta\in\mathfrak B$ the graph on $V(D)$, in which $u$ and $w$ are adjacent whenever some
option of $\mathfrak B$ arises from $\beta$ by an exchange between $u$ and $w$, has a
component that contains $U$.

If $\mathfrak B_1,\ldots,\mathfrak B_k$ are bundles on pairwise disjoint sets
$T_1,\ldots,T_k$, their \emph{product} is the set of all partial families on
$T_1\cup\cdots\cup T_k$ whose restriction to $T_i$ belongs to $\mathfrak B_i$ for every
$i$.
\end{definition}

The product is a bundle. Its inventory is $\sum_i[\mathfrak B_i]$, and the numbers of words
that end at a vertex are added. An exchange within one factor, with the options of the
other factors kept, is an exchange within the product. The next lemma is the principle by
which the rows of all tables in this section give flexible sets.

\Needspace{5\baselineskip}
\begin{lemma}[Independent bundles]\label{A2:blocks}
Let $D$ be a graph on $\{0,\ldots,m\}$ with the natural order, and let $\mathfrak
B_1,\ldots,\mathfrak B_k$ be bundles on pairwise disjoint sets of starts whose union is
$\signset(D)$. Suppose that
\begin{enumerate}
\item $\sum_{i=1}^k[\mathfrak B_i]=2\sum_{e\in E(D)}e$, and
\item for every vertex $v$ the numbers of words ending at $v$ in the bundles have the sum
two.
\end{enumerate}
Then every member of the product of the bundles is a system on $D$. If moreover $\mathcal
U$ is a collection of sets of vertices, each of which is connected by one of the bundles,
and the graph on $V(D)$, in which two vertices are adjacent whenever they belong to a
common member of $\mathcal U$, is connected, then these systems form a flexible set.
\end{lemma}

\begin{proof}
Let $\Sigma$ be a member of the product. Its inventory is $2\sum_{e\in E(D)}e$. All
coefficients in the inventory of a word are non-negative, so every pair of consecutive
letters of a word is an edge of $D$. Hence every word is a path, and by the definition of
a partial family it is an arm at its start. By (i) every edge lies on exactly two arms,
and by (ii) every vertex is the terminal vertex of exactly two arms. So $\Sigma$ is a
system.

For the second assertion consider the graph of \cref{cor:exchange} for $\Sigma$. It
contains the graphs of exchanges within each bundle $\mathfrak B_i$ at the restriction of
$\Sigma$, so the vertices of every member of $\mathcal U$ lie in one component. By the
hypothesis on $\mathcal U$ all vertices lie in the same component. By \cref{cor:exchange}
the set of systems is flexible.
\end{proof}

We say that the sets in a collection $\mathcal U$ \emph{link} all vertices if the graph in
the last hypothesis of \cref{A2:blocks} is connected.

A table of words defines a bundle in the following way. The starts are given in the heading
of a column or by the first letters of the words, and every row, or every listed option,
is one option of the bundle. That it is a bundle is verified for every option in the
following steps: no letter is repeated in a word, all letters after the first one lie on
the prescribed side, the pairs of consecutive letters add up to the stated inventory, and
the target sequence is the stated one. The exchanges are read off from the target
sequences: two rows differ by an exchange between $u$ and $w$ if their target sequences
differ exactly in two positions, which contain $u,w$ in one row and $w,u$ in the other.

One bundle occurs in almost all systems. The \emph{outer bundle} $\mathfrak O$ on
$\{0^-,1^-,2^-\}$ has the two options \eqref{A1:common}, that is, $L_0=0$ and
$(L_1,L_2)=(1,210)$ or $(10,21)$. Its inventory is $01+12$, two of its words end at $0$
and one ends at $1$, and it connects $\{0,1\}$. The reflection of a bundle is again a
bundle. For the reflection $\overline{\mathfrak O}$ on $\{m^+,(m-1)^+,(m-2)^+\}$ the
inventory is $\langle m-1,m\rangle+\langle m-2,m-1\rangle$, two words end at $m$ and one
ends at $m-1$, and $\{m-1,m\}$ is connected.

For $m\in\{4,5\}$ we combine both outer bundles with one bundle at the $2m-4$ other starts.
The following special case of \cref{A2:blocks} describes what has to be verified.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:inner}
Let $m\in\{4,5\}$, let $D$ be a graph on $\{0,\ldots,m\}$, and let $\mathfrak T$ be a
bundle on the set of the starts $i^-$ with $3\le i\le m$ and $i^+$ with $0\le i\le m-3$.
Suppose that
\[
  [\mathfrak T]=2\sum_{e\in E(D)}e-01-12-\langle m-2,m-1\rangle-\langle m-1,m\rangle,
\]
that every option of $\mathfrak T$ has one word ending at $1$, one word ending at $m-1$
and two words ending at each of $2,\ldots,m-2$, and that $\mathfrak T$ connects
$\{1,\ldots,m-1\}$. Then the natural order of $D$ is flexible.
\end{lemma}

\begin{proof}
We apply \cref{A2:blocks} to $\mathfrak O$, $\overline{\mathfrak O}$ and $\mathfrak T$.
The sum of the inventories is $2\sum_{e\in E(D)}e$. Two words of $\mathfrak O$ end at $0$,
two words of $\overline{\mathfrak O}$ end at $m$, and the words that end at $1$ and at
$m-1$ are one word of an outer bundle and one word of $\mathfrak T$. The other vertices are
the last letters of two words of $\mathfrak T$. The sets $\{0,1\}$, $\{1,\ldots,m-1\}$ and
$\{m-1,m\}$ link all vertices.
\end{proof}

For $m\ge6$ the systems consist of a part at the negative starts and a part at the
positive starts, which are chosen independently. We put $c=\lceil m/2\rceil$, and we fix
the following number $\tau_m(v)$ of words at negative starts that end at $v$.
\begin{center}\smalltable
\begin{tabular}{@{}ccll@{}}
\toprule
$m$ & $c$ & $\tau_m(v)=2$ for & $\tau_m(v)=1$ for\\
\midrule
6 & 3 & $0,1,2$ & $3$\\
7 & 4 & $0,1,2$ & $3,4$\\
8 & 4 & $0,1,2,3$ & $4$\\
9 & 5 & $0,1,2,3$ & $4,5$\\
10 & 5 & $0,1,2,3$ & $4,5,6$\\
11 & 6 & $0,1,2,3,4$ & $5,6$\\
\bottomrule
\end{tabular}
\end{center}
For all other vertices $\tau_m(v)=0$. In every row the sum of the numbers $\tau_m(v)$ is
$m+1$, and
\begin{equation}\label{A2:tau}
  \tau_m(v)+\tau_m(m-v)=2\qquad\text{for }0\le v\le m .
\end{equation}

The two parts are defined as follows.

\Needspace{5\baselineskip}
\begin{definition}[Sides]\label{A2:side}
Let $6\le m\le11$. A \emph{left side} for $m$ is a bundle on the set of all negative starts
in which $\tau_m(v)$ words end at $v$ for every vertex $v$ and which connects
$\{0,\ldots,c\}$. A \emph{right side} for $m$ is a bundle on the set of all positive starts
in which $2-\tau_m(v)$ words end at $v$ for every vertex $v$ and which connects
$\{c,\ldots,m\}$.
\end{definition}

The next lemma combines the two parts.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:sides}
Let $6\le m\le11$.
\begin{enumerate}
\item The reflection of a left side for $m$ is a right side for $m$.
\item If $\mathcal L$ is a left side and $\mathcal R$ is a right side for $m$ with
$[\mathcal L]+[\mathcal R]=2\sum_{e\in E(D)}e$ for a graph $D$ on $\{0,\ldots,m\}$, then
the product of $\mathcal L$ and $\mathcal R$ is a flexible set of systems on $D$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the reflection of a left side $\tau_m(m-v)$ words end at $v$, and this number is
$2-\tau_m(v)$ by \eqref{A2:tau}. The reflection connects $\{m-c,\ldots,m\}$, which
contains $\{c,\ldots,m\}$ because $m-c\le c$. This proves (i). Part (ii) is
\cref{A2:blocks} for two bundles, since the sets $\{0,\ldots,c\}$ and $\{c,\ldots,m\}$ have
the vertex $c$ in common and cover all vertices.
\end{proof}

Most left sides are products of the outer bundle and small bundles at consecutive starts. We
define these small bundles next.

\Needspace{5\baselineskip}
\begin{definition}[Groups]\label{A2:group}
Let $j\ge1$ and $p\in\{2,3,4\}$. A \emph{group of size $p$ at $j$} is a bundle on
$\{(2j+1)^-,(2j+2)^-,\ldots,(2j+p)^-\}$ whose options, for the starts in this order, have
exactly the target sequences
\[
\begin{array}{ll}
  (j,j+1),\ (j+1,j) &\text{if }p=2,\\
  (j,j+1,j+2),\ (j+1,j,j+2),\ (j,j+2,j+1),\ (j+2,j,j+1) &\text{if }p=3,
\end{array}
\]
and, if $p=4$, the four sequences for $p=3$ with the last letter $j+3$ appended.
\end{definition}

The following lemma shows how groups are combined to a left side.

\Needspace{5\baselineskip}
\begin{lemma}[Concatenation of groups]\label{A2:concat}
Let $6\le m\le11$. Put $p=2$ if $m\in\{6,8\}$, $p=3$ if $m$ is odd and $p=4$ if $m=10$,
and let $t=(m-p)/2$. Let $\mathfrak G_j$ be a group of size two at $j$ for $1\le j<t$, and
let $\mathfrak G_t$ be a group of size $p$ at $t$. Then the product of $\mathfrak
O,\mathfrak G_1,\ldots,\mathfrak G_t$ is a left side for $m$ with the inventory
$01+12+[\mathfrak G_1]+\cdots+[\mathfrak G_t]$.
\end{lemma}

\begin{proof}
The starts of the bundles are $0^-,1^-,2^-$, then $(2j+1)^-,(2j+2)^-$ for $1\le j<t$, and
$(2t+1)^-,\ldots,(2t+p)^-=m^-$, so every negative start occurs once. We count the words
that end at $v$. Two words of $\mathfrak O$ end at $0$ and one ends at $1$. For $j<t$ one
word of $\mathfrak G_j$ ends at $j$ and one at $j+1$, and one word of $\mathfrak G_t$ ends
at each of $t,\ldots,t+p-1$. So two words end at each of $0,\ldots,t$ and one word ends at
each of $t+1,\ldots,t+p-1$. For $m=6,\ldots,11$ we have $t=2,2,3,3,3,4$, and these numbers
are $\tau_m(v)$.

The outer bundle connects $\{0,1\}$, and a group of size two at $j$ connects $\{j,j+1\}$.
Let $p\ge3$ and $j=t$. The first and the third target sequence of \cref{A2:group} differ
by an exchange between $j+1$ and $j+2$, and so do the second and the fourth. The first and
the second differ by an exchange between $j$ and $j+1$, and the third and the fourth by an
exchange between $j$ and $j+2$. So the group connects $\{j,j+1,j+2\}$. The product
therefore connects $\{0,\ldots,t+1\}$ if $p=2$ and $\{0,\ldots,t+2\}$ if $p\ge3$. In both
cases this set is $\{0,\ldots,c\}$.
\end{proof}

The groups that we use are listed in \cref{s:grouptables}, where they are numbered from 1
to 85, and in \cref{lcl:base}. By \cref{A1:bound} and its proof, the alternatives of
$\mathcal B_{10}$ at the starts $3,4$, at $5,6$ and at $7,8,9$ form groups at $1$, $2$ and
$3$, and those of $\mathcal B_{12}$ at $3,4$, at $5,6$, at $7,8$ and at $9,10,11$ form
groups at $1$, $2$, $3$ and $4$. In particular every $6$-boundary is a left side for
$m=11$: property (iii) of \cref{A1:boundary} with $\ell=6$ gives the numbers
$\tau_{11}(v)$, and property (iv) gives the exchanges.

\subsection{One missing edge}\label{s:nearshort}

In this subsection $D$ is the complete graph on $\{0,\ldots,m\}$ without the edge $0m$.
The two smallest cases are treated by the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:nearfour}
For $m\in\{4,5\}$ the natural order of the complete graph on $\{0,\ldots,m\}$ without the
edge $0m$ is flexible.
\end{lemma}

\begin{proof}
We apply \cref{A2:inner} to the bundles $\mathfrak T$ given by \cref{A2:tab-n4,A2:tab-n5}.
\tabletitle{A2:tab-n4}{The inner arms for $m=4$ and $N=\{1,2,3\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cl@{}}
\toprule
Targets & $L_3,L_4,R_1,R_0$\\
\midrule
\txt{1223} & \txt{3021 41302 1342 01423}\\
\txt{1232} & \txt{3201 41302 1243 03142}\\
\txt{2123} & \txt{3012 42031 1432 02413}\\
\txt{2132} & \txt{3102 42031 1423 03412}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-n5}{The inner arms for $m=5$ and $N=\{1,2,3,4\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cl@{}}
\toprule
Targets & $L_3,L_4,L_5,R_2,R_1,R_0$\\
\midrule
\txt{122334} & \txt{3201 40312 531402 2453 15243 032514}\\
\txt{122433} & \txt{3201 41302 514032 2534 12453 042513}\\
\txt{123324} & \txt{3201 40312 520413 2453 15342 032514}\\
\txt{123423} & \txt{3201 41302 521403 2354 15342 042513}\\
\txt{212334} & \txt{3102 40231 514032 2453 15243 035214}\\
\txt{212433} & \txt{3102 42031 514032 2354 15243 041253}\\
\txt{213324} & \txt{3102 40231 512403 2453 14352 032514}\\
\txt{213423} & \txt{3102 42031 512403 2354 14352 041523}\\
\bottomrule
\end{tabular}
\end{center}
Every row of \cref{A2:tab-n4} has the inventory
\[
  01+12+23+34+2(02+03+13+14+24),
\]
and every row of \cref{A2:tab-n5} has the inventory
\[
  01+12+34+45+2(02+03+04+13+14+15+23+24+25+35).
\]
These are the inventories required in \cref{A2:inner}. In \cref{A2:tab-n4} the first two
targets are $1,2$ in some order and the last two targets are $2,3$ in some order, and all
four combinations occur. So every row allows an exchange between $1$ and $2$ and one
between $2$ and $3$. In \cref{A2:tab-n5} the targets in the positions $1$ and $2$ are
$1,2$, those in the positions $3$ and $5$ are $2,3$, and those in the positions $4$ and
$6$ are $3,4$, in some order each time, and all eight combinations occur. So every row
allows exchanges between $1$ and $2$, between $2$ and $3$, and between $3$ and $4$. Hence
the bundles connect $\{1,\ldots,m-1\}$, and the numbers of words ending at the vertices are
those of \cref{A2:inner}.
\end{proof}

For $6\le m\le10$ we define a left side $\mathcal C_m$ by \cref{A2:concat} or directly.
\begin{itemize}
\item For $6\le m\le9$ the group at $1$ is that of $\mathcal B_{10}$, with the options
\txt{3201 40312} and \txt{3102 40321}. For $m\in\{8,9\}$ the group at $2$ is also that of
$\mathcal B_{10}$, with the options \txt{503142 6024153} and \txt{514203 6053142}. The
last group is given in \cref{A2:tab-near}.
\item For $m=10$ the options of $\mathcal C_{10}$ consist of a member of $\mathcal B_{10}$
and the word $L_{10}=\txt{A1928370546}$.
\end{itemize}

\tabletitle{A2:tab-near}{The last groups of $\mathcal C_m$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclc@{}}
\toprule
$m$ & Starts & Words & Targets\\
\midrule
6 & $5,6$ & \txt{503142 6152043} & \txt{23}\\
 &  & \txt{514203 6134052} & \txt{32}\\
7 & $5,6,7$ & \txt{531402 6051423 71625034} & \txt{234}\\
 &  & \txt{502413 6051432 71625304} & \txt{324}\\
 &  & \txt{503142 6023514 71625043} & \txt{243}\\
 &  & \txt{502314 6150342 71406253} & \txt{423}\\
8 & $7,8$ & \txt{70451623 817250634} & \txt{34}\\
 &  & \txt{71605234 815407263} & \txt{43}\\
9 & $7,8,9$ & \txt{71526043 807163254 9183462705} & \txt{345}\\
 &  & \txt{71506234 807162543 9183640725} & \txt{435}\\
 &  & \txt{71526043 807164325 9183627054} & \txt{354}\\
 &  & \txt{71623405 817062543 9152708364} & \txt{534}\\
\bottomrule
\end{tabular}
\end{center}

The next lemma records the inventories of these sides.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:Csides}
For $6\le m\le10$ the set $\mathcal C_m$ is a left side for $m$ with the inventory in
\cref{A2:tab-invc}, and $[\mathcal C_m]+[\overline{\mathcal C_m}]$ contains every pair
$\langle i,j\rangle$ with $0\le i<j\le m$ except $\langle0,m\rangle$ exactly twice.
\end{lemma}

\tabletitle{A2:tab-invc}{The inventories of the left sides $\mathcal C_m$.}
\begin{center}\smalltable
\begin{tabular}{@{}ll@{}}
\toprule
Side & Inventory\\
\midrule
$[\mathcal C_{6}]$ & \txt{112233445/2233456/345/4}\\
$[\mathcal C_{7}]$ & \txt{11223344556/223344567/33456/45}\\
$[\mathcal C_{8}]$ & \txt{1122334455667/22334455678/3344567/456/5}\\
$[\mathcal C_{9}]$ & \txt{112233445566778/2233445567789/334455667/44568/56}\\
$[\mathcal C_{10}]$ & \txt{11223344556677889/22334455667789A/33445566789/4455678/5567}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
In \cref{A2:tab-near} the first letter of every word is its greatest letter, no letter is
repeated in a word, and the target sequences are those of \cref{A2:group} with
$j=2,2,3,3$. All options for the same $m$ have the same inventory, which is
\[
\begin{array}{ll}
  \txt{2345/3456/45/4}&\text{for }m=6,\\
  \txt{234556/344567/3456/45}&\text{for }m=7,\\
  \txt{4567/5678/3567/46/5}&\text{for }m=8,\\
  \txt{456778/567789/355667/4468/56}&\text{for }m=9.
\end{array}
\]
So the last groups are groups in the sense of \cref{A2:group}. The groups of $\mathcal
B_{10}$ at $1$ and $2$ have the inventories \txt{1234/23/3} and \txt{2356/3445/44/5} by
\cref{A1:inv-ten}. By \cref{A2:concat} the set $\mathcal C_m$ is a left side for $6\le
m\le9$, and adding $01+12$ and the inventories of its groups gives the first four rows of
\cref{A2:tab-invc}.

For $m=10$ the members of $\mathcal B_{10}$ have two words ending at each of $0,1,2,3$ and
one word ending at each of $4,5$, and $\mathcal B_{10}$ connects $\{0,\ldots,5\}$, by
\cref{A1:boundary}. The word $L_{10}$ ends at $6$. So $\mathcal C_{10}$ is a left side for
$10$, and its inventory is the sum of the inventory of $\mathcal B_{10}$ in
\cref{A1:inventories} and the pairs of $L_{10}$.

The coefficient of $\langle i,j\rangle$ in $[\overline{\mathcal C_m}]$ is that of $\langle
m-j,m-i\rangle$ in $[\mathcal C_m]$. The last assertion therefore says that in
\cref{A2:tab-invc} the coefficients of $\langle i,j\rangle$ and $\langle m-j,m-i\rangle$
add up to two for $\langle i,j\rangle\ne\langle0,m\rangle$ and that the coefficient of
$\langle0,m\rangle$ is zero, which is read off from the table. For example, for $m=6$ the
pairs $05$ and $16$ have the coefficients $1$ and $1$, the pair $23$ and its reflection
$34$ have the coefficients $1$ and $1$, and $01$ and $56$ have the coefficients $2$ and
$0$.
\end{proof}

We can now finish part (i) of \cref{prop:dense}. The following lemma also records two
properties of the systems that correspond to those in \cref{A1:Nsystems}.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:nearsix}
For $6\le m\le9$ the product of $\mathcal C_m$ and $\overline{\mathcal C_m}$ is a flexible
set of systems on the complete graph on $\{0,\ldots,m\}$ without the edge $0m$. In all
these systems, and in the systems of \cref{A2:nearfour}, the arm $R_0$ contains all
vertices, and the terminal matching pairs $0^-$ with $1^-$ or $2^-$.
\end{lemma}

\begin{proof}
The first assertion follows from \cref{A2:sides,A2:Csides}. For $6\le m\le9$ every word at
the start $m$ in \cref{A2:tab-near} has $m+1$ letters, and $R_0$ is the reflection of such
a word. In \cref{A2:tab-n4,A2:tab-n5} every word $R_0$ has $m+1$ letters. In the outer
bundle $L_0$ and one of $L_1$ and $L_2$ end at $0$.
\end{proof}

\begin{proof}[Proof of \cref{A2:near}]
This is contained in \cref{A2:nearfour,A2:nearsix}.
\end{proof}

\subsection{Partial attachment at four and five clique vertices}\label{A2:s-fourfive}

For $m\in\{4,5\}$ no edges are deleted, but the greatest vertex of the order is
prescribed. The following lemma treats all cases with $d\le m-2$.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:fourfive}
Let $m\in\{4,5\}$, let $K$ be a complete graph with $m$ vertices, and add a new vertex $u$
whose set $N$ of neighbours in $K$ satisfies $1\le|N|\le m-2$. For every $z\in
V(K)\setminus N$ the resulting graph has a flexible order with smallest vertex $u$ and
greatest vertex $z$.
\end{lemma}

The proof needs one more criterion for flexibility, in which the terminal matching is
found by successive halving of a list. We consider a list $A_1,\ldots,A_{2^r}$ of perfect
matchings of a set $S$ of $2r+2$ ports, where the pairs of every matching are written in a
fixed order, $A_i=\{p_{i,1},\ldots,p_{i,r+1}\}$. For $0\le s\le r$ the \emph{segments of
level $s$} are the $2^s$ sets of $2^{r-s}$ consecutive indices into which
$\{1,\ldots,2^r\}$ is divided. A segment of level $s<r$ is the union of two segments of
level $s+1$, its first and its second half.

\Needspace{5\baselineskip}
\begin{lemma}[Successive halving]\label{A2:halving}
Suppose that for $1\le s\le r$ and for every segment $I$ of level $s-1$ the pairs
$p_{i,1},\ldots,p_{i,s-1}$ do not depend on $i\in I$, and that there are three different
ports $a,b,b'$ such that $p_{i,s}=\{a,b\}$ for all $i$ in the first half of $I$ and
$p_{i,s}=\{a,b'\}$ for all $i$ in the second half. Then $\{A_1,\ldots,A_{2^r}\}$ is
flexible.
\end{lemma}

\begin{proof}
Let $M$ be a perfect matching of $S$. We choose segments $\{1,\ldots,2^r\}=I_0\supset
I_1\supset\cdots\supset I_r$, where $I_s$ has the level $s$, such that the multigraph with
the edge set $M\sqcup\{p_{i,1},\ldots,p_{i,s}\}$, for $i\in I_s$, has no cycle. For $s=0$
this holds. Suppose that $I_{s-1}$ has been chosen, and let $M'$ be the matching induced
by $M$ on the remaining ports after contracting the common pairs
$p_{i,1},\ldots,p_{i,s-1}$. The two pairs $\{a,b\}$ and $\{a,b'\}$ have the port $a$ in
common, so at least one of them does not belong to $M'$. We let $I_s$ be a half of
$I_{s-1}$ for which the $s$-th pair does not belong to $M'$. The path components of the
multigraph for $s-1$ are represented by the pairs of $M'$. The new pair joins the ends of
two different components, so no cycle arises. After $r$ steps $I_r=\{i\}$, and two ports
remain. They form the pair $p_{i,r+1}$, and this pair closes the only perfect matching on
two ports. By \cref{lem:contract} the matching $A_i$ closes $M$.
\end{proof}

\begin{proof}[Proof of \cref{A2:fourfive}]
Every permutation of $V(K)$ extends to an isomorphism between graphs of the kind
considered. Therefore it suffices to find, for each $m$ and each $d$ with $1\le d\le m-2$,
one set $N\subseteq\{1,\ldots,m-1\}$ with $d$ elements for which the natural order of
$\{0,\ldots,m\}$ with $u=0$ is flexible. We then name $z$ by $m$ and choose the other
names such that $N$ is the given set.

\case{$m=4$, $d=1$; $m=5$, $d=2$; $m=5$, $d=3$}
Let $N=\{1,\ldots,d\}$. We apply \cref{A2:inner} to the bundles of
\cref{A2:tab-41,A2:tab-52,A2:tab-53}.
\tabletitle{A2:tab-41}{The inner arms for $m=4$ and $N=\{1\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
Targets & $L_3,R_1,R_0,L_4$ & Exchanges\\
\midrule
\txt{1232} & \txt{31 142 01423 4312} & $12,23$\\
\txt{1322} & \txt{31 1423 0142 4312} & $12,23$\\
\txt{2231} & \txt{312 142 0143 4231} & $12,23$\\
\txt{2321} & \txt{312 143 0142 4231} & $12,23$\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-52}{The inner arms for $m=5$ and $N=\{1,2\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
Targets & $L_3,R_2,L_4,R_1,L_5,R_0$ & Exchanges\\
\midrule
\txt{232314} & \txt{312 253 43102 15423 53241 02514} & $14,23,34$\\
\txt{232341} & \txt{312 2543 4132 14253 51024 02351} & $14,23,34$\\
\txt{233214} & \txt{312 2543 42013 1532 53241 02514} & $14,23,34$\\
\txt{233241} & \txt{312 253 41023 1542 52314 024351} & $14,23,34$\\
\txt{242313} & \txt{312 254 43102 1523 53241 024153} & $13,23,34$\\
\txt{242331} & \txt{312 254 43102 14253 51423 02351} & $13,23,34$\\
\txt{243213} & \txt{312 254 42013 1532 53241 025143} & $13,23,34$\\
\txt{243231} & \txt{312 254 42013 1532 51423 025341} & $13,23,34$\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-53}{The inner arms for $m=5$ and $N=\{1,2,3\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
Targets & $R_2,L_3,L_4,R_1,L_5,R_0$ & Exchanges\\
\midrule
\txt{322413} & \txt{2543 312 41302 15324 530241 01523} & $13,23,34$\\
\txt{322431} & \txt{2543 312 41302 15324 524103 02351} & $13,23,34$\\
\txt{323412} & \txt{2543 312 41023 15324 530241 03152} & $12,23,34$\\
\txt{323421} & \txt{2543 312 41023 15324 51302 035241} & $12,23,34$\\
\txt{422313} & \txt{2534 312 41302 15423 530241 01523} & $13,23,34$\\
\txt{422331} & \txt{2534 312 41302 15423 524103 02351} & $13,23,34$\\
\txt{423312} & \txt{2534 312 41023 15423 530241 03152} & $12,23,34$\\
\txt{423321} & \txt{2534 312 41023 15423 51302 035241} & $12,23,34$\\
\bottomrule
\end{tabular}
\end{center}
The inventories of the rows in the three tables are, respectively,
\begin{gather*}
  01+12+23+34+2(13+14+24),\\
  01+12+34+45+2(02+13+14+15+23+24+25+35),\\
  01+12+34+45+2(02+03+13+14+15+23+24+25+35).
\end{gather*}
These are the inventories required in \cref{A2:inner}. In every target sequence $1$ and
$m-1$ occur once and the other vertices between them occur twice. The last column of the
tables lists, for every row, pairs $u,w$ such that another row of the same table arises by
an exchange between $u$ and $w$. In every row these pairs connect $1,\ldots,m-1$.

\case{$m=4$, $d=2$}
Let $N=\{1,3\}$. We denote the starts $0^-,0^+,1^-,1^+,\ldots,4^-,4^+$ by the digits
$0,1,\ldots,9$ in this order. \Cref{A2:tab-42} gives eight families of words, in the order
of these ten starts, together with the pairs of starts whose words have the same last
letter.
\tabletitle{A2:tab-42}{Eight systems for $m=4$ and $N=\{1,3\}$.}
\begin{center}\smalltable
\begin{tabular}{@{}ll@{}}
\toprule
Pairs of starts & Words\\
\midrule
\txt{02 41 63 58 79} & \txt{0 03241 10 132 21 243 312 34 4103 4}\\
\txt{02 41 63 59 78} & \txt{0 03241 10 1342 21 234 312 3 4103 4}\\
\txt{02 41 68 35 79} & \txt{0 031 10 1423 21 243 3012 34 4132 4}\\
\txt{02 41 68 39 57} & \txt{0 03241 10 134 21 243 312 3 41032 4}\\
\txt{02 46 13 58 79} & \txt{0 03142 10 132 21 243 321 34 4103 4}\\
\txt{02 46 13 59 78} & \txt{0 03142 10 1342 21 234 321 3 4103 4}\\
\txt{02 46 18 35 79} & \txt{0 0312 10 1423 21 243 301 34 4132 4}\\
\txt{02 46 18 37 59} & \txt{0 03142 10 1423 21 234 31 3 43012 4}\\
\bottomrule
\end{tabular}
\end{center}
Eight further families arise from these by replacing $(L_1,L_2)=(10,21)$ by $(1,210)$.
This does not change the inventory. It interchanges the last letters of the words at the
starts $2$ and $4$, so the pairs of starts of a new family arise from those of the old one
by interchanging the digits $2$ and $4$.

All words satisfy the sign conditions, and all families have the inventory
$2(01+03+12+13+14+23+24+34)$. Every vertex is the last letter of two words. So the sixteen
families are systems. We list the eight terminal matchings of \cref{A2:tab-42} in the
order of the table, followed by the eight new ones in the same order, and verify the
hypothesis of \cref{A2:halving} with $r=4$. The first pair is \txt{02} in the first half
and \txt{04} in the second half. In the first half the second pair is \txt{41} in the
first four rows and \txt{46} in the other four. The third pairs in the four segments of
two rows are \txt{63}, \txt{68}, \txt{13}, \txt{18}. So the alternatives are \txt{63} and
\txt{68} after \txt{41}, and \txt{13} and \txt{18} after \txt{46}. The fourth pairs are
the alternatives \txt{58}, \txt{59}, then \txt{35}, \txt{39}, then \txt{58}, \txt{59}, and
finally \txt{35}, \txt{37}. Each time the two alternatives have exactly one start in
common. In the second half the same holds after the interchange of $2$ and $4$. By
\cref{A2:halving} the set of the sixteen systems is flexible.

\case{$m=5$, $d=1$}
Let $N=\{1\}$. We apply \cref{A2:blocks} to $\mathfrak O$, $\overline{\mathfrak O}$, the
bundle with the single option $R_2=253$, the bundle on $\{3^-,4^-\}$ with the options
$(31,412)$ and $(312,41)$, and a bundle $\mathfrak T$ on $\{5^-,1^+,0^+\}$ with six
options. An option of $\mathfrak T$ is given by a row of the following table. The arm
$L_5$ is the word in the first column. One of the two words in the second column is $R_1$,
and the other one with the letter $0$ prefixed is $R_0$; both assignments are allowed.
\begin{center}\smalltable
\begin{tabular}{@{}llcc@{}}
\toprule
$L_5$ & Two words at $1$ & Target of $L_5$ & Targets of the two words\\
\midrule
\txt{51432} & \txt{13524}, \txt{15423} & $2$ & $4,3$\\
\txt{51423} & \txt{13524}, \txt{15432} & $3$ & $4,2$\\
\txt{51324} & \txt{14352}, \txt{15423} & $4$ & $2,3$\\
\bottomrule
\end{tabular}
\end{center}
The three words of every row have the inventory $13+14+25+34+35+45+2(15+23+24)$, and the
prefix adds $01$. The two outer bundles contribute $01+12+34+45$, the word $R_2$
contributes $25+35$, and the options at $3^-,4^-$ contribute $12+13+14$. The sum of all
inventories is twice the sum of the edges of $D$. The six options of $\mathfrak T$ have
the six permutations of $2,3,4$ as target sequences, so $\mathfrak T$ connects
$\{2,3,4\}$. The bundle at $3^-,4^-$ connects $\{1,2\}$, and one of its words ends at $1$
and the other at $2$. Together with the words of the outer bundles, which end at $0,0,1$
and $5,5,4$, and with $R_2$, which ends at $3$, exactly two words end at every vertex. The
sets $\{0,1\},\{1,2\},\{2,3,4\},\{4,5\}$ link all vertices.
\end{proof}

For $d=1$ the graph of \cref{A2:fourfive} is the graph $\Lambda_m$, in which $1,\ldots,m$
form a complete graph and $0$ is a leaf at $1$. The next lemma records properties of the
systems of the preceding proof on this graph, which are used in \cref{s:doubleclique}.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:fourfive-leaf}
Let $m\in\{4,5\}$. The natural order of $\Lambda_m$ has a flexible set of systems in all
of whose members the arms $L_0,L_1,L_2$ are given by \eqref{A1:common}, the arm $R_0$
begins with $0,1$ and contains $m$, and the arm $R_1$ is non-trivial. For $m=4$ the arm
$R_0$ begins with $0,1,4$ and the arm $R_1$ begins with $1,4$ in every member.
\end{lemma}

\begin{proof}
We take the sets of systems of the proof of \cref{A2:fourfive} for $N=\{1\}$, which are
flexible. In both of them the arms at the starts $0^-,1^-,2^-$ are those of the bundle
$\mathfrak O$, and these are given by \eqref{A1:common}. For $m=4$ the arms $R_1$ and $R_0$
are listed in \cref{A2:tab-41}: the arm $R_1$ is \txt{142}, \txt{1423} or \txt{143}, and
$R_0$ is \txt{01423}, \txt{0142} or \txt{0143}. For $m=5$ the arm $R_1$ is one of the two
words at $1$ in a row of the table of the bundle $\mathfrak T$, and $R_0$ is the other one
with the letter $0$ prefixed. All these words have at least two letters and contain $5$.
\end{proof}

\subsection{Inventory rules for six to eleven clique vertices}\label{s:rules}

For $6\le m\le11$ let $\Lambda_m$ be the graph on $\{0,\ldots,m\}$ in which $1,\ldots,m$
form a complete graph and $0$ is a leaf at $1$, as in \cref{s:largeclique}. We now define
the left sides for $\Lambda_m$ and for the graphs that arise by changing the neighbours of
$0$ and by deleting edges. \Cref{A2:tab-fp,A2:tab-d,A2:tab-q} specify them as follows. A
row names two or three groups of \cref{s:grouptables}, which are a group at $1$, a group
at $2$ and, for $m\ge8$, a group at $3$; for $m=11$ there is a fourth group, at $4$. The
corresponding side is the product of $\mathfrak O$ and these groups. For $m=11$ we put
$\mathcal F_{11}=\mathcal B_{12}$. A set of digits is written as a word, and a dash in the
position of $O$ denotes the empty set.

\tabletitle{A2:tab-fp}{The left sides $\mathcal F_m$ and $\mathcal P_m(N)$.}
\begin{center}\smalltable
\begin{tabular}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
Side & Groups & Side & Groups & Side & Groups\\
\midrule
$\mathcal F_{6}$ & $3,13$ & $\mathcal P_{7}(1456)$ & $4,39$ & $\mathcal P_{9}(145678)$ & $4,26,67$\\
$\mathcal F_{7}$ & $1,35$ & $\mathcal P_{7}(156)$ & $1,38$ & $\mathcal P_{9}(15678)$ & $1,25,66$\\
$\mathcal F_{8}$ & $1,14,48$ & $\mathcal P_{7}(16)$ & $1,36$ & $\mathcal P_{9}(1678)$ & $1,17,66$\\
$\mathcal F_{9}$ & $1,14,62$ & $\mathcal P_{8}(134567)$ & $8,24,53$ & $\mathcal P_{9}(178)$ & $1,20,63$\\
$\mathcal F_{10}$ & $1,14,77$ & $\mathcal P_{8}(14567)$ & $4,24,53$ & $\mathcal P_{9}(18)$ & $1,20,61$\\
$\mathcal P_{6}(1345)$ & $8,23$ & $\mathcal P_{8}(1567)$ & $1,25,52$ & $\mathcal P_{10}(189)$ & $1,14,79$\\
$\mathcal P_{6}(145)$ & $4,23$ & $\mathcal P_{8}(167)$ & $1,17,52$ & $\mathcal P_{10}(19)$ & $1,14,78$\\
$\mathcal P_{6}(15)$ & $3,16$ & $\mathcal P_{8}(17)$ & $1,14,51$ &  & \\
$\mathcal P_{7}(13456)$ & $8,39$ & $\mathcal P_{9}(1345678)$ & $8,26,67$ &  & \\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-d}{The left sides $\mathcal D_m(O;J)$.}
\begin{center}\smalltable
\begin{tabular}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
Side & Groups & Side & Groups & Side & Groups\\
\midrule
$\mathcal D_{6}(-;13)$ & $7,31$ & $\mathcal D_{8}(-;13,24)$ & $6,28,55$ & $\mathcal D_{9}(2;13)$ & $5,29,70$\\
$\mathcal D_{6}(2;13)$ & $5,27$ & $\mathcal D_{8}(2;13)$ & $5,29,56$ & $\mathcal D_{9}(23;14)$ & $4,18,71$\\
$\mathcal D_{7}(-;13)$ & $7,41$ & $\mathcal D_{8}(23;14)$ & $4,18,57$ & $\mathcal D_{9}(234;15)$ & $1,30,64$\\
$\mathcal D_{7}(2;13)$ & $5,40$ & $\mathcal D_{8}(246;13)$ & $5,21,49$ & $\mathcal D_{9}(2345;17)$ & $1,17,65$\\
$\mathcal D_{7}(25;13)$ & $5,37$ & $\mathcal D_{9}(-;13)$ & $7,32,68$ &  & \\
$\mathcal D_{8}(-;13)$ & $7,32,54$ & $\mathcal D_{9}(-;13,24)$ & $6,28,69$ &  & \\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-q}{The left sides $\mathcal Q_m(Y)$.}
\begin{center}\smalltable
\begin{tabular}{@{}ll@{\qquad}ll@{\qquad}ll@{}}
\toprule
Side & Groups & Side & Groups & Side & Groups\\
\midrule
$\mathcal Q_{7}(3)$ & $2,34$ & $\mathcal Q_{9}(345)$ & $2,10,60$ & $\mathcal Q_{11}(3)$ & $2,22,47,80$\\
$\mathcal Q_{7}(45)$ & $2,33$ & $\mathcal Q_{9}(3456)$ & $2,9,59$ & $\mathcal Q_{11}(34)$ & $2,11,45,85$\\
$\mathcal Q_{8}(3)$ & $2,19,43$ & $\mathcal Q_{10}(3)$ & $2,22,73$ & $\mathcal Q_{11}(345)$ & $2,9,50,82$\\
$\mathcal Q_{8}(34)$ & $2,12,43$ & $\mathcal Q_{10}(34)$ & $2,11,75$ & $\mathcal Q_{11}(3456)$ & $2,9,46,83$\\
$\mathcal Q_{8}(345)$ & $2,10,44$ & $\mathcal Q_{10}(345)$ & $2,9,76$ & $\mathcal Q_{11}(34567)$ & $2,9,42,84$\\
$\mathcal Q_{9}(3)$ & $2,22,58$ & $\mathcal Q_{10}(3456)$ & $2,9,74$ & $\mathcal Q_{11}(345678)$ & $2,9,42,81$\\
$\mathcal Q_{9}(34)$ & $2,15,58$ & $\mathcal Q_{10}(34568)$ & $2,9,72$ &  & \\
\bottomrule
\end{tabular}
\end{center}

The meaning of the names is given by the inventories in the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}[Inventory rules]\label{A2:rules}
All sets in \cref{A2:tab-fp,A2:tab-d,A2:tab-q} and the set $\mathcal F_{11}$ are left
sides for the respective $m$. The inventories of the sets $\mathcal F_m$ are given in
\cref{A2:tab-invf}, and for all other sets in the tables
\begin{align*}
  [\mathcal P_m(N)]&=[\mathcal C_m]-2\sum_{\substack{1\le x\le m-1\\x\notin N}}
    \langle0,x\rangle,\\
  [\mathcal D_m(O;J)]&=[\mathcal C_m]-2\sum_{x\in O}\langle0,x\rangle-2\sum_{e\in J}e,\\
  [\mathcal Q_m(Y)]&=[\mathcal F_m]-2\sum_{y\in Y}\langle1,y\rangle .
\end{align*}
\end{lemma}

\tabletitle{A2:tab-invf}{The inventories of $\mathcal F_m$ and $\mathcal F_m^+$.}
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$m$ & Side & Inventory\\
\midrule
6 & $[\mathcal F_m]$ & \txt{1/22334556/345/4}\\
 & $[\mathcal F_m^+]$ & \txt{1/46/34566/45566/5566/66}\\
7 & $[\mathcal F_m]$ & \txt{1/2233445566/33467/45}\\
 & $[\mathcal F_m^+]$ & \txt{1/77/45567/456677/556677/6677/77}\\
8 & $[\mathcal F_m]$ & \txt{1/223344556778/3344567/456/5}\\
 & $[\mathcal F_m^+]$ & \txt{1/68/56788/4567788/5667788/667788/7788/88}\\
9 & $[\mathcal F_m]$ & \txt{1/22334455667889/334456678/44556/57}\\
 & $[\mathcal F_m^+]$ & \txt{1/79/57899/6778899/56678899/66778899/778899/8899/99}\\
10 & $[\mathcal F_m]$ & \txt{1/223344556678899A/33445566789/4455677/5567}\\
 & $[\mathcal F_m^+]$ & \txt{1/7A/789AA/68899AA/678899AA/66778899AA/}\\
 &  & \txt{778899AA/8899AA/99AA/AA}\\
11 & $[\mathcal F_m]$ & \txt{1/223344556677889AAB/334455667789A/445567789/55667/68}\\
 & $[\mathcal F_m^+]$ & \txt{1/9B/89ABB/689AABB/78899AABB/677899AABB/}\\
 &  & \txt{778899AABB/8899AABB/99AABB/AABB/BB}\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}
By \cref{A2:groups} the numbered sets are groups, and by the headings of
\cref{A2:tab-g2,A2:tab-g2b,A2:tab-g3,A2:tab-g3b,A2:tab-g3c,A2:tab-g4} the groups in every
row are at $1,2,\ldots,t$ and have the sizes required in \cref{A2:concat}. So all sets are
left sides. For $\mathcal F_{11}=\mathcal B_{12}$ this was shown in \cref{A2:s-blocks}.
The inventory of a side is the sum of $01+12$ and the inventories of its groups in
\cref{A2:tab-i1,A2:tab-i2,A2:tab-i3,A2:tab-i4}. For $\mathcal F_m$ with $m\le10$ this sum
is the row of \cref{A2:tab-invf}, and for $m=11$ the inventory is that of
\cref{A1:inventories}. For the other sets the sum is compared with the inventory of
$\mathcal C_m$ in \cref{A2:tab-invc} or that of $\mathcal F_m$. In every case it differs
by exactly the stated pairs, each with coefficient two.
\end{proof}

We carry out one comparison of each kind. For $\mathcal P_6(145)$ the groups 4 and 23 have
the inventories \txt{14/23} and \txt{45/3456/345/4}, and with $01+12$ the sum is
\txt{11445/2233456/345/4}, which is $[\mathcal C_6]-2(02)-2(03)$. For $\mathcal D_6(2;13)$
the groups 5 and 27 have the inventories \txt{13/24} and \txt{3445/56/345/4}, and the sum
\txt{1133445/22456/345/4} is $[\mathcal C_6]-2(02)-2(13)$. For $\mathcal Q_7(3)$ the
groups 2 and 34 give the sum \txt{1/22445566/33467/45}, which is $[\mathcal F_7]-2(13)$.

\subhead{Right sides for a leaf}
To complete $\mathcal F_m$ to systems on $\Lambda_m$ we need right sides with the
complementary inventories. For $6\le m\le11$ let $\mathcal F_m^+$ be the product of the
following bundles. The first one is the reflection of a part of $\mathcal B_{10}$, which
consists of $\mathfrak O$ and the first groups of $\mathcal B_{10}$. The others are given
by \cref{A2:tab-right}, where the two entries for $R_1,R_0$ are the options of one bundle,
and the word $R_2$, if it is given, is the only option of a further bundle.

\tabletitle{A2:tab-right}{The right sides $\mathcal F_m^+$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclcl@{}}
\toprule
$m$ & Part of $\mathcal B_{10}$ & Its reflection & $R_2$ & $R_1,R_0$\\
\midrule
6 & $L_0,\ldots,L_4$ & $R_6,\ldots,R_2$ & & \txt{146253 016324}\\
 & & & & \txt{163524 014623}\\
7 & $L_0,\ldots,L_4$ & $R_7,\ldots,R_3$ & \txt{257463} & \txt{1726354 0173425}\\
 & & & & \txt{1726345 0173524}\\
8 & $L_0,\ldots,L_6$ & $R_8,\ldots,R_2$ & & \txt{16527384 01826345}\\
 & & & & \txt{16273845 01825634}\\
9 & $L_0,\ldots,L_6$ & $R_9,\ldots,R_3$ & \txt{27659384} & \txt{173829465 019254736}\\
 & & & & \txt{192837456 017364925}\\
10 & $L_0,\ldots,L_9$ & $R_{10},\ldots,R_1$ & & \txt{017283A564} (only $R_0$)\\
11 & $L_0,\ldots,L_9$ & $R_{11},\ldots,R_2$ & & \txt{193A284B675 01B29483657}\\
\bottomrule
\end{tabular}
\end{center}

The following lemma gives flexible orders for $d=1$.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:leafshort}
Let $6\le m\le11$. The set $\mathcal F_m^+$ is a right side for $m$ with the inventory in
\cref{A2:tab-invf}, and the product of $\mathcal F_m$ and $\mathcal F_m^+$ is a flexible
set of systems on the natural order of $\Lambda_m$. In every option of $\mathcal F_m^+$
the arm $R_0$ begins with $0,1$ and contains $m$, and the arm $R_1$ is non-trivial.
\end{lemma}

\begin{proof}
In \cref{A2:tab-right} the first letter of every word is its smallest letter, no letter is
repeated in a word, and the two options for $R_1,R_0$ have the same inventory. The part of
$\mathcal B_{10}$ up to $L_4$, $L_6$ or $L_9$ is the product of $\mathfrak O$ and one, two
or three groups. By the count in the proof of \cref{A2:concat} its words end at the
vertices
\[
  0,0,1,1,2,\qquad 0,0,1,1,2,2,3,\qquad 0,0,1,1,2,2,3,3,4,5,
\]
respectively, and it connects $\{0,1,2\}$, $\{0,1,2,3\}$ and $\{0,\ldots,5\}$. We obtain
the following last letters.
\begin{center}\smalltable
\begin{tabular}{@{}cllcc@{}}
\toprule
$m$ & Reflected part & Connected & $R_2$ & $R_1,R_0$\\
\midrule
6 & $6,6,5,5,4$ & $4,5,6$ & & $3,4$ or $4,3$\\
7 & $7,7,6,6,5$ & $5,6,7$ & $3$ & $4,5$ or $5,4$\\
8 & $8,8,7,7,6,6,5$ & $5,6,7,8$ & & $4,5$ or $5,4$\\
9 & $9,9,8,8,7,7,6$ & $6,7,8,9$ & $4$ & $5,6$ or $6,5$\\
10 & $10,10,9,9,8,8,7,7,6,5$ & $5,\ldots,10$ & & $4$ (only $R_0$)\\
11 & $11,11,10,10,9,9,8,8,7,6$ & $6,\ldots,11$ & & $5,7$\\
\bottomrule
\end{tabular}
\end{center}
In every row $2-\tau_m(v)$ words end at $v$. The reflected part, together with the
exchange between the last letters of $R_1$ and $R_0$ for $m\le9$, connects
$\{c,\ldots,m\}$. So $\mathcal F_m^+$ is a right side. Its inventory is the sum of the
reflection of the inventory of the part of $\mathcal B_{10}$, which is given by
\cref{A1:inv-ten}, and the pairs of the words in \cref{A2:tab-right}. This gives
\cref{A2:tab-invf}, in which the two inventories for every $m$ add up to
$2(01)+2\sum_{1\le i<j\le m}\langle i,j\rangle=2\sum_{e\in E(\Lambda_m)}e$. By
\cref{A2:sides} the product is a flexible set of systems on $\Lambda_m$. The last
assertion is read off from \cref{A2:tab-right}; for $m=10$ the arm $R_1$ is the reflection
of a word at the start $9^-$ in \cref{lcl:base}.
\end{proof}

The sides $\mathcal Q_m(Y)$ will be used in \cref{s:doubleclique}. The next lemma
describes the systems that they provide.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:deleteone}
For every set $\mathcal Q_m(Y)$ in \cref{A2:tab-q} the product of $\mathcal Q_m(Y)$ and
$\mathcal F_m^+$ is a flexible set of systems on the natural order of the graph obtained
from $\Lambda_m$ by deleting the edges $1y$ with $y\in Y$. In all these systems
$L_0,L_1,L_2$ are given by \eqref{A1:common}.
\end{lemma}

\begin{proof}
By \cref{A2:rules,A2:leafshort} the sum of the two inventories is
\[
  2\sum_{e\in E(\Lambda_m)}e-2\sum_{y\in Y}\langle1,y\rangle ,
\]
and \cref{A2:sides} applies. The first three arms belong to the outer bundle.
\end{proof}

\subhead{More neighbours without deleted edges}
The next lemma treats the case $E_0=\varnothing$ for $2\le d\le m-2$.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:contacts}
Let $6\le m\le9$ and $2\le d\le m-2$, or $m=10$ and $d\in\{2,3\}$, or $m=11$ and
$d\in\{2,3,4\}$. Then \cref{A2:partial}\textup{(ii)} holds for $E_0=\varnothing$.
\end{lemma}

\begin{proof}
It suffices to consider one set $N$ of $d$ vertices for each $m$ and $d$.

Let $m\le10$. \Cref{A2:tab-fp} contains exactly one set $\mathcal P_m(N)$ with $|N|=d$. By
\cref{A2:rules,A2:Csides} the inventories of $\mathcal P_m(N)$ and of $\overline{\mathcal
C_m}$ add up to twice the sum of all pairs in $\{0,\ldots,m\}$ except $0m$ and the pairs
$\langle0,x\rangle$ with $1\le x\le m-1$ and $x\notin N$. By \cref{A2:sides} the natural
order of the graph, in which $1,\ldots,m$ form a complete graph and $0$ has the set $N$ of
neighbours, is flexible.

Let $m=11$. For $d=3$ and $d=4$ we use the $6$-boundaries $\mathcal
B_{12}(67,\varnothing)$ and $\mathcal B_{12}(678,\varnothing)$ of \cref{lcl:twelve}, which
are left sides for $11$. By \cref{A1:bound} their inventories arise from that of $\mathcal
B_{12}$ by adding $2(06+07)$ and $2(06+07+08)$. By \cref{A2:leafshort,A2:sides} their
products with $\mathcal F_{11}^+$ are flexible sets of systems on the graphs in which $0$
has the neighbours $1,6,7$ and $1,6,7,8$.

For $m=11$ and $d=2$ we change the systems of \cref{A2:leafshort}. In every member of
$\mathcal B_{12}$ the word $L_{11}$ begins with $11,1,10$ and does not contain $0$, and
$R_0=\txt{01B29483657}$ does not contain $10$. We insert $0$ between $1$ and $10$ on
$L_{11}$ and $10$ between $0$ and $1$ on $R_0$. The new words satisfy the sign conditions
and have the same last letters. The inventory changes by
\[
  \bigl(01+\langle0,10\rangle-\langle1,10\rangle\bigr)
  +\bigl(\langle0,10\rangle+\langle1,10\rangle-01\bigr)=2\langle0,10\rangle .
\]
So the new families are systems on the graph in which $0$ has the neighbours $1$ and $10$.
They have the same terminal matchings as the systems of \cref{A2:leafshort}, so they form
a flexible set.
\end{proof}

\subhead{Two or three neighbours and one deleted edge}
For $m\ge8$ this case follows from \cref{lcl:small}, as stated in the following lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:smalldelete}
Let $8\le m\le11$ and $d\in\{2,3\}$. Then \cref{A2:partial}\textup{(ii)} holds for
$|E_0|=1$.
\end{lemma}

\begin{proof}
The first two groups of $\mathcal F_m$ have the options \txt{31 412} and \txt{312 41} at
the starts $3,4$ and the options \txt{5132 61423} and \txt{51423 6132} at $5,6$. For
$m\le10$ these are the groups 1 and 14, and for $m=11$ they are groups of $\mathcal
B_{12}$. Let $\mathcal R$ be the product of the remaining groups of $\mathcal F_m$ and
$\mathcal F_m^+$. By \cref{A2:leafshort} the first hypothesis of \cref{lcl:small} holds.
The remaining groups of $\mathcal F_m$ are at $3$ and, for $m=11$, at $4$, and by the
proof of \cref{A2:concat} they connect $\{3,\ldots,c\}$. Since $\mathcal F_m^+$ connects
$\{c,\ldots,m\}$, the exchanges within $\mathcal R$ connect $3,\ldots,m$ at every member.
By \cref{lcl:small} the natural order is flexible for the graphs in which $0$ has the
neighbours $1,3$ or $1,2,3$ and the edge $13$ is deleted.
\end{proof}

\subhead{Deletion of several edges}
The following lemma treats most of the cases with $d\ge4$ and $E_0\ne\varnothing$.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:delete}
Let $6\le m\le9$, $4\le d\le m-1$ and $1\le e\le\lfloor d/2\rfloor$, where $e=1$ if $m=6$
and $e\le2$ if $m=7$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|=e$.
\end{lemma}

\begin{proof}
For every $m$ and $d$ we use the set $N=\{1,\ldots,m-1\}\setminus O$ of neighbours of $0$,
where $O$ is given in \cref{A2:tab-del}. The left side is $\mathcal D_m(O;J)$ and the
right side is the reflection of $\mathcal C_m$ or of $\mathcal D_m(-;J')$, where $J$ and
$J'$ are given in the table; the last column lists the reflections of the pairs in $J'$.
\tabletitle{A2:tab-del}{Deleted edges for $6\le m\le9$.}
\begin{center}\smalltable
\begin{tabular}{@{}ccclccc@{}}
\toprule
$m$ & $d$ & $O$ & $N$ & $J$ & $J'$ & Reflection of $J'$\\
\midrule
6 & 4 & $2$ & $1345$ & $13$ & --- & ---\\
6 & 5 & --- & $12345$ & $13$ & --- & ---\\
7 & 4 & $25$ & $1346$ & $13$ & $13$ & $46$\\
7 & 5 & $2$ & $13456$ & $13$ & $13$ & $46$\\
7 & 6 & --- & $123456$ & $13$ & $13$ & $46$\\
8 & 4 & $246$ & $1357$ & $13$ & $13$ & $57$\\
8 & 5 & $23$ & $14567$ & $14$ & $13$ & $57$\\
8 & 6 & $2$ & $134567$ & $13$ & $13,24$ & $57,46$\\
8 & 7 & --- & $1234567$ & $13,24$ & $13$ & $57$\\
9 & 4 & $2345$ & $1678$ & $17$ & $13$ & $68$\\
9 & 5 & $234$ & $15678$ & $15$ & $13$ & $68$\\
9 & 6 & $23$ & $145678$ & $14$ & $13,24$ & $68,57$\\
9 & 7 & $2$ & $1345678$ & $13$ & $13,24$ & $68,57$\\
9 & 8 & --- & $12345678$ & $13,24$ & $13,24$ & $68,57$\\
\bottomrule
\end{tabular}
\end{center}
In every row the pairs in $J$ and the reflected pairs are disjoint, and all their ends
belong to $N$. All required sides of the form $\mathcal D_m(O;J)$ are listed in \cref{A2:tab-d}. This includes the sides
in which a set $\{13,24\}$ is replaced by $\{13\}$, and the row $\mathcal D_m(-;13)$ for
$J'=\{13\}$. We delete $e$ edges in the following way.
\begin{itemize}
\item For $e=1$ we use one pair at the left, which is the pair in $J$, or $13$ if $J$ has
two elements, and the right side $\overline{\mathcal C_m}$.
\item For $e=2$ we use the same left side and the reflection of $\mathcal D_m(-;13)$.
\item For $e=3$ we have $m\in\{8,9\}$ and $d\ge6$, and one of $J$ and $J'$ has two
elements. We use two pairs on this side and one pair on the other side.
\item For $e=4$ we have $m=9$ and $d=8$, and we use $J$ and $J'$.
\end{itemize}
Let $J_1$ be the set of the pairs used at the left and $J_1'$ the set of the pairs used at
the right, before reflection. By \cref{A2:rules,A2:Csides} the inventories of the two
sides add up to twice the sum of all pairs in $\{0,\ldots,m\}$ except $0m$, the pairs $0x$
with $x\in O$, the pairs in $J_1$ and the reflections of the pairs in $J_1'$. By
\cref{A2:sides} the natural order of the graph with the set $N$ of neighbours of $0$ and
these $e$ deleted edges is flexible.
\end{proof}

One pair $m,d$ with $m\ge8$ remains. The following lemma treats it.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:eleven}
Let $m=11$ and $d=4$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|\in\{1,2\}$.
\end{lemma}

\begin{proof}
Let $N=\{1,6,7,8\}$. The left side is the $6$-boundary $\mathcal B_{12}(678,\{17\})$ of
\cref{lcl:twelve}. The right side is $\mathcal F_{11}^+$, or it arises if we replace in
$\mathcal F_{11}^+$ the reflection of $\mathcal B_{10}$ by the reflection of the
$5$-boundary $\mathcal B_{10}(0,\{35\})$ of \cref{lcl:ten}. The latter has the same
starts, the same numbers of words ending at each vertex and the same connected set as
$\mathcal B_{10}$, so the result is again a right side. By \cref{A1:bound} its inventory
is $[\mathcal F_{11}^+]-2(68)$, because $68$ is the reflection of $35$. By
\cref{A1:bound,A2:leafshort,A2:sides} the natural order is flexible for the graphs in
which $0$ has the neighbours $1,6,7,8$ and in which $17$, or $17$ and $68$, are deleted.
\end{proof}

\subsection{The remaining matching deletions at six and seven clique
vertices}\label{A2:s-remaining}

There remain the cases $m\in\{6,7\}$ and $d\in\{2,3\}$ with one deleted edge, $m=6$ and
$d\in\{4,5\}$ with two deleted edges, and $m=7$ and $d=6$ with three deleted edges. For
$m=6$ the set of systems from which we choose depends on the exterior matching $M$. After
some pairs of the terminal matching have been fixed, the exchange argument is applied to
the remaining pairs. The next lemma states this procedure.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:reduce}
Let $\mathfrak S$ be a nonempty set of systems on an ordered graph $D$, and let $M$ be a
perfect matching of $\signset(D)$. Let $S_1$ be a nonempty subset of $\signset(D)$, let
$M_1$ be a perfect matching of $S_1$, and let $W$ be a set of vertices. Suppose that for
every $\Sigma\in\mathfrak S$ there is a perfect matching $A_1(\Sigma)$ of $S_1$, whose
pairs are labelled bijectively by the elements of $W$, with the following properties.
\begin{enumerate}
\item If $A_1(\Sigma)$ closes $M_1$, then $A(\Sigma)$ closes $M$.
\item The graph on $W$ is connected in which $u$ and $w$ are adjacent if there is a
$\Sigma'\in\mathfrak S$ such that $A_1(\Sigma')\ne A_1(\Sigma)$ and $A_1(\Sigma')$ agrees
with $A_1(\Sigma)$ outside the four ports of the pairs with the labels $u$ and $w$.
\end{enumerate}
Then some member of $\mathfrak S$ closes $M$.
\end{lemma}

\begin{proof}
By (ii) and \cref{lem:exchange} the set $\{A_1(\Sigma):\Sigma\in\mathfrak S\}$ is
flexible. We choose $\Sigma$ such that $A_1(\Sigma)$ closes $M_1$ and apply (i).
\end{proof}

We shall use the lemma in two situations. In the first one a set $B$ of pairs is contained
in $A(\Sigma)$ for all $\Sigma\in\mathfrak S$, and the multigraph $(\signset(D),M\sqcup
B)$ has no cycle. Then we take the ports outside $B$ as $S_1$, the induced matching $M/B$
as $M_1$ and $A(\Sigma)\setminus B$ as $A_1(\Sigma)$, where the label of a pair is the
common terminal vertex of its two arms. Property (i) is \cref{lem:contract}. In the second
one the matching to be closed contains a pair $\{p_1,p_2\}$ of ports whose arms end at
different vertices $u_1$ and $u_2$. If $q_i$ is the port paired with $p_i$, then by
\cref{lem:link} we may remove $p_1,p_2$ and replace the pairs $\{p_1,q_1\}$ and
$\{p_2,q_2\}$ by $\{q_1,q_2\}$. We say that the new pair \emph{joins} the two pairs, and
we label it by $u_2$.

In both situations an exchange between two vertices $u,w\in W$ within a bundle of
$\mathfrak S$, which does not change the terminal vertices of the removed ports, gives an
adjacency of $u$ and $w$ in (ii).

The first application concerns $m=6$ and few neighbours.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:sixlow}
Let $m=6$ and $d\in\{2,3\}$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|=1$.
\end{lemma}

\begin{proof}
Let $N=\{1,3\}$ for $d=2$ and $N=\{1,2,3\}$ for $d=3$, and let $E_0=\{13\}$. Let $D$ be
the resulting graph on $\{0,\ldots,6\}$. For the positive starts we use the right side
$\mathcal F_6^+$, which connects $\{3,4,5,6\}$ and none of whose words ends at $0,1,2$. By
\cref{A2:tab-invf} the words at the negative starts must have the inventory
\begin{equation}\label{A2:sixinv}
  [\mathcal F_6]+2(03)-2(13)
  =01+2(03+12+15)+14+16+23+24+25+34
\end{equation}
for $d=2$, and for $d=3$ this inventory plus $2(02)$. Their last letters must be
$0,0,1,1,2,2,3$ in some order. In all cases we put $L_0=0$ and $L_1=1$. Let $M$ be a
perfect matching of $\signset(D)$.

\case{The case $\{1^-,2^-\}\in M$}
We put $L_2=2$ and use the following words. For every bijection
$f:\{4^-,5^-,6^-\}\to\{0,2,3\}$ with $f(4^-)\ne0$ the arm at $4^-$, $5^-$ or $6^-$ is the
word with first letter $4$, $5$ or $6$ in the column of the assigned letter.
\begin{center}\smalltable
\begin{tabular}{@{}cclll@{}}
\toprule
$d$ & $L_3$ & Assigned $0$ & Assigned $2$ & Assigned $3$\\
\midrule
2 & \txt{301} & \txt{512430 6152430} & \txt{412 512 6152} & \txt{4123 5123 61523}\\
3 & \txt{3201} & \txt{512430 6152430} & \txt{412 512 6152} & \txt{41203 51203 615203}\\
\bottomrule
\end{tabular}
\end{center}
Every word has its greatest letter first and has no repeated letter. Let $d=2$. The word
$L_3$ has the pairs $01+03$, and the initial parts \txt{412}, \txt{512}, \txt{6152} have
the pairs $2(12+15)+14+16+25$. The letter $3$ that is appended for the assigned letter $3$
adds $23$, and the letters $4,3,0$ that are appended for the assigned letter $0$ add
$24+34+03$. The sum is \eqref{A2:sixinv}. For $d=3$ the pair $03$ in $L_3$ is replaced by
$23+02$, and the pair $23$ in the arm that is assigned $3$ is replaced by $02+03$. This
adds $2(02)$.

The arms $L_1$ and $L_3$ end at $1$. By the assumption on $M$ the pair $\{1^-,3^-\}$ is
not in $M$. So $(\signset(D),M\sqcup B)$ with $B=\{\{1^-,3^-\}\}$ has no cycle, and we are
in the first situation above with $W=\{0,2,3,4,5,6\}$. We verify property (ii) of
\cref{A2:reduce}. If $f(4^-)=2$, then $5^-,6^-$ are assigned $0$ and $3$. Interchanging
these two values is an exchange between $0$ and $3$, and interchanging the values of $4^-$
and of the start assigned $3$ is an exchange between $2$ and $3$. If $f(4^-)=3$, then in
the same way there are an exchange between $0$ and $2$ and one between $2$ and $3$. The
exchanges within $\mathcal F_6^+$ connect $3,4,5,6$. So all of $W$ is connected, and some
system closes $M$.

\case{The case $\{1^-,2^-\}\notin M$}
We put $L_2=21$. The arms at $1^-$ and $2^-$ end at $1$, and we contract the pair
$\{1^-,2^-\}$. Let $M'$ be the induced matching on the other ports. The four remaining
arms are given by a row of the following table.
\begin{center}\smalltable
\begin{tabular}{@{}cllc@{}}
\toprule
Row & $L_3,L_4,L_5,L_6$ for $d=2$ & $L_3,L_4,L_5,L_6$ for $d=3$ & Targets\\
\midrule
1 & \txt{30 42103 51432 6152} & \txt{320 42103 514302 6152} & \txt{0322}\\
2 & \txt{30 412 510342 61523} & \txt{320 412 510342 615203} & \txt{0223}\\
3 & \txt{32 4103 512430 6152} & \txt{302 41023 512430 6152} & \txt{2302}\\
4 & \txt{32 412 5103 6152430} & \txt{302 412 51023 6152430} & \txt{2230}\\
\bottomrule
\end{tabular}
\end{center}
All words have their greatest letter first and no repeated letter. In each row the four
words have, for $d=2$, the inventory \eqref{A2:sixinv} diminished by $12$, which is the
contribution of $L_2$, and for $d=3$ the same inventory plus $2(02)$. The last letters are
those required.

If $\{0^-,3^-\}\notin M'$, we use the rows 1 and 2. The arms at $0^-$ and $3^-$ end at
$0$, and we contract this pair as well. The set of labels is $W=\{2,3,4,5,6\}$. The rows 1
and 2 differ by an exchange between $2$ and $3$, in which $4^-$ and $6^-$ interchange
their targets. Together with the exchanges within $\mathcal F_6^+$ this connects $W$.

If $\{0^-,3^-\}\in M'$, we use the rows 3 and 4. The arm at $0^-$ ends at $0$ and the arm
at $3^-$ ends at $2$. By \cref{lem:link} we remove these two ports and join the pairs with
the labels $0$ and $2$; the new pair gets the label $2$. In row 3 it is $\{5^-,6^-\}$, and
the pair with the label $3$ consists of $4^-$ and a positive start $r$. In row 4 the new
pair is $\{4^-,6^-\}$, and the pair with the label $3$ consists of $5^-$ and $r$. The rows
therefore give an adjacency between $2$ and $3$ in \cref{A2:reduce}(ii), and with the
exchanges within $\mathcal F_6^+$ the set $W=\{2,3,4,5,6\}$ is connected. In both cases
some system closes $M$ by \cref{A2:reduce}.
\end{proof}

For $m=7$ the same graphs have a left side that does not depend on the exterior matching.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:sevenlow}
Let $m=7$ and $d\in\{2,3\}$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|=1$.
\end{lemma}

\begin{proof}
Let $N=\{1,3\}$ or $N=\{1,2,3\}$ and $E_0=\{13\}$. We construct a left side $\mathcal L$
for $7$ and combine it with $\mathcal F_7^+$. Let $L_0=0$ and $L_1=1$, and make the
following four choices independently.
\begin{enumerate}
\item $(L_2,L_3)$ is $(2,321)$ or $(21,32)$ for $d=2$, and $(2,3201)$ or $(201,32)$ for
$d=3$.
\item $\{i,k\}=\{5,6\}$ in one of the two possible ways. The arm $L_i$ begins with the
word $i103$ for $d=2$ and with $i1203$ for $d=3$, the arm $L_k$ begins with $k142$, and
$L_4$ begins with $412$.
\item Exactly one of the arms $L_4$ and $L_k$ is continued by $3,0$. So these two arms are
$41230$ and $k142$, or $412$ and $k14230$.
\item Either $L_7=7261534$ and $L_i$ is the word given in (ii), or $L_7=726153$ and $L_i$
is continued by $4$ to $i1034$ or $i12034$.
\end{enumerate}
All these words have distinct letters, and the first letter is the greatest one. For $d=2$
the arms $L_2,\ldots,L_6$, without the continuation in (iv), have the inventory
\begin{multline*}
  (12+23)+(14+12)+(\langle1,i\rangle+01+03)+(\langle1,k\rangle+14+24)+(23+03)\\
  =01+2(03+12+14+23)+15+16+24,
\end{multline*}
where the last bracket belongs to (iii). The pair $34$ occurs once in both cases of (iv),
so $L_7$ and the continuation contribute $15+16+26+27+34+35$. The sum is $[\mathcal
F_7]+2(03)-2(13)$ by \cref{A2:tab-invf}. For $d=3$ the pair $12$ in (i) is replaced by
$01+02$, and the pair $01$ on $L_i$ is replaced by $12+02$. This adds $2(02)$.

The last letters of $L_0,\ldots,L_7$ are $0$; $1$; $2$ and $1$ in some order; $0$ and $2$
in some order at $4^-$ and $k^-$; and $3$ and $4$ in some order at $i^-$ and $7^-$. These
are the numbers $\tau_7(v)$. Changing the choice (i), (iii) or (iv) is an exchange between
$1$ and $2$, between $0$ and $2$, and between $3$ and $4$, respectively. If the choice
(ii) is changed and the others are kept, then $5^-$ and $6^-$ interchange their targets,
one of which is $0$ or $2$ and the other one is $3$ or $4$, and all other targets are
unchanged. So the bundle connects $\{0,1,2,3,4\}$, and $\mathcal L$ is a left side. By
\cref{A2:sides} the natural order is flexible for the graph with the set $N$ of neighbours
of $0$ and the deleted edge $13$.
\end{proof}

The next lemma deletes two edges for $m=6$. Its right part depends on the exterior
matching.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:sixtwo}
Let $m=6$ and $d\in\{4,5\}$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|=2$.
\end{lemma}

\begin{proof}
Let $N=\{1,3,4,5\}$ for $d=4$ and $N=\{1,2,3,4,5\}$ for $d=5$, and let $E_0=\{13,45\}$. At
the negative starts we use the left side $\mathcal D_6(2;13)$ for $d=4$ and $\mathcal
D_6(-;13)$ for $d=5$. It connects $\{0,1,2,3\}$, and its inventory is $[\mathcal
C_6]-2(02)-2(13)$ or $[\mathcal C_6]-2(13)$. Since $45$ is the reflection of $12$, by
\cref{A2:Csides} the words at the positive starts must have the reflection of the
inventory
\begin{equation}\label{A2:sixright}
  [\mathcal C_6]-2(12)=2(01+02+03+04+13)+05+14+15+16+23+24+25+34 ,
\end{equation}
and their last letters must be the reflections of $0,0,1,1,2,2,3$. We describe these words
before reflection. Thus we choose words $L_0,\ldots,L_6$ below, and the arm at $(6-i)^+$
is the reflection of $L_i$. For a perfect matching $M$ of the starts let $\hat M$ be the
matching in which the positive start $(6-i)^+$ is renamed $i^-$ and the negative start
$(6-i)^-$ is renamed $i^+$. With these names the exchanges within the given side connect
$\{3,4,5,6\}$, and none of its words ends at $0$, $1$ or $2$. Let $L_0=0$. In the first
two cases let
\[
  (L_5,L_6)=(503142,6152043)\quad\text{or}\quad(514203,6134052)
\]
be a free choice. The two options have the inventory \txt{2345/3456/45/4} by the proof of
\cref{A2:Csides}, and they differ by an exchange between $2$ and $3$.

\case{The case $\{0^-,1^-\}\notin\hat M$}
Let $L_1=10$, and choose $(L_2,L_3,L_4)$ among
\[
  (2,3201,4031),\qquad(201,32,4031),\qquad(201,31,4032).
\]
The words $L_1,\ldots,L_4$ have the inventory $2(01)+02+03+04+13+23$ in each case, and the
last letters of $L_2,L_3,L_4$ are $(2,1,1)$, $(1,2,1)$ and $(1,1,2)$. The arms at $0^-$
and $1^-$ end at $0$, and we contract this pair. Any two of the three choices differ by an
exchange between $1$ and $2$. With the exchange between $2$ and $3$ and those of the given
side, the set $W=\{1,\ldots,6\}$ is connected.

\case{The case $\{0^-,1^-\}\in\hat M$ and $\{2^-,3^-\}\notin\hat M$}
Here we use the words
\[
  L_1=1,\qquad L_2=20,\qquad L_3=301,\qquad L_4=40132 ,
\]
which have the same inventory $2(01)+02+03+04+13+23$ as in the first case. The arms at
$0^-,2^-$ end at $0$, those at $1^-,3^-$ end at $1$, and $L_4$ ends at $2$. Let $B$
consist of the pairs $\{0^-,2^-\}$ and $\{1^-,3^-\}$. In the multigraph with the edge set
$\hat M\sqcup B$ these pairs and $\{0^-,1^-\}$ form a path from $2^-$ to $3^-$. Since
$\{2^-,3^-\}\notin\hat M$, there is no cycle, and we contract $B$. The set
$W=\{2,\ldots,6\}$ is connected by the exchange between $2$ and $3$ and the exchanges of
the given side.

\case{The case $\{0^-,1^-\},\{2^-,3^-\}\in\hat M$}
Let $(L_1,L_2,L_3,L_4)=(1,201,3102,4130)$ and
\[
  (L_5,L_6)=(52403,6150432)\quad\text{or}\quad(50432,6152403).
\]
The inventory of the first four words is $2(01+02+13)+03+14$, and that of the last two
words is \txt{3445/56/345/4} for both options. The last letters of $L_0,\ldots,L_4$ are
$0,1,1,2,0$, and those of $L_5,L_6$ are $3,2$ or $2,3$. Let $x$ be the start among
$5^-,6^-$ whose arm ends at $2$. The pairs of the terminal matching with the labels
$0,1,2$ are
\[
  \{0^-,4^-\},\qquad\{1^-,2^-\},\qquad\{3^-,x\}.
\]
We contract $\{1^-,2^-\}$. The pairs $\{0^-,1^-\}$ and $\{2^-,3^-\}$ of $\hat M$ show that
no cycle arises and that the induced matching contains $\{0^-,3^-\}$. By \cref{lem:link}
we remove $0^-$ and $3^-$ and join the pairs with the labels $0$ and $2$ to the pair
$\{4^-,x\}$, which gets the label $2$. The two options for $(L_5,L_6)$ interchange the
starts with the targets $2$ and $3$, so they give an adjacency between $2$ and $3$. With
the exchanges of the given side the set $W=\{2,\ldots,6\}$ is connected.

In all three cases every word has its greatest letter first and no repeated letter, the
inventories add up to \eqref{A2:sixright}, and the last letters are $0,0,1,1,2,2,3$ in
some order. By \cref{A2:reduce} some system closes the given matching.
\end{proof}

The last case has three deleted edges, and one of them is shared by the two parts.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:seventhree}
Let $m=7$ and $d=6$. Then \cref{A2:partial}\textup{(ii)} holds for $|E_0|=3$.
\end{lemma}

\begin{proof}
Let $N=\{1,\ldots,6\}$ and $E_0=\{13,25,46\}$. Let $\mathcal L$ be the product of
$\mathfrak O$ and the bundle on $\{3^-,\ldots,7^-\}$ whose options are given by
\cref{A2:tab-three}. An option consists of a row and one of the two entries for $L_3,L_4$
in this row.
\tabletitle{A2:tab-three}{The arms $L_3,\ldots,L_7$ for $m=7$ and three deleted edges.}
\begin{center}\smalltable
\begin{tabular}{@{}cllc@{}}
\toprule
Row & $L_3,L_4$ & $L_5,L_6,L_7$ & Targets of $L_5,L_6,L_7$\\
\midrule
1 & \txt{3021 402} or \txt{302 4021} & \txt{51403 6105324 71432605} & \txt{345}\\
2 & \txt{3021 402} or \txt{302 4021} & \txt{51403 6234105 71605324} & \txt{354}\\
3 & \txt{3021 402} or \txt{302 4021} & \txt{53014 6051423 71623405} & \txt{435}\\
4 & \txt{3021 4032} or \txt{302 40321} & \txt{5014 6023415 71624053} & \txt{453}\\
\bottomrule
\end{tabular}
\end{center}
All words have their greatest letter first and no repeated letter. In the rows 1 to 3 the
words $L_3,L_4$ have the inventory $2(02)+03+04+12$, and in row 4 they have
$02+2(03)+04+12+23$. The words $L_5,L_6,L_7$ have in the rows 1 to 3 the inventory
\[
  01+03+04+2(05)+06+2(14)+15+16+17+2(23)+24+26+34+35 ,
\]
and in row 4 this inventory plus $02-03-23$. Hence all options of $\mathcal L$ have the
inventory
\[
  2(01+02+03+04+05+12+14+23)+06+15+16+17+24+26+34+35 ,
\]
which is $[\mathcal C_7]-2(13)-25$. Since $46$ and $25$ are the reflections of $13$ and
$25$, the sum of $[\mathcal L]$ and $[\overline{\mathcal L}]$ is twice the sum of all
pairs in $\{0,\ldots,7\}$ except $07,13,25,46$, by \cref{A2:Csides}.

In every option of $\mathcal L$ two words end at each of $0$ and $1$, one word ends at
each of $2,3,4,5$, and no word ends at $6$ or $7$. So the numbers of words of $\mathcal L$
and $\overline{\mathcal L}$ that end at a vertex add up to two. The outer bundle connects
$\{0,1\}$. The two entries for $L_3,L_4$ in a row differ by an exchange between $1$ and
$2$. If the first entries or the second entries for $L_3,L_4$ are used in two rows, then
their target sequences for $L_3,L_4$ are equal. So the rows 1 and 2 differ by an exchange
between $4$ and $5$, the rows 2 and 4 by an exchange between $3$ and $4$, the rows 4 and 3
by an exchange between $3$ and $5$, and the rows 3 and 1 by an exchange between $3$ and
$4$. Every row has two of these exchanges, and they connect $\{3,4,5\}$. Hence $\mathcal
L$ connects $\{0,1,2\}$ and $\{3,4,5\}$, and $\overline{\mathcal L}$ connects $\{5,6,7\}$
and $\{2,3,4\}$. These four sets link all vertices. By \cref{A2:blocks} for the two bundles
$\mathcal L$ and $\overline{\mathcal L}$ the natural order is flexible.
\end{proof}

We can now collect the results of the last three subsections.

\begin{proof}[Proof of \cref{A2:partial}]
The graph in part (ii) is determined up to an isomorphism that fixes $u$ by $m$, $d$ and
$e=|E_0|\le\lfloor d/2\rfloor$, because any two sets of $e$ disjoint pairs in $N$
correspond to each other under a permutation of $N$. For $m\in\{4,5\}$ part (i) is
\cref{A2:fourfive} if $d\le m-2$, and it follows from \cref{A2:near} if $d=m-1$, where the
vertex outside $N$ is named $m$. Let $m\ge6$. For $e=0$ we use \cref{A2:leafshort} if
$d=1$, \cref{A2:contacts} if $2\le d\le m-2$, and \cref{A2:near} if $d=m-1$. This also
proves part (i) for $m\ge6$. For $e\ge1$ we have $d\ge2$. If $d\in\{2,3\}$, then $e=1$,
and we use \cref{A2:sixlow} for $m=6$, \cref{A2:sevenlow} for $m=7$ and
\cref{A2:smalldelete} for $m\ge8$. Let $d\ge4$. For $m=11$ we have $d=4$ and use
\cref{A2:eleven}, and $m=10$ does not occur. For $m\in\{8,9\}$ we use \cref{A2:delete}.
For $m=7$ we use \cref{A2:delete} if $e\le2$ and \cref{A2:seventhree} if $e=3$, where
$d=6$. For $m=6$ we use \cref{A2:delete} if $e=1$ and \cref{A2:sixtwo} if $e=2$.
\end{proof}

Together with \cref{A1:near,A1:partial} this proves parts (i) and (ii) of
\cref{prop:dense}. For $m\ge12$, for $m=11$ and $d\ge5$, and for $m=10$ and $d\ge4$, part
(ii) is contained in \cref{A1:partial}. All other values of $m$ and $d$ are those of
\cref{A2:partial}.

\subsection{Groups of short words}\label{s:grouptables}

This subsection contains the 85 groups to which \cref{s:rules} refers. Every number
denotes one group, and every listed option is a sequence of words whose starts are the
negative starts of their first letters. A horizontal rule separates different sets of
starts. The following lemma states what the tables provide.

\Needspace{5\baselineskip}
\begin{lemma}\label{A2:groups}
\begin{enumerate}
\item The numbers 1 to 8 are groups of size two at $1$, the numbers 9 to 32 are groups of
size two at $2$, and the numbers 42 to 57 are groups of size two at $3$.
\item The numbers 33 to 41, 58 to 71 and 80 to 85 are groups of size three at $2$, at $3$
and at $4$, respectively, and the numbers 72 to 79 are groups of size four at $3$.
\item The inventories of the groups are those in
\cref{A2:tab-i1,A2:tab-i2,A2:tab-i3,A2:tab-i4}.
\end{enumerate}
\end{lemma}

\begin{proof}
For every option we verify the following three statements. The first letters are the
consecutive numbers $2j+1,\ldots,2j+p$, every first letter is greater than all other
letters of its word, and no letter is repeated in a word. The last letters are $j,j+1$ in
the first option and $j+1,j$ in the second one if $p=2$; if $p\ge3$, the last letters of
the options 1 to 4 are the sequences of \cref{A2:group} in the order given there. The
pairs of consecutive letters add up to the inventory in
\cref{A2:tab-i1,A2:tab-i2,A2:tab-i3,A2:tab-i4}. By \cref{A2:block} the options form a
bundle, and by the second statement it is a group.
\end{proof}

For example, the options \txt{31 4312} and \txt{312 431} of the group 3 have the target
sequences $1,2$ and $2,1$, and both have the inventory $12+2(13)+34$. The options
\txt{5142 61523} and \txt{51423 6152} of the group 13 have the target sequences $2,3$ and
$3,2$ and the inventory $14+2(15)+16+23+24+25$.

\tabletitle{A2:tab-g2}{Groups of size two at $1$ and at $2$.}
\begin{center}\smalltable
\begin{tabular}{@{}rll@{\quad}rll@{}}
\toprule
No. & Option 1 & Option 2 & No. & Option 1 & Option 2\\
\midrule
1 & \txt{31 412} & \txt{312 41} & 5 & \txt{301 412} & \txt{3012 41}\\
2 & \txt{321 42} & \txt{32 421} & 6 & \txt{301 402} & \txt{302 401}\\
3 & \txt{31 4312} & \txt{312 431} & 7 & \txt{3021 402} & \txt{302 4021}\\
4 & \txt{31 4012} & \txt{312 401} & 8 & \txt{301 40312} & \txt{3012 4031}\\
\midrule
9 & \txt{52 623} & \txt{523 62} & 18 & \txt{532 6150423} & \txt{50423 61532}\\
10 & \txt{52 6243} & \txt{5243 62} & 19 & \txt{5142 614523} & \txt{51423 61452}\\
11 & \txt{52 61523} & \txt{523 6152} & 20 & \txt{51432 642513} & \txt{51423 643152}\\
12 & \txt{542 61523} & \txt{523 61542} & 21 & \txt{51432 615423} & \txt{51423 615432}\\
13 & \txt{5142 61523} & \txt{51423 6152} & 22 & \txt{51432 614253} & \txt{51423 614352}\\
14 & \txt{5132 61423} & \txt{51423 6132} & 23 & \txt{51342 6140523} & \txt{51423 6134052}\\
15 & \txt{5342 61523} & \txt{523 615342} & 24 & \txt{53142 6041523} & \txt{51423 6041352}\\
16 & \txt{5142 610523} & \txt{51423 61052} & 25 & \txt{50132 6051423} & \txt{501423 605132}\\
17 & \txt{5132 601423} & \txt{51423 60132} & 26 & \txt{51432 6042513} & \txt{51423 6043152}\\
27 & \txt{50432 6152403} & \txt{52403 6150432} & 30 & \txt{501432 605423} & \txt{501423 605432}\\
28 & \txt{503412 615023} & \txt{502143 615032} & 31 & \txt{514032 6105243} & \txt{510423 6143052}\\
29 & \txt{514032 605243} & \txt{50423 6034152} & 32 & \txt{530142 6051423} & \txt{501423 6035142}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-g2b}{Groups of size two at $3$.}
\begin{center}\smalltable
\begin{tabular}{@{}rll@{}}
\toprule
No. & Option 1 & Option 2\\
\midrule
42 & \txt{7243 82534} & \txt{72534 8243}\\
43 & \txt{7153 8172634} & \txt{71534 817263}\\
44 & \txt{7163 8172354} & \txt{716354 81723}\\
45 & \txt{716243 81534} & \txt{71534 816243}\\
46 & \txt{7243 8172534} & \txt{72534 817243}\\
47 & \txt{715263 8162734} & \txt{7152634 816273}\\
48 & \txt{7154263 8172534} & \txt{7152634 8172453}\\
49 & \txt{72503 817053624} & \txt{7053624 8172503}\\
50 & \txt{7164253 8162734} & \txt{7162534 8164273}\\
51 & \txt{7154263 81072534} & \txt{7152634 81072453}\\
52 & \txt{7162453 815270634} & \txt{7162534 815427063}\\
53 & \txt{71605423 815072634} & \txt{71506324 816270543}\\
54 & \txt{71604523 815072634} & \txt{71605234 815407263}\\
55 & \txt{72514063 817062354} & \txt{71532604 814527063}\\
56 & \txt{71605423 815362704} & \txt{71605324 815407263}\\
57 & \txt{71506243 813607254} & \txt{70625134 817245063}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-g3}{Groups of size three at $2$.}
\begin{center}\smalltable
\begin{tabular}{@{}rll@{}}
\toprule
No. & Options 1 and 3 & Options 2 and 4\\
\midrule
33 & \txt{532 613 726134} & \txt{53 6132 726134}\\
 & \txt{532 6134 72613} & \txt{534 6132 72613}\\
34 & \txt{51432 6153 72614} & \txt{5143 61532 72614}\\
 & \txt{51432 614 726153} & \txt{514 61532 726143}\\
35 & \txt{5132 61423 7261534} & \txt{51423 61532 726134}\\
 & \txt{51432 615324 72613} & \txt{51324 61532 726143}\\
36 & \txt{5132 614253 7106234} & \txt{51423 61352 7106234}\\
 & \txt{51432 613524 710623} & \txt{51324 614352 710623}\\
37 & \txt{5342 6041523 7162304} & \txt{5243 614032 71532604}\\
 & \txt{5342 6152304 7140623} & \txt{5234 6153042 7140623}\\
38 & \txt{51432 610523 71350624} & \txt{52413 610532 71506234}\\
 & \txt{5132 6105234 71426053} & \txt{52314 6105342 7150623}\\
39 & \txt{51432 6140523 71350624} & \txt{52413 6140532 71506234}\\
 & \txt{51432 6132504 71426053} & \txt{52314 6150432 71426053}\\
40 & \txt{53042 6140523 71506234} & \txt{50423 6140352 71506234}\\
 & \txt{50432 6150324 71406253} & \txt{50324 6150432 71406253}\\
41 & \txt{530142 6140523 71506234} & \txt{501423 6140352 71506234}\\
 & \txt{501432 6150324 71406253} & \txt{523014 6150432 71426053}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-g3b}{Groups of size three at $3$.}
\begin{center}\smalltable
\begin{tabular}{@{}rll@{}}
\toprule
No. & Options 1 and 3 & Options 2 and 4\\
\midrule
58 & \txt{7153 816274 91826345} & \txt{7154 8162743 9182635}\\
 & \txt{7153 8162745 9182634} & \txt{715 81627453 9182634}\\
59 & \txt{7453 8172634 9182435} & \txt{726354 81743 9182435}\\
 & \txt{7453 8172435 9182634} & \txt{7435 8172453 9182634}\\
60 & \txt{7163 8162354 91827435} & \txt{716354 8162743 918235}\\
 & \txt{7163 81627435 9182354} & \txt{71635 81627453 918234}\\
61 & \txt{716253 8172634 91083245} & \txt{7162534 817263 91083245}\\
 & \txt{716253 81726345 9108324} & \txt{7162435 817263 91083254}\\
62 & \txt{7162543 81536274 9182435} & \txt{7162534 81547263 9182435}\\
 & \txt{7154263 81627435 9182534} & \txt{7162435 81547263 9182534}\\
63 & \txt{716253 81072634 917083245} & \txt{7162534 8107263 917083245}\\
 & \txt{716253 810726345 91708324} & \txt{7162435 8107263 917083254}\\
64 & \txt{716253 81360724 9170834625} & \txt{7135264 81706243 916380725}\\
 & \txt{716253 817063425 913807264} & \txt{7163425 81706253 913807264}\\
65 & \txt{7064253 8152634 9162708345} & \txt{7062534 8152463 9162708345}\\
 & \txt{7062543 8162435 9152708364} & \txt{7062435 8162543 9152708364}\\
66 & \txt{7152463 817062534 9162708345} & \txt{7152634 817064253 9162708345}\\
 & \txt{7162543 817062435 9152708364} & \txt{7162435 817062543 9152708364}\\
67 & \txt{71605423 817052634 9146270835} & \txt{71605234 817054263 9146270835}\\
 & \txt{71605423 814362705 9170835264} & \txt{71432605 817052463 9162708354}\\
68 & \txt{71526043 817052364 9162708345} & \txt{71523604 817052643 9162708345}\\
 & \txt{71625043 817062345 9152708364} & \txt{71623405 817062543 9152708364}\\
69 & \txt{71526043 817063254 9146270835} & \txt{71523604 817062543 9146270835}\\
 & \txt{71406253 817062345 9152708364} & \txt{71406235 817062543 9152708364}\\
70 & \txt{71524063 817053264 9162708345} & \txt{71506324 817046253 9162708345}\\
 & \txt{71624053 817062345 9152708364} & \txt{71623405 817062453 9152708364}\\
71 & \txt{71506243 813607254 9170834625} & \txt{70625134 817245063 9170834625}\\
 & \txt{71506243 813460725 9170836254} & \txt{71342605 817062543 9152708364}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-g4}{Groups of size four at $3$.}
\begin{center}\smalltable
\begin{tabular}{@{}rl@{}}
\toprule
No. & Options 1 to 4\\
\midrule
72 & \txt{726453 825374 917345 A192436}\\
 & \txt{7354 825473 91726435 A192436}\\
 & \txt{7453 827345 91735264 A192436}\\
 & \txt{7345 827453 91735264 A192436}\\
73 & \txt{7153 8162734 918263745 A192546}\\
 & \txt{7154 816273 918263745 A1925346}\\
 & \txt{7153 81627345 91826374 A192546}\\
 & \txt{716345 81546273 91825374 A1926}\\
74 & \txt{72543 817354 918264735 A192436}\\
 & \txt{7354 8172543 918264735 A192436}\\
 & \txt{726453 817345 91825374 A192436}\\
 & \txt{7345 81726453 91825374 A192436}\\
75 & \txt{71543 81627354 918264735 A192436}\\
 & \txt{7351624 817453 91826345 A1927346}\\
 & \txt{71543 81624735 91826354 A1927346}\\
 & \txt{7162435 815473 91826354 A1927346}\\
76 & \txt{716453 81625374 91827345 A192436}\\
 & \txt{7162534 816473 91827345 A1924536}\\
 & \txt{716453 81627345 91825374 A192436}\\
 & \txt{716435 81625473 91827354 A192436}\\
77 & \txt{7162543 8152734 918264735 A1924536}\\
 & \txt{7162534 81526473 91827345 A1924536}\\
 & \txt{7152643 81627345 91825374 A1924536}\\
 & \txt{7342615 81745263 91827354 A1925346}\\
78 & \txt{7152643 8172534 916283745 A10924536}\\
 & \txt{7162534 81526473 91728345 A10924536}\\
 & \txt{7162543 81726435 91528374 A10924536}\\
 & \txt{7342615 81745263 91728354 A10925346}\\
79 & \txt{7162543 81726354 910824735 A152908346}\\
 & \txt{7162534 8172453 9108263745 A152908346}\\
 & \txt{7162453 81726345 910825374 A152908346}\\
 & \txt{7162435 81745263 910827354 A152908346}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-g3c}{Groups of size three at $4$.}
\begin{center}\smalltable
\begin{tabular}{@{}rll@{}}
\toprule
No. & Options 1 and 3 & Options 2 and 4\\
\midrule
80 & \txt{93718564 A192745 B1A283546} & \txt{93817465 A192854 B1A273546}\\
 & \txt{9183564 A173928546 B1A2745} & \txt{9183546 A173928564 B1A2745}\\
81 & \txt{938564 A19263745 B1A273546} & \txt{937465 A19263854 B1A273546}\\
 & \txt{938564 A19273546 B1A263745} & \txt{938546 A19273564 B1A263745}\\
82 & \txt{918354 A174639285 B1A273456} & \txt{91746385 A1829354 B1A273456}\\
 & \txt{9183564 A174582936 B1A27345} & \txt{91745836 A18293564 B1A27345}\\
83 & \txt{91856374 A17392645 B1A283546} & \txt{9173645 A185629374 B1A283546}\\
 & \txt{9183564 A173928546 B1A263745} & \txt{9183546 A173928564 B1A263745}\\
84 & \txt{91856374 A18392645 B1A273546} & \txt{9183645 A185629374 B1A273546}\\
 & \txt{9183564 A185473926 B1A273645} & \txt{91853746 A18392654 B1A273645}\\
85 & \txt{918273654 A174629385 B1A273546} & \txt{918263745 A172938564 B1A273546}\\
 & \txt{918273564 A172938546 B1A263745} & \txt{918273546 A172938564 B1A263745}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-i1}{Inventories of the groups 1 to 32.}
\begin{center}\smalltable
\begin{tabular}{@{}rl@{\quad}rl@{\quad}rl@{}}
\toprule
No. & Inventory & No. & Inventory & No. & Inventory\\
\midrule
1 & \txt{-/234} & 12 & \txt{-/56/345/-/5} & 23 & \txt{45/3456/345/4}\\
2 & \txt{-/2/34} & 13 & \txt{-/4556/345} & 24 & \txt{46/3445/345/5}\\
3 & \txt{-/233/-/4} & 14 & \txt{-/3456/334} & 25 & \txt{1556/345/334}\\
4 & \txt{14/23} & 15 & \txt{-/56/345/45} & 26 & \txt{46/3455/345/4}\\
5 & \txt{13/24} & 16 & \txt{15/456/345} & 27 & \txt{3445/56/345/4}\\
6 & \txt{1234} & 17 & \txt{16/345/334} & 28 & \txt{2355/2456/3/4}\\
7 & \txt{2234/2} & 18 & \txt{45/56/334/5} & 29 & \txt{3456/45/345/4}\\
8 & \txt{1334/23} & 19 & \txt{-/4456/345/-/5} & 30 & \txt{1556/4/334/4/5}\\
9 & \txt{-/-/356} & 20 & \txt{-/3455/345/4/6} & 31 & \txt{1345/456/345/4}\\
10 & \txt{-/-/456/4} & 21 & \txt{-/4556/334/4/5} & 32 & \txt{1356/445/344/5}\\
11 & \txt{-/56/355} & 22 & \txt{-/4456/345/45} &  & \\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-i2}{Inventories of the groups 33 to 57.}
\begin{center}\smalltable
\begin{tabular}{@{}rl@{\quad}rl@{}}
\toprule
No. & Inventory & No. & Inventory\\
\midrule
33 & \txt{-/3366/367/45} & 46 & \txt{-/78/4577/445}\\
34 & \txt{-/445566/367/45} & 47 & \txt{-/5678/5667/467}\\
35 & \txt{-/345566/33467/45} & 48 & \txt{-/5778/4567/456/5}\\
36 & \txt{16/34567/33456/45} & 49 & \txt{3557/78/4567/56}\\
37 & \txt{3446/4567/33456/45} & 50 & \txt{-/6678/4567/457/6}\\
38 & \txt{1556/34567/33456/45} & 51 & \txt{17/578/4567/456/5}\\
39 & \txt{4556/344567/33456/45} & 52 & \txt{67/5678/4567/456/5}\\
40 & \txt{344556/4567/33456/45} & 53 & \txt{5567/5678/3467/46/5}\\
41 & \txt{134556/44567/33456/45} & 54 & \txt{4567/5678/3567/46/5}\\
42 & \txt{-/-/4578/445} & 55 & \txt{4667/4578/3567/56/5}\\
43 & \txt{-/5778/67/456} & 56 & \txt{4567/5678/3467/56/5}\\
44 & \txt{-/6778/37/56/5} & 57 & \txt{5667/3578/4567/46/5}\\
45 & \txt{-/5678/46/445} &  & \\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-i3}{Inventories of the groups 58 to 71.}
\begin{center}\smalltable
\begin{tabular}{@{}rl@{\quad}rl@{}}
\toprule
No. & Inventory & No. & Inventory\\
\midrule
58 & \txt{-/567889/6678/456/57} & 65 & \txt{6778/5689/455667/44568/56}\\
59 & \txt{-/7889/4678/44556/57} & 66 & \txt{6778/567789/455667/44568/56}\\
60 & \txt{-/667889/3678/4556/57} & 67 & \txt{556778/467789/345667/4568/56}\\
61 & \txt{18/67789/345667/4568/5} & 68 & \txt{456778/567789/355667/4468/56}\\
62 & \txt{-/567889/456678/44556/57} & 69 & \txt{466778/457789/355667/4568/56}\\
63 & \txt{1778/67789/345667/4568/5} & 70 & \txt{456778/567789/345667/4568/56}\\
64 & \txt{6778/367789/455667/4568/6} & 71 & \txt{566778/357789/455667/4468/56}\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{A2:tab-i4}{Inventories of the groups 72 to 85.}
\begin{center}\smalltable
\begin{tabular}{@{}rl@{}}
\toprule
No. & Inventory\\
\midrule
72 & \txt{-/799A/456789/4455677/5567}\\
73 & \txt{-/5678899A/566789/45677/5567}\\
74 & \txt{-/78899A/456789/4455677/5567}\\
75 & \txt{-/5678899A/466789/4455677/5567}\\
76 & \txt{-/6678899A/456789/4455677/5567}\\
77 & \txt{-/5678899A/45566789/4455677/5567}\\
78 & \txt{19/567789A/45566789/4455678/5567}\\
79 & \txt{1889/567789A/45566789/4455678/5567}\\
80 & \txt{-/789AAB/789A/5789/55667/68}\\
81 & \txt{-/9AAB/679A/567789/55667/68}\\
82 & \txt{-/789AAB/789A/456789/5567/68}\\
83 & \txt{-/789AAB/689A/567789/55667/68}\\
84 & \txt{-/889AAB/679A/567789/55667/68}\\
85 & \txt{-/789AAB/67789A/567789/55667/68}\\
\bottomrule
\end{tabular}
\end{center}

\section{Two positive starts at the attaching vertex}\label{s:doubleclique}

In this section we prove \cref{prop:dense}(iii). Let $K$ be a complete graph with $m-1$
vertices, where $m\ge4$, and let $v\notin V(K)$ be adjacent to exactly $d$ vertices of
$K$, one of which is $r$. We have to construct a strong double system on $v,K$ ending at
$r$ for all $m\ge4$ and all $d$ with $2\le d\le m-1$. For $m\ge4$ and
$C\subseteq\{2,\ldots,m\}$ let $D_m(C)$ denote the graph on $\{1,\ldots,m\}$ in which
$2,\ldots,m$ form a complete graph and $1$ has the set $C$ of neighbours. All vertices
of $K$ are equivalent. Therefore it suffices to consider, for each pair $(m,d)$, the
graph $D_m(C)$ for \emph{one} set $C$ with $m\in C$ and $|C|=d$. Here $v$ corresponds to
$1$ and $r$ to $m$, and $\{2,\ldots,m\}$ has its natural order. In some of the
constructions we use the names $c$ for $v$ and $0,1,\ldots,m-2$ for the vertices of $K$
in their order.

\Cref{double:coverage} shows where each pair $(m,d)$ is treated. We put
\[
  g=\Bigl\lfloor\frac{m-11}4\Bigr\rfloor\qquad\text{for }m\ge12 .
\]

\tabletitle{double:coverage}{The cases of \cref{prop:dense}(iii), where $m-1$ is the
number of vertices of the clique and $d$ the number of neighbours of $v$.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
$m$ & $d$ & Construction\\
\midrule
$4,5$ & $2\le d\le m-2$ & Tables, \cref{double:direct}\\
 & $m-1$ & Removal of a leaf, \cref{double:full}\\
$6$ & $2$ & Two contacts, \cref{double:shortlow}\\
 & $3,4$ & Removal of a leaf, \cref{double:special}\\
 & $5$ & Removal of a leaf, \cref{double:full}\\
$7$ & $2$ & Two contacts, \cref{double:shortlow}\\
 & $3$ & Removal of a leaf, \cref{double:special}\\
 & $4,5$ & Removal of a leaf, \cref{double:shorthigh}\\
 & $6$ & Removal of a leaf, \cref{double:full}\\
$8,\ldots,11$ & $2,3$ & Two contacts and a cut, \cref{double:shortlow}\\
 & $4\le d\le m-2$ & Removal of a leaf, \cref{double:shorthigh}\\
 & $m-1$ & Removal of a leaf, \cref{double:full}\\
$\ge12$ & $2\le d\le m-9-2g$ & Two contacts and cuts, \cref{double:low}\\
 & $m-8-2g\le d\le m-1$ & Removal of a leaf, \cref{double:high}\\
\bottomrule
\end{tabular}
\end{center}

We keep the conventions of \cref{s:dense} and use the bundles and sides of
\cref{A2:s-blocks}. In particular $L_i$ and $R_i$ are the arms at $i^-$ and $i^+$, the
inventory $[\mathsf w]$ of a word is the formal sum of its pairs of consecutive letters,
$\mathtt A$ and $\mathtt B$ stand for $10$ and $11$ in short words, and an inventory in
the notation $\mathsf w_0/\mathsf w_1/\cdots$ lists in $\mathsf w_i$ the greater letters
of the pairs with smaller letter $i$. The neighbours of $v$ are also called its
\emph{contacts}.

\subsection{Three operations}\label{double:s-operations}

We first describe how a strong double system arises from flexible systems on slightly
different graphs. The first operation starts from a graph in which $v$ carries an
additional leaf. The next lemma removes this leaf and turns its positive start into a
second positive start at $v$.

\Needspace{5\baselineskip}
\begin{lemma}[Removing a temporary leaf]\label{double:leaf}
Let $D$ be an ordered graph with at least three vertices whose smallest vertices are
$l<v$, and suppose that $l$ is a leaf with the neighbour $v$. Let $\mathfrak S$ be a
flexible set of systems on $D$ such that in every member the arm at $v^+$ is nontrivial
and the arm at $l^+$ has at least three vertices. Let $\Sigma\in\mathfrak S$ be a system
whose arm at $v^-$ is trivial. Then there is exactly one vertex $j>v$ whose arm
$\Sigma_{j^-}$ contains $l$, and this arm ends with $v,l$. Define $U=U(\Sigma)$ as
follows.
\begin{itemize}
\item $U_{F_1}$ arises from $\Sigma_{l^+}$ by deleting the first letter $l$, and
$U_{F_2}=\Sigma_{v^+}$.
\item $U_{j^-}$ arises from $\Sigma_{j^-}$ by deleting the last letter $l$.
\item $U_s=\Sigma_s$ for all other starts $s$ of $D-\{l,v\}$.
\end{itemize}
The families $U(\Sigma)$ obtained in this way form a strong double system on
$v,D-\{l,v\}$.
\end{lemma}

\begin{proof}
Let $\Sigma\in\mathfrak S$. The arm at $l^-$ is trivial, since $l$ is the smallest
vertex. The arm at $l^+$ is nontrivial and begins with $l,v$. So the edge $lv$ lies on
exactly one further arm, and this is the only arm other than those at $l^-$ and $l^+$
that contains $l$. It arrives at $l$ along $vl$ and ends there. Its start is negative,
because $l$ is the smallest vertex. Hence it is either the arm $vl$ at $v^-$ or an arm
at $j^-$ with $j>v$ that ends with $v,l$.

\subhead{Unit systems}
Suppose now that $\Sigma_{v^-}$ is trivial, and let $j$ and $U$ be as in the statement.
The words of $U$ are paths of $D-l$ and satisfy the sign conditions. The paths $U_{F_1}$
and $U_{F_2}$ start at $v$ and are nontrivial by hypothesis. The edge $lv$ has been
removed from both arms that contain it, the omitted arms at $l^-$ and $v^-$ are trivial,
and all other edges are used as in $\Sigma$. So every edge of $D-l$ lies on exactly two
paths of $U$.

In $\Sigma$ the arms at $l^-$ and $j^-$ end at $l$. The arm at $v^-$ and one further arm
end at $v$. Let $a$ be the start of this further arm. The arms at $v^+$ and $l^+$ do not
end at $v$, so $a$ is a start of $D-\{l,v\}$, and $a\ne j^-$. The paths of $U$ that end
at $v$ are those at $a$ and $j^-$, and for every other vertex of $D-l$ the two arms that
end there are kept. Hence $U$ is a two-fold unit system. If $l^+$ and $v^+$ are renamed
as $F_1$ and $F_2$, then
\begin{equation}\label{double:eq-leaf}
  A(U)=\bigl(A(\Sigma)\setminus\{\{l^-,j^-\},\{v^-,a\}\}\bigr)\cup\{\{j^-,a\}\} .
\end{equation}

\subhead{The exterior matching}
Let $M$ be a perfect matching of $\signset(D-\{l,v\})\cup\{F_1,F_2\}$. With the same
renaming let $M'$ be the perfect matching $M\cup\{\{l^-,v^-\}\}$ of $\signset(D)$, and
choose $\Sigma\in\mathfrak S$ that closes $M'$. If $\Sigma_{v^-}$ were the arm $vl$,
then $\{l^-,v^-\}$ would belong to $A(\Sigma)$ and to $M'$, and it would form a
component of $\Gamma(A(\Sigma),M')$. This is impossible, because $\signset(D)$ has more
than two elements. So $\Sigma_{v^-}$ is trivial and $U=U(\Sigma)$ is defined. The cycle
$\Gamma(A(\Sigma),M')$ contains the path $j^-,l^-,v^-,a$. By \eqref{double:eq-leaf}
replacing this path by the edge $j^-a$ gives $\Gamma(A(U),M)$, which is therefore a
single cycle.
\end{proof}

The second operation does not need an additional leaf. It adds $v$ and one further edge
to a flexible order in which the smallest and the greatest vertex are not adjacent. The
following lemma describes it.

\Needspace{5\baselineskip}
\begin{lemma}[Two contacts]\label{double:two}
Let $D$ be an ordered graph with smallest vertex $y$ and greatest vertex $x\ne y$, and
suppose that $xy\notin E(D)$. Let $\mathfrak S$ be a nonempty flexible set of systems on
$D$ such that in every member $\Sigma$ the arm $\Sigma_{y^+}$ contains $x$ and the arm
$\Sigma_{x^-}$ does not end at $y$. Let $D^+$ be the graph obtained from $D$ by adding
the edge $xy$, and let $c$ be a new vertex, smaller than all vertices of $D$, with the
contacts $x$ and $y$. For $\Sigma\in\mathfrak S$ write $\Sigma_{y^+}=y\,P\,x\,Q$, where
$P$ and $Q$ are possibly empty words, and let $b$ be the start paired with $y^-$ in
$A(\Sigma)$. We define two families $U$ and $U'$. In both of them the paths at
$F_1,F_2,y^+,x^-$ are
\[
  c\,\Sigma_{x^-},\qquad c\,x\,P^{-1}\,y,\qquad y\,x\,Q,\qquad x\,y\,c .
\]
Furthermore
\[
  U_{y^-}=y\,c,\quad U_b=\Sigma_b,\qquad\text{and}\qquad
  U'_{y^-}=y,\quad U'_b=\Sigma_b\,c ,
\]
and $U_s=U'_s=\Sigma_s$ for all other starts $s$ of $D$. Then the families $U$ and $U'$,
for all $\Sigma\in\mathfrak S$, form a strong double system on $c,D^+$. In every member
$x^-$ is an arrival, and its path is $x\,y\,c$.
\end{lemma}

\begin{proof}
Let $\Sigma\in\mathfrak S$. The arm at $y^-$ is trivial, so $b$ is the start of the only
other arm that ends at $y$. The arm at $y^+$ contains $x$ and does not end at $y$, and
$b\ne x^-$ by hypothesis. An arm that ends at the smallest vertex $y$ and is nontrivial
belongs to a negative start. Hence $b=z^-$ with $y<z<x$, and the definitions of $U$ and
$U'$ do not conflict.

\subhead{Unit systems}
The word $\Sigma_{x^-}$ begins with $x$, and $c$ is not a vertex of $D$, so all words
are paths. The paths at $F_1$ and $F_2$ start at $c$ and are nontrivial. The path
$y\,x\,Q$ is an arm at $y^+$, because its letters are letters of $\Sigma_{y^+}$. The
remaining new words are arms at the starts $x^-,y^-,b$, since $c$ is smaller than all
other vertices and $y<x$.

The edges of $\Sigma_{x^-}$ now lie on the path at $F_1$. The edges of $y\,P\,x$ lie on
the path at $F_2$, and those of $x\,Q$ on the path at $y^+$. So every edge of $D$ is
used twice. The edge $xy$ lies on the paths at $y^+$ and $x^-$, the edge $cx$ on those
at $F_1$ and $F_2$, and the edge $cy$ on the path at $x^-$ and on the path at $y^-$ in
$U$ or at $b$ in $U'$.

The paths at $F_1$ and $y^+$ end where $\Sigma_{x^-}$ and $\Sigma_{y^+}$ end. The path
at $F_2$ and one of the paths at $b$ and $y^-$ end at $y$. The path at $x^-$ and the
other one of the paths at $b$ and $y^-$ end at $c$. All other terminal vertices are
unchanged, so $U$ and $U'$ are two-fold unit systems. Let $\varphi$ be the renaming with
$\varphi(x^-)=F_1$ and $\varphi(y^-)=F_2$ that fixes all other starts, and write
$\varphi(A)$ for the image of a matching. Then $\{b,F_2\}\in\varphi(A(\Sigma))$ and
\begin{align*}
  A(U)&=\varphi(A(\Sigma))\cup\{\{x^-,y^-\}\},\\
  A(U')&=\bigl(\varphi(A(\Sigma))\setminus\{\{b,F_2\}\}\bigr)
    \cup\{\{b,x^-\},\{y^-,F_2\}\} .
\end{align*}

\subhead{The exterior matching}
Let $M$ be a perfect matching of $\signset(D)\cup\{F_1,F_2\}$. Suppose first that
$\{x^-,y^-\}\notin M$. Let $M_1$ be the matching induced by $M$ after contracting
$\{x^-,y^-\}$. Choose $\Sigma\in\mathfrak S$ such that $A(\Sigma)$ closes
$\varphi^{-1}(M_1)$. By \cref{lem:contract} the matching $A(U)$ closes $M$.

Suppose now that $\{x^-,y^-\}\in M$ and put $M_1=M\setminus\{\{x^-,y^-\}\}$. Choose
$\Sigma\in\mathfrak S$ such that $A(\Sigma)$ closes $\varphi^{-1}(M_1)$. Then
$\Gamma(\varphi(A(\Sigma)),M_1)$ is a single cycle. Deleting its edge $bF_2$ that comes
from $\varphi(A(\Sigma))$ leaves a path from $b$ to $F_2$ through all ports other than
$x^-$ and $y^-$. Together with the edges $F_2y^-$ and $x^-b$ of $A(U')$ and the edge
$y^-x^-$ of $M$ it forms the single cycle $\Gamma(A(U'),M)$.
\end{proof}

In the situation of \cref{double:two} the path of a start $s$ other than $x^-,y^-,y^+$
is $\Sigma_s$, except possibly for the start $b$ that is paired with $y^-$ in
$A(\Sigma)$. The third operation adds a contact of $v$ to a strong double system. It
cuts an arm at the new contact and inserts $v$ there, as described in the next lemma.

\Needspace{5\baselineskip}
\begin{lemma}[Cutting an arm]\label{double:cut}
Let $\mathfrak S$ be a strong double system on $v,D$, let $a=i^-$ and $b=j^-$ be
different negative starts of $D$, and let $z$ be a vertex of $D$ that is not adjacent to
$v$. Suppose that for every $U\in\mathfrak S$ the following holds.
\begin{enumerate}
\item The start $a$ is an arrival of $U$. We write $U_a=P\,v$.
\item The path $U_b$ contains $z$ and does not contain $v$. We write $U_b=P'\,z\,Q$,
where $P'$ is empty if $z=j$.
\item The letters of $z\,Q$ are smaller than $i$ and do not occur in $P$.
\end{enumerate}
For $U\in\mathfrak S$ let $U^{z}$ arise from $U$ by the replacements
\[
  U^{z}_a=P\,v\,z\,Q,\qquad U^{z}_b=P'\,z\,v .
\]
Then the families $U^{z}$ form a strong double system on $v,D$ for the graph that arises
from $v+D$ by adding the edge $vz$. In every member $b$ is an arrival with the path
$P'\,z\,v$, and the other arrival and its path are the same as in $U$.
\end{lemma}

\begin{proof}
By (ii) and (iii) the word $P\,v\,z\,Q$ has distinct letters, and its letters after the
first one are smaller than $i$. The word $P'\,z\,v$ has distinct letters, and $v$ is the
smallest vertex. So both words are arms at their starts. The edges of $P\,v$ and of
$z\,Q$ lie on the new path at $a$, those of $P'\,z$ on the new path at $b$, and $vz$
lies on both. Hence every edge is used twice. The path at $a$ now ends where $U_b$
ended, and the path at $b$ ends at $v$. Thus $U^{z}$ is a two-fold unit system, and
$A(U^{z})$ arises from $A(U)$ by interchanging the names $a$ and $b$. Let $\tau$ be this
interchange. Then $A(U^{z})$ closes a matching $M$ if and only if $A(U)$ closes
$\tau(M)$, and since $\tau$ does not depend on $U$, the set of the matchings $A(U^{z})$
is flexible.
\end{proof}

\subsection{Deletion of edges at the attaching vertex}\label{double:s-blocks}

The systems with a temporary leaf at $v$ are products of bundles in the sense of
\cref{A2:block}. We delete edges by exchanging some of the bundles for bundles with a
smaller inventory. The next lemma states what has to be verified for this operation.

\Needspace{5\baselineskip}
\begin{lemma}[Deleting edges]\label{double:delete}
Let $D$ be a graph on $\{0,\ldots,m\}$ with the natural order, and let $\mathfrak
B_1,\ldots,\mathfrak B_k$ be bundles on pairwise disjoint sets $T_1,\ldots,T_k$ of starts
with the union $\signset(D)$, such that all members of their product are systems on $D$.
Let $E'\subseteq E(D)$, and let $\mathfrak B_i'$ be a bundle on $T_i$ for $1\le i\le k$.
Suppose that
\begin{enumerate}
\item for every $i$ and every vertex $w$ the number of words that end at $w$ is the same
in $\mathfrak B_i$ and in $\mathfrak B_i'$,
\item $\sum_i[\mathfrak B_i']=\sum_i[\mathfrak B_i]-2\sum_{e\in E'}e$, and
\item there are sets of vertices, each of which is connected by one of the bundles
$\mathfrak B_i'$, such that the graph on $\{0,\ldots,m\}$, in which two vertices are
adjacent whenever they belong to a common one of these sets, is connected.
\end{enumerate}
Then the product of $\mathfrak B_1',\ldots,\mathfrak B_k'$ is a flexible set of systems
on $D-E'$.
\end{lemma}

\begin{proof}
Since the members of the product of the bundles $\mathfrak B_i$ are systems on $D$, we
have $\sum_i[\mathfrak B_i]=2\sum_{e\in E(D)}e$, and at every vertex two words of the
bundles end. By (i) and (ii) the bundles $\mathfrak B_i'$ satisfy the hypotheses (i) and
(ii) of \cref{A2:blocks} for the graph $D-E'$. By (iii) the last assertion of that lemma
applies.
\end{proof}

The set $E'$ may be empty. In this case the lemma allows us to restrict the choices in a
bundle. For large $m$ we apply it to the families of \cref{A1:assemble}. They are
products of the following bundles: the left boundary at the starts
$0^-,\ldots,(2\ell-1)^-$, the reflected right boundary at the starts
$m^+,\ldots,(m-9)^+$, and for every $k$ with $\ell\le k\le m-5$ the bundle of the two
arms with centre $k$, whose two options are the two assignments of the tails. The right
boundary connects $\{m-5,\ldots,m\}$ by \cref{A1:boundary}(iv), and the bundle with
centre $k$ connects $\{k-1,k+1\}$. Some of our left boundaries do not connect all of
$\{0,\ldots,\ell\}$. The next lemma shows that this is not necessary.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:link}
Let $\ell\in\{5,6\}$ and $m\ge\ell+5$. The graph on $\{0,\ldots,m\}$, in which two
vertices are adjacent whenever they belong to a common one of the sets
\[
  \{0,1,\ldots,\ell-2,\ell\},\qquad\{k-1,k+1\}\ \text{ for }\ell\le k\le m-5,\qquad
  \{m-5,\ldots,m\},
\]
is connected.
\end{lemma}

\begin{proof}
For $\ell-1\le w\le m-6$ the vertices $w$ and $w+2$ are adjacent, since $\ell\le w+1\le
m-5$. Hence each of the vertices $\ell-1,\ell,\ldots,m-6$ lies in the component that
contains $m-5,\ldots,m$. This component contains $\ell$, because $\ell\le m-5$, and
therefore also $0,\ldots,\ell-2$.
\end{proof}

\subsection{High degrees for large cliques}\label{double:s-high}

Let $m\ge12$. In this subsection $\Lambda_m$ is the graph of \cref{s:largeclique}, in
which $1,\ldots,m$ form a complete graph and $0$ is a leaf at $1$. We delete edges $1x$
with $2\le x\le m-1$ from $\Lambda_m$ and change only negative arms of the systems in
\cref{A1:Lsystems}. The changes concern the complete groups and the left boundary.

\subhead{Complete groups}
As in \cref{s:largeclique}, a complete group consists of the starts $T^-,U^-,V^-,W^-$
for a number $H\in\{12,16,\ldots\}$ with $W=H+3\le m$, where
\[
  X=H-5,\qquad(P,Q,R,S,T,U,V,W)=(H-4,H-3,\ldots,H+3) .
\]
There are $g$ complete groups. \Cref{double:t-groups} contains the prefixes of the heads
$\mu_T,\mu_U,\mu_V,\mu_W$ from \cref{lcl:leaf} and the prefixes that replace them.

\tabletitle{double:t-groups}{Prefixes in a complete group without the edges $1T$ and
$1V$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclllll@{}}
\toprule
$H$ & Deleted & $T^-$ & $U^-$ & $V^-$ & $W^-$\\
\midrule
$12$ & --- & \txt{T1S2Q4P} & \txt{U2P4R3T1Q} & \txt{V1U3R2S} & \txt{W1V2T4S3Q}\\
 & $1T,1V$ & \txt{T2S1Q4P} & \txt{U2P4R3Q} & \txt{V2R3S} & \txt{W1U3T4S2Q}\\
$\ge16$ & --- & \txt{T1Q2S3X4P} & \txt{U1T2R3P} & \txt{V1S5P2U3R4Q} & \txt{W1V2S4T3Q}\\
 & $1T,1V$ & \txt{T2Q1S3X4P} & \txt{U3R2P} & \txt{V2S5P3R4Q} & \txt{W1U2S4T3Q}\\
\bottomrule
\end{tabular}
\end{center}

The next lemma states the effect of this replacement.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:groups}
If the prefixes of $\mu_T,\mu_U,\mu_V,\mu_W$ in a complete group are replaced by those
in the second row for the respective $H$ in \cref{double:t-groups}, then the resulting
words are heads at the same starts with the same centres, and the inventory decreases by
$2(1T+1V)$.
\end{lemma}

\begin{proof}
In every column the prefixes for the same $H$ have the same first and the same last
letter. All letters of a new prefix occur in the old prefix, except for the letter $U$
at $W^-$. By \cref{lcl:leaf} the letter $U$ does not occur in $\mu_W$. It is smaller
than $W$, and it differs from the two neighbours $k\pm1$ of the centre $k$ of $\mu_W$,
because $U$ is a letter of $\lambda_W$ and $k\pm1$ are not, by \cref{A1:headlemma}. All
further letters of the new prefixes are smaller than the first one. By \cref{A1:prefix}
the new words are heads with the same centres.

Every pair of consecutive letters in these prefixes consists of one letter in
$\{1,\ldots,5\}$ and one letter in $\{X,P,\ldots,W\}$. The following table lists the
neighbours of the former letters in the four prefixes, with multiplicities.
\begin{center}\smalltable
\begin{tabular}{@{}cllll@{}}
\toprule
 & \multicolumn{2}{c}{$H=12$} & \multicolumn{2}{c}{$H\ge16$}\\
Letter & Old & New & Old & New\\
\midrule
1 & \txt{QSTTUVVW} & \txt{QSUW} & \txt{QSTTUVVW} & \txt{QSUW}\\
2 & \txt{PQRSSTUV} & \txt{PQRSSTUV} & \txt{PQRSSTUV} & \txt{PQRSSTUV}\\
3 & \txt{QRRSTU} & \txt{QRRSTU} & \txt{XPQRRSTU} & \txt{XPQRRSTU}\\
4 & \txt{PPQRST} & \txt{PPQRST} & \txt{XPQRST} & \txt{XPQRST}\\
5 & --- & --- & \txt{PS} & \txt{PS}\\
\bottomrule
\end{tabular}
\end{center}
This proves the assertion about the inventory.
\end{proof}

\subhead{The left boundary}
For $0\le\delta\le7$ let $X_\delta$ be the set in the following table, which has
$\delta$ elements.
\begin{center}\smalltable
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$\delta$ & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
\midrule
$X_\delta$ & $\varnothing$ & \txt{3} & \txt{34} & \txt{34A} & \txt{3456} & \txt{3456A} &
  \txt{34567A} & \txt{345678A}\\
\bottomrule
\end{tabular}
\end{center}
We define sets $\mathcal B_{12}^{\delta}$ of families $(L_0,\ldots,L_{11})$. In all of
them $L_0,L_1,L_2$ are chosen as in \eqref{A1:common}. We put $\mathcal
B_{12}^0=\mathcal B_{12}$. The other arms are described by \cref{double:t-low}, and for
$\delta\le5$ the arms at the starts that are missing in the table are those of $\mathcal
B_{12}$ in \cref{lcl:base}.
\begin{itemize}
\item For $\delta=1$ and $\delta=2$ we use the parts I and II of \cref{double:t-low},
respectively. For $\delta=3$ we use the parts II and IV.
\item For $\delta\ge4$ we use part III, where $\{i,j\}=\{7,8\}$ and $\mathsf p,\mathsf
q$ are words whose first letters are $i$ and $j$. For $\delta=4$ and $\delta=5$ we take
$(\mathsf p,\mathsf q)=(\txt{7126},\txt{81})$ or $(\txt{8126},\txt{71})$. For $\delta=5$
we also use part IV.
\item For $\delta=6$ we take either $(\mathsf p,\mathsf q)=(\txt{726},\txt{81})$ and
part V, or $(\mathsf p,\mathsf q)=(\txt{826},\txt{721})$ and part VI.
\item For $\delta=7$ we take $(\mathsf p,\mathsf q)=(\txt{726},\txt{821})$ or
$(\txt{826},\txt{721})$, and we use part VII.
\end{itemize}
In each case an alternative of every part that is used, the pair $(\mathsf p,\mathsf
q)$, the alternatives of $\mathcal B_{12}$ at the other starts and the choice in
\eqref{A1:common} are independent of each other. The alternatives for $\delta=6$ in the
parts V and VI depend on $(\mathsf p,\mathsf q)$ as described.

\tabletitle{double:t-low}{Parts of the sets $\mathcal B_{12}^{\delta}$. In part III the
words belong to the starts $3,4,5,6,i,j$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclc@{}}
\toprule
Part & Starts & Alternatives & Last letters\\
\midrule
I & $3,4,5,6$ & \txt{32 41 5142 6123} & \txt{2123}\\
 & & \txt{32 41 51423 612} & \txt{2132}\\
 & & \txt{32 412 51423 61} & \txt{2231}\\
 & & \txt{32 4123 5142 61} & \txt{2321}\\
\midrule
II & $3,4,5,6$ & \txt{32 42 51 6123} & \txt{2213}\\
 & & \txt{32 423 51 612} & \txt{2312}\\
 & & \txt{32 423 512 61} & \txt{2321}\\
 & & \txt{32 42 5123 61} & \txt{2231}\\
\midrule
III & $3,\ldots,8$ & \txt{32 42 5243 623} $\mathsf p$\txt{354} $\mathsf q$
 & \txt{223341}\\
 & & \txt{32 42 5243 62354} $\mathsf p$\txt{3} $\mathsf q$ & \txt{223431}\\
 & & \txt{32 423 5342 6254} $\mathsf p$\txt{3} $\mathsf q$ & \txt{232431}\\
 & & \txt{32 423 52 6243} $\mathsf p$\txt{354} $\mathsf q$ & \txt{232341}\\
\midrule
IV & $9,10,11$ & \txt{918273546 A2937465 B1725834} & \txt{654}\\
 & & \txt{91827354 A2937465 B17258346} & \txt{456}\\
\midrule
V & $9,10,11$ & \txt{918273546 A2937465 B125834} & \txt{654}\\
 & & \txt{91827354 A2937465 B1258346} & \txt{456}\\
\midrule
VI & $9,10,11$ & \txt{918527346 A2937465 B18354} & \txt{654}\\
 & & \txt{91852734 A2937465 B183546} & \txt{456}\\
\midrule
VII & $9,10,11$ & \txt{9273546 A258374 B193465} & \txt{645}\\
 & & \txt{927354 A2583746 B193465} & \txt{465}\\
\bottomrule
\end{tabular}
\end{center}

The following lemma states the properties of these sets that are required in
\cref{double:delete,double:link}.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:bounds}
For $0\le\delta\le7$ the set $\mathcal B_{12}^{\delta}$ is a bundle on
$\{0^-,\ldots,11^-\}$ that connects $\{0,1,2,3,4,6\}$. Its inventory is
\[
  [\mathcal B_{12}^{\delta}]=[\mathcal B_{12}]-2\sum_{x\in X_\delta}\langle1,x\rangle ,
\]
and at every vertex the same number of words end in $\mathcal B_{12}^{\delta}$ and in
$\mathcal B_{12}$.
\end{lemma}

\begin{proof}
For $\delta=0$ this is part of \cref{A1:bound}. Let $\delta\ge1$. In every word of
\cref{double:t-low} the letters are distinct and the first one is the greatest one.

\case{Inventories}
The four alternatives of part III have the same inventory for a fixed pair $(\mathsf
p,\mathsf q)$, and the alternatives of every other part have the same inventory. The
values are given in the following table, in which the starts $3,\ldots,8$ of part III
are listed for each pair $(\mathsf p,\mathsf q)$. The first three rows are the
inventories of $\mathcal B_{12}$ at the respective starts, by \cref{A1:inv-twelve} and
by the inventory $13+12+14$ at the starts $3,4$.
\begin{center}\smalltable
\begin{tabular}{@{}lcl@{}}
\toprule
Arms & Starts & Inventory\\
\midrule
$\mathcal B_{12}$ & $3,\ldots,6$ & \txt{-/2334456/334}\\
$\mathcal B_{12}$ & $7,8$ & \txt{-/5678/4566/456/5}\\
$\mathcal B_{12}$ & $9,10,11$ & \txt{-/789AAB/57789A/457789/5667/68}\\
\midrule
I & $3,\ldots,6$ & \txt{-/24456/334}\\
II & $3,\ldots,6$ & \txt{-/256/334}\\
III, $(\txt{7126},\txt{81})$ or $(\txt{8126},\txt{71})$ & $3,\ldots,8$ &
  \txt{-/278/3344566/456/5}\\
III, $(\txt{726},\txt{81})$ & $3,\ldots,8$ & \txt{-/8/33445667/456/5}\\
III, $(\txt{826},\txt{721})$ or $(\txt{726},\txt{821})$ & $3,\ldots,8$ &
  \txt{-/2/334456678/456/5}\\
IV & $9,10,11$ & \txt{-/789B/57789A/457789/5667/68}\\
V & $9,10,11$ & \txt{-/289B/5789A/457789/5667/68}\\
VI & $9,10,11$ & \txt{-/889B/579A/457789/5667/68}\\
VII & $9,10,11$ & \txt{-/9B/579A/457789/5667/68}\\
\bottomrule
\end{tabular}
\end{center}
Subtracting the inventories of $\mathcal B_{12}$ gives the change $-2(13)$ for part I,
$-2(13+14)$ for part II and $-2\langle1,10\rangle$ for part IV. For part III with
$\delta\in\{4,5\}$ the change is $-2(13+14+15+16)$. If we start from the arms for
$\delta=5$, then the two changes for $\delta=6$ are
\begin{gather*}
  (-17-12+27)+(-17-27+12)\qquad\text{and}\\
  (-17-18+27+28)+(-17+18-27-28),
\end{gather*}
where the first bracket belongs to the starts $3,\ldots,8$ and the second one to
$9,10,11$. Both sums are $-2(17)$. For $\delta=7$ the change is
\[
  (-17-18+27+28)+(-17-18-27-28)=-2(17+18) .
\]
Hence in each case all members have the asserted inventory.

\case{Last letters}
The arms $L_0,L_1,L_2$ end at $0,0,1$ in some order. By \cref{double:t-low} the arms at
the starts $3,\ldots,6$ end at $1,2,2,3$ in some order for the parts I and II, and the
arms $L_7,L_8$ of $\mathcal B_{12}$ end at $3,4$ in some order. In part III the six arms
end at $1,2,2,3,3,4$ in some order. The arms at the starts $9,10,11$ end at $4,5,6$ in
some order. So each of $0,\ldots,4$ is the last letter of two words, and each of $5$ and
$6$ is the last letter of one word. By \cref{A1:boundary}(iii) the same holds for
$\mathcal B_{12}$.

\case{Exchanges}
We have to connect $0,1,2,3,4,6$ at every member. The choice in \eqref{A1:common} is an
exchange between $0$ and $1$. Consider the four alternatives of part I, II or III in
their cyclic order. The last letters show that the passage from one alternative to the
next one, and from the last one to the first one, is an exchange between the following
pairs.
\begin{center}\smalltable
\begin{tabular}{@{}ccccc@{}}
\toprule
Part & First, second & Second, third & Third, fourth & Fourth, first\\
\midrule
I & $2,3$ & $1,2$ & $2,3$ & $1,3$\\
II & $2,3$ & $1,2$ & $2,3$ & $1,3$\\
III & $3,4$ & $2,3$ & $3,4$ & $2,3$\\
\bottomrule
\end{tabular}
\end{center}
For $\delta\le3$ the two exchanges that are available at an alternative of part I or II
connect $1,2,3$. The arms $L_7,L_8$ of $\mathcal B_{12}$ give an exchange between $3$
and $4$. For $\delta\ge4$ the two exchanges available at an alternative of part III
connect $2,3,4$. If the two pairs $(\mathsf p,\mathsf q)$ are interchanged and the
alternative of part III is kept, then the last letters at $7^-$ and $8^-$ are
interchanged. One of them is $1$ and the other one is $3$ or $4$. For $\delta=6$ we also
replace the alternative of part V by the alternative of part VI with the same last
letters, or conversely. So this is an exchange between $1$ and $3$ or between $1$ and
$4$. Hence $0,1,2,3,4$ are connected in all cases.

For $\delta\in\{1,2,4\}$ the arms at $9^-,10^-,11^-$ are those of $\mathcal B_{12}$, and
their exchanges connect $4,5,6$, as shown in the proof of \cref{A1:bound}. In each of
the parts IV--VII the two alternatives differ by an exchange between $4$ and $6$. So $6$
is connected with $4$ as well.
\end{proof}

We combine the boundaries with the changes in the complete groups. The next proposition
contains the high degrees.

\Needspace{5\baselineskip}
\begin{proposition}\label{double:high}
Let $m\ge12$ and $m-8-2g\le d\le m-1$. For a suitable set $C$ with $m\in C$ and $|C|=d$
there is a strong double system on $1,\{2,\ldots,m\}$ for the graph $D_m(C)$. If
$d=m-1$, then the path at $F_1$ visits $m$ in all members.
\end{proposition}

\begin{proof}
Let $q=m-1-d$, so that $0\le q\le2g+7$. We choose $t=\min\{g,\lfloor q/2\rfloor\}$ and
$\delta=q-2t$. Then $0\le t\le g$ and $0\le\delta\le7$. We choose $t$ complete groups.
Let $X$ be the union of $X_\delta$ and the sets $\{T,V\}$ of the chosen groups. The
elements of $X_\delta$ are at most $10$, those of the sets $\{T,V\}$ are at least $12$,
and $V<W\le m$. So $X\subseteq\{3,\ldots,m-1\}$ and $|X|=q$. Let $D$ be the graph
obtained from $\Lambda_m$ by deleting the edges $1x$ with $x\in X$.

\case{Systems on $D$}
We modify the families of \cref{A1:Lsystems}. The boundary $\mathcal B_{12}$ is replaced
by $\mathcal B_{12}^{\delta}$, and in every chosen group the heads are replaced
according to \cref{double:groups}. All other parts are kept. In particular the heads
$\rho_j$ at the positive starts and the right boundary are unchanged. By
\cref{A1:Lsystems} the original inventory is $2\sum_{e\in E(\Lambda_m)}e$. By
\cref{double:groups,double:bounds} the new inventory is $2\sum_{e\in E(D)}e$. The new
heads have the same centres as the old ones, so the bundles of the centres are changed
only in their first parts, and the same number of words end at every vertex as before.
By \cref{double:bounds} the left boundary connects $\{0,1,2,3,4,6\}$. By
\cref{double:link} with $\ell=6$ and by \cref{double:delete} the new families form a
flexible set of systems on $D$.

\case{Removal of the leaf}
The heads at $0^+$ and $1^+$ are those of \cref{A1:Lsystems}. Hence in all our systems
$R_1$ is nontrivial, and $R_0$ begins with $0,1$ and contains $m$. Therefore $R_0$ has
at least three vertices, and \cref{double:leaf} applies with $l=0$ and $v=1$. It gives a
strong double system on $1,\{2,\ldots,m\}$ for the graph $D-0$, which is $D_m(C)$ with
$C=\{2,\ldots,m\}\setminus X$. The path at $F_1$ is $R_0$ without its first letter, so
it visits $m$.
\end{proof}

\subsection{Low degrees for large cliques}\label{double:s-low}

Let $m\ge12$ and $n=m-2$. We now denote the vertices of the clique by $0,1,\ldots,n$ and
the attaching vertex by $c$, where $c$ is smaller than $0$. By \cref{A1:Nsystems} the
set $\mathfrak N_n$ is a flexible set of systems on the natural order of the complete
graph on $\{0,\ldots,n\}$ without the edge $0n$. We use the subset $\mathfrak N_n'$ that
arises if the alternatives at the starts $7^-,8^-,9^-$ are restricted to
\begin{equation}\label{double:restricted}
\begin{gathered}
  \txt{71604325 807162543 9081536274}\quad\text{and}\\
  \txt{71526043 807162345 9081635274} .
\end{gathered}
\end{equation}
These are the two alternatives of $\mathcal B_{10}$ in \cref{lcl:base} in which $L_9$
ends at $4$. The right boundary is not restricted. The next lemma collects the
properties that we need.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:restrict}
Let $n\ge10$. The set $\mathfrak N_n'$ is a flexible set of systems. In every member
$R_0$ contains $n$, the terminal matching pairs $0^-$ with $1^-$ or $2^-$, and the
following assertions hold for $3\le j<n$.
\begin{enumerate}
\item If $j\ge12$ and $j\equiv0$ or $1$ modulo $4$, then $L_j$ begins with $j,0,j-1$.
\item If $j=11$, then $L_j$ begins with \txt{B190A}. If $j=10$, then $L_j$ is
\txt{A18293705} followed by \txt{46} or \txt{64}.
\item If $j=9$, then $L_j$ ends at $4$.
\end{enumerate}
\end{lemma}

\begin{proof}
We apply \cref{double:delete} with $E'=\varnothing$ to the bundles of $\mathfrak N_n$,
where the left boundary $\mathcal B_{10}$ is replaced by its restriction. The inventory
is unchanged, and by \cref{A1:boundary}(iii) the number of words ending at a vertex is
the same in all members of $\mathcal B_{10}$. In every member of the restricted set the
choice in \eqref{A1:common} and the alternatives at the starts $3,4$ and $5,6$ give
exchanges between $0$ and $1$, between $1$ and $2$ and between $2$ and $3$. The last
letters of the two alternatives in \eqref{double:restricted} are $5,3,4$ and $3,5,4$,
which gives an exchange between $3$ and $5$. So the restricted set is a bundle that
connects $\{0,1,2,3,5\}$. By \cref{double:link}, applied with $\ell=5$ and with $n$ in
place of $m$, the hypothesis (iii) of \cref{double:delete} holds, and $\mathfrak N_n'$
is a flexible set of systems. The assertions about $R_0$ and $0^-$ hold in all members
of $\mathfrak N_n$.

For $10\le j<n$ the head at $j^-$ in \cref{A1:Nsystems} is $\lambda_j$. If $j\ge12$ is
congruent to $0$ or $1$ modulo $4$, then $j$ is the letter $T$ or $U$ of its group, and
$\lambda_j$ begins with $T,0,S$ or with $U,0,T$ by \eqref{A1:heads}. This proves (i).
Assertion (ii) is contained in \eqref{A1:tenlast}, where the head $\lambda_{10}$ has the
centre $5$ and is followed by one of the two tails $(5,4,6)$ and $(5,6,4)$. Assertion
(iii) holds by the choice of the alternatives.
\end{proof}

We cut the arms $L_j$ at the vertices $z_j$ that are defined as follows. Let $J_n$ be
the sequence of all $j$ with $9\le j<n$ that satisfy $j\le11$, or $j\ge12$ and
$j\equiv0$ or $1$ modulo $4$, in decreasing order. Put
\[
  z_j=j-1\ \text{ for }j\ge12,\qquad z_{11}=10,\qquad z_{10}=5,\qquad z_9=4 .
\]
The next proposition contains the low degrees.

\Needspace{5\baselineskip}
\begin{proposition}\label{double:low}
Let $m\ge12$, $n=m-2$ and $0\le p\le|J_n|$, and let $j_1>\cdots>j_p$ be the first $p$
elements of $J_n$. There is a strong double system on $c,\{0,\ldots,n\}$ for the graph
in which $0,\ldots,n$ form a complete graph and $c$ has the $p+2$ contacts
$0,n,z_{j_1},\ldots,z_{j_p}$. In particular, for every $d$ with $2\le d\le m-9-2g$ there
is a strong double system on $1,\{2,\ldots,m\}$ for the graph $D_m(C)$ with a suitable
set $C$ with $m\in C$ and $|C|=d$.
\end{proposition}

\begin{proof}
The numbers $z_j$ with $j\ge12$ are different, at least $11$ and at most $n-2$. So the
vertices $0,n,z_{j_1},\ldots,z_{j_p}$ are different.

\case{Two contacts}
Let $p=0$. By \cref{double:restrict} the hypotheses of \cref{double:two} hold for
$\mathfrak N_n'$ with $y=0$ and $x=n$. The arm $L_n$ does not end at $0$, because $0^-$
is paired with $1^-$ or $2^-$. We obtain a strong double system $\mathfrak D_0$ in which
$n^-$ is an arrival with the path $n,0,c$. The arms $L_j$ with $3\le j<n$ are arms of
members of $\mathfrak N_n'$ and do not contain $c$. The second arrival is $0^-$, $1^-$
or $2^-$.

\case{Further contacts}
Put $j_0=n$. By induction on $p$ we construct a strong double system $\mathfrak D_p$
with the required contacts and with the following properties. In every member $j_p^-$ is
an arrival, and its path is $P_p\,c$ with
\[
  P_0=(n,0),\qquad P_p=(j_p,0,j_p-1)\ \text{ if }p\ge1\text{ and }j_p\ge12,
\]
and, for $p\ge1$, with
\[
  P_p=(11,1,9,0,10)\ \text{ if }j_p=11,\qquad
  P_p=(10,1,8,2,9,3,7,0,5)\ \text{ if }j_p=10 .
\]
If $j_p=9$, the word $P_p$ may depend on the member, since this is the last cut.
The arms $L_j$ with $3\le j<j_p$ are those of a member of $\mathfrak N_n'$. We have seen
this for $p=0$. Let $p\ge1$, let $j=j_p$, $z=z_j$ and $i=j_{p-1}$. We apply
\cref{double:cut} to $\mathfrak D_{p-1}$ with $a=i^-$, $b=j^-$ and the vertex $z$, which
is not yet a contact. The arm $L_j$ does not contain $c$. By \cref{double:restrict} it
contains $z$, and we have to check that the part $z\,Q$ of $L_j$ that starts at $z$
consists of letters that are smaller than $i$ and do not occur in $P_{p-1}$. All letters
of $L_j$ are at most $j<i$.
\begin{itemize}
\item Let $j\ge12$. By \cref{double:restrict}(i) the letters of $z\,Q$ belong to
$\{1,\ldots,j-1\}$. The letters of $P_{p-1}$ are $n,0$ or $i,0,i-1$, and $i-1\ge j$.
\item Let $j=11$. Here $z=10$, and the letters of $z\,Q$ belong to $\{1,\ldots,10\}$.
The letters of $P_{p-1}$ are $n,0$ or $i,0,i-1$ with $i\ge12$.
\item Let $j=10$. Here $z=5$, and $z\,Q$ is $(5,4,6)$ or $(5,6,4)$. None of the letters
$4,5,6$ occurs in $P_{p-1}$, which is $(11,0)$ if $n=11$ and $(11,1,9,0,10)$ if
$n\ge12$.
\item Let $j=9$. Here $z=4$ is the last letter of $L_9$. It does not occur in $P_{p-1}$,
which is $(10,0)$ if $n=10$ and $(10,1,8,2,9,3,7,0,5)$ if $n\ge11$.
\end{itemize}
Thus \cref{double:cut} gives a strong double system $\mathfrak D_p$ with the additional
contact $z$. In every member $j^-$ is an arrival, and its path is the part of $L_j$ up
to $z$ followed by $c$. By \cref{double:restrict} this is the path $P_p\,c$ if $j\ge10$.
For $j=9$ the sequence $J_n$ ends. The other arms $L_h$ with $3\le h<j$ have not been
changed.

\case{Degrees}
Since $m\ge12$ we may write $m=4k+r$ with $k\ge3$ and $0\le r\le3$. For $m=12,13,14$ the
sequence $J_n$ has $1,2,3$ elements, and $g=0$, so that $m-9-2g$ is $3,4,5$. For
$m\ge15$ all of $9,10,11$ belong to $J_n$. The elements $j\ge12$ of $J_n$ are at most
$n-1=4k+r-3$, and their number is $2(k-3)$ if $r\le2$ and $2(k-3)+1$ if $r=3$. Hence
$p+2$ takes all values from $2$ to $|J_n|+2$, where
\[
  |J_n|+2=2k-1\ \text{ for }r\le2,\qquad |J_n|+2=2k\ \text{ for }r=3 .
\]
On the other hand $g=k-3$ for $r\le2$ and $g=k-2$ for $r=3$, and $m-9-2g$ is $2k-3$,
$2k-2$, $2k-1$, $2k-2$ for $r=0,1,2,3$. In each case this number is at most $|J_n|+2$.
Renaming $c,0,\ldots,n$ as $1,2,\ldots,m$ preserves the order and maps $n$ to $m$.
\end{proof}

\subsection{Small cliques}\label{double:s-short}

Let $m\le11$. We apply the same operations to the systems of \cref{s:shortclique}. For
small $d$ we start from the complete graph without one edge on $n+1=m-1$ vertices. The
next lemma applies \cref{double:two,double:cut} to the systems of \cref{s:nearshort}.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:shortlow}
Let $d=2$ and $6\le m\le11$, or let $d=3$ and $8\le m\le11$. For a suitable set $C$ with
$m\in C$ and $|C|=d$ there is a strong double system on $1,\{2,\ldots,m\}$ for the graph
$D_m(C)$.
\end{lemma}

\begin{proof}
Let $n=m-2$, so that $4\le n\le9$, and denote the vertices by $c,0,\ldots,n$ as in
\cref{double:s-low}. By \cref{A2:nearfour,A2:nearsix} there is a flexible set of systems
on the natural order of the complete graph on $\{0,\ldots,n\}$ without the edge $0n$
such that in every member $R_0$ contains $n$ and $0^-$ is paired with $1^-$ or $2^-$.
Hence $L_n$ does not end at $0$. By \cref{double:two} with $y=0$ and $x=n$ there is a
strong double system for the contacts $0$ and $n$, in which $n^-$ is an arrival with the
path $n,0,c$. This settles $d=2$.

Let $m\ge8$, so that $6\le n\le9$. The systems of \cref{A2:nearsix} for $n$ contain the
group of $\mathcal B_{10}$ at the starts $3^-,4^-$, and therefore $L_4$ is \txt{40312}
or \txt{40321} in all of them. Since $4^-$ is not paired with $0^-$, this arm is not
changed in \cref{double:two}. We apply \cref{double:cut} with $a=n^-$, $b=4^-$ and
$z=3$. The part of $L_4$ that starts at $3$ consists of the letters $1,2,3$. They are
smaller than $n$ and do not occur in $(n,0)$. So we obtain a strong double system for
the three contacts $0,3,n$. Renaming $c,0,\ldots,n$ as $1,\ldots,m$ gives the assertion.
\end{proof}

For the other degrees we use a temporary leaf. Let $\Lambda_m$ be the graph on
$\{0,\ldots,m\}$ in which $1,\ldots,m$ form a complete graph and $0$ is a leaf at $1$.
The next lemma treats the case in which $v$ is adjacent to all vertices of the clique.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:full}
Let $4\le m\le11$. There is a strong double system on $1,\{2,\ldots,m\}$ for the
complete graph $D_m(\{2,\ldots,m\})$ in which the path at $F_1$ visits $m$ in every
member. For $m=4$ the paths at $F_1$ and $F_2$ begin with $1,4$ in every member.
\end{lemma}

\begin{proof}
For $6\le m\le11$ let $\mathfrak S$ be the product of $\mathcal F_m$ and $\mathcal
F_m^+$, which is a flexible set of systems on $\Lambda_m$ by \cref{A2:leafshort}. For
$m\in\{4,5\}$ let $\mathfrak S$ be the flexible set of systems on $\Lambda_m$ of
\cref{A2:fourfive-leaf}. In all members of these
sets $R_1$ is nontrivial, and $R_0$ begins with $0,1$ and contains $m$. For $m=4$ the
arm $R_0$ begins with $0,1,4$ and $R_1$ begins with $1,4$. We apply \cref{double:leaf}
with $l=0$ and $v=1$. The path at $F_1$ is $R_0$ without its first letter, and the path
at $F_2$ is $R_1$.
\end{proof}

For the following values of $d$ the deletion of edges at $1$ has been carried out in
\cref{s:shortclique}.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:shorthigh}
Let $m=7$ and $d\in\{4,5\}$, or let $8\le m\le11$ and $4\le d\le m-2$. For a suitable
set $C$ with $m\in C$ and $|C|=d$ there is a strong double system on $1,\{2,\ldots,m\}$
for the graph $D_m(C)$.
\end{lemma}

\begin{proof}
\Cref{A2:tab-q} contains a set $\mathcal Q_m(Y)$ with $|Y|=m-1-d$ for each of these
pairs. For $m=7$ the sets $Y$ have $1$ and $2$ elements, and for $m=8,9,10,11$ they have
$1,2,\ldots,m-5$ elements. In all cases $Y\subseteq\{3,\ldots,8\}$ and $m\notin Y$. By
\cref{A2:deleteone} the product of $\mathcal Q_m(Y)$ and $\mathcal F_m^+$ is a flexible
set of systems on $\Lambda_m-\{1y:y\in Y\}$. By \cref{A2:leafshort} the arm $R_1$ is
nontrivial in all members, and $R_0$ begins with $0,1$ and contains $m$. So
\cref{double:leaf} gives a strong double system for $D_m(C)$ with
$C=\{2,\ldots,m\}\setminus Y$.
\end{proof}

There remain the pairs $(m,d)=(6,4),(6,3),(7,3)$. For them we delete the edges $1y$ with
$y\in Y$, where $Y$ is $\{5\}$, $\{3,5\}$ and $\{3,5,6\}$, respectively. The left arms
consist of the outer bundle $\mathfrak O$, that is, $L_0=0$ and $(L_1,L_2)=(1,210)$ or
$(10,21)$, and of the bundles in \cref{double:t-special}. For $m=7$ there are two such
bundles, one at the starts $3^-,4^-$ and one at $5^-,6^-,7^-$.

\tabletitle{double:t-special}{Left arms for three further sets $Y$.}
\begin{center}\smalltable
\begin{tabular}{@{}cclcc@{}}
\toprule
$m$ & $Y$ & Options & Last letters & Inventory\\
\midrule
6 & \txt{5} & \txt{31 412 5243 6132} & \txt{1232} & \txt{-/23346/345/4}\\
 & & \txt{312 41 5243 6132} & \txt{2132} & \\
 & & \txt{312 431 52 61423} & \txt{2123} & \\
 & & \txt{31 4312 52 61423} & \txt{1223} & \\
\midrule
6 & \txt{35} & \txt{32 43 521 6142} & \txt{2312} & \txt{-/246/345/4}\\
 & & \txt{321 43 52 6142} & \txt{1322} & \\
 & & \txt{321 42 52 6143} & \txt{1223} & \\
 & & \txt{32 42 521 6143} & \txt{2213} & \\
\midrule
7 & \txt{356} & \txt{321 432} & \txt{12} & \txt{-/2/33/4}\\
 & & \txt{32 4321} & \txt{21} & \\
\addlinespace
 & & \txt{52 6243 714} & \txt{234} & \txt{-/47/456/4}\\
 & & \txt{5243 62 714} & \txt{324} & \\
 & & \txt{524 62 7143} & \txt{423} & \\
 & & \txt{52 624 7143} & \txt{243} & \\
\bottomrule
\end{tabular}
\end{center}

For $m=6$ the right arms are those of $\mathcal F_6^+$ in \cref{A2:tab-right}. For $m=7$
the arms $R_2,\ldots,R_7$ are those of $\mathcal F_7^+$, and the other two arms are
\begin{equation}\label{double:sevenright}
  (R_1,R_0)=(\txt{1726354},\txt{0142735})
  \quad\text{or}\quad(\txt{142735},\txt{01726354}) .
\end{equation}
The next lemma contains these three cases.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:special}
Let $(m,d)$ be $(6,4)$, $(6,3)$ or $(7,3)$. For a suitable set $C$ with $m\in C$ and
$|C|=d$ there is a strong double system on $1,\{2,\ldots,m\}$ for the graph $D_m(C)$.
\end{lemma}

\begin{proof}
Let $D=\Lambda_m-\{1y:y\in Y\}$. We show that the arms that we have described form a
left side $\mathcal L$ and a right side $\mathcal R$ for $m$ in the sense of
\cref{A2:side} with $[\mathcal L]+[\mathcal R]=2\sum_{e\in E(D)}e$.

\case{Words and inventories}
In every word of \cref{double:t-special} the letters are distinct and the first one is
the greatest one. The options in every part of the table have the stated inventory. The
inventory of $\mathfrak O$ is $01+12$, so the left arms have the inventories in the
second column of the following table. The third column contains the inventory of the
right arms.
\begin{center}\smalltable
\begin{tabular}{@{}cll@{}}
\toprule
$Y$ & Left arms & Right arms\\
\midrule
\txt{5} & \txt{1/223346/345/4} & \txt{1/46/34566/45566/5566/66}\\
\txt{35} & \txt{1/2246/345/4} & \txt{1/46/34566/45566/5566/66}\\
\txt{356} & \txt{1/2247/33456/44} & \txt{1/47/45677/556677/556677/6677/77}\\
\bottomrule
\end{tabular}
\end{center}
For $m=6$ the right arms are those of $\mathcal F_6^+$, whose inventory is given in
\cref{A2:tab-invf}. For $m=7$ the two options in \eqref{double:sevenright} have distinct
letters, the first one of which is the smallest one, and both have the inventory
\txt{1/47/4677/5567/5}. The options of $\mathcal F_7^+$ at the same starts have the
inventory \txt{1/77/4567/4567/5}. Hence the inventory of the right arms arises from
$[\mathcal F_7^+]$ by adding $14+27+35-17-25-34$, which gives the last row. In each row
the two inventories add up to $2(01)$, twice the sum of the edges $1w$ with
$w\in\{2,\ldots,m\}\setminus Y$, and twice the sum of the edges between the vertices
$2,\ldots,m$.

\case{Last letters and exchanges}
The words of $\mathfrak O$ end at $0,0,1$. For $m=6$ the other left arms end at
$1,2,2,3$ in some order. In the order in which the options are listed, and cyclically,
the passages from one option to the next one are exchanges between $1$ and $2$ and
between $2$ and $3$ alternately. So both exchanges are available at every option. For
$m=7$ the other left arms end at $1,2$ and at $2,3,4$. The two options at $3^-,4^-$
differ by an exchange between $1$ and $2$. The passages between the four options at
$5^-,6^-,7^-$, taken in cyclic order, are exchanges between $2$ and $3$, between $3$ and
$4$, between $2$ and $4$, and between $3$ and $4$, so at every option the vertices
$2,3,4$ are connected. Together with the exchange between $0$ and $1$ in $\mathfrak O$
the left arms connect $\{0,1,2,3\}$ for $m=6$ and $\{0,1,2,3,4\}$ for $m=7$, and the
numbers of words that end at the vertices are $\tau_m(w)$. Hence they form a left side.

For $m=6$ the right side is $\mathcal F_6^+$. For $m=7$ the two options in
\eqref{double:sevenright} end at $4,5$ and at $5,4$, as the options of $\mathcal F_7^+$
at the same starts do. So the right arms form a right side as well.

\case{Conclusion}
By \cref{A2:sides} the product of $\mathcal L$ and $\mathcal R$ is a flexible set of
systems on $D$. In every member $R_1$ is nontrivial, and $R_0$ begins with $0,1$ and has
more than two letters. By \cref{double:leaf} with $l=0$ and $v=1$ there is a strong
double system for $D_m(C)$ with $C=\{2,\ldots,m\}\setminus Y$, and $m\in C$.
\end{proof}

\subsection{Cliques with three and four vertices}\label{double:s-four}

For $m\in\{4,5\}$ and $d\le m-2$ we give the strong double systems directly, as in the
next lemma.

\Needspace{5\baselineskip}
\begin{lemma}\label{double:direct}
Let $(m,d)$ be $(4,2)$, $(5,2)$ or $(5,3)$, and let $C=\{2,\ldots,d\}\cup\{m\}$. The
rows of \cref{double:t-42,double:t-52,double:t-53}, respectively, form a strong double
system on $1,\{2,\ldots,m\}$ for the graph $D_m(C)$. For $m=5$ the path at $F_1$ visits
$5$ in every member.
\end{lemma}

\begin{proof}
Every row describes a family of words at the starts in the heading of the second column,
in this order. The first column lists the last letters of these words, and the last
column lists some of the pairs $uw$ of vertices for which another row of the same table
arises by an exchange between $u$ and $w$. For every row we verify the following from
the table.
\begin{itemize}
\item The letters of every word are distinct, and they are on the side of the first
letter that is prescribed by the start. The words at $F_1$ and $F_2$ begin with $1$ and
have further letters.
\item The pairs of consecutive letters of the words are the edges of $D_m(C)$, each of
them exactly twice. Hence all words are paths of $D_m(C)$.
\item Every vertex occurs exactly twice in the first column.
\item For every pair $uw$ in the last column there is a row whose first column arises by
interchanging one entry $u$ and one entry $w$. The pairs in the last column connect all
vertices $1,\ldots,m$.
\end{itemize}
So every row is a two-fold unit system. The vertices correspond to the pairs of its
terminal matching, and by \cref{lem:exchange} the terminal matchings of the rows form a
flexible set. For $m=5$ the first word of every row contains $5$.
\end{proof}

\tabletitle{double:t-42}{The arms for $m=4$ and $d=2$, where $1$ has the contacts
$2,4$.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Terminal vertices & $F_1,F_2,L_2,R_2,\ldots,L_4,R_4$ & Exchanges\\
\midrule
\txt{23142314} & \txt{142 143 21 24 32 3 4321 4} & $12$, $23$, $34$\\
\txt{23241314} & \txt{142 143 2 24 321 3 4321 4} & $12$, $23$, $34$\\
\txt{24132314} & \txt{142 14 21 243 32 3 4321 4} & $12$, $24$, $34$\\
\txt{24231314} & \txt{142 14 2 243 321 3 4321 4} & $12$, $24$, $34$\\
\txt{32142314} & \txt{143 142 21 24 32 3 4321 4} & $12$, $23$, $34$\\
\txt{32241314} & \txt{143 142 2 24 321 3 4321 4} & $12$, $23$, $34$\\
\txt{42132314} & \txt{14 142 21 243 32 3 4321 4} & $12$, $24$, $34$\\
\txt{42231314} & \txt{14 142 2 243 321 3 4321 4} & $12$, $24$, $34$\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{double:t-52}{The arms for $m=5$ and $d=2$, where $1$ has the contacts
$2,5$.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Terminal vertices & $F_1,F_2,L_2,R_2,\ldots,L_5,R_5$ & Exchanges\\
\midrule
\txt{3224151435} & \txt{153 1542 2 254 321 35 4321 4 5243 5} & $13$, $23$, $34$, $45$\\
\txt{3224153415} & \txt{15243 1532 2 254 321 35 43 4 5421 5} & $13$, $23$, $34$, $45$\\
\txt{3225141435} & \txt{153 1542 2 25 321 354 4321 4 5243 5} & $13$, $23$, $35$, $45$\\
\txt{3225143415} & \txt{15243 1532 2 25 321 354 43 4 5421 5} & $13$, $23$, $35$, $45$\\
\txt{3324151425} & \txt{153 15243 2 254 321 35 4321 4 542 5} & $12$, $23$, $34$, $45$\\
\txt{3324152415} & \txt{153 15243 2 254 321 35 432 4 5421 5} & $12$, $23$, $34$, $45$\\
\txt{3325141425} & \txt{153 15243 2 25 321 354 4321 4 542 5} & $12$, $23$, $35$, $45$\\
\txt{3325142415} & \txt{153 15243 2 25 321 354 432 4 5421 5} & $12$, $23$, $35$, $45$\\
\txt{4223151435} & \txt{1524 1542 2 2543 321 35 4321 4 53 5} & $13$, $23$, $34$, $45$\\
\txt{4223153415} & \txt{1524 1542 2 253 321 35 43 4 54321 5} & $13$, $23$, $34$, $45$\\
\txt{4323151425} & \txt{1524 153 2 2543 321 35 4321 4 542 5} & $12$, $23$, $34$, $45$\\
\txt{4323152415} & \txt{154 15243 2 253 321 35 432 4 5421 5} & $12$, $23$, $34$, $45$\\
\txt{5223141435} & \txt{15 1542 2 253 321 354 4321 4 5243 5} & $13$, $23$, $35$, $45$\\
\txt{5223143415} & \txt{15 152 2 2543 321 354 423 4 53421 5} & $13$, $23$, $35$, $45$\\
\txt{5323141425} & \txt{15 15243 2 253 321 354 4321 4 542 5} & $12$, $23$, $35$, $45$\\
\txt{5323142415} & \txt{15 15243 2 253 321 354 432 4 5421 5} & $12$, $23$, $35$, $45$\\
\bottomrule
\end{tabular}
\end{center}
\tabletitle{double:t-53}{The arms for $m=5$ and $d=3$, where $1$ has the contacts
$2,3,5$.}
\begin{center}\smalltable
\begin{tabular}{@{}lll@{}}
\toprule
Terminal vertices & $F_1,F_2,L_2,R_2,\ldots,L_5,R_5$ & Exchanges\\
\midrule
\txt{3224151435} & \txt{15243 13542 2 254 321 35 4321 4 513 5} & $13$, $23$, $34$, $45$\\
\txt{3224153415} & \txt{15243 1532 2 254 321 35 4213 4 5431 5} & $13$, $23$, $34$, $45$\\
\txt{3225141435} & \txt{15243 13542 2 25 321 354 4321 4 513 5} & $13$, $23$, $35$, $45$\\
\txt{3225143415} & \txt{15243 1532 2 25 321 354 4213 4 5431 5} & $13$, $23$, $35$, $45$\\
\txt{3324151425} & \txt{15423 15243 2 254 321 35 431 4 5312 5} & $12$, $23$, $34$, $45$\\
\txt{3324152415} & \txt{15423 153 2 254 321 35 4312 4 52431 5} & $12$, $23$, $34$, $45$\\
\txt{3325141425} & \txt{15423 15243 2 25 321 354 431 4 5312 5} & $12$, $23$, $35$, $45$\\
\txt{3325142415} & \txt{153 15243 2 25 321 354 4312 4 54231 5} & $12$, $23$, $35$, $45$\\
\txt{4223151435} & \txt{1524 13542 2 2543 321 35 4321 4 513 5} & $13$, $23$, $34$, $45$\\
\txt{4223153415} & \txt{15324 152 2 2543 321 35 4213 4 5431 5} & $13$, $23$, $34$, $45$\\
\txt{4323151425} & \txt{1524 15423 2 2543 321 35 431 4 5312 5} & $12$, $23$, $34$, $45$\\
\txt{4323152415} & \txt{1524 153 2 2543 321 35 4312 4 54231 5} & $12$, $23$, $34$, $45$\\
\txt{5223141435} & \txt{13425 1542 2 253 321 354 4321 4 513 5} & $13$, $23$, $35$, $45$\\
\txt{5223143415} & \txt{15 1532 2 2543 321 354 4213 4 52431 5} & $13$, $23$, $35$, $45$\\
\txt{5323141425} & \txt{125 15423 2 253 321 354 431 4 51342 5} & $12$, $23$, $35$, $45$\\
\txt{5323142415} & \txt{15 15243 2 253 321 354 4312 4 54231 5} & $12$, $23$, $35$, $45$\\
\bottomrule
\end{tabular}
\end{center}

For example, the first row of \cref{double:t-42} has the words \txt{142}, \txt{143},
\txt{21}, \txt{24}, \txt{32}, \txt{3}, \txt{4321}, \txt{4}. They contain the pairs
$14,24,14,34,12,24,23$ and $34,23,12$, which are the five edges $12,14,23,24,34$, each
twice. The first two words end at $2$ and $3$, and interchanging these two entries of
the first column gives the first column of the fifth row, as the pair $23$ in the last
column requires.

All cases of \cref{double:coverage} are now settled, and we can complete the proof of
\cref{prop:dense}.

\begin{proof}[Proof of \cref{prop:dense}(iii)]
Let $m=|V(K)|+1$ and let $d$ be the number of neighbours of $v$ in $K$. Then $m\ge4$ and
$2\le d\le m-1$. By the statements listed in \cref{double:coverage} there is a set $C$
with $m\in C$ and $|C|=d$ and a strong double system on $1,\{2,\ldots,m\}$ for the graph
$D_m(C)$. We choose a bijection from $V(K)$ to $\{2,\ldots,m\}$ that maps $r$ to $m$ and
the set of neighbours of $v$ to $C$, and we give $K$ the corresponding order. This gives
a strong double system on $v,K$ ending at $r$.

If $v$ is adjacent to all vertices of $K$, then $d=m-1$, and the path at $F_1$ visits
$r$ by \cref{double:full} for $m\le11$ and by \cref{double:high} for $m\ge12$. If
$|V(K)|=4$, then $m=5$. In this case the path at $F_1$ visits $r$ by
\cref{double:direct} for $d\in\{2,3\}$ and by \cref{double:full} for $d=4$. If
$|V(K)|=3$ and $v$ is adjacent to all vertices of $K$, then $m=4$, and the paths at
$F_1$ and $F_2$ begin with the edge $vr$ by \cref{double:full}.
\end{proof}

\Needspace{12\baselineskip}
\begingroup
\fontsize{10}{12}\selectfont
\setlength{\bibsep}{4pt}

\endgroup
\end{document}